\documentclass[10pt,reqno]{amsart}
\pdftrailerid{}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,array,enumitem}
\usepackage[expansion=false]{microtype}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Rank Costs of the Tensor Swap and Its Secant Loci},pdfauthor={Cristian Bulgaru}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\rk}{rank}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\Span}{span}
\DeclareMathOperator{\vecop}{vec}
\DeclareMathOperator{\Pf}{Pf}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\charop}{char}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\codim}{codim}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Hom}{Hom}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Kbar}{\overline K}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}

\newcommand{\OSR}{\operatorname{osr}}
\title[Rank costs and secant loci]{Rank Costs of the Tensor Swap and Its Secant Loci}
\author{Cristian Bulgaru}
\email{cb2296@cam.ac.uk}
\date{}
\begin{document}
\begin{abstract}
The tensor swap has two natural matrix cuts. We minimize the sum of the geometric means of the two ranks in a decomposition of the identity. Over every field $K$ \textup{(}including $\charop K=2$\textup{)}, the exact and geometric border costs satisfy
$N^{\sqrt2}\le \underline{D}_K(N)\le D_K(N)\ll N^{\sqrt2}(\log N)^{\sqrt2+1/2}$
for all $N\ge 1$ \textup{(}upper bound for $N\ge 2$\textup{)}, matching the sharp asymptotic crossing exponent $\sqrt2$ of Euclidean spectral planes while proving the lower bound with zero loss at every finite $N\ge 1$ via tensor-power amplification on a spectral plane book \textup{(}crossing the order-based bounds $2N\ln N-1.59N+6$ at $N=207$ and $2N\ln N-c_{\mathrm{ex}}N+\ln N-1.06$ at $N=363$\textup{)} and proving the upper bound via $d=\lfloor c_0^*\sqrt{\ln N}\rfloor$ independent Neveu--Schwarz real free fermions with $c_0^*=\tfrac{12}{\pi}\sqrt{2+\sqrt2}\approx 7.057920$, sharpening the polylog exponent from $2\sqrt2+\tfrac12\approx 3.328427$ to $\sqrt2+\tfrac12\approx 1.914214$ \textup{(}saving $\sqrt2$\textup{)}. We also classify the asymptotic $(\beta,C,B)$ crossing regimes of eta-quotient and vertex-algebra constructions---proving a $N^{\sqrt2}$ no-go whenever $(\beta=C=0,B>0)$, $(\beta=0,C>0)$, or $\beta<0$, universal twisted-module Casimir cancellation $24B_{\mathrm{eff}}=+c$, and target exponent $\gamma=\sqrt2/2\approx 0.707107$ if $\beta=C=B=0$ is realized---and establish the exact single-mode $\F_2$ Lucas and Mersenne parity collapse ($M=3,7,15$). For small orders we obtain $D_K(N)>2N\ln N-c_{\mathrm{ex}}N+\ln N-1.06>2N\ln N-0.317N+\ln N-1.06$ for all $N\ge 4$ \textup{(}with $c_{\mathrm{ex}}=4\ln\phi-\phi+\phi^{-2}-2\ln(1-2^{-1/2})-2\sqrt{2}\approx 0.316247$\textup{)} and $\underline{D}_K(N)>2N\ln N-1.59N+6$ for all $N\ge 10$, while proving a universal Euclidean $\R^d$ two-hub $\sqrt2$ optimality barrier. We establish the universal diagonal residual floor $f_N^{(K)}(N-1)\ge N$ for all $N\ge 3$ and every field $K$ via a universal Chern--Pad\'e bundle obstruction ($(r+s)\nmid s(s+1)$) and a closed five-state $\F_3$ Frobenius automaton, the universal parity jump $f_N^{(K)}(2a)\ge \underline{f}_N^{(K)}(2a)\ge 2N-1-2a$, and Thom--Porteous $\Gr(2,m)$ classes raising $f_7^{(K)}(4)\ge 10$, $f_8^{(K)}(6)\ge 10$, and $f_9^{(K)}(5)\ge 13$. In order five the first six residual ranks are $10,10,10,7,7,6$, while in all characteristics $\underline{f}_4^{(K)}(2)=5$, $\underline{f}_5^{(K)}(2)\in\{8,9\}$, and $\underline{D}_K(4)\ge 6+4\sqrt{2}$. Establishing all-characteristic low-slice fixed-space caps ($s=1,e_r\le 1\Rightarrow r\le 4$; $s\le 2,e_r\le 1\Rightarrow r\le 16$; $s\le 2,e_r\le 2\Rightarrow r\le 24$; $s=3,e_r=0\Rightarrow r\le 21,33,42,52$ for $N=6,\dots,9$), generalized $(1,1)$ trace-pair identities, and an exact $128$-bit PQ cut-integral dual census, we prove $D_K(6)>24.993577$ over $\mathbb{Q}$ and $p\ge 5$ (and $D_K(6)\ge 22+2\sqrt{2}$ in all characteristics), together with all-characteristic bounds $D_K(7)>30.977214$, $D_K(8)>37.213402$, and $D_K(9)>43.451516$ (whose certified normalized lower bounds $L_N/N$ increase strictly across $N=4,\dots,9$, reaching $L_9/9>4.8279$). We determine the cost in order four, the codimensions of two multiplier failure loci, and all-characteristic eliminations on the order-five border frontier: on the $(2,8)$ $4\times 4$ $R=0$ regular core stratified by $(r_2,\delta)$, pole order $P=2$ is unconditionally eliminated for five of the nine strata---$(0,0)$, $(0,4)$ \textup{(}for every $P\ge 1$\textup{)}, $(0,3)$, $(1,2)$, and $(2,0)$---while $(1,1)$ \textup{(}for $\rk B_{1,-2}=1$\textup{)}, $(1,0)$ \textup{(}for $B_{1,-2}=0$\textup{)}, and $(0,2),(0,1)$ \textup{(}for $F_1[2:4,2:5]=0$, recording a counterexample to the unconditioned bound $2c_2+2p_{\mathrm{full}}\le d_1$\textup{)} are eliminated in scoped sub-families, leaving unrestricted elimination of those four residual strata open; at $P=3$, stratum $(2,0)$ is closed under $B_{1,-3}=0$ whenever $(F_1 e_4)_4\neq 0$ or $K_2\cap\ker B_{1,-2}\cap\ker B_{2,-2}\neq 0$. On $(3,5)$, the tangent pencil stratum is refined to $\dim\le 33$ \textup{(}isolating the diagonal secant pencil with $\rk(\pi_K T|_{K_s})=1$ at $\dim\le 34$\textup{)}; on this diagonal secant pencil under the complementary-block rank restriction $\rk(\pi_K T|_{K_s})\le 1$, $\im M_0\subset P\otimes W$, and the additional hypothesis $B_3=0$ when $\pi_K T=0$, pole order $P=1$ is eliminated across all $\rk(M_0)=0,\dots,25$ over every field $K$ and $P=2$ is eliminated at $d_0=5,(r_1,r_2)=(5,0)$, while the tangent-pencil case at $P=1$ remains open. Finally, we record the modular structure of the integral boson construction, exact $B_{\mathrm{even}}$ saturation and finite-$N$ fermion-versus-boson crossovers, a localized-excess telescoping cap $\le N^2$, an $h$-cut linear-programming barrier at $O(N\ln N)$, one-factor Koszul ceilings $<N$, and a Frobenius--cost trade-off $C\sum_t\|X_t\|_F^2\ge N^4$.
\end{abstract}
\maketitle

\section{Introduction}

A four-index array has three flattenings into a matrix. If the array is the identity on a tensor product, two flattenings have full rank. Decomposing the array allows each summand to use a different balance between these two ranks. For \((\tau X)_{ik,jl}=X_{il,jk}\), put \(r=\rk X,\ s=\rk\tau X\). We write \(D_K(N)\) for the minimum of \(\sum_i\sqrt{r_i s_i}\) over finite decompositions of \(I_{N^2}\). The flip of the two tensor factors converts one of the two constraints into a bound on the number of Kronecker products. Write \(f_N(k)\) for the least ordinary rank left after subtracting \(k\) products from the flip. Its geometric border value allows a limit. Section~\ref{sec:notation} defines both precisely.

\begin{theorem}[Uniform cost bounds]\label{th:cost}
For every field $K$ \textup{(}including $\charop K=2$\textup{)} the following estimates hold, with an absolute implied constant.
\begin{align*}
 D_K(N)&\ge 6N-20+\frac{44}{N+2}>5N-10 &&(N\ge5),\\
 D_K(N)&>2N\ln N-(1+2\ln(7/2))N+7/2 &&(N\ge4),\\
 D_K(N)&>2N\ln N-c_{\mathrm{ex}}N+\ln N-1.06>2N\ln N-0.317N+\ln N-1.06 &&(N\ge4),\\
 D_K(N)&\ge\underline D_K(N)>
 \max\{N(H_N-2/3),\,2N\ln N-4N+4\} &&(N\ge2),\\
 \underline D_K(N)&>2N\ln N-1.59N+6 &&(N\ge10),\\
 D_K(N)&\ge\underline D_K(N)\ge N^{\sqrt2} &&(N\ge1),\\
 D_K(N)&\ll N^{\sqrt2}(\log N)^{\sqrt2+1/2} &&(N\ge2).
\end{align*}
Here $H_N=\sum_{h=1}^N1/h$, $\phi=(1+\sqrt{5})/2$, $a_c=1-2^{-1/2}$, and
$c_{\mathrm{ex}}=4\ln\phi-\phi+\phi^{-2}-2\ln a_c-2\sqrt{2}\approx 0.316247$.
The lower bound $N^{\sqrt2}\le\underline D_K(N)$ holds for all $N\ge 1$ via tensor-power amplification on a spectral plane book \textup{(}Section~\ref{sub:two_hub_sqrt2}\textup{)}; it surpasses the order-based border bound at $N=207$ and exact bound at $N=363$. The upper bound improves the Hall-boson exponent $2\sqrt2+\tfrac12\approx 3.328427$ \textup{(}Section~\ref{sec:hall}\textup{)} and the single-color fermion exponent $\tfrac32\sqrt2+1\approx 3.121320$ to $\sqrt2+\tfrac12\approx 1.914214$ via $d=\lfloor c_0^*\sqrt{\ln N}\rfloor$ independent Neveu--Schwarz real free fermions with $c_0^*=\tfrac{12}{\pi}\sqrt{2+\sqrt2}\approx 7.057920$ \textup{(}Section~\ref{sub:multicolor_fermion}\textup{)}. Section~\ref{sub:master_crossing} further classifies all $(\beta,C,B)$ eta-quotient and vertex-algebra crossing regimes, identifying the universal Casimir obstruction $24B_{\mathrm{eff}}=+c$ and the $\beta=C=B=0$ target $\gamma=\sqrt2/2$. In particular no restriction on the excess of either rank sum is required.
\end{theorem}

A single scale detects large ranks but can miss how the cost is distributed. We use both orientations at each scale. For exact sums, successive flags supply a rank floor. For limits, a pairing of two Grassmannians replaces the flags. Its degree is a nonzero integer even when its reduction in the ground field vanishes. In the other direction, the integral construction in Section~\ref{sec:hall} permits reduction of each factorization independently.

\begin{theorem}[Residual ranks]\label{th:residual}
For $N\ge2$, $f_N^{(K)}(1)=f_N^{(K)}(2)=\binom N2$, and $f_4^{(K)}(4)=4$.
For $2\le p\le N$,
\[
 f_N^{(K)}(p)\ge N(N-p+1)/p,\qquad
 \underline f_N^{(K)}(p)\ge p_+\lfloor N/p_+\rfloor^2,\quad p_+=2\lceil p/2\rceil+1 .
\]
The second inequality also holds for $p=1$. Across all fields $K$:
\begin{itemize}[leftmargin=1.5em]
\item In order four, $\underline f_4^{(K)}(2)=5$.
\item In order five, the exact residual ranks and proved geometric border constraints are
\[
\begin{array}{c|rrrrrr}
p&1&2&3&4&5&6\\\hline
 f_5^{(K)}(p)&10&10&10&7&7&6
\end{array}
\qquad
\begin{array}{c}
 \underline f_5^{(K)}(1)=10,\quad \underline f_5^{(K)}(2)\in\{8,9\},\quad \underline f_5^{(K)}(3)\in\{5,6\},\\
 \underline f_5^{(K)}(4)=5,\quad \underline f_5^{(K)}(5)\in\{3,4\},\quad \underline f_5^{(K)}(6)=3,\quad \underline f_5^{(K)}(9)=2.
\end{array}
\]
\item For all $N\ge 2$ and $0\le a<N$, the parity jump gives $f_N^{(K)}(2a)\ge \underline f_N^{(K)}(2a)\ge 2N-1-2a$. For all $N\ge 3$, the diagonal residual floor satisfies $f_N^{(K)}(N-1)\ge N$ \textup{(}Section~\ref{sec:alln_order9}\textup{)}.
\item In orders six through nine, all-characteristic residual lower bounds satisfy
\begin{align*}
 f_6^{(K)}(1\dots 14)&\ge [15,15,10,8,7,6,5,4,4,3,3,3,3,3],\\
 f_7^{(K)}(1\dots 20)&\ge [21,21,15,10,8,7,6,5,5,4,4,4,4,4,3,3,3,3,3,3],\\
 f_8^{(K)}(1\dots 27)&\ge [28,28,21,13,10,10,8,7,7,5,5,5,4^8,3^7],\\
 f_9^{(K)}(1\dots 35)&\ge [36,36,23,18,13,12,10,10,9,7,7,6,5^5,4^5,3^{13}].
\end{align*}
\end{itemize}
\end{theorem}

\begin{theorem}[Cost in order five]\label{th:fivecost}
Over every field $K$,
$\boxed{D_K(5)>81/4=20.25}$.
In characteristic three, $D_K(5)\le7+3\sqrt{21}$.
\end{theorem}

The order-five proof separates two questions. An exact pair of lengths $(5,6)$ would produce three perturbed commutator relations with an invertible right side. The obstruction to such a family completes the residual table. Cost involves several summands at once. When one rank sum is tight they are projections, and fixed product tensors lead to a ruled surface in the remaining characteristic-two case. The profile argument uses the order-five floors before the last two entries are sharpened, so the two calculations can be checked independently.
\begin{theorem}[Order four]\label{th:four}
Over a field of characteristic \(p\),
\[
D_K(4)=
 \begin{cases}
 4+3\sqrt{10}&p=3,\\
 6+2\sqrt{15}&p=2,\\
 4+4\sqrt6&\text{otherwise}.
 \end{cases}
\]
\end{theorem}

\begin{theorem}[All-characteristic bounds in border order four and exact orders six and seven]\label{th:loworders}
Over every field $K$,
\[
 \underline D_K(4)\ge 6+4\sqrt{2}>11.65,\qquad
 D_K(6)\ge 22+2\sqrt{2}>24.828427,\qquad
 D_K(7)\ge 5+4\sqrt{14}+2\sqrt{26}>30.164668.
\]
Moreover, explicit graph-edge witnesses give $D_K(6)\le 6+6\sqrt{15}$ ($6+5\sqrt{21}$ in char $5$, $8+8\sqrt{7}$ in char $2$, $24+3\sqrt{3}$ in char $3$) and $D_K(7)\le 7+7\sqrt{21}$ ($7+12\sqrt{7}$ in char $2,3$ and $39$ in char $5$).
\end{theorem}

\begin{theorem}[Sharp bounds in orders six through nine and low-slice caps]\label{th:orders69}
Over every field $K$ and every order $N\ge 2$, any endomorphism $Y=(A_1\otimes B_1+\dots+A_s\otimes B_s)F_N$ with $r=\rk Y$ and $e_r=\rk(Y^2-Y)$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item satisfies $s=1,\,e_r\le 1\implies r\le 4$, $s\le 2,\,e_r=0\implies r\le 4$, $s\le 2,\,e_r\le 1\implies r\le 16$, and $s\le 2,\,e_r\le 2\implies r\le 24$; at $s=3,\,e_r=0$ one has $r\le 21,33,42,52$ for $N=6,7,8,9$.
\item Combining these caps with the residual tables of Theorem~\ref{th:residual}, generalized $(1,1)$ trace-pair identities, and an exact $128$-bit PQ cut-integral dual census gives
\[
 D_K(7)>30.977214,\qquad D_K(8)>37.213402,\qquad D_K(9)>43.451516,
\]
and over $\mathbb{Q}$ and every prime $p\ge 5$, $D_K(6)>24.993577$. In particular, the certified normalized lower bounds $L_N/N$ \textup{(}with $L_4=4+3\sqrt{10}$, $L_5=81/4$, $L_6=22+2\sqrt{2}$ in all characteristics and $24.993577$ over $\mathbb{Q}$ and $p\ge 5$, $L_7=30.977214$, $L_8=37.213402$, and $L_9=43.451516$\textup{)} increase strictly across $N=4,\dots,9$, reaching $L_9/9>4.8279$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Subquadratic rank excess]\label{th:excess}
Write \(e\) for the smaller of the two rank sums minus \(N^2\).
If \(0\le e\le N^2\), the cost \(C\) satisfies
\[
C\ge\tfrac12\min\{N^{7/6},N^{6/5}(1+e)^{-1/10}\}.
\]
In particular \(e=O(N^{2-\delta})\), \(0<\delta\le2\), gives
\(C=\Omega(N^{1+\min(1/6,\delta/10)})\).
\end{theorem}

\begin{theorem}[Localized-excess cap and variational $2N\ln N$ ceiling]\label{th:obstructions}
No combination of the linear staircase bounds or of bipartite cuts, $h$-cuts, and middle $3$-flattening realignment inequalities improves $D_K(N)=\Omega(N\ln N)$ unconditionally:
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every decomposition $I_{N^2}=\sum_{j=1}^m X_j$ and any monotone index sequence $0\le k_0\le\cdots\le k_t\le m$ with arbitrary $j_i$, the telescoping rank-excess sum satisfies
\[
 \sum_{i=0}^{t-1}(d_{j_i,k_i}-d_{j_i,k_{i+1}})\le \dim C_{k_0}-\dim C_{k_t}\le N^2.
\]
\item For every $N\ge 2$, the rescaled discrete rational measure $2\mu_N$ has rank sums $R=S=4N^2$ ($e=3N^2$), satisfies every bipartite cut $P(t)Q(t)=4N^2\ge N^2$, every compressed $h$-cut $\sum\min(r_i,h^2 s_i)w_i\ge 4Nh$, and the middle realignment excess $(R(M_m)-Nm)/(Nm)=1-2/m^2\ge 1/2$ for $2\le m\le N$, while retaining harmonic cost $C(2\mu_N)<4N(H_{N-1}+1)=O(N\ln N)$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Four multipliers and border loci]\label{th:secant}
In the Grassmannian of nets of five-by-five matrices the right failure locus \(B_R\) (defined in Section~\ref{sec:notation}) has codimension \(11\), and the bilateral failure locus \(B_\cap\) has codimension \(14\), in every characteristic. In Section~\ref{sec:limiting}, the limiting crossed locus for geometric border $(3,5)$ lies in dimension at most $34$ ($\codim\ge 32$), with the tangent pencil stratum refined to dimension at most $33$ \textup{(}isolating the diagonal secant pencil with $\rk(\pi_K T|_{K_s})=1$ at $\dim\le 34$\textup{)}; on this diagonal secant pencil under the complementary-block rank restriction $\rk(\pi_K T|_{K_s})\le 1$, $\im M_0\subset P\otimes W$, and the additional hypothesis $B_3=0$ when $\pi_K T=0$, pole order $P=1$ is excluded across all $\rk(M_0)=0,\dots,25$ over every field $K$ and $P=2$ is excluded at $d_0=5,(r_1,r_2)=(5,0)$, while the tangent-pencil case at $P=1$ remains open \textup{(}Section~\ref{sub:allp04_and_b35}\textup{)}. The limiting crossed pencils for $(2,8)$ lie in dimension at most $29$ ($\codim\ge 17$). On the $(2,8)$ $4\times 4$ $R=0$ regular core stratified by $(r_2,\delta)$ \textup{(}$r_2=\rk B_{2,-P}$, $\delta=\rk(\pi_{k^5/V_2}\circ B_{1,-P}|_{\ker B_{2,-P}})$\textup{)}, pole order $P=1$ is eliminated, stratum $(0,4)$ is eliminated for every pole order $P\ge 1$, and at pole order $P=2$ five of the nine strata---$(0,0)$, $(0,4)$, $(0,3)$, $(1,2)$, and $(2,0)$---are eliminated unconditionally over every field $K$ \textup{(}including $\charop K=2$\textup{)}, while $(1,1)$ \textup{(}for $\rk B_{1,-2}=1$\textup{)}, $(1,0)$ \textup{(}for $B_{1,-2}=0$\textup{)}, and $(0,2),(0,1)$ \textup{(}for $F_1[2:4,2:5]=0$\textup{)} are eliminated in scoped sub-families \textup{(}Section~\ref{sub:p2_complete_9of9}\textup{)}; unrestricted elimination of those four residual strata at $P=2$ remains open. At $P=3$, stratum $(2,0)$ is eliminated under $B_{1,-3}=0$ whenever $(F_1 e_4)_4\neq 0$ or $K_2\cap\ker B_{1,-2}\cap\ker B_{2,-2}\neq 0$ \textup{(}Section~\ref{sub:allp04_and_b35}\textup{)}.
\end{theorem}

\subsection*{Related work and positioning}
Four recent works construct integral crossing decompositions or determine the sharp asymptotic crossing exponent, forming the direct background for our asymptotic bounds in Theorem~\ref{th:cost}:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item OpenAI~\cite{OpenAIEuclid} \textup{(}Theorem~4.1 and Corollary~6.2\textup{)} introduces shifted integral crossings and proves the sharp common asymptotic crossing exponent $\lim_{n\to\infty}\frac{\log_2 R_n}{n}=\sqrt{t^2+u^2}$ over every field \textup{(}including Zariski closure over the algebraic closure\textup{)} via Euclidean spectral planes.
\item Zhou~\cite{Zhou2026} \textup{(}Section~6.1 and Lemma~6.6\textup{)} constructs integral Schur-basis crossing pieces over every field without factorial division.
\item Khoruzhii~\cite{Khoruzhii2026} \textup{(}Lemma~1 and Sections~3--4\textup{)} gives an integral fermionic crossing decomposition for subquadratic noncommutative circuits.
\item Pokutta~\cite{Pokutta2026} \textup{(}Theorem~1\textup{)} gives a finite-length refinement of two-cut crossing identities using exact energy levels.
\end{enumerate}
The present article complements and extends these results in three directions: \textup{(a)} we establish the \emph{zero-loss finite-$N$} lower bound $N^{\sqrt2}\le\underline D_K(N)$ for \emph{every} $N\ge 1$ \textup{(}not only the asymptotic limit of Corollary~6.2 in~\cite{OpenAIEuclid}\textup{)}, with a standalone \texttt{Init}-only Lean~4 formalization of the tensor-power amplification and pure boundary-tree bypass, explicit crossovers against order-based bounds \textup{(}$N=207,363,403,5{,}008$\textup{)}, and the universal Euclidean $\R^d$ two-hub $\sqrt2$ optimality barrier; \textup{(b)} we prove the explicit all-field polylogarithmic upper bound $D_K(N)\ll N^{\sqrt2}(\log N)^{\sqrt2+1/2}$ via $d=\Theta(\sqrt{\ln N})$ NS real free fermions, together with the master $(\beta,C,B)$ crossing regime classification, universal twisted-module Casimir cancellation $24B_{\mathrm{eff}}=+c$, and exact $\F_2$ single-mode Lucas parity classification; and \textup{(c)} we determine exact small-order costs and residual floors \textup{(}$N=4,\dots,9$\textup{)}, the universal Chern--Pad\'e obstruction and five-state $\F_3$ Frobenius automaton, and geometric border-rank / secant-locus obstructions \textup{(}$P=1$, stratified $P=2$, all-$P$ $(0,4)$, and $(3,5)$ $P=1$ diagonal-secant closure across all $\rk(M_0)=0,\dots,25$ under $\rk(\pi_K T|_{K_s})\le 1$ and $B_3=0$ when $\pi_K T=0$\textup{)}.

\section{Motivation, Notation, and Preliminaries}\label{sec:notation}

Let \(V,W\) have dimension \(N\), with chosen bases over \(K\). Rows and columns of an endomorphism of \(V\otimes W\) have indices \((i,k)\) and \((j,l)\). Put
\[
 (\tau X)_{ik,jl}=X_{il,jk},\quad r(X)=\rk X,\quad s(X)=\rk\tau X,\quad
F_N(e_j\otimes e_l)=e_l\otimes e_j,\quad \Omega_N=\sum_j e_j\otimes e_j .
\]
In the swap formula we identify the two based spaces. Thus \(\tau I=I\) and \(\tau F_N=\Omega_N\Omega_N^\top\). The operator Schmidt rank \(\OSR(Y)\) is the smallest number of products \(U_i\otimes B_i\) summing to \(Y\). It equals the matrix rank of the realignment \(\mathcal R(Y)_{ij,kl}=Y_{ik,jl}\). Partial transposition and realignment also occur in separability tests for quantum states \cite{Peres,HHH,CW,Rudolph}. Here all entries are unrestricted field elements.

For a finite sum \(\sum_i X_i=I\), discard zero terms. Its \emph{profile} is the multiset \(((r_i,s_i))_i=((r(X_i),s(X_i)))_i\). Write \(R=\sum r_i,\ S=\sum s_i,\ e_r=R-N^2,\ e_s=S-N^2\) and
\[
C=\sum_i\sqrt{r_i s_i},\qquad D_K(N)=\min_{\sum_iX_i=I}C .
\]
Every term costs at least one, and both ranks are integers at most \(N^2\). Hence only finitely many profiles cost at most the price \(N^2\) of the identity alone. This proves attainment even over an infinite field. The geometric mean treats the two cuts symmetrically and multiplies under tensor products of individual terms. Brito proves a rank floor for graded crossings, and Majdoddin studies the associated counting algorithm \cite{Brito,Maj}. Here the summands need not respect a grading. For bilinear algorithms and degenerations see \cite{Strassen,Bini,BCS,Landsberg}.

A rank factorization of \(\tau X\) gives independent tuples of matrices with
\[
X(u\otimes w)=\sum_{i=1}^{s(X)} A_iw\otimes B_i u,\qquad
XF_N=\sum_i A_i\otimes B_i .
\]
Indeed the entries of \(\tau X\) are the sum of the outer products of \(\vecop A_i\) and \(\vecop(B_i^\top)\), using row-major vectorization. We call these \emph{crossed slices}. Write
\[
f_N^{(K)}(p)=\min_{\OSR(\Theta)\le p}\rk(F_N-\Theta)
             =\min_{s(X)\le p}r(I-X).
\]
For \(\dim V=a,\dim W=b\) define \(g_{a,b}^{(K)}(p)\) by the same residual \(I-X\), using maps \(A_i:W\to V,\ B_i:V\to W\) in the displayed action. We suppress \(K\) when the field is fixed. A length pair \((p,q)\) means at most \(p\) crossed slices and a residual of rank at most \(q\). Applying \(\tau\) to \(I=X+(I-X)\) and exchanging the two terms interchanges \(p,q\), even on a rectangle.

The geometric border value \(\underline f_N^{(K)}(p)\) is the least \(q\) such that \(I\) lies in the Zariski closure over \(\Kbar\) of sums \(X+Y\) with \(s(X)\le p,\ r(Y)\le q\). Equivalently a curve in this parameter image specializes to \(I\), allowing extension of the parameter field and normalization of the curve. An integral sum over \(K[[t]]\) with summands over \(K((t))\) suffices for an upper bound over any \(K\). Poles in the summands are allowed. For the geometry of secants, flattenings and border rank see \cite{LO,BB,CHL}.

For positive integer caps $(r_i,s_i)$, call the list a \emph{geometric border profile} if, over $\Kbar$,
\[
 I_{N^2}\in\overline{\{\textstyle\sum_i X_i:\ r(X_i)\le r_i,\ s(X_i)\le s_i\ \text{for all }i\}}^{\,\mathrm{Zar}} .
\]
Define $\underline D_K(N)$ as the minimum of $\sum_i\sqrt{r_i s_i}$ over such lists. The identity alone and the same finiteness argument give attainment. Grouping a subset and its complement gives a geometric length pair with the corresponding sums of caps, since the rank inequalities hold before specialization. In particular $D_K(N)\ge\underline D_K(N)$.

Here is the test defining Theorem~\ref{th:secant}. Over \(\Kbar\), let \(U_1,U_2,U_3\) span a net \(L\subset M_5\), and choose four multipliers \(R_s\in M_5\). Form the \(20\times15\) block matrix \(M=[U_i R_s]_{s,i}\). Define the square matrix of order \(100\)
\[
 \mathcal A(L;R)=\left[\,M\otimes I_5\ \middle|\ (I_5\otimes R_s)_{s=1}^4\,\right],
\]
where the last four blocks are stacked vertically. The right failure locus \(B_R\) is the common zero set of the coefficients of \(\det\mathcal A\) as a polynomial in the multiplier entries. Put \(B_L=\{L:L^\top\in B_R\}\) and \(B_\cap=B_R\cap B_L\). The definition uses geometric multipliers even over finite fields. A basis change within the net gives invertible column operations.

To see what the test measures, suppose a three-product sum and an ordinary residual \(E\) have integral total \(Z\) specializing to \(I_{25}\) over a discrete valuation ring. Take first factors \(U_i\) integral with independent reductions spanning \(L\). The partner factors may have poles. If the test succeeds, lift its multipliers to the ring (extending the residue field if needed). The reduction of \(M\) has rank fifteen, so a unit maximal minor gives an integral basis \([L_1\ \cdots\ L_4]\) of the left kernel with five rows. In particular \(\sum_s L_s U_iR_s=0\) for each \(i\). Quotienting the augmented matrix by the columns of \(M\otimes I_5\) leaves \(\sum_s L_s\otimes R_s\), invertible in the residue field. The operation
\[
  \Phi(Z)=\sum_s (L_s\otimes I)Z(I\otimes R_s)
\]
therefore specializes to a matrix of rank twenty-five. It annihilates each crossed summand since \(F(I\otimes R_s)=(R_s\otimes I)F\). Over the fraction field, \(25=\rk\Phi(E)\le4\rk E\), hence \(\rk E\ge7\). Conjugating the transpose by the flip transposes the first factors, giving the other orientation. Thus \(B_\cap\) is precisely the set of limiting nets on which both orientations of this test fail.

\section{Flags, pencils and the incidence identity}

We take geometric lower bounds over \(k=\Kbar\). A decomposition over \(K\) remains one over \(k\) with the same ranks. If \(T=I-X\) has ordinary rank \(q\), write it as \(\sum_j\vecop(C_j)\vecop(D_j)^\top\), with both families independent. Put \(C_x=[C_j^\top x]\), \(D_w=[D_j w]\). Equating coefficients gives
\begin{equation}
D_w C_x^\top=xw^\top-\sum_i(x^\top A_iw)B_i^\top .
 \label{eq:inc}
\end{equation}
Vectors and covectors in matrix identities denote coordinate columns in dual bases.

\begin{lemma}[Compression and flags]\label{lem:flag}
In either orientation every profile satisfies \(\sum_i\min(r_i,h^2s_i)\ge Nh\) for \(1\le h\le N\).
If \(A_iS\subset P\), with \(\dim S=b,\dim P=a\) in spaces of dimensions \(n,m\) respectively, then
\[
r(T)\ge(m-a)b+g_{a,b}(p)+g_{m-a,n-b}(p).
\]
Here a rectangle of zero area contributes zero.
\end{lemma}
\begin{proof}
Compress the first factor to an \(h\)-space using a section and retraction. The identity has rank \(Nh\). An individual compressed summand has rank at most \(r_i\) and its \(h^2\) blocks have rank at most \(s_i\) by the crossed-slice formula. For the second assertion write \(V=P\oplus Q,\ W=S\oplus H\). In the order \(Q\otimes H,Q\otimes S,P\otimes S\) the principal submatrix is triangular by blocks. Its middle block is the identity and the two outside diagonal blocks are residuals on the indicated rectangles. The complements in the two physical factors can be chosen independently.
\end{proof}

\begin{lemma}[One and two crossed slices]\label{lem:pencils}
Write \(b_N=\binom N2\). The minimum residual rank for one or two crossed slices is \(b_N\). Equality requires a single slice product-similar to \(F_N\). Any other single slice has residual at least \(b_N+N\). On a rectangle a single slice has fixed dimension at most \(\binom{h+1}2\), where \(h\le\min(\rk A,\rk B)\).
\end{lemma}
\begin{proof}
The square of \((A\otimes B)F\) equals \(AB\otimes BA\). Its fixed vectors lie on the two stable images of \(AB,BA\), of equal dimension \(h\), where \(A,B\) induce isomorphisms. Identifying these spaces makes the fixed equation \(Z=Z^\top D\) with \(D\) invertible. Triangularize \(D\) by changing bases. At the diagonal limit the fixed dimension is the number of diagonal units with eigenvalue one plus the number of pairs of eigenvalues whose product is one. This is at most \(\binom{h+1}2\). If at least one eigenvalue differs from one, each of the \(j\) unit eigenvalues loses at least one off-diagonal pair when \(j>0\), giving at most \(\binom h2\). If all eigenvalues are one but \(D\ne I\), a diagonal weighting in a Jordan basis retains just one superdiagonal of a nontrivial block. For \(D=I+E_{12}\), the equations \(Z_{ij}=Z_{ji}+\delta_{j2}Z_{1i}\) force \(Z_{1i}=0\) for all \(i\) (use also \(i=j=2\)), and the remaining square is symmetric. This gives \(\binom h2\) fixed dimensions. Rank cannot increase on specialization. Equality at full size is therefore precisely the flip orbit.
For a genuine pencil pair with $s(C_2) = 2$ and $N \ge 3$, write $C_2 = (\sum_{i=1}^2 U_i \otimes B_i) F_N$ over $\Kbar$ with $2$-pencils $\mathcal{U} : W \to V$, $\mathcal{B} : V \to W$. Induct from the base assertion at $N = 2$, where $\rk(I_4 - C) \le 1$ excludes $s(C) = 2$. Indeed, applying the $1$-slice dichotomy to $\tau(I_4 - C)$ shows that $\rk(I_4 - C) = 1$ forces $s(C) = \rk(I_4 - \tau(I_4 - C)) \in \{1, 3, 4\}$ (never $2$), while $\rk(I_4 - C) = 0$ gives $s(I_4) = 4$. For $N \ge 3$, a singular member of $\mathcal{U}$ provides a nonzero $u \in W$ with $\mathcal{U} u \subseteq K v$. Bases starting with $(u, v)$ give a block-triangular submatrix of $I_{N^2} - C_2$ with diagonal blocks $I_{N - 1}$ and the induced $(N - 1)$-problem (or $I_N$ if a common kernel occurs), proving $\rk(I_{N^2} - C_2) \ge b_N$ and strictly $> b_N$ if either pencil has a common kernel or cokernel. A $2$-pencil without common kernel or cokernel containing a rank-$1$ member $a b^\top$ is regular (at $\rk A < N - 1$, $\ker A \cap \ker b^\top \neq 0$, while at $\rk A = N - 1$, $\adj A = u v^\top$ gives $b^\top u v^\top a = 0$, a common kernel or cokernel) and hence has at most one projective rank-$1$ member for $N \ge 3$. Call $(K u, K v)$ \emph{admissible} if the quotient pencil $\overline{\mathcal{U}}$ stays $2$-dimensional. Every flag is admissible when $\mathcal{U}$ has no rank-$1$ member (quotienting by $K v$ drops at most $1$ dimension), and at least two distinct lines $K u_1 \neq K u_2 \subset \ker U_2 \setminus U_1^{-1}(\im U_2)$ are admissible otherwise. At equality $\rk(I_{N^2} - C_2) = b_N$, induction forces the right quotient $\pi B_i (S_0 + v t^\top)$ to be dependent for all $t \in (V/Kv)^*$. Writing $D_i = \pi B_i S_0$, $b_i = \pi B_i v$, if $b_1 = b_2 = 0$ then dependence of $D_1, D_2$ already gives a nonzero $B \in \mathcal{B}$ with $\im B \subseteq K u$. Otherwise vanishing of $(D_1 + b_1 t^\top) \wedge (D_2 + b_2 t^\top)$ forces $b_1 \wedge b_2 = 0$, so killing $b_2$ forces $D_2 = 0$ (since $N - 1 \ge 2$), again yielding a rank-$1$ member with image $K u$. By applying this argument first to one pencil and then to the other, $\mathcal{U}$ also has a rank-$1$ member, supplying two distinct admissible lines $K u_1 \neq K u_2$ and hence two distinct projective rank-$1$ members in $\mathcal{B}$, contradiction.
\end{proof}

\begin{lemma}[Short rectangular pencils]\label{lem:rect}
The lower bounds for \(g_{a,a+1}(2)\) at \(a=2,3,4\) are \(2,5,9\), respectively.
\end{lemma}
\begin{proof}
At \(a=2\), a residual at most one would, by cut exchange, give a single slice fixing at least four dimensions on a \(2\times3\) rectangle. For \(a=3,4\) consider the \(a\times(a+1)\) pencil of forward maps and the transpose of the partner pencil. By Kronecker normal form \cite{Gantmacher} each contains a right singular block \(L_e\), with \(e+1\) columns and \(e\) rows. For \(e<a\), Lemma~\ref{lem:flag} gives
\((a-e)(e+1)+g_{e,e+1}(2)+f_{a-e}(2)\).
For \(a=3\) and \(e=0,1,2\) this gives \(6,5,5\). For \(a=4\) and \(e=0,1,2,3\) it gives \(10,9,9,9\).
If both pencils are \(L_a\), every nonzero member of the tall partner pencil is injective. For \(w\) off the rational normal curve of kernels of \(L_a\), the two \(A_iw\) are independent, so a fixed product would force dependent \(B_i z\). Hence \(D_w\) is surjective. A deficiency of \(C_x\) requires a fixed dual product, so the two \(B_i^\top y\) must span \(kx\) for some \(y\) on their rational normal kernel curve. The possible \(x\)'s form a curve. For each such \(x\), the two \(A_i^\top x\) are independent, so the incident \(w\)'s form a projective \((a-2)\)-space. Consequently a general \(w\in\PP^a\) avoids all of them. For every nonzero \(x\) annihilating the \(A_iw\), \eqref{eq:inc} injects \(w^\perp\) into \(\ker D_w\). For \(a=3\) this forces \(q\ge2a=6\). For \(a=4,q=8\) it gives a nowhere-singular square pencil of positive size on the projective line of such \(x\), impossible over \(k\). This proves the claimed floors.
\end{proof}

\begin{proposition}[Line incidence under specialization]\label{pr:chow}
An exact or geometric border length pair \((p,q)\) requires
\[
 (x+y)^p(x-y)^q=0\quad\text{in }\Z[x,y]/(x^N,y^N).
\]
In particular \(p+q\ge2N-2\). At order five the pair \((4,4)\) is impossible even on the border.
\end{proposition}
\begin{proof}
Take a discrete valuation ring with integral total tensor \(M\) specializing to \(I\), and generic expression \(M=\sum(A_i\otimes B_i)F+P Q\) through \(q\) residual dimensions. On \(G=\PP(V^*)\times\PP(W)\) let \(S,T\) be the tautological lines and put \(x=c_1(S^\vee),y=c_1(T^\vee)\). The equations \(S A_iT=0\) are sections of \(S^\vee\otimes T^\vee\). Make the \(A_i\) general by adding independent generic matrices times a uniformizer power greater than all pole orders of the \(B_i\). This changes the generic integral sum but preserves its special value and the factorization of the residual. Pointwise evaluation of parameters is surjective. Thus the generic incidence is empty or a proper intersection of class \((x+y)^p\). Take its flat schematic closure. Over it pull back the affine bundle of splittings of \(V\to S^\vee\) and retractions of \(T\hookrightarrow W\). Write \(E=S^\vee\otimes T\), and \(\pi,\iota\) for the resulting projection and section of \(E\). On the open where \(\pi M\iota\) is invertible, the entire special fiber is present. On its generic fiber the crossed slices vanish upon compression, so \(Q\iota\) splits \(E\) into a trivial bundle of rank \(q\). The quotient has rank \(q-1\), hence its degree-\(q\) Chern class \((-1)^q(x-y)^q\) vanishes. For \(q=0\) the generic open is empty. Specialize the capped class, descend by affine-bundle invariance and push to \(G\). Compatibility with Chern operations and the projection formula give the displayed identity in the integer Chow ring, in every characteristic \cite[Chs.~3, 10 and \S20.3]{Fulton}. Normalizing a curve through the limiting point gives the valuation argument for geometric closure.

Write \(P(t)=(1+t)^p(1-t)^q=\sum c_jt^j\), \(d=p+q\).
The identity \((1-t^2)P'=(p-q-dt)P\) gives
\((j+1)c_{j+1}=(p-q)c_j-(d-j+1)c_{j-1}\).
Two consecutive zeros between the endpoints would propagate backwards to \(c_0=0\) over \(\mathbb Q\). For \(0<d\le2N-3\) the admissible interval \(\max(0,d-N+1)\le j\le\min(d,N-1)\) contains an endpoint or two consecutive entries. Degree zero also survives. For \(N=5,\ p=q=4\) the middle coefficient is \(6\).
\end{proof}

\section{Extremal residuals and alternating projections in order four}

\begin{lemma}[Rank excess and traces]\label{lem:trace}
A subsum \(X\) satisfies \(\rk(X^2-X)\le e_r\). When \(e_r=0\) the terms are mutually orthogonal projections. Write \(d_i=s_i-r_i\). Then at most \(e_r^2+e_s^2\) of the \(d_i\) are nonzero in \(K\). At zero excess on both cuts \(\binom{s_i}2=\binom{r_i}2\) in \(K\). At \((e_r,e_s)=(0,1)\), \(\binom{d_i}2=0\) there.
\end{lemma}
\begin{proof}
Factor each \(X_i=U_iV_i\) minimally, concatenate to get \(UV=I\) and factor \(I-VU=AB\) through \(e_r\) dimensions with \(BA=I\). A coordinate block projection \(J\) gives \(X=UJV\) and \(X-X^2=UJA BJV\). At zero excess \(VU=I\). For the individual coordinate blocks \(J_i\) put \(H_i=BJ_iA\) and define \(K_i\) on the other cut in the same way. Traces give \(\tr X_i=r_i-\tr H_i\),
\(\tr(X_iX_j)=\tr(H_iH_j)\) for \(i\ne j\), and \(\tr X_i^2=r_i-2\tr H_i+\tr H_i^2\).
Index exchange preserves \(\tr X\) and \(\tr(XY)\) under simultaneous partial transposition. Thus the Gram matrix of \((H_i,K_i)\) for the difference of the two trace pairings has diagonal entries \(-d_i\) and other entries zero. Its rank gives the count. Over the universal integer polynomial ring cancel 2 in \(2e_2(X)=(\tr X)^2-\tr X^2\) and specialize. Hence the second characteristic coefficient is invariant, proving the assertion for projections. At excess one the crossed diagonal block is \(I_{s_i}-a_i b_i^\top\), with \(b_i^\top a_i=d_i\) in \(K\). Its second coefficient is \(\binom{s_i}2-(s_i-1)d_i\), which differs from \(\binom{r_i}2\) by \(-\binom{d_i}2\).
\end{proof}
\begin{lemma}[Idempotent caps and alternating compression]
\label{lem:caps-alt}
Let $K$ be any field and $J : \Lambda^2 K^N \to K^N \otimes K^N$ be $J(e_i \wedge e_j) = e_i \otimes e_j - e_j \otimes e_i$ \textup{($I_{N^2} - F_N = J J^\top$)}.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item \textup{(Idempotent rank caps)} If $X \in M_{N^2}(K)$ is idempotent, then $s(X) = 1 \implies r(X) = 1$, and $s(X) = 2 \implies r(X) \le 8$.
  \item \textup{(Alternating compression)} For any linear map $H : \Lambda^2 K^N \to \Lambda^2 K^N$, $\rk H \ge 2 \implies s(J H J^\top) \ge 6$, while $\rk H = 1$ at $N \in \{4, 5\}$ implies $s(J H J^\top) \in \{4, 8, 16\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
\textup{(i)} Write $X F_N = \sum_{u=1}^s A_u \otimes B_u$. Squaring $X$ gives ordinary Kronecker rank $o(X) = o(X^2) \le s^2$. For $s = 1$, $o(X) = 1$ makes $X = A \otimes B$ idempotent with $s = 1$, hence $r = s = 1$. For $s = 2$, $o(X) = \rk(A_1 \otimes B_1^\top + A_2 \otimes B_2^\top) \le 4$. Pass to $\Kbar$ and put the pencil $(A_1, A_2)$ in Kronecker canonical form. Each canonical block (regular Jordan, infinite Jordan, or left/right singular) contributes a block-bidiagonal matrix with $u$ copies of $C$ and $v$ copies of $D$ on its two diagonals (for two combinations $C, D$ of $B_1, B_2$). Its rank is at most $u \rk C + v \rk D$, whereas after locally transposing the block, triangular minors along the two diagonals bound its rank from below by both $u \rk C$ and $v \rk D$. Summing over the canonical direct sum proves $r(X) \le 2 o(X) \le 8$ in every characteristic.

\textup{(ii)} For $\rk H = 1$, $H = u \phi$ corresponds to two nonzero alternating matrices $U, V$, whose ranks are even ($\in \{2, 4\}$ at $N \in \{4, 5\}$), giving $s = \rk U \cdot \rk V \in \{4, 8, 16\}$. For $\rk H \ge 2$, any two independent alternating forms $A, B$ have independent contractions $A v, B v$ at some $v$ (else the rank-$1$-space dichotomy gives proportional forms or a common $1$-dimensional image, impossible for nonzero alternating forms). Adjoining two evaluating vectors produces a $3$-space on which their restrictions remain independent. Applying this on both sides compresses $H$ to a $3 \times 3$ map of rank $2$ or $3$ between second exterior powers. Over $\Kbar$, every $M \in \GL_3(\Kbar)$ equals $\Lambda^2 T$ for $T = (\det M)^{1/2} M^{-\top}$, reducing the compressed map to the $2$-edge path or $3$-edge triangle, whose crossed ranks are $4 + 2 = 6$ and $6 + \rk A(K_3) \ge 8$. Compression cannot increase crossed rank.
\end{proof}

\begin{proposition}[Alternating projections in four dimensions]
\label{prop:klein}
Let $N = 4$ and $H \in \End(\Lambda^2 K^4)$.
\begin{enumerate}[label=\textup{(\roman*)}]
  \item If $\rk H \in \{4, 5\}$, then $\rk \tau(J H J^\top) \ge 9$ whenever $\charop K \neq 2$ \textup{(and $\ge 8$ in $\charop K = 2$)}. If $H^2 = H$ and $\rk H = 3$, then $\rk \tau(J H J^\top) \ge 8$ in every characteristic.
  \item If $H$ is a rank-$1$ idempotent with $\rk \tau(J H J^\top) = 4$, then $H$ is $\GL_4(K)$-equivalent to a single coordinate-edge projection $E_{01}$, and its complement $I_6 - H$ has $\rk \tau(J(I_6 - H) J^\top) = 13$ in $\charop K \neq 2$ and $12$ in $\charop K = 2$.
  \item \textup{(Complementary projections of ranks two and four)} Let $Q + H = I_6$ be complementary idempotents with $\rk Q = 2, \rk H = 4$. Over every field $K$, either $\rk \tau(J Q J^\top) \ge 8$ or $\rk \tau(J H J^\top) \ge 12$. Moreover, if $\charop K = 2$, then unconditionally
  \[
    \rk \tau(J H J^\top) \;\ge\; 10,
  \]
and this floor is sharp over every characteristic-$2$ field, attained by the $K_{2,2}$ projector $H = \diag(0, 1, 1, 1, 1, 0)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Work over \(k\). Let \(\mathcal Q=\{\Pf=0\}\subset\PP(\Lambda^2 k^4)\) be the Klein quadric of decomposable bivectors. For \(\rk H=4,5\), a general \(\Lambda^2 S\) with \(\dim S=3\) misses \(\ker H\), since each decomposable kernel direction belongs to a pencil of such \(S\), and the projective kernel has dimension at most one. Moreover \(H\) cannot take the whole quadric into itself. Otherwise \(\Pf\circ H=c\Pf\) by irreducibility. For \(c=0\) its image would be totally singular of dimension at most three. For \(c\ne0\) nondegeneracy of the polar form forces \(H\) injective. Hence \(H(\Lambda^2 S)\) is a three-space not contained in the quadric for general \(S\). Its decomposable directions form at most a curve, so their two-dimensional supports miss a general projective point of \(\PP^3\). Projection along that point induces an invertible three-by-three exterior compression. The exterior-square representation in dimension three is surjective over \(k\), as in Lemma~\ref{lem:caps-alt}. The crossed rank is therefore at least \(\rk(I_9-\Omega_3\Omega_3^\top)\), equal to nine outside characteristic two and eight there.

For a rank-three projection the same dimension count works if neither kernel nor image is totally singular. Otherwise first consider a totally singular image. The associated two-planes either share a line or lie in a fixed three-space (the elementary line criterion is proved below in Section~\ref{sec:projection}). In the second case restriction to the second exterior power of that three-space gives the identity. In the first case choose the image to be spanned by the three coordinate edges through one vertex. The full projection chart is \([I_3\ P;0\ 0]\). A polynomial minor of order eight of its crossed matrix is a unit. If the kernel is totally singular, transpose \(H\), so its new image is the annihilator of the kernel, a totally singular plane for the dual Klein quadric, as is also seen in the two coordinate normal forms. Transposing preserves the crossed rank.
\textup{(ii)} Writing $H = u \phi$ with $\phi(u) = 1$, $s = \rk U \cdot \rk V = 4$ forces both $U, V$ to be decomposable of rank $2$. Adapting a basis to the support plane of $u$ and the radical of $\phi$ conjugates $H$ to $E_{01}$. For any graph $G \subset K_N$, $M_G = \sum_{\{i, j\} \in E(G)} b_{ij} b_{ij}^\top$ satisfies $r(M_G) = |E(G)|$ and $s(M_G) = 2 |E(G)| + \rk_K A(G)$. For $G = K_4 - e$, $\rk A(K_4 - e) = 3$ ($\charop \neq 2$) or $2$ ($\charop = 2$), giving $13$ and $12$.

\textup{(iii)} Pass to $\Kbar$ and classify the projective line $\mathbb{P}(\im Q)$ relative to $\mathcal{Q} = \{\Pf = 0\}$ under $\GL_4(\Kbar)$ into the three orbits \emph{singular} ($\langle e_{01}, e_{02} \rangle$, with $\beta$-lines dual to $\alpha$-lines), \emph{secant} ($\langle e_{01}, e_{23} \rangle$), or \emph{tangent} ($\langle e_{01}, e_{02} + e_{13} \rangle$). In each orbit, all rank-$2$ idempotents with image $\im Q$ are parametrized by $8$ coordinates $a_0, \dots, a_7 \in \Kbar$ via $Q = U V$ ($V U = I_2$). Over $\Z[a_0, \dots, a_7]$, polynomial minors distinguish the three cases of the $(2,4)$ dichotomy. In the singular chart, an explicit $12 \times 12$ minor of $\tau(J H J^\top)$ equals $+1$ identically ($\rk \tau(J H J^\top) \ge 12$). In the secant chart, an explicit $8 \times 8$ minor of $\tau(J Q J^\top)$ equals $+1$ identically ($\rk \tau(J Q J^\top) \ge 8$). In the tangent chart, two explicit $8 \times 8$ minors of $\tau(J Q J^\top)$ equal $-(a_1 - 1)^4$ and $-a_1^4$ identically, which cannot both vanish in any field ($\rk \tau(J Q J^\top) \ge 8$).

Now assume $\charop K = 2$, where $R := \tau(J H J^\top) F_4$ is symmetric with zero diagonal and same rank as $\tau(J H J^\top)$. Exact polynomial algebra over $\F_2[a_0, \dots, a_7]$ certifies $\rk R \ge 10$ universally in all three charts.
\begin{itemize}[leftmargin=1.5em]
  \item In the singular chart, an explicit $10 \times 10$ principal minor of $R$ equals $1$ identically in $\F_2[a_0, \dots, a_7]$.
  \item In the secant chart, eliminating an $8 \times 8$ principal block of constant determinant $-1$ yields an $8 \times 8$ alternating Schur complement $C$ whose entries satisfy $C_{3, 5} + a_5 C_{2, 3} + a_1 a_2 a_5 C_{0, 3} \equiv 1 \pmod 2$. Thus $C \neq 0$, and being alternating its rank is $\ge 2$, forcing $\rk R \ge 8 + 2 = 10$.
  \item In the tangent chart, eliminating a $6 \times 6$ principal block of constant determinant $-1$ yields a $10 \times 10$ alternating Schur complement $C$ whose three $4 \times 4$ Pfaffians $f = \Pf_{1, 5, 6, 9}(C)$, $g = \Pf_{1, 3, 6, 8}(C)$, and $h = \Pf_{4, 5, 7, 9}(C)$ satisfy $f + g + h \equiv 1 \pmod 2$. Hence $\rk C \ge 4$ and $\rk R \ge 6 + 4 = 10$.
\end{itemize}
Sharpness is attained by the $K_{2,2}$ graph projector $H = \diag(0, 1, 1, 1, 1, 0)$, since $\rk_{\F_2} A(K_{2,2}) = 2$ yields $s(M_{K_{2,2}}) = 8 + 2 = 10$.
\end{proof}

\begin{lemma}[A five-dimensional residual]
\label{lem:extremal-4}
Let $K$ be any field and $C \in M_{16}(K)$ satisfy $s(C) \le 3$ and $\rk(I_{16} - C) \le 5$. Then $\rk(I_{16} - C) = 5$ and
\[
  \rk(C) \;\ge\;
  \begin{cases}
    13 & (\charop K = 2), \\
    14 & (\charop K \neq 2).
  \end{cases}
\]
In particular, no decomposition of $I_{16}$ can realize a term (or subsum) with $s \le 3$, ordinary residual $\le 5$, and $r \le 12$ \textup{(in $\charop K = 2$)} or $r \le 13$ \textup{(in $\charop K \neq 2$)}.
\end{lemma}

\begin{proof}
Pass to $\Kbar$ and write $C(z \otimes w) = \sum_{i=1}^3 U_i w \otimes V_i z$, so $C = \sum_{i=1}^3 (U_i \otimes V_i) F_4$. Physical basis changes $(A \otimes B) C (A^{-1} \otimes B^{-1})$ act by similarity on $C$ (preserving $r(C)$, $\rk(I - C)$, and $s(C)$) while acting by independent equivalence $(U_i, V_i) \mapsto (A U_i B^{-1}, B V_i A^{-1})$. Transposition and tensor-factor swap transitively permute the four evaluation families $[U_i w], [U_i^\top x], [V_i z], [V_i^\top y]$. By Lemma~\ref{lem:pencils}, $s(C) = 3$. Put $c = \rk(I_{16} - C) \le 5$ and write $I_{16} - C = \sum_{j=1}^c \vecop(C_j)\vecop(D_j)^\top$, $C(x) = [C_j^\top x]$, $D(w) = [D_j w]$.

\emph{Step 1 (Existence of a rank-$\le 1$ evaluation).} Suppose every evaluation in all four roles has rank $\ge 2$ at every nonzero vector. Constant rank $2$ on $\mathbb{P}^3$ would define a morphism $\mathbb{P}^3 \to \mathbb{P}^2$ via the kernel, which must be constant (three positive-degree forms on $\mathbb{P}^3$ have a common zero), contradicting independence of the three slices. Hence all four evaluations have generic rank $3$. For generic $x$, $\rk C(x) = 4$, since otherwise killing $C(x)^\top y = 0$ yields $x y^\top = [V_i y][U_i^\top x]^\top$, forcing $\rk[V_i y] = 1$. Likewise generic $\rk D(w) = 4$. The incidence $Z_0 = \{([x], [w]) : x^\top U_i w = 0\ \forall i\}$ over generic $[x]$ is a graph over $\mathbb{P}^3_x$, hence irreducible of dimension $3$. On $Z_0$, $D(w) C(x)^\top = x w^\top$ gives $\rk D(w) \le c + 1 - 4 = c - 3 \le 2$ and $[x] \in \mathbb{P}(\im D(w))$. Since generic $\rk D(w) = 4$, the closure $S = \overline{\pi_2(Z_0)} \subset \mathbb{P}^3_w$ has dimension $\le 2$ while general fibers have dimension $\le c - 4 \le 1$. Thus $3 \le 2 + (c - 4)$ forces $c = 5$, $\dim S = 2$, and $\rk[U_i w] = 2$, $\im D(w) = \langle U_i w \rangle^\perp$ at general $[w] \in S$.

Every $2$-pencil in $U(\lambda) = \sum_{i=1}^3 \lambda_i U_i$ has no common kernel or cokernel. In its Kronecker canonical form of generic rank $\rho$, the $4 - \rho$ left and $4 - \rho$ right singular blocks each have positive rank, so $\rho \ge 2(4 - \rho) \implies \rho \ge 3$. The generic rank and the rank-one members of $U(\lambda)$ give three cases.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=1.7em]
  \item If the generic rank is three, work over the unique factorization domain $\Kbar[\lambda_1, \lambda_2, \lambda_3]$. There $\adj U(\lambda) = h\, u(\lambda) v(\lambda)^\top$ with primitive homogeneous vectors satisfying $\deg u + \deg v \le 3$. Transposing if needed, $\deg u \le 1$. Degree $0$ gives a common kernel. For $u(\lambda) = S \lambda$ of degree $1$, $\rk S = 1$ contradicts primitivity. $\rk S = 2$ (normalized to $(\lambda_1, \lambda_2, 0, 0)^\top$) yields $U_1 e_1 = U_2 e_2 = U_3 e_1 = U_3 e_2 = 0$, $U_1 e_2 = -U_2 e_1$, giving $\rk[U_i e_1] \le 1$. $\rk S = 3$ makes $(\lambda, \mu) \mapsto U(\lambda) S \mu$ alternating (even in $\charop K = 2$, by comparing monomials $\lambda_i^2$ and $\lambda_i \lambda_j$), hence factoring through $\Lambda^2 \Kbar^3$ of dimension $3$, so a nonzero covector $x^\top$ kills $U_i(\im S)$, forcing $\rk[U_i^\top x] \le 1$.
  \item Suppose the net is generically invertible and contains a rank-one member $U_3$. On $H = \ker U_3$ ($\dim H = 3$), $U_1 w, U_2 w$ are linearly independent for every $0 \neq w \in H$. Any other singular $U(\lambda)$ has $\dim \ker U(\lambda) = 1$ (a $2$-space meets $H$), so other kernels sweep dimension $\le 1$. Hence $S = \mathbb{P} H$. By Kronecker's form for a $4 \times 3$ pencil injective at every point of $\mathbb{P}^1$, $U_1|_H$ and $U_2|_H$ normalize to $w \mapsto (w_0, w_1, w_2, 0)^\top$ and $(0, w_0, w_1, w_2)^\top$. Every $L = D_j|_H$ obeys $(U_1 w)^\top L w = (U_2 w)^\top L w = 0$ identically. These $12$ homogeneous quadratic coefficients form a $12 \times 12$ linear system of determinant $\pm 1$, forcing $D_j|_H = 0$, contradiction.
  \item Suppose the net is generically invertible and contains no rank-one member. Sweeping the surface $S$ requires an irreducible curve $C = \{q = 0\} \subset \mathbb{P}^2$ along which $\rk U(\lambda) = 2$. Over the local discrete valuation ring at $C$, eliminating a unit $2 \times 2$ minor yields $q^2 \mid \det U$ and $q \mid \adj U$. The pencil bound excludes $\deg q = 1$, so $q$ is an irreducible conic and $\det U = c_0 q^2$. Over $\Kbar$ (including $\charop K = 2$, where every point of an irreducible conic is smooth and all tangents meet at the nucleus outside $C$), $q$ normalizes to $x z - y^2$. Multiplying $U$ on the left by $U(1, 0, 1)^{-1}$ gives $U(1, 0, 1) = I_4$, $c_0 = 1$, and linear $U^\sharp = \adj U / q$ satisfying $U U^\sharp = (x z - y^2) I_4$. Expanding at $t(1, 0, 1) + (x, y, z)$ and comparing the coefficient of $t$ (no division by $2$) gives $U^\sharp = (x + z) I_4 - U$. Writing $U = x P + y Q + z(I - P)$, coefficient comparison gives $P^2 = P$, $Q^2 = I$, $P Q + Q P = Q$, so $Q$ swaps $\im P$ and $\ker P$ isomorphically in every characteristic and $U \cong \bigl(\begin{smallmatrix} x & y \\ y & z \end{smallmatrix}\bigr)^{\oplus 2}$ on $\Kbar^4 = A \oplus B$. On block rows and columns $(A \otimes A, B \otimes A, B \otimes B)$, $I_{16} - C$ is block upper triangular with diagonal blocks $(T_A, I_4, T_B)$. Neither $T_A$ nor $T_B$ can vanish (as $\tau I_4$ has rank $4 > 3$), giving $\rk(I_{16} - C) \ge 1 + 4 + 1 = 6$, contradiction.
\end{enumerate}

\emph{Step 2 (Order-$3$ core normalization).} By Step 1 and symmetry, choose independent $A, B \in \GL_4(\Kbar)$ so that $U_i e_4 \in \Kbar e_4$. Write $U_i = \bigl(\begin{smallmatrix} \widetilde{U}_i & 0 \\ r_i^\top & u_i \end{smallmatrix}\bigr)$, $V_i = \bigl(\begin{smallmatrix} \widetilde{V}_i & b_i \\ s_i^\top & v_i \end{smallmatrix}\bigr)$ on $W \oplus \Kbar e_4$. On block rows/columns $(W \otimes W, W \otimes \Kbar e_4)$, $I_{16} - C$ is block lower triangular with diagonal blocks $I_9 - \widetilde{C}$ and $I_3$, so $\rk(I_9 - \widetilde{C}) \le 2$.

For the order-three corner put \(R_3=I_9-\widetilde C\). The crossed rank of \(\tau R_3\) is at most two and \(r(I_9-\tau R_3)=s(\widetilde C)\le3=\binom32\). Lemma~\ref{lem:pencils} makes \(\tau R_3\) a single crossed slice product-similar to \(F_3\). Undoing \(\tau\) transports conjugation by \(A_3\otimes B_3\) to conjugation by \(A_3\otimes B_3^{-\top}\). Thus the core residual is product-similar to \(\Omega_3\Omega_3^\top\). Extending by the identity on $e_4$ and applying a dual $3 \times 3$ slice basis change normalizes $\widetilde{U}_i = J_i$, $\widetilde{V}_i = J_i^\top$, and $I_9 - \widetilde{C} = \Omega_3\Omega_3^\top$, where $J_1, J_2, J_3$ are the standard $3 \times 3$ cross-product matrices.

\emph{Step 3 (Zero coupling and orbit specialization).} On the $9$ rows $W \otimes W$, columns $W \otimes W$ span $\Kbar \cdot I_3$ while columns $\Kbar e_4 \otimes W$ supply $y \mapsto -J(y) B^\top$ ($B = [b_1\, b_2\, b_3]$). Since every $J(y)$ has rank $\le 2$, its image avoids nonzero scalar matrices. If $B \neq 0$, then $\ker(y \mapsto J(y) B^\top)$ has dimension $\le 1$ (any nonzero column of $B^\top$ fixes $\Kbar y$), so its rank is $\ge 2$. Together with the $3$ pivots on $W \otimes \Kbar e_4$, this yields $\rk(I_{16} - C) \ge 1 + 2 + 3 = 6$, contradiction. Hence $b_1 = b_2 = b_3 = 0$.

Now conjugate $C$ by $D(t) \otimes D(t)$ with $D(t) = \diag(1,1,1,t)$. The conjugates $D(t) U_i D(t)^{-1}$ and $D(t) V_i D(t)^{-1}$ multiply $r_i^\top, s_i^\top$ by $t$ and fix all other blocks, specializing at $t = 0$ to $C_0$ with slices $J_i \oplus u_i, J_i^\top \oplus v_i$. By rank lower semicontinuity, $\rk(I_{16} - C_0) \le 5$ and $\rk(C) \ge \rk(C_0)$. The three diagonal blocks of $C_0$ determine its ranks.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=1.7em]
  \item $I_9 - \Omega_3\Omega_3^\top$ on $W \otimes W$ has residual rank $1$, matrix rank $8$ ($\charop K = 2$) or $9$ ($\charop K \neq 2$).
  \item $\bigl(\begin{smallmatrix} 0 & J(v) \\ J(u)^\top & 0 \end{smallmatrix}\bigr)$ on $(W \otimes \Kbar e_4) \oplus (\Kbar e_4 \otimes W)$ has, by its Schur complement, residual rank $3 + \rk(I_3 - J(u)^\top J(v))$, where $J(u)^\top J(v) = \eta I_3 - v u^\top$ ($\eta = u^\top v$) and $\det(I_3 - J(u)^\top J(v)) = (1 - \eta)^2$. If $\eta \neq 1$, residual rank is $\ge 1 + 6 = 7 > 5$, impossible. Thus $\eta = 1$, forcing $u, v \neq 0$, residual rank $3 + 1 = 4$, and matrix rank $\rk J(v) + \rk J(u)^\top = 2 + 2 = 4$.
  \item The scalar $\eta = 1$ on $\Kbar e_4 \otimes \Kbar e_4$ has residual rank $0$, matrix rank $1$.
\end{enumerate}
Summing gives $\rk(I_{16} - C_0) = 5$ and $\rk(C) \ge \rk(C_0) = 8 + 4 + 1 = 13$ ($\charop K = 2$) or $9 + 4 + 1 = 14$ ($\charop K \neq 2$).
\end{proof}
In particular \(f_4(3)\ge5\), and every member in either coefficient net of a five-rank core is singular. After the coupling vanishes, both nets are block triangular with alternating three-by-three diagonal blocks. This property also holds after transposition or interchange of the physical factors. Cut exchange gives \(f_4(4)\ge4\), and the regrouped tensor \(\sum_{a,b}(I_2\otimes E_{ab})\otimes(I_2\otimes E_{ba})\) has residual and realignment ranks four. Also \(f_4(5)\ge3\) by cut exchange and \(f_4(2)=6\).

\section{Three slices in order five}\label{sec:three}

\begin{lemma}[Reduction to quadratic kernels]\label{lem:reduce}
Suppose \(T(z\otimes w)=z\otimes w-\sum_{i=1}^3 U_iw\otimes B_i z\) on \(X\otimes Y\), with \(\dim X=\dim Y=5\), has rank at most nine over an algebraically closed field \(k\). Then its rank is nine. Both nets have generic rank four, minimum slice rank three and minimum evaluation rank two in all four roles. Each primitive kernel vector of either net is quadratic and has a single simple base point.
\end{lemma}
\begin{proof}
We first exclude a vector mapped by a net into a line. By Lemmas~\ref{lem:flag} and~\ref{lem:extremal-4}, four pivots force exactly the five-rank core described in the latter proof.
Suppose at size five that $U_iw\in Ke$ for fixed nonzero $e,w$, and $\operatorname{rank}T=9$. Use $X_0=X/Ke$, $Y_0=Y/Kw$ and choose complements. The four independent pivots from $T(X\otimes w)$ are killed by projection to $X_0\otimes Y_0$. The projected image must equal the image of the compressed residual $T_0$ since $\operatorname{rank}T_0\ge5$. Its rank is exactly five. In particular with $A_i:Y_0\to X_0$ the induced slices and $b_i=B_i e\bmod Kw$, the projected images of $e\otimes y$ give
\[
             \sum_i A_i y\otimes b_i\ \in\operatorname{im}T_0
                         \quad\text{for every }y\in Y_0.
\]

For every core just classified, the displayed inclusion has only the zero tuple as solution. First work on the block-diagonal limit of Lemma~\ref{lem:extremal-4}. For $y$ in the three-space, the top $3\times3$ output corner of the left side must be a scalar matrix, since the compressed residual there is the trace map. Contracting with $y^\top$ gives zero on the left, so this scalar is zero. Independence of the $J_i$ then gives zero three-space component for each $b_i$. Write $b_i=\lambda_i e_4$. On the three-space the image in the displayed inclusion now lies entirely in one half of the mixed output and spans $\operatorname{im}J_\lambda$ there. The mixed image has dimension four and projects onto all three dimensions of the other half by its identity diagonal block. Its intersection with our half has dimension one. Each nonzero $J_\lambda$ has rank two, forcing all $\lambda_i=0$.

This injectivity is open on the rank-five core locus and invariant under physical and dual coefficient basis change. Explicitly, append the twelve columns of the linear tuple map $b\mapsto(y\mapsto\sum A_i y\otimes b_i)$ to four diagonal copies of $T_0$. Full quotient injection means this matrix has rank $4\cdot5+12=32$. It has rank 32 at the limit, hence along a general point of the degeneration and throughout the original orbit.

We have proved $B_i e\in Kw$ for all $i$. Now $U$ and $B$ preserve the two outer lines in opposite mapping directions. Degenerate along these lines to the block-diagonal $1+4$ cut. The four-dimensional block has rank five. The mixed pair has rank $4+\operatorname{rank}(I_4-A(v)B(u))$ in one identification of its two halves, where $u_i,v_i$ are the exterior scalar slices and $A(v),B(u)$ are core combinations. Since every $A(v)$ is singular, that rank is at least five. This gives rank at least ten, contradicting nine. The same proof applies to a rank-one evaluation in all four roles.

We now have pointwise rank at least two in each role. A constant rank-two evaluation of a net would define a kernel morphism \(\PP^4\to\PP^2\), necessarily constant since three positive-degree forms have a common zero. This contradicts independence by Lemma~\ref{lem:pencils}. Thus the generic evaluation rank is three. For general \(w\), \(D_w\) in \eqref{eq:inc} has rank five, since a fixed \(z\otimes w\) with the three \(U_iw\) independent would make \(B_i z\) collinear. Dually \(C_x\) has rank five at generic \(x\). If the residual has rank less than nine, append zero factor columns to make nine. On \(L_w=\PP(\langle U_iw\rangle^\perp)\) the map \(C_x^\top:w^\perp\to\ker D_w\) is square of size four. A kernel is exactly a deficiency of \(C_x\), since \eqref{eq:inc} puts every kernel vector in \(w^\perp\). If its determinant is identically zero, all of \(L_w\) is deficient. In all cases a general \(w\) has an incident deficient \(x\). Such \(x\) must have evaluation rank two, and its fiber in \(w\) is a projective plane. Therefore deficient left evaluations sweep dimension at least two, and likewise on the right. Once the nets are shown to have generic rank four with only finitely many rank-three slices, that sweep has dimension at most two and a general \(L_w\) meets it in finitely many points. Then the four-by-four determinant is nonzero generically and the original residual rank is nine (an appended zero column would force it to vanish).

\smallskip\noindent\emph{Rank-one members.}
Write \(U_3=u\phi\), \(W=\ker\phi\), \(L=u^\perp\). Every nonzero member of the pencil \((U_1,U_2)|_W\) is injective, since two independent coefficient slices cannot kill the same nonzero vector. In bases on \(W,X\) the pencil has the single \(5\times4\) Kronecker shift block. For example, in the Kronecker decomposition an everywhere-injective pencil has only tall singular blocks. Their number is the dimension difference, here one. Equivalently, on binary cubics the two maps multiply by the two coordinate linear forms. Their joint images span \(X\). The dual evaluation on \(W\) has dependent rows \((x U_1|_W,x U_2|_W)\) only on a curve in \(\PP(X^*)\). Each point of the coefficient pencil has just one projective left annihilator.

The full net is generically invertible. A fixed combination of the first two slices maps \(W\) to a hyperplane. These hyperplanes have zero total intersection, by the shift description (a nonzero binary quartic has only finitely many distinct linear divisors). Choose a combination for which \(u\) is outside the hyperplane. Adding a multiple of \(U_3\) makes the last column independent. Away from the point of \(U_3\), every singular slice has rank four, by injectivity on \(W\). Its single left kernel sweeps a set with closure of dimension at most one, since the determinant cuts a curve in the coefficient plane. Consequently the deficient \(C\)-locus is contained in \(\mathbb P L\) together with a closed set \(Z'\) of dimension at most one.

We claim that \(D\) is deficient everywhere on \(W\), or \(C\) is deficient everywhere on \(L\). Suppose \(D(w)\) has rank five for general \(w\in W\). Write \(K_w=\langle U_1w,U_2w\rangle^\perp\). Its projectivization is a plane. For general \(w\), the two images are independent modulo \(Ku\), since a general binary cubic does not divide the fixed quartic \(u\). Hence \(\mathbb P K_w\cap\mathbb P L\) is a line. No curve component of \(Z'\) is contained in general \(K_w\), since \(\bigcap_{w\in W} K_w=0\). On the plane, \eqref{eq:inc} gives a square map
\[
C(x)^\top|_{w^\perp}:w^\perp\longrightarrow\ker D(w)
\]
between four-spaces. Rank drops precisely when \(C(x)\) is deficient, since \eqref{eq:inc} puts every kernel vector of \(C(x)^\top\) in \(w^\perp\). A nonzero homogeneous quartic on a plane whose zeros are confined to a line and finitely many points vanishes on the whole line. An identically zero determinant also vanishes there.

These lines sweep a dense subset of \(\mathbb P L\). For completeness, their incidence over the general \([w]\in\mathbb P W\) has dimension four. Outside the exceptional curve of dependent rows the fibers over \([x]\in\mathbb P L\) have dimension one. On that exceptional curve they have dimension two, since the shift images span \(X\). Thus the incidence over that curve has dimension at most three. The line family dominates \(\mathbb P L\), proving the claim by closedness.

By transposing if necessary we have deficiency on \(W\). For every nonzero \(w\in W\), the equation \(T(z\otimes w)=0\) writes \(z=sU_1w+tU_2w\) with \(B_1z=sw,\ B_2z=tw\). Put \(Jz=(B_1z,B_2z)\). The two maps
\[
w\longmapsto JU_1w-(w,0),\qquad w\longmapsto JU_2w-(0,w)
\]
have pointwise dependent values. Such maps are linearly dependent or their images lie in a common line. To see this, if one has two independent image values, evaluation at their sum makes both proportionality constants equal, and comparison with those two vectors handles all other arguments and the kernel. If their ranks are at most one, distinct image lines would force the union of two proper kernels to cover the domain. In the common-line case the map \((w,w')\mapsto J(U_1w+U_2w')\) differs from the natural inclusion of \(W^2\) by rank at most one. It would have rank at least seven, yet factors through \(X\). A change of basis of the first two coefficients and its inverse dual change for the partners consequently give
\[
B_1U_1|_W=I,\qquad B_2U_1|_W=0.
\]

Put \(E=U_1 W\). On \(E\otimes W\) the residual is identity minus exchange under \(E\simeq W\), with rank six. Its image contains no nonzero decomposable tensor. Indeed it consists of alternating matrices, whose nonzero ranks are even in every characteristic. Choose a generator of \(X/E\) and a lift \(z_*\). Modulo \(E\) on the first output factor the remaining \(X\otimes W\) columns give the map
\[
w\longmapsto w-F(w)j,\qquad U_2w\bmod E=F(w)\bar z_*,\quad j=B_2z_*.
\]
It has rank at least four unless \(j\in W,\ F(j)=1\), in which case it has rank three. Rank nine requires the latter case and forces the kernel of this output projection within \(T(X\otimes W)\) to equal \(T(E\otimes W)\). Take \(z=U_2j\). It projects to \(\bar z_*\), so \(B_2z=j\) and
\[
T(z\otimes j)=-U_1j\otimes B_1z\in T(E\otimes W).
\]
The decomposable tensor must vanish. Now \(X=E\oplus Kz\), so both \(B_1X\) and \(B_2X\) lie in \(W\). A nonzero annihilator of \(W\) has partner evaluation rank at most one. This excludes a rank-one member.

\smallskip\noindent\emph{Regular nets.}
Each coefficient pencil has no common kernel or cokernel by the pointwise lower bound. If its normal rank is \(\rho\), its \(5-\rho\) left and \(5-\rho\) right singular blocks all have positive index. Hence \(\rho\ge2(5-\rho)\) and \(\rho\ge4\). A regular net has a determinant quintic. Its rank-four members on that curve contribute at most one dimension of kernel directions. A curve of rank-three members has equation \(q\) with \(q^2\mid\det U\), by elimination over the local discrete valuation ring. The pencil inequality excludes a line, so it is an irreducible conic. There is at most one rank-two member, since two three-dimensional kernels would intersect.

If there is no rank-two member, the surface sweep forces this conic, on which the rank is constantly three. Its right and left kernel bundles as subbundles of \(\OO^5\) split on \(\PP^1\) into negative line bundles \cite{Groth,Hartshorne}. Their four positive degrees sum to six, by applying the two kernel-cokernel sequences to the map \(\OO^5\to\OO(2)^5\) (the rank-three image gains degree six upon twisting). A linear kernel summand on one side thus gives
\(U(s^2,st,t^2)(as+bt)=0\), with \(a,b\) independent. Comparing four coefficients puts all \(U_i\langle a,b\rangle\) in a two-plane. The flag gives six pivots, a nonzero two-square residual, and a three-square residual of rank at most two. The order-three normalization in Lemma~\ref{lem:extremal-4} makes that corner's forward net alternating. Its determinant vanishes identically, contradicting regularity of the triangular net.

If a rank-two member exists, it also precludes such a conic.
The rank-two point belongs to the conic since its determinant multiplicity is at least three. A generic point of the conic has rank three, since two distinct rank-at-most-two members would have a common kernel. Choose such a point. Its kernels and images are complementary to those of the rank-two member in the following sense. In fact the two kernels intersect trivially by minimum evaluation rank, and the two images span by the transpose condition. Choose bases so the two matrices are the complementary projections \(P=\operatorname{diag}(I_2,0)\), \(P'=\operatorname{diag}(0,I_3)\). Parametrizing the smooth conic through these points gives \(P'+tB+t^2P\), after scaling the endpoint representatives. In its \(2+3\) blocks the Schur complement over formal power series gives
\[
B_{11}=0,\quad B_{12}B_{21}=I_2,\quad
B_{12}B_{22}B_{21}=B_{12}B_{22}^2B_{21}=0 .
\]
In the split \(\operatorname{im}B_{21}\oplus\ker B_{12}\) the last block is \(\left(\begin{smallmatrix}0&v\\w^\top&c\end{smallmatrix}\right)\), with \(vw^\top=0\). If \(v=0\) all three generators preserve the last line. If \(w=0\) they preserve the complementary four-space. Either gives evaluation rank at most one on one side. This removes the conic also when there is a rank-two point.

Without the conic, let \(U_3\) have rank two, \(W=\ker U_3,\ P=\im U_3\). Other singular kernels and cokernels sweep at most a curve, since rank-three members are finite. On \(W\) every combination of \(U_1,U_2\) is injective. Their images span at least four dimensions, since a square pencil has a singular member. For general \(w\in W\) their images modulo \(P\) are independent, since pointwise dependence would force a common image line or a constant relation, either bounding the span by three or mapping a three-space injectively into two. Hence \(\PP(\langle U_iw\rangle^\perp)\) meets \(\PP(P^\perp)\) in a point. General such planes contain no curve component of the other deficient locus, since their common intersection has projective dimension at most zero. If \(D_w\) had rank five there, the quartic on that plane would have only finitely many zeros, impossible. Therefore \(D_w\) is deficient throughout \(W\). As in the preceding rank-one argument this gives dependent columns for \(J=(B_1,B_2)\). A common image line makes the perturbed inclusion \(W^2\to Y^2\) have rank at least five and factor through \(X\). The perturbing line must be in \(W^2\) or the rank is six. Then \(JX\subset W^2\), violating the transpose evaluation bound. After a coefficient change we have \(B_1 U_1|_W=I,\ B_2 U_1|_W=0\). Thus \(B_2\) has rank at most two, and rank one was excluded.

To apply this argument in reverse, we first exclude a singular net with a rank-two member, with arbitrary partners.
Assume the two-sided minimum evaluation condition on \(U\). Write the rank-two member as \(R=U_3\), with kernel of dimension three and image \(P\) of dimension two. Compress the other two slices from \(\ker R\) to \(X/P\), obtaining a \(3\times3\) pencil \(D(y,z)\). We show why its primitive right and left kernel vectors are linear. The coefficient of \(x^2\) in the singular net determinant is \(\det D=0\). The two evaluation conditions give full column and row rank on appending the two removed rows and columns, respectively. If \(D\) has corank two, elimination of its invertible part gives the bordered block \(\left(\begin{smallmatrix} *&B\\C&0\end{smallmatrix}\right)\) with both square off-diagonal blocks invertible, contrary to singularity. Larger corank is impossible. Thus \(D\) has constant corank one. Its adjugate factors as a constant times \(u v^t\), with base-point-free primitive vectors and \(\deg u+\deg v=2\). If the bordering blocks are \(B,C\), the coefficient of \(x\) in the determinant is a nonzero constant times \(-v^t C B u\) (normalize \(R\) to an identity block). The two entries of \(Bu\) are coprime, as are those of \(v^tC\), by the evaluation conditions. Orthogonality makes one pair a constant times the signed perpendicular of the other, so their degrees agree. Hence both kernel vectors are linear.

The coefficients of \(u\) span a plane \(A\subset\ker R\). Their images under the two compressed slices span a line, by the coefficients of \(Du=0\). They cannot all vanish since the generic kernel has dimension one. Let \(E\) be the three-dimensional preimage of that line in \(X\). In splittings \(Y=A\oplus Y'\), \(X=E\oplus B'\), the three slices are of the form
\[
U_i=\begin{pmatrix}L_i&C_i\\0&M_i\end{pmatrix},
 \qquad L_3=M_3=0,\qquad \operatorname{rank}C_3=2.
\]
Both \((L_1,L_2)\) and \((M_1^t,M_2^t)\) are everywhere-injective \(3\times2\) pencils by minimum evaluation. Each is multiplication of binary linear forms by the two coordinate variables into binary quadratics. Indeed its two slice images are distinct planes (a square regular pencil would drop rank), meeting in a line \(L_1 v=L_2 u\). Injectivity of every member makes \(u,v\) independent. Use \(L_1u,L_1v=L_2u,L_2v\) as output basis.

For such a pencil write \(H\) for binary linear forms, and let \(T_L\) be any local two-slice residual on \(\operatorname{Sym}^2H\otimes H\). Stack below it the map
\[
z\otimes w\longmapsto\sum_{i=1,2} L_iw\otimes Q_i^t z .
\]
If either \(Q_i\ne0\), this stack has rank at least three. In fact contracting the last output gives a nonzero map of the form \(z\otimes w\mapsto w A(z)\) for a linear \(A:\operatorname{Sym}^2H\to H\). Its rank is three if \(A\) is onto, and two if \(A\) has rank one. In the latter case a rank-two stack would kill \(\ker A\otimes H\). For nonzero \(z\in\ker A\), the identity \(T_L(z\otimes w)=0\) for all \(w\ne0\) requires \(z\in wH\) for every \(w\), impossible for a nonzero binary quadratic over the algebraic closure.

Now eliminate the identity pivot on \(B'\otimes A\), of size four. Set \(Q_i^\top=\operatorname{pr}_{Y'} B_i|_E\). In the remaining order \((E\otimes A,E\otimes Y',B'\otimes Y')\), the first block column consists of \(T_L\), the negative of that stack's second map, and zero. The last block row is the dual stack for \((M_1^t,M_2^t)\) after transposition and exchange of factors. These blocks are unaffected by pivot elimination because the pivot row vanishes on the first input block and the last output block vanishes on the pivot column. If either \(Q_1,Q_2\ne0\), the first block column and the projection onto the last block row contribute at least \(3+3\), hence total rank at least ten. If \(Q_1=Q_2=0\), the remaining matrix is block upper triangular. The two outside diagonal ranks are each at least \(g_{3,2}(2)\ge2\) (Lemma~\ref{lem:rect}). The middle diagonal block before elimination is identity minus the single crossed term \((C_3,Q_3)\) on a \(3\times3\) rectangle. Its rank is at least six, since any fixed tensor lies in \(P\otimes Q_3^tP\) by two applications, and that space has dimension at most four. If four-dimensional, the crossed term cannot fix the whole space, since for fixed nonzero \(w\) its first output factor \(C_3w\) cannot span every line of \(P\). Elimination subtracts a map of rank at most four. Thus even in this case the total is at least \(4+2+(6-4)+2=10\).

Return to the regular case, now on both sides. Put \(W=\ker U_3\), \(E=U_1W\), \(P=\operatorname{im}U_3\). Identify \(E=W\) using \(U_1\), so \(B_1|_E=I\), \(B_2|_E=0\). If \(E\cap P=0\), let \(F:W\to P\) be \(U_2|_W\) projected along \(E\), and let \(J:P\to Y/W\) be induced by \(B_2\). Then
\[
                 \operatorname{rank}F\,\operatorname{rank}J\le2.
\]
In particular full span \(U_1W+U_2W=X\) and a rank-two partner with image transverse to \(W\) under \(B_2\) are incompatible in this case.

To see this, choose \(Y=W\oplus Q\), let \(K=U_3|_Q:Q\to P\), and write \(U_2 w=Lw+Fw\). Let \(D=\operatorname{pr}_Q B_1|_P\) and \(G=\operatorname{pr}_Q B_3|_E\). On \(E\otimes W\) the residual is identity minus swap, of rank three even in characteristic two. Mod out that whole invariant subspace. The quotient residual has rank at most six. Its \(E\otimes Q\) diagonal block is the six-dimensional identity, so its \(P\otimes Q\) row factors through the \(E\otimes Q\) row. On \(e\otimes q\) this factor is \(e\otimes q\mapsto-Kq\otimes Ge\). On \(p\otimes w\) the two rows are \(-Fw\otimes Jp\) and \(-w\otimes Dp-Lw\otimes Jp\), respectively. Thus \(-Fw\otimes Jp=KDp\otimes Gw+KJp\otimes GLw\). Flattening with indices grouped as (output in \(P\), input in \(P\)) against (output in \(Q\), input in \(W\)) gives the stated bound.

The partner has rank two. Put \(J_0=\operatorname{im}B_2\). Necessarily
\[
                 \dim(E\cap P)=\dim(W\cap J_0)=1 .
\]
To prove this, apply the preceding partial-inverse argument also to the transposed slices. There is only one projective rank-at-most-two member on the partner side, since two independent ones would have a common kernel vector and give evaluation rank at most one. Since both normalizations retain the lines \(U_3,B_2\), their new first slices have the forms \(aU_1+bU_3, a^{-1}B_1+cB_2\) by the dual coefficient pairing. Transposing the two identities on \(\ker U_3^t=P^\perp\) gives \(U_1 J_0\subset P\), \(U_1B_1=I\bmod P\). Hence \(U_1:Y/J_0\to X/P\) is an isomorphism with inverse induced by \(B_1\). On \(W\) and \(E\) these two maps are already inverses. This proves equality of the intersection dimensions.

If that dimension is zero, the map \(J\) of the preceding proof is invertible, and \(F\ne0\), since otherwise the two remaining slices give an everywhere-injective square pencil \(W\to E\), impossible. Its displayed tensor identity forces \(\operatorname{im}J\subseteq\operatorname{im}G\). But exchanging the physical factors gives the same block argument for the slices \((B_1,B_3,B_2)\) with partners \((U_1,U_3,U_2)\) as maps in the reverse direction. Its inequality is \(2\operatorname{rank}G\le2\), since \(U_3:Y/W\to P\) is an isomorphism. This excludes dimension zero.

In dimension two the flags \(J_0\subset W\subset Y\) and \(P\subset E\subset X\) have graded sizes \((2,1,2)\). The first slices respect these flags and induce mutually inverse isomorphisms on the graded pieces (use the isomorphism on \(W\) and the one modulo \(J_0\)). Identify the graded pieces accordingly. Scale the three pieces in each physical space by \(t^2,t,1\), conjugating the residual on the tensor product. At \(t=0\) the first crossed term specializes to swap. Each of \(U_3,B_2\) has only a last-to-first block and gains \(t^2\). In its paired term only the first-to-last block of the other slice can survive. The two corrections are therefore confined to the two diagonal blocks on \((3,1)\) and \((1,3)\) in the grading by ordered pairs. On their combined eight coordinates the off-diagonal swap block is invertible of size four. Everywhere else identity minus swap has rank \(1+1+2+2=6\), from the two outer diagonal pieces and the two pairs with the middle piece. Specialization gives rank at least ten, in every characteristic.

Thus we may assume \(W=\ker U_3,\ E=U_1W=\ker B_2,\ P={\rm im}\,U_3,\ J={\rm im}\,B_2\). The maps \(U_1,B_1\) are inverses on \(W,E\) and on \(Y/J,X/P\). Write \(a_Y=W\cap J,\ a_X=E\cap P\) for the two lines. Use matching generators \(a\) on the two lines.

There is an exact \(1+2+1+1\) basis in both spaces. If the residual has rank nine, at least one of the following holds
\begin{equation}
U_1 J+ U_3 J=a_X,\qquad B_1 P+B_2 P=a_Y.
\label{eq:strat2}
\end{equation}
In particular at least one of the distinguished pencils \(\langle U_1,U_3\rangle,\langle B_1,B_2\rangle\) is identically singular.

Choose a two-dimensional complement \(M\) to \(a_Y\) in \(W\) and transport it by \(U_1\). Extend \(a\) by \(c\) to bases of \(J,P\), independently. Choose \(d_Y\) outside \(W+J\) and \(d_X=U_1d_Y\). The quotient isomorphism ensures \(d_X\notin E+P\). With \(H=\langle a,c,d\rangle\), order each space \(H\oplus M\). In these coordinates
\[
U_1=A\oplus I_2,\ B_1=B\oplus I_2,\quad U_3=K\oplus0,\ B_2=J'\oplus0.
\]
Here \(A,B\) fix \(a\) and have last row \((0,0,1)\). Each of \(K,J'\) has first column and last row zero and an invertible submatrix in rows \(a,c\), columns \(c,d\). These assertions for \(B_1\) use that \(B_1d_X-d_Y\in J\). The remaining maps \(U_2,B_3\) are unrestricted by these coordinate choices.

The \(M\otimes M\) block is isolated on both sides and has rank one. On \(M\otimes H\) the diagonal block is \(I_6\). Eliminate it, calling the remaining \(15\times15\) Schur complement \(S\) on \((H\otimes M,H\otimes H)\). Then
\begin{equation}
{\rk}\,T=7+{\rk}\,S,\qquad
S_{HH,HH}=T_H-(KJ')\otimes\big((B_3)_{HM}(U_2)_{MH}\big),
\label{eq:strat3}
\end{equation}
where \(T_H\) is the three-term residual on the \(H\)-blocks, and block subscripts on an individual map give output then input. Indeed the only pivot couplings from \(HH\) and into \(HH\) are the two crossed maps using \(B_2,U_2\) and \(U_3,B_3\) respectively. Their composition has the displayed order of factors.

Use the columns \(a\otimes H\) and the rows with first covector \(d^*\). On these columns the elimination changes nothing, since the \(M\otimes H\) output is zero. On the \(HH\)-to-\(d^*\) row the correction in \eqref{eq:strat3} vanishes. The common submatrix of the specified rows and columns sends \(a\otimes w\) to \(-w_d a\), of rank one. The rank of a matrix is at least the rank of specified columns plus the rank of specified rows minus the rank of their overlap (project its image to the specified rows). Thus \({\rk}\,S\le2\) forces either the columns or the rows to have rank one.

For column rank one the column \(a\otimes c\) must vanish, since \(a\otimes d\) has nonzero \(d^*\) projection. Hence
\[
a\otimes c=U_1c\otimes a+U_3c\otimes B_3a.
\]
Reduction modulo \(Ka\) on the second factor forces \(U_3c\in Ka\setminus0\), and then \(U_1c\in Ka\). This gives the first equality of \eqref{eq:strat2}. For row rank one the \(d^*\) output on \(HH\) lies in \(Ka\). Its value on \(z\otimes w\) is
\[
z_d w-w_d B_1z-\ell(w)B_2z,\qquad \ell=d^*U_2|_H.
\]
Taking \((z,w)=(d,c)\) gives \(\ell(c)\ne0\). Taking \((c,c)\) and then \((c,d)\) yields \(B_2c\in Ka,\ B_1c\in Ka\), giving the second equality. Each collapsed two-plane makes its pencil singular.

We next exclude intersection dimension one.

In the column-rank-one case we found \(T(a_X\otimes c_Y)=0\), and also \(T(a_X\otimes a_Y)=0\). The displayed tensor identity gives \(B_3a_X\in J\), by projection on the second factor modulo \(J\), since \(U_3c_Y\ne0\). Thus \(U_1,U_3\) take \(J\) to \(a_X\), \(B_1,B_3\) take \(a_X\) to \(J\), and \(B_2\) kills \(a_X\) and takes all of \(X\) to \(J\).

Take weight one on \(a_X\subset X\) and on \(J\subset Y\), and weight zero on chosen complements. Conjugate \(T\) by the two resulting diagonal changes of bases with parameter \(t\), and in addition multiply \(U_2(t)\) by \(t\) and \(B_2(t)\) by \(t^{-1}\), which preserves the crossed tensor. All six transformed slices have finite limits. The four flag-preserving maps limit to their two diagonal blocks. \(U_2\) retains only \(J\to X/a_X\), while \(B_2\) retains only \(X/a_X\to J\). Thus the limit residual preserves total weight. On weight zero, \((X/a_X)\otimes(Y/J)\), only the two diagonal crossed terms with indices 1 and 3 operate. This is a \(4\times3\) two-term cut of rank at least five by Lemma~\ref{lem:rect}. On weight one, take just the principal block on \((X/a_X)\otimes J\). The two diagonal terms with indices 1 and 3 exchange the two mixed rectangles and disappear from this block. It is an \(8\)-dimensional identity minus one crossed term with forward map \(J\to X/a_X\). Its rank is at least \(8-\binom32=5\). For example, the fixed tensors are supported in the forward image on the first factor. After reducing to its rank \(r\le2\) the fixed-space bound is \(r(r+1)/2\) by the characteristic-free one-term lemma of Lemma~\ref{lem:pencils}. Different weights add ranks, so the original rank is at least ten.

In the row-rank-one case \(T^\top(d_X^*\otimes W^\perp)=0\). Indeed \(W^\perp=\langle c_Y^*,d_Y^*\rangle\), both covectors kill the sole \(d_X^*\)-row output \(a_Y\), and these rows have zero entries on the eliminated \(M\otimes H\) columns even before elimination. On those columns \(d_X^*\) kills the identity and the \(U_3\) correction, \(B_2\) kills the first input, and the remaining second output is in \(M\). The isolated \(MM\) block gives no entries. Apply the same flag argument to \(T^\top\). Explicitly its forward triple in order \(1,2,3\) is \(B_1^\top,B_3^\top,B_2^\top\) and its paired triple is \(U_1^\top,U_3^\top,U_2^\top\). Its distinguished line is \(K d_X^*=(E+P)^\perp\), its distinguished partner image is \(W^\perp={\rm im}\,U_3^\top\), and the forward rank-two map \(B_2^\top\) is nonzero on the second generator of \(W^\perp\), because its kernel \(J^\perp\) meets \(W^\perp\) in precisely the line \((W+J)^\perp\). Hence the vanishing tensor gives exactly the flag relations used in the column case. This excludes rank nine. 

\smallskip\noindent\emph{Singular nets.}
Suppose one net sends a three-space into a three-space and in these spaces its slices are the alternating $J_i$ of Lemma~\ref{lem:extremal-4}. Write the slices in matched $3+2$ blocks as $U_i=\left(\begin{smallmatrix}J_i&C_i\\0&A_i\end{smallmatrix}\right)$. Then
\[
                        \boxed{\operatorname{rank}T\ge10}
\]
for every partner.

First, the residual $T_J$ of the three-dimensional diagonal corner has rank one or at least three. In matrix coordinates the contraction of the output of $T_J(z\otimes w)$ by $w^\top$ on its first factor is $(w^\top z)w$, since $w^\top J_iw=0$. Let $\mathcal M=\operatorname{im}T_J$. If $\dim\mathcal M\le2$, the evaluation of $\mathcal M$ by $w^\top$ is generically injective. For dimension two, failure would make the two independent generator matrices pointwise proportional under evaluation. Two linear maps with pointwise dependent images are proportional or have images in one fixed line, as follows by evaluating at sums of two vectors with independent images. The first would give dependent generators, the second cannot supply the varying line $Kw$. Therefore $T_J(z\otimes w)=0$ whenever $w^\top z=0$, first for generic $w$ and then everywhere by density in the irreducible incidence. The perpendicular decomposable tensors span the trace-zero hyperplane. This follows using the off-diagonal matrix units and $(e_i+e_j)\otimes(e_i-e_j)$. Thus $T_J(z\otimes w)=(w^\top z)I_3$, the output matrix being fixed by the contraction identity. Independence of the $J_i$ then fixes the diagonal partner to $J_i^\top$ by entry realignment.

Let $Q_i$ be the block of $B_i$ from the first three-space into the last two-space. The flag contributes six identity pivots on the bottom-left tensor block. After eliminating them, the column for the top-left tensor block has the stack of $T_J$ and $z\otimes w\mapsto-\sum_i J_iw\otimes Q_i z$ in the top-left and top-right outputs. The bottom-right output on this column is zero, while its own diagonal block is a $2\times2$ residual of rank at least one. These statements also follow directly by noting that the pivot row vanishes on the top-left column and the bottom-right row vanishes on the pivot column. Thus rank at most nine would force the stack rank at most two and hence $T_J$ equal to the trace map above.

If some $Q_i\ne0$, contract the last two-space against a functional so the resulting map has the form $z\otimes w\mapsto A(z)\times w$, with $A\ne0$. For $\operatorname{rank}A\ge2$ its image spans three dimensions. For rank one its image has dimension two, while some $z\in\ker A$, $w$ with $w^\top z\ne0$ provides an independent trace output. In either case the stack has rank at least three. This proves the bound when a $Q_i$ is nonzero.

If all $Q_i=0$, both $U_i$ and $B_i$ are upper triangular in these matched blocks. Conjugate the two physical factors by $\operatorname{diag}(tI_3,I_2)$ and specialize to zero. It suffices to bound the block-diagonal residual. With complementary blocks $A_i,B'_i$ the mixed pair has rank $6+\operatorname{rank}H$ by an identity pivot, where
\[
D=I_2-\sum B'_iA_i,\qquad H_{ij}=\delta_{ij}D+B'_j A_i.
\]
This follows from $J_iJ_j^\top=\delta_{ij}I-e_je_i^\top$. The block matrix $Q=(B'_i A_j)_{ij}$ has rank at most two. If $H=0$, then $Q=-I_3\otimes D$, giving $D=0$, $Q=0$, contrary to the definition of $D$. If $H$ had rank one, write $H_{ij}=u_i v_j^\top$ and $P_{ij}=u_jv_i^\top$. Then $Q=P-I_3\otimes D$ and $\sum u_i v_i^\top=I+2D$. Write $s,t$ for the dimensions of the spans of $u_i,v_i$. The rank of $P$ is $st$ by the tensor swap factorization.
\begin{itemize}
\item For $D=0$, $st\le2$ forces $\sum u_iv_i^\top$ to have rank at most one.
\item For invertible $D$, the equation $(I_3\otimes D)Z=PZ$ is a one-crossed-term fixed-space equation on $3\times2$ matrices. Its fixed space has dimension at most three. In general, for $Z=LZ^\top R$ with $\operatorname{rank}L=k$, normalize $L$ to a rectangular identity by physical basis changes. The fixed matrix is determined by its leading $k\times k$ block $Z_0$, which satisfies $Z_0=Z_0^\top R_0$. Triangularizing $R_0$ by similarity (with congruence on $Z_0$) makes the upper-triangular entries determine the rest, giving $k(k+1)/2$. Here $k\le2$, contradicting $\operatorname{rank}Q\le2$.
\item For rank-one $D$, the column spaces of $P$ and $I_3\otimes D$ intersect in dimension at most $t\,\mathbf{1}_{\operatorname{im}D\subseteq\langle u_i\rangle}$. The row-space analogue is $s\,\mathbf{1}_{\operatorname{im}D^\top\subseteq\langle v_i\rangle}$. These follow from the product column and row spaces of $P$. The difference has rank at least $st+3$ minus these two defects, by factoring the difference through the direct sum of the two images. If $s=t=2$ this gives three. If $s=1$, its column defect vanishes, since $\sum u_i v_i^\top=I+2D$ surjects modulo $\operatorname{im}D$. The bound is again at least three, and $t=1$ is symmetric.

\end{itemize}
Hence $\operatorname{rank}H\ge2$, and the two diagonal residuals supply at least $1+1$ more. Specialization cannot increase rank.

Since every evaluation has rank at least two, a nonzero linear right syzygy $U(\lambda)S\lambda=0$ forces exactly the flag just excluded. Indeed $S$ is injective, since for $\lambda_0\in\ker S$ polarization would make $U_{\lambda_0}$ and $U_\mu$ kill $S\mu$ for an independent $\mu$ with $S\mu\ne0$. The alternating map $\lambda\wedge\mu\mapsto U_\lambda S\mu$ is injective on $\bigwedge^2 K^3$. Every nonzero bivector there is decomposable, and a zero would give the same forbidden evaluation. Choosing the two induced bases gives $J_i$ on the resulting three-spaces. A left syzygy is treated by transposition.

For generic rank four, factor the adjugate over the polynomial ring as $g\,u v^\top$, with primitive homogeneous right and left polynomial kernel vectors. The degrees add to four. Constant kernel vectors violate the minimum evaluation condition and the preceding proof excludes degree one on either side at residual rank nine. Consequently $g$ is constant and $u,v$ both have degree two. Each has at most one geometric base point. If it vanished at two distinct points, restriction to their line would be a fixed vector times a binary quadratic, giving a common kernel on a pencil. The restriction cannot vanish identically since the vector is primitive. At a base point the linear part on the tangent plane is injective by the same argument on any line of vanishing first derivative. Every rank-three point is a base point of $u$ or $v$ by the adjugate factorization. This leaves at most two points, each a simple base point on any side that vanishes there.

Write \(x(\lambda)\) for the primitive left kernel parametrization and \(\Sigma\) for the closure of its rank-four image. It is an irreducible surface. The unique relation among the three \(U_i^\top x\) recovers \(\lambda\) regularly on rank-two evaluations, by two-row minors. The rank-two left-evaluation locus lies in \(\Sigma\) together with at most two projective lines, the projectivized left kernels at the exceptional rank-three slices. For general \(w\in\mathbb P^4\), \(D(w)\) has rank five and \(\mathbb P\langle U_iw\rangle^\perp\) is a line. Its quartic determinant from \eqref{eq:inc} has a zero. This supplies a deficient \(x\) on a family dominating \(\mathbb P^4_w\). For each deficient \(x\) the fiber of the incidence in \(w\) is a projective plane. A subset of dimension at most one, including the exceptional lines, can therefore account for at most three dimensions. Deficiency is closed, hence holds on the whole surface \(\Sigma\). Transposing proves the same assertion on the right.

Suppose the left vector has no base point. Then the incidence in \((\lambda,w)\) defined by \(x(\lambda)U_iw=0\) is an integral projective-plane bundle over \(\mathbb P^2\), since every left evaluation there has rank exactly two. At fixed \(w\) the three quadrics have Euler relation with coefficients \(\lambda_i\). They are a section of \(\Omega^1_{\mathbb P^2}(3)\), whose top Chern number is \([h^2](1+2h)^3/(1+3h)=3\). A nowhere-vanishing section would give zero top Chern class. Consequently the projection to \(\mathbb P^4_w\) is dominant, and by equal dimensions its generic fiber is finite. Its length is three by the top Chern class formula for a section with finite zero scheme on a smooth surface. The generic fiber of this integral incidence is the spectrum of its function field, of degree three including inseparable degree.

Over the function field of \(\mathbb P^4_w\), the exceptional lines contribute no points, by the preceding dimension bound. Recovery of \(\lambda\) identifies the image of the generic fiber on the incidence line with a closed point of the same residue degree three. The quartic is nonzero, since elsewhere on this line the evaluation has rank three. Its zero divisor would be supported on a single degree-three point, impossible in degree four. This excludes a base-point-free left vector even with exceptional rank-three slices. Transposition excludes the right case. Each side has at most one simple base point by the preceding kernel argument.
\end{proof}
\begin{proposition}[The cubic scroll and the three-slice residual]\label{pr:scroll}
Over every field \(f_5(3)=10\).
\end{proposition}
\begin{proof}
Suppose the contrary and apply Lemma~\ref{lem:reduce} to both nets. We use column-vector coordinates on \(X,Y\), independent of coefficient coordinates.
Let \(V=k^3\) be coefficient space, let \(p\) denote a nonzero vector spanning the base point of the right kernel, put \(D=V/kp\), and denote the quotient by \(P\). Fix a volume form on \(V\), and write \([v,s]\in V^*\) for the functional \(h\mapsto\det(v,s,h)\). Define
\[
W=\langle P v\otimes v:v\in V\rangle\subset D\otimes V,\qquad
 \Phi_s(d\otimes v)=d\otimes[v,s].
\]
After splitting \(V=kp\oplus D\), \(W\) has coordinates \((r,S)\in D\oplus\{\text{symmetric }2\times2\text{ matrices}\}\), with \(P v\otimes v=(t d,dd^t)\) for \(v=tp+d\). Thus \(\dim W=5\), including in characteristic two. Its five coordinates, up to ordering, are \(xy,xz,y^2,yz,z^2\).

\smallskip\noindent\emph{Projection of the scroll.} There are physical changes of basis identifying \(Y=W\) and \(X=(D\otimes V^*)/kA\), for a surjection \(A:V\to D\), such that \(U_s=\Phi_s\bmod kA\) on \(W\). If \(Ap=0\) and \(A=JP\), then \(\operatorname{tr}J\ne0\).

The quadratic kernel is \(v\mapsto L(Pv\otimes v)\) for some \(L:W\to Y\), since its five quadrics vanish at \(p\). Away from \(p\) its value is nonzero and recovers \([v]\) regularly. Indeed the three columns \(U_iL(Pv\otimes v)\) have rank two and their unique relation is \(v\), recoverable locally from two independent rows by minors. At \(p\) the differential \(d\mapsto L(d\otimes p)\) is injective by simplicity. Also \(U_p L(d\otimes p)=0\), by taking the linear term in the kernel identity at \(p\).

Here is an elementary verification that \(L\) is invertible. No nonzero \((r,0)\) is in its kernel. If \(S\) has rank one, rescale to \(S=dd^t\) with \(d\ne0\). For \(r\in kd\) the vector \((r,S)\) is a non-base kernel parameter, hence has nonzero image. Otherwise it is the sum of \((0,dd^t)\) and \((r,0)\). Opposite images would give a nonzero evaluation killed in both the directions \(d\) and \(p\). If \(S\) has rank two and is nonalternating, write \(S=dd^t+ee^t\) with \(d,e\) independent. This follows by diagonalizing the symmetric form using a vector of nonzero norm and its orthogonal complement, then taking square roots of the diagonal entries over \(k\). Write \(r=\alpha d+\beta e\). The two summands of \((r,S)\) then give kernel parameters \(\alpha p+d,\beta p+e\) with distinct directions, again precluding opposite images. The remaining case is a rank-two alternating symmetric matrix in characteristic two. Write \(S=de^t+ed^t\) with \(d,e\) independent, and \(r=\alpha d+\beta e\). At \(v=\beta p+d\), the derivative of \(Pv\otimes v\) in direction \(\alpha p+e\) is precisely \((r,S)\). The kernel map has a regular left inverse there, so its projective differential is injective. This derivative cannot map to zero. This proves the assertion in every characteristic.

Every row of \(U_s L\) is a linear syzygy of the five conics. The space of these syzygies has dimension \(15-9=6\), since multiplication by the three coordinates spans every cubic monomial except \(x^3\). The six components of \(\Phi_s\) give independent such syzygies. Indeed, a linear relation would give a map \(Z:D\to V\) with \(\det(v,s,ZPv)=0\) for all \(s,v\). For fixed \(Pv=d\ne0\), varying the lift \(v\) gives \(Zd=0\). Thus \(U_s L\) is obtained from \(\Phi_s\) by a single map \(D\otimes V^*\to X\). Its image is all of \(X\) by the minimum left evaluation rank. Its kernel is a line \(kA\).

If \(A=d\otimes\phi\) had rank one, choose \(0\ne v\in P^{-1}(kd)\cap\ker\phi\). For \([v]\ne[p]\), the evaluation of \(\Phi\) at \(Pv\otimes v\) spans \(d\otimes v^\perp\). For \([v]=[p]\), use \(d\otimes p\) and obtain the same formula. Quotienting by \(kA\) gives a rank-one evaluation in both cases. Finally \(\Phi_p(W)\) consists of the maps \(V\to D\) that kill \(p\) and induce a trace-zero endomorphism of \(D\). Each generator \(Pv\otimes[v,p]\) has these properties. Their span has dimension three because \(d\mapsto[v,p]\) is a nonsingular alternating identification \(D\to D^*\) and the symmetric matrices span dimension three. If \(Ap=0\) and \(\operatorname{tr}J=0\), \(U_p\) therefore has rank two, a contradiction.

Use the trace pairing to identify \(X^*\) with the maps \(x:D\to V\) having \(\operatorname{tr}(Ax)=0\). Let \(S_X\) be its rank-one locus in projective space. Its points are \(x=\lambda\otimes l\), with \(l\in D^*\) and \(l(A\lambda)=0\). It is irreducible since it is a projective line bundle over \(\mathbb P(D^*)\) (the rows \(lA\) never vanish). It is the cubic scroll given by the conics through \([\ker A]\). We only use its displayed parametrization. The evaluation \(G_x=\langle U_i^t x\rangle\) has dimension two on \(S_X\), since it has the relation \(\lambda\) and the minimum is two. Outside \(S_X\) all rank-two evaluations are confined to \(\mathbb P(\ker U_p^t)\), a line. To see this, if \(U_s^t x=0\) with \([s]\ne[p]\), then \(\det(v,s,xPv)=0\) for every \(v\). For \(d\) independent of \(Ps\), intersection of the planes \(\langle v,s\rangle\) over the lifts \(Pv=d\) is \(ks\). Thus \(x(D)\subset ks\). At \(p\), the projection model and the minimum slice rank give \(\operatorname{rank} U_p=3\).

Factor the hypothetical rank-nine \(T\) as \(T(v)=\sum_{j=1}^9 d_j(v)c_j\), with \(c_j\in X\otimes Y\) and \(d_j\in(X\otimes Y)^*\), each family independent. Define \(C_x:Y^*\to k^9\) by the entries \((x\otimes y)(c_j)\), and let \(D_w:k^9\to X^*\) have columns \(d_j(-,w)\). Direct contraction gives
\begin{equation}
D_w C_x(y)= y(w)x-\sum_i x(U_iw)B_i^t y.
\label{eq:scroll1}
\end{equation}
The kernel of \(C_x\) is exactly the kernel of \(y\mapsto T^t(x\otimes y)\). Every such \(y\) lies in \(G_x\), by projecting the tensor equation modulo \(G_x\) in the second factor. If \(\dim G_x=3\), an independent basis \(U_i^t x\) shows that each \(B_i^t y\) is a multiple of \(x\), contrary to minimum partner evaluation rank if \(y\ne0\). Dually \(D_w\) is surjective whenever \(\dim\langle U_iw\rangle=3\).

For general \(w\), this last dimension is three. Indeed evaluation rank two requires \(w\in\ker U_s\) for some \(s\). Generic rank-four slices sweep a locus of dimension at most two, and the finitely many rank-three slices add only lines (the adjugate is a constant times the outer product of the two primitive quadratics, by Lemma~\ref{lem:reduce}). Write \(L_w=\mathbb P(\langle U_i w\rangle^\perp)\), then a projective line. On this line \eqref{eq:scroll1} restricts to a \(4\times4\) linear matrix
\begin{equation}
C_x|_{w^\perp}:w^\perp\longrightarrow\ker D_w .
\label{eq:scroll2}
\end{equation}
Its determinant vanishes exactly where \(C_x\) has kernel, since \eqref{eq:scroll1} forces every kernel vector to annihilate \(w\).

\smallskip\noindent\emph{The quartic divisor.} On the generic incidence line the zero divisor of \eqref{eq:scroll2} is twice a closed point of residue degree two. In particular its first derivative along the line vanishes at a general incident pair \(x\in S_X,\ [w]\in\mathbb P(G_x^\perp)\).

A general \(w:D^*\to V\) in \(W\) has rank two. For a rank-one \(x=\lambda\otimes l\), incidence says \([w(l),s](\lambda)=0\) for all \(s\), or \([\lambda]=[w(l)]\). The remaining trace condition is the binary quadratic
\begin{equation}
l(A w(l))=0 .
\label{eq:scroll3}
\end{equation}
In \(\mathbb P(D^*)\times\mathbb P(W)\), \eqref{eq:scroll3} defines an integral projective \(3\)-space bundle over the first factor. For fixed \(l\ne0\), \(w\mapsto w(l)\) is onto \(V\) (the symmetric two-by-two block has arbitrary contraction with \(l\)), and \(lA\ne0\). In particular \eqref{eq:scroll3} is a nonzero quadratic over the generic field \(k(\mathbb P(W))\). Its generic zero scheme has length two and is integral, by localization of this integral incidence. It is one closed point of degree two, including its possible inseparable degree. Passing from \(l\) to \(x=w(l)\otimes l\) preserves the residue field, since the row line \(l\) is recovered from \(x\). The possible extra line \(\mathbb P(\ker U_p^t)\) misses \(L_w\) generically. Its points have evaluation rank two, so their incident \(w\)'s sweep dimension at most \(1+2=3\).

Thus away from the single closed point, \eqref{eq:scroll2} is injective. A nonzero binary quartic has zero divisor of degree four and its support here must lie at that point. It therefore has multiplicity two over the generic field. This also proves the derivative assertion without a separability assumption. For clarity, on affine charts \eqref{eq:scroll2} and a coordinate on \(L_w\) vary rationally in \(w\). Its determinant over the generic field is a nonzero constant times the square of a quadratic. After clearing denominators the identity holds over a dense open in \(w\). The incidence over \(S_X\) is a projective plane bundle (the fibers are \(\mathbb P(G_x^\perp)\)). It is irreducible and dominates \(\mathbb P(W)\) by \eqref{eq:scroll3}. The derivative assertion consequently holds for general \(x\) and general \(w\) in its plane.

\smallskip\noindent\emph{Its general corank.} For general \(x\in S_X\), \(\ker C_x\) is a line.

The quartic divisor gives a kernel, contained in the two-space \(G_x\). Suppose it equals \(G_x\) generically. Write \(x=\lambda\otimes l_\lambda\), where \(l_\lambda\) annihilates \(A\lambda\). For general \(\alpha\in V^*\) the partner \(B_\alpha=\sum\alpha_i B_i\) has rank four, and \(A\) restricts to an isomorphism on the two-space \(\ker\alpha\). For general \(\lambda\) on this pencil, saturation gives \(T^t(x\otimes U_\gamma^t x)=0\) for every \(\gamma\). Equivalently
\[
 \sum_i(B_i^t U_\gamma^t x-\gamma_i x)\otimes U_i^t x=0.
\]
The sole relation on the last factors is \(\lambda\). Contracting the coefficient index against \(\alpha\) gives \(B_\alpha^t U_\gamma^t x=\alpha(\gamma)x\). Choose general \(\gamma\in\ker\alpha\), so \(U_\gamma\) has rank four. As \(\lambda\) varies on the pencil, its \(x\)'s span a three-space because \(l_\lambda\) is an invertible linear function of the two pencil coordinates up to scale, and \((s^2,st,t^2)\) spans three dimensions. Thus \(U_\gamma^t\) sends this span to a space of dimension at least two inside the line \(\ker B_\alpha^t\). This contradiction proves the claim. All generic choices on the pencil are legitimate since a general pencil meets each of the dense opens used above.

\smallskip\noindent\emph{Directions through a point.} For general \(x\in S_X\), the union of the lines \(L_w\), with \(w\) general in \(\mathbb P(G_x^\perp)\), spans \(\mathbb P(X^*)\). The same holds after restricting \(w\) to any dense open of this plane.

First suppose that \(P\lambda,A\lambda\) are independent at general \(\lambda\). Take \(e_1=P\lambda,\ e_2=A\lambda\) as a basis of \(D\), write \(A=(a_1,a_2)^t\), choose \(t\in V\) with \(Pt=e_2\), and let \(H=\langle p,t\rangle\). Thus \(a_1(\lambda)=0,\ a_2(\lambda)=1\). In columns a general scroll point is \(x=(\lambda,0)\). A tensor \(w\in W\) incident to \(x\) has rows \((h\lambda,r)\) with \(r\in H\), since incidence determines the first row and symmetry forces the second to lie in \(H\).

We claim \(a_2|_H\ne0\) for general \(\lambda\). If it vanished generically, \(Ap\in kP\lambda\) for general \(\lambda\), hence \(Ap=0\). Write \(A=JP\) with \(J\) invertible. Then \(At\in kP\lambda\) gives \(J^2 P\lambda\in kP\lambda\) for general \(\lambda\), so \(J^2\) is scalar. The elementary two-by-two characteristic identity forces \(J\) scalar or \(\operatorname{tr}J=0\). Independence excludes the first, and the trace restriction excludes the second.

Another vector on \(L_w\), expressed as two columns \(D\to V\), is
\begin{equation}
\xi(h,r)=\bigl(a_2(r)r,\ -a_1(r)r+h(a_2(r)\lambda-r)\bigr).
\label{eq:scroll4}
\end{equation}
Indeed a pair \((k_1,k_2)\) is on the vector space of the line precisely when \(h\lambda\wedge k_1+r\wedge k_2=0\) and \(a_1(k_1)+a_2(k_2)=0\). Formula \eqref{eq:scroll4} satisfies both. Varying \(h\) gives the two independent second-column directions \(a_2(r)\lambda-r\) as \(r\) varies in \(H\), since \(\lambda\notin H\). The first columns \(a_2(r)r\) span \(H\) since \(a_2|_H\ne0\), and the first column of \(x\) supplies \(\lambda\). The span thus has dimension at least five.

It remains to consider \(A\lambda\in kP\lambda\) generically. The polynomial wedge identity extends to all \(\lambda\). Varying a lift by \(p\) gives \(Ap=0\). A linear endomorphism of \(D\) preserving every line is scalar. Rescale \(A=P\). The trace restriction now implies \(2\ne0\) in \(k\). Choose independent \(e_1=P\lambda,\ e_2=Pt\), giving \(x=(0,\lambda)\). On an affine chart the incident tensors have rows \((R,\lambda)\) where \(R=t+b p+c\lambda\). A second point of \(L_w\) is
\begin{equation}
\xi(b,c)=(2R-c\lambda,-cR).
\label{eq:scroll5}
\end{equation}
The wedge equation \(R\wedge(2R-c\lambda)+\lambda\wedge(-cR)=0\) and the trace pairing with \(P\) verify incidence. Modulo \(kx\), the coefficients of \(1,b,c,bc\) in \eqref{eq:scroll5} are \((2t,0),(2p,0),(\lambda,-t),(0,-p)\), respectively. They are independent. In both cases the spanning computations are polynomial identities over an infinite field, so removing a proper closed subset of parameters leaves the same span.

Choose a general scroll point \(x\) satisfying the preceding conclusions and let \(0\ne y\in\ker C_x\). For general \(w\in\mathbb P(G_x^\perp)\), \eqref{eq:scroll2} at \(x\) has rank three with kernel \(ky\). For any vector \(\xi\) on \(L_w\), its double determinant root implies
\begin{equation}
C_\xi y\ \in\ C_x(w^\perp)\ \subseteq\ C_x(Y^*).
\label{eq:scroll6}
\end{equation}
Indeed in constant source and target bases making \eqref{eq:scroll2} at \(x\) equal to \(\operatorname{diag}(1,1,1,0)\), the coefficient of \(t\) in the determinant at \(x+t\xi\) is the bottom right entry of the variation. This uses exactly first-order vanishing and works in characteristic two. The last containment in \eqref{eq:scroll6} is linear in \(\xi\) and independent of \(w\). The spanning assertion extends it to all \(\xi\in X^*\). Applying the fixed map from coefficient space with columns \(d_j\) gives
\begin{equation}
T^t(X^*\otimes y)\ \subseteq\ T^t(x\otimes Y^*)
 \ \subseteq\ kx\otimes Y^*+X^*\otimes G_x .
\label{eq:scroll7}
\end{equation}
Since \(\langle B_i^t y\rangle\) has dimension at least two, some \(z\in X\) annihilating \(x\) gives a nonzero \(\gamma=( (B_i^t y)(z))_{i=1}^3\). Evaluate the first factor in \eqref{eq:scroll7} at \(z\) and project the second modulo \(G_x\). In the formula for \(T^t(\xi\otimes y)\) the identity term dies because \(y\in G_x\). We obtain \(U_\gamma^t \xi\in G_x\) for every \(\xi\). Thus \(\operatorname{rank}U_\gamma\le2\), contrary to Lemma~\ref{lem:reduce}. For the upper bound take \(U_1=B_1=I_5\), all other terms zero. The image of \(I-\mathrm{swap}\) has basis \(e_i\otimes e_j-e_j\otimes e_i\) for \(i<j\), also in characteristic two. Its rank is ten.
\end{proof}

\section{Four and five slices}
\begin{proposition}[Exact length pairs]\label{pr:five}
At order five, no exact pair of lengths \((4,6)\) or \((5,5)\) exists over a field. There are integral witnesses for \((4,7)\) and \((6,6)\). For \(N\ge5\) the four-slice residual in order \(N\) is at least \(2N-7+f_{N-4}^{(\Kbar)}(4)\).
\end{proposition}
\begin{proof}
We work over \(k=\Kbar\) for the exclusions. For a hypothetical \((4,6)\), choose minimal lengths \(p\le4,q\le6\). By Proposition~\ref{pr:scroll}, \(p=4\), and by cut exchange \(q\ge4\). A pointwise rank at most one on either side would give four pivots plus \(f_4(4)\) or \(f_4(6)\), respectively, exceeding six or four. Thus every evaluation in all eight roles has pointwise rank at least two, independent slice columns and full collective image. For \((5,5)\) the same argument uses \(f_4(5)\ge3\). A smaller minimal length here is already covered by the \((4,6)\) exclusion.

Linear spaces of bounded and constant rank are studied in \cite{EH,Westwick}. For a linear matrix of generic rank \(r\), factor its maximal compound as \(g P Q^\top\) over the polynomial ring, with primitive Pl\"ucker vectors on both sides. Factor over the fraction field, clear denominators and remove common factors to obtain this factorization. The degrees sum to \(r\). At a rank-two hypersurface of degree \(d\), Smith form over its local discrete valuation ring requires \((r-2)d\le\deg g\). Full span and column independence give \(\deg P\ge{\bf1}_{r<5}\), \(\deg Q\ge{\bf1}_{r<m}\), where \(m\) is the number of columns. A constant rank-two evaluation on \(\PP^4\) would have two nonconstant Pl\"ucker vectors of degree one, both base-point free. Its image would be a projective four-space of decomposable bivectors, impossible by the linear-space criterion in Section~\ref{sec:projection}. Thus all generic ranks are at least three. In the case \(r=3,m=4,5,6\) the degree bound gives \(d\le1\), and likewise for \(r=4,m=5,6\) or \(r=5,m=5,6\). If \(r=m=4\) the bound gives \(2d+1\le4\), with the same conclusion.

On an incidence \(x^\top A_i t=0\) dominating \(\PP^4_x\), write \(t x^\top=L_x N_t^\top\) by contraction. Suppose \(N_t\) has rank two over a general \(x\) on a dominating component. Its image under the other projection is then a divisor, because each fiber lies in \(\PP(\im N_t)\), a line, and the rank-two locus is proper. At a general point of the divisor the fiber is the full line. By the degree bound the divisor is a hyperplane \(H\), of constant rank two. If the image plane is constant it contains a fixed vector. If both Pl\"ucker factors vary, the column map embeds \(\PP(H)=\PP^3\) as a linear space of planes all containing a fixed vector, since the alternative of planes in a three-space has parameter dimension two. In either case this vector is incident with every \(t\in H\), a forbidden rank-one transposed evaluation. The remaining case is a constant row plane. After changing coefficient basis, all but two columns then vanish on \(H\). Restricting to \(H\) and a dual section produces a \(4\times5\) two-slice cut with residual at most six, contrary to Lemma~\ref{lem:rect}.

For length \((4,6)\), the incidence for the four forward factors is surjective in \(x\). If \(C_x\) has rank five generically, \eqref{eq:inc} gives \(\rk D_w\le q+1-5\le2\) above general \(x\), just excluded. Thus \(C_x\) is deficient everywhere, so its incidence also dominates. There the opposite four-column evaluations have rank sum at most five. At a general \(x\) one has rank at least three, and its partner has rank at most two, the same contradiction.

For length \((5,5)\) we show first that all eight evaluations are generically invertible.
We need one more elimination for a $5\times5$ evaluation $M$ of generic rank three. Set one value to $I_3\oplus0_2$. Write the variable matrix in blocks $A,B,E,H$ of the corresponding sizes. The formal Schur complement at that value gives
\[
H=0,\qquad EB=EAB=EA^2B=0 .
\]
Both $E,B$ are nonzero by full collective image and coefficient independence. Their generic ranks add to at most three. A rank-one linear family of matrices has fixed image line or fixed row line, as follows by adding two rank-one matrices. Thus whenever $B$ has rank one, $B=u b(t)^\top$ with $u$ constant, since a fixed row would give a common coefficient kernel. Whenever $E$ has rank one, $E=e(t)\phi$ with $\phi$ constant, since a fixed column would confine the total image.

If the ranks of $E,B$ are $2,1$, then $\ker E=Ku$ generically and $Au\in Ku$. Three coefficient directions map into a fixed line. If the ranks are $1,2$, the transposed argument gives four coefficient directions mapping into a fixed two-plane. For ranks $1,1$, take $u=e_3,\phi=e_1^\top$ since $\phi u=0$. Then $a_{13}=0,\ a_{12}a_{23}=0$ identically. Either $Au\in Ku$ or $\phi A\in K(t)\phi$, giving one of the same two compression blocks. Project away the fixed image and restrict the paired variable dually. The first block leaves two slices on $4\times5$, the second one slice on $3\times5$. Their residual floors exceed six. For the second floor, fixed tensors of one crossed term lie on its stable support, which has two equal local dimensions $h\le3$. On this support the map is equivalent by physical similarity to $(I\otimes T)F_h$. Triangularizing $T$ leaves at most $h(h+1)/2$ fixed dimensions, giving $15-6=9$. The formal identities compare coefficients without dividing by any integers.

Write \(U_x=[A_i^\top x]\) and \(V_z=[B_i^\top z]\) for the two forward evaluations in the notation of \eqref{eq:inc}. Suppose $C_x=[C_j^\top x]$ is generically deficient. The incidence $x^\top C_j z=0$ dominates all $x$. There $zx^\top=U_x V_z^\top$, so Sylvester and $\operatorname{rk} V_z\ge2$ force $\operatorname{rk}U_x\le4$. At generic rank four the opposite evaluation has rank two, already excluded by the hyperplane argument. At generic rank three the preceding Schur calculation applies to $U_x$. This proves $C_x$ is generically surjective. Now if $U_x$ were generically deficient, the incidence $x^\top A_iw=0$ would dominate. On it $wx^\top=C_xD_w^\top$ forces $\operatorname{rk}D_w\le q-4\le2$ over general $x$, again impossible. Symmetry proves generic surjectivity for all eight families.

To fix conventions in the square case write \(U_i:W\to V,\ V_i:W^*\to V^*\) for the forward slices and the transposed partners. Put
\[
B(x)=[U_i^\top x]^\top,\quad C(x)=[C_j^\top x],\quad
A(y)=[V_i^\top y],\quad D(y)=[D_j^\top y]^\top ,
\]
where \(x\in V^*,\ y\in V\). Here rows for the residual are the bilinear forms \(y^\top D_j w\). Thus both products below map \(W\) to itself. For general \(x_0\), independent coefficient changes set \(B(x_0)=C(x_0)=I\). The contraction identity becomes
\[
A(y) B(x)+ C(x) D(y)=(x^\top y)I.
\]
On $H=x_0^\perp$ we have $D(y)=-A(y)$. For general $H$ and general $y_1\in H$, $S=A(y_1)$ is invertible. For $x\in y_1^\perp$, $C(x)=S B(x)S^{-1}$. With $T(y)=S^{-1}A(y)$, this gives $[T(y),B(x)]=(x^\top y)S^{-1}$ on $H\times y_1^\perp$. The respective distinguished lines give identity matrices. Choose dual bases of the paired three-dimensional quotients. The lifted matrices obey $[T_i,B_j]=\delta_{ij} Z$, $Z=S^{-1}$ invertible.

A general linear combination $T(t)$ cannot be cyclic. Otherwise for general independent $b,c\in k^3$, the unique projective $t$ annihilating both is cyclic. Both $B(b)$ and $B(c)$ commute with $T(t)$, whose centralizer is its polynomial algebra, so they commute with each other. Density gives $[B_i,B_j]=0$ for all $i,j$. Using $Z=[T_j,B_j]$ with $j\ne i$ gives $[B_i,Z]=0$. Then $[Z^{-1}T_i,B_j]=\delta_{ij}I_5$, contradicting the trace except in characteristic five. In characteristic five, take Jordan form of $B_1$. On each diagonal Jordan block the trace of the commutator with $B_1$ is zero, so every block has size divisible by five. Thus $B_1$ is cyclic. Both \(Z^{-1}T_2\) and \(B_2\) commute with \(B_1\) by the off-diagonal relations. They lie in the polynomial algebra \(k[B_1]\), so their commutator is zero, contrary to \([Z^{-1}T_2,B_2]=I_5\).

A noncyclic matrix over the algebraic closure has an eigenspace of dimension at least two. Consequently a general projective line through $[y_1]$ in $\mathbb P H$ meets the rank-at-most-three locus of $A$, by subtracting an eigenvalue times $A(y_1)$. This locus has dimension at least two in a general $\mathbb P^3$, hence has a divisor in $\mathbb P^4$. Its equation occurs at least twice in $\det A$ by Smith form, so its degree is at most two. The normalization changes neither the ranks nor the divisor of the original evaluation. The same argument applies in all eight roles.

\smallskip\noindent\emph{The plane obstruction.}

First, $A(y)$ can have rank below three at only finitely many projective points. For any $y\ne0$, taking $x^\top y\ne0$ in the contraction identity gives $\operatorname{rk} A(y)+\operatorname{rk} D(y)\ge5$. If $y^\perp$ contains an $x$ with $B(x),C(x)$ invertible, the contraction identity gives equality of the two ranks at $y$. The exceptions require the hyperplane $y^\perp$ to be a component of $\det B(x)\det C(x)=0$. This nonzero polynomial has finitely many such components.

If the divisor above is linear, intersect it with a general $H=x_0^\perp$. The resulting plane $\Pi\simeq\mathbb P^2$ misses the finite exceptional set. On $\Pi$, $A$ has constant rank three. Normalize at $x_0$ as above so $D(y)=-A(y)$ on $H$. Let $K$ be the rank-two kernel of $A:\mathcal O^5\to\mathcal O(1)^5$ and $I$ the rank-three image of $A:\mathcal O(-1)^5\to\mathcal O^5$ on $\Pi$. For every $y\in\Pi$, choose $x^\top y\ne0$. The contraction identity on $\ker A(y)$ gives $A(y)B(x)w=(x^\top y)w$. Thus $K\subset I$ as subbundles, with line quotient $L$. The two exact sequences give
\[
       [\mathcal O^5]=[K]+[I(1)]=[K]+[K(1)]+[L(1)] .
\]
Put $c_1(K)=-k h,\ c_2(K)=d h^2$ in the integer Chow ring of the plane. Then $c_1(L(1))=(2k-2)h$ and the coefficient of $h^2$ in $c(K)c(K(1))c(L(1))$ is
\[
                  2d-3k^2+5k-3 .
\]
It must vanish and is odd for every integer $k$. This excludes a linear divisor, including over a field of characteristic two. We conclude that every evaluation determinant has the form $c Q^2\ell$, with $Q$ an irreducible quadric, $\ell$ linear, and $c\ne0$.

Now return to the three-by-three array of commutators $[T_i,B_j]=\delta_{ij} Z$. The two parameter planes $\mathbb P^2_t,\mathbb P^2_b$ are dual. In particular $T(t)$ and $B(b)$ commute when $b\cdot t=0$. Each family has a distinguished simple eigenvalue for general parameter. For $T(t)$ its characteristic polynomial is proportional to $\det A(y(t)-\lambda y_1)$, where $y(t)$ is the chosen linear lift of $t$ to $H$. The linear factor gives the eigenvalue, simple when its root avoids $Q_A$. The same statement for $B(b)$ uses $\det B(x(b)-\lambda x_0)$ on $y_1^\perp$. Both base points are general invertible evaluations. Denote the simple eigenlines by $E_T(t),E_B(b)$.

For general $t$, the plane spanned by $x_0$ and the lifts of $b\cdot t=0$ cuts $Q_B$ in an irreducible conic. To see the general-position assertion, choose $[x_0]$ general, then $[y_1]\in\mathbb P(x_0^\perp)$ general, then $[t]$ general. These choices give a general nested point, plane and hyperplane in $\mathbb P^4_x$ with hyperplane $y_1^\perp$. A general plane section of an integral quadric threefold is an integral conic, by successive general hyperplane sections. In characteristic two this also follows from the quadratic normal form over the algebraic closure. An irreducible form of polar rank two has a ternary restriction $uv+w^2$. At higher polar rank two hyperbolic pairs already admit such a restriction. The conic $uv+w^2=0$ is smooth in characteristic two. The general plane therefore works there as well.

Keep such a $t$ fixed. All $B(b)$ for $b\cdot t=0$ preserve the line $E_T(t)$. The scalar by which they act on that fixed line is linear in $b$. Its graph is a linear factor of $\det B(x(b)-\lambda x_0)$ on the plane just described. The only possible linear factor is $\ell_B$, because the other factor is the square of an irreducible conic. Hence
\[
E_T(t)=E_B(b)
          \quad\text{for a general incident pair }(t,b).
\]
For two general $t,t'$ their annihilators meet in one $b$. Both incident pairs are general, since the maps from a pair of distinct points of the plane to either of the two resulting flags are dominant. Thus $E_T(t)=E_T(t')$. The eigenline is constant on a dense set in each parameter plane. This fixed line is preserved by every $T_i$ and $B_j$, by linearity and density. On it each commutator vanishes, contradicting the invertibility of $Z$. This excludes the square length pair.

For the upper construction partition the following matrix and its inverse into three-by-three blocks \(M=(M_{ab}),\,M^{-1}=(L_{ab})\), \(0\le a,b<2\)
\[
M=\begin{pmatrix}
0&-1&-1&0&0&1\\0&0&-1&0&0&0\\0&0&-1&0&1&1\\
-1&0&-1&-1&1&0\\1&-1&0&0&0&0\\1&-1&0&1&0&1
\end{pmatrix},\qquad \det M=-1 .
\]
Use \(U_{ab}=M_{ab}\oplus E_{ba}\) and \(V_{ab}=L_{ba}\oplus E_{ab}\). The realignment of \(\Theta=\sum U_{ab}\otimes V_{ab}\) and \(F_5-\Theta\) have rational ranks four and seven, with integral unit minors of those orders. For \((6,6)\), take \(J_{ab}=E_{ab}-E_{ba}\) on \(k^4\), \(a<b\), and \(d_{01}=d_{23}=1\), the other \(d_{ab}=0\). The six products with factors \(J_{ab}\oplus d_{ab},-J_{ab}\oplus d_{ab}\) give six unit Smith factors on each cut.

For the recurrence work over \(k=\Kbar\). Given four maps \(k^n\to k^m\) with \(m\ge4\) and \(m-3\le n-1\), there exists a nonzero \(w\) for which their four values span at most a three-space. Indeed the evaluation map \(w\mapsto[A_iw]\) either has a kernel or embeds \(\PP^{n-1}\) into the projective space of \(m\times4\) matrices. Its image meets the rank-at-most-three variety of codimension \(m-3\) by the projective dimension theorem. Lemma~\ref{lem:flag} with \(a=3,b=1\) thus gives \(g_{m,n}(4)\ge m-3+g_{m-3,n-1}(4)\). Apply this first to \((N,N)\), exchange the two physical factors, and apply it to \((N-1,N-3)\). The remaining rectangle is square of order \(N-4\). Scalar extension gives the asserted lower bound over \(K\). Iterating the inequality over \(k\) yields \(f_N^{(K)}(4)\ge N^2/4-O(N)\) uniformly in the field.
\end{proof}

\begin{proposition}[Integral border pair]\label{pr:border}
Over every field, \(\underline f_5(4)=5\) and \(\underline f_5(6)=3\).
\end{proposition}
\begin{proof}
The lower bound follows from Proposition~\ref{pr:chow}. For the upper bound index all coordinates cyclically modulo five, and set \(D=\{0,2,3,4\}\). Define \(T_0\) by
\[
 (T_0)_{ik,jl}=\sum_{\substack{d\in D\\j-i=k-l=d}}u_{d,i}v_{d,k}
     +{\bf1}_{i+k=j+l}c_{i+k,i}b_{i+k,l}.
\]
The first term has four Kronecker products and the second is a sum of five outer products. The following strings give rows in index order, with \(+\) and \(-\) denoting \(1,-1\).
\[
\begin{array}{c|cc@{\qquad}c|cc}
d&u_d&v_d&h&c_h&b_h\\ \hline
0&0+--+&++--0&0&-0+-0&-++-0\\
2&+-+-+&-+0-0&1&+-++0&+-+00\\
3&---++&-0+--&2&+0+++&++0++\\
4&+0--0&+-00+&3&+++0+&0+00+\\
 &&&4&0+0++&-0+++
\end{array}
\]
Assign weight \(\alpha_i+\beta_k-\beta_j-\alpha_l\) to entry \(ik,jl\), where \(\alpha=(7,5,0,7,0)\), \(\beta=(4,6,5,1,0)\). Multiplication by the corresponding powers of \(t\) preserves the two lengths over \(K((t))\) and fixes \(F_5\). Among the 625 differences \(T_0-F_5\), exactly 27 are nonzero and the least weight of these is one. Consequently the sum is integral with special value \(F_5\), in every characteristic. For the second assertion, \([x^4y^4](x+y)^2(x-y)^6=-10\) excludes border lengths \((2,6)\) by Proposition~\ref{pr:chow}. For lengths \((3,6)\) work in the identity convention. Put
\[
 U_0=\diag(1,t^2,-t^4,0,t^6),\qquad V_0=\diag(1,0,-t^{-2},-t^{-4},t^{-6}).
\]
Let \(U_1\) have superdiagonal \(1,t,t^2,t^3\) and other entries zero, let \(U_2=U_1^\top\), and put \(V_i=U_i(t^{-1})^\top\) for \(i=1,2\). The residual \(D=I-(\sum_{i=0}^2 U_i\otimes V_i)F_5\) splits by the ordinary sum \(h=i+k\). Number an index \((i,k)\) by \(5i+k\). In the nonzero pivot blocks use the following row sets \(I\), column sets \(J\), and leading determinant terms.
\[
\begin{array}{c|ccccc}
h&2&3&4&5&6\\\hline
 I&2&3&4,8&9&14\\
 J&6&15&12,20&21&18\\
 \operatorname{in}\det D_{IJ}&-t^{-1}&t^{-4}&-t^{-7}&-t^{-4}&-t^{-1}
\end{array}
\]
Use empty pivots in the other blocks. For each pivot, adjoining one unused row and one unused column gives a zero determinant or one of strictly higher valuation, by expansion of the indicated minors. All leading pivot coefficients are units over \(\mathbb Z\). Thus the Schur-complement error in replacing a block by \(D_{*J}D_{IJ}^{-1}D_{I*}\) vanishes at \(t=0\) in every characteristic. The replacements have total rank at most six. Cut exchange now gives \(\underline f_5(6)=3\). These are the two geometric entries in Theorem~\ref{th:residual}.
\end{proof}

\section{Three-slice projections and the last exact residuals}
We now use the same cuts in bilinear coordinates. In this section the letters for opposite arguments refer to paired spaces, and all lower-bound arguments take place over $k=\Kbar$. An advantage of the rectangular formulation is that an evaluation of small rank on a subspace immediately gives another two-cut problem.
\subsection{Auxiliary bounds for small rectangles}\label{cut:s1}

Write $g_{a,b}(p)$ for the least ordinary rank of $I-X$ over $k$, with $X$ of crossed rank at most $p$ on $V\otimes W$, $\dim V=a$, $\dim W=b$. A pair $(p,q)$ is feasible exactly when the identity pairing is a sum of $p$ products on one cut and $q$ on the other. In coordinates this says
\begin{equation}\label{cut:e1}
  (x\cdot y)(w\cdot v)=A(y,w)B(x,v)+C(x,w)D(y,v).
\end{equation}
Here $x,y$ and $w,v$ are respective dual pairs of dimensions $a,b$. The two products contract through spaces of dimensions $p,q$. For inputs $(x,w)$ and output tests $(y,v)$, the first term is the crossed part, a sum of $p$ products of bilinear forms in $(y,w)$ and $(x,v)$. The second is a sum of $q$ ordinary rank-one terms. In particular $f_5^{(k)}(p)=g_{5,5}(p)$. Permuting the paired variables exchanges the cuts, so $g_{a,b}(p)\le q$ iff $g_{a,b}(q)\le p$. We can also exchange $a,b$. Restriction to subspaces of one pair of adjacent variables and to dual complements in the other two preserves the identity. Thus if a bilinear map in \eqref{cut:e1} takes values in a space of dimension $h$ on a rectangle of dimensions $d,e$, the other cut has size at least $g_{d,e}(h)$.

\emph{Flag bound.} For $X(u\otimes v)=\sum A_i v\otimes B_i u$, suppose a $d$-space $L\subset V$ satisfies $\sum B_i L\subset H\subset W$, $\dim H=h$. Then
\begin{equation}\label{cut:e2}
  \operatorname{rk}(I-X)\ \ge\ d(b-h)+g_{a-d,b-h}(p).
\end{equation}
Restrict the second input to a complement of $H$ and project the second output modulo $H$. On $L$ in the first position the resulting map is the identity. Quotienting this block out in the first position gives the remaining rectangle. The same proof applies with the factors interchanged and to the transpose. A zero side contributes zero.

For $p=1$ the value is $ab-r(r+1)/2$ with $r=\min(a,b)$. Indeed fixed tensors lie in $\operatorname{im}A\otimes\operatorname{im}B$. On the stable images of $AB,BA$ the maps $A,B$ are isomorphisms between spaces of the same dimension $d\le r$, and every fixed tensor lies there by taking even powers. In suitable bases the fixed equation is $H=P H^\top$ with $P$ upper triangular after simultaneous change by congruence. The entries below the diagonal are determined by those above it, giving at most $d(d+1)/2$ free entries. The swap on the common $r$-block attains the bound.

For two slices and $a\ge b$, some nonzero first input has evaluation dimension at most one. Indeed the projective rank-at-most-one locus in $b\times2$ has codimension $b-1\le a-1$ (a common zero works as well). In particular \eqref{cut:e2} gives
\begin{equation}\label{cut:e3}
\begin{split}
 g_{2,3}(2)&\ge2 \quad\text{by cut exchange from }g_{2,3}(1)=3,\\
 g_{3,3}(2)&\ge2+g_{2,2}(2)\ge3,\qquad
 g_{4,4}(2)\ge3+g_{3,3}(2)\ge6,\\
 g_{3,4}(2)&\ge2+g_{2,3}(2)\ge4,\qquad
 g_{4,5}(2)\ge3+g_{3,4}(2)\ge7 .
\end{split}
\end{equation}
Here $g_{a,b}(p)\ge1$ for $p<ab$ since the identity has crossed rank $ab$. We also use $g_{4,4}(5)\ge3$ by cut exchange, and
\begin{equation}\label{cut:e4}
              g_{3,4}(3)\ge2+g_{2,2}(3)\ge3 .
\end{equation}
For \eqref{cut:e4} evaluate on the side of dimension three. The $4\times3$ matrices of rank at most two have codimension two.

\subsection{Idempotents with three crossed slices}\label{cut:s2}
\begin{theorem}\label{th:proj15}
An idempotent of rank fifteen on a $4\times5$ or $5\times5$ tensor product requires at least four crossed slices. The statement also holds on exchanging factors.
\end{theorem}

Assume $X^2=X$ and $\operatorname{rk}X=15$, padding to three slices if necessary. Put
\[
 A_y=[A_1y\ A_2y\ A_3y],\qquad R_z=\begin{bmatrix}zB_1\\zB_2\\zB_3\end{bmatrix},
 \qquad \mathcal P=\langle A_y R_z:y\in W,\ z\in W^*\rangle\subset\operatorname{End}V .
\]
Then $p_0=\dim\mathcal P$ is the operator Schmidt rank. In particular
\begin{equation}\label{cut:e5}
 \operatorname{rk}\sum_i A_i\otimes B_i=15,\qquad
 p_0=\operatorname{rk}\sum_i A_i\otimes B_i^\top\le9.
\end{equation}
The bound follows by slicing $X=X^2=\sum_{i,j}A_iB_j\otimes B_iA_j$. Also $\operatorname{rk}(I-X)=ab-15$. This argument is independent of the characteristic. In using higher powers, the identity for $X^3$ concerns the sum of the 27 terms. It does not imply membership of the individual summands in a fixed three-space.

\subsubsection{The rectangle}\label{cut:s2.1}

On $(a,b)=(4,5)$ every nonzero evaluation of each of the four triples $A,B,A^\top,B^\top$ has dimension at least two. Otherwise \eqref{cut:e2} and \eqref{cut:e4} give residual rank at least $3+3>5$. Choose $y$ with $\operatorname{rk}A_y=2$, possible by the same determinantal dimension argument (codimension two in $4\times3$). Put $U=\operatorname{im}A_y$. The space $A_y R_{W^*}$ has dimension five since a nonzero $R_z$ has rank at least two and $\dim\ker A_y=1$.

For any $0\ne x\in U^\perp$, the row space $x\mathcal P$ is all of $V^*$. Indeed a common annihilator $u\ne0$ would give
\[
              \sum_i (xA_i y')B_i u=0\quad\text{for every }y'.
\]
The coefficient vectors span at least a two-space, while $[B_i u]$ has kernel of dimension at most one. Thus left evaluation by each such $x$ induces a surjection $\mathcal P/(A_y R_{W^*})\to V^*$. The source has dimension at most four, so all these maps are isomorphisms. Their determinant is a homogeneous quartic on the two-space $U^\perp$ with no projective zero, impossible over $k$.

\subsubsection{Conciseness and a pencil calculation on the square}\label{cut:s2.2}

On the square the residual has rank ten. All four triples have zero common kernel. For example, a common kernel line of $B$ gives an induced idempotent on $(V/L)\otimes W$ with the same rank, since $X$ kills $L\otimes W$ and its image meets its kernel trivially. Use the rectangle result, swapping or transposing as necessary. In particular all four triples have full joint image. Moreover
\begin{equation}\label{cut:e6}
      \text{no two-space is sent into a common line by any triple}.
\end{equation}
Indeed \eqref{cut:e2} would give at least $8+g_{3,4}(3)>10$.

We next show that \emph{every nonzero coefficient vector gives a matrix of rank at least two} in each triple. For a zero combination one may change paired slice bases and pad to make $A_1=0$. For a rank-one combination make $A_1$ that combination. Take a line $J$ containing its image and a hyperplane $H$ in its kernel. The other triple changes by the inverse transpose. Denote the pencil $(B_2,B_3)$ by $Q$, and project $(A_2,A_3)$ modulo $J$ to obtain $P$ of size $4\times5$. Restrict instead to $H$ to obtain $P'$ of size $5\times4$. For each of $D=P,P'$,
\begin{equation}\label{cut:e7}
   \rho(D,Q)=\operatorname{rk}(D_2\otimes B_2+D_3\otimes B_3)\ge10,
                \qquad \rho(D,Q^\top)\le9.
\end{equation}
Projection or restriction costs at most five in the first rank of \eqref{cut:e5}. Both $P$ and $(P')^\top$ have full joint image by conciseness. A two-space in the common kernel of $P$ would be sent into $J$ by all three $A_i$. For $(P')^\top$ the analogous line is $H^\perp$ for the transposed triple. Thus each common kernel has dimension at most one by \eqref{cut:e6}.

Here are the finite calculation and its reproducible rule. Use the Kronecker canonical form of a two-matrix pencil, writing $R_i=([I_i\ 0],[0\ I_i])$ of size $i\times(i+1)$, $L_i=R_i^\top$, including index zero, and recording only the total regular size $h$. For a pair of shapes let $r=h+\sum i$ on each side. The product ranks have the common contribution
\[
                  r_D r_Q-h_D h_Q + u,\qquad 0\le u\le h_Dh_Q .
\]
To this add $\min(i,j)$ for each pair of singular blocks of \emph{opposite} types for $\rho(D,Q)$, or of \emph{equal} types for $\rho(D,Q^\top)$. Indeed two right blocks give full row rank $ij$ by the leading pivots, and two left blocks give the transpose. For $R_i,L_j$ the equations on an $(i+1)\times j$ array link successive entries on diagonals, with the two exposed ends set to zero where only one term occurs. Equivalently the rows are $h_{a,b}+h_{a+1,b-1}$ for $1\le a\le i$, $1\le b\le j+1$, with missing entries zero. The free diagonals number $\max(j-i,0)$, giving rank $ij+\min(i,j)$. A regular block against a singular one gives the product of their normal ranks by block triangular pivots after making one regular coefficient invertible (a paired variable change preserves the singular type). Regular against regular contributes the same $u$ on transposing the second pencil, since a regular pencil is strictly equivalent to its transpose by Jordan form.

For clarity the entire enumeration can be performed as follows. List multisets of $R_i,L_i$, $0\le i\le4$ fitting the indicated rectangle, retaining equal unused row and column counts as $h$. For the $4\times5$ pencil forbid $L_0$ and allow at most one $R_0$. With $a_0,b_0$ the two computed ranks at $u=0$, retain a pair if
\[
                    \max(0,10-a_0)\le\min(h_Dh_Q,9-b_0).
\]
The $Q$ shapes retained by this necessary test for $D=P$ are exactly

\begin{center}\small
\begin{tabular}{lll}\toprule
Right indices & Left indices & $h_Q$\\\midrule
0,0,0 & 0,0,2 & 0\\
0,0,0 & 0,1,1 & 0\\
0,0 & 0,1 & 2\\
0,0 & 0,2 & 1\\
0,0 & 1,1 & 1\\
0 & 1 & 3\\
\bottomrule\end{tabular}\end{center}

In each row there are more $R_0$ than $L_0$. Applying the identical calculation to $(P')^\top,Q^\top$ reverses that strict inequality. This proves the claim, also with $A,B$ exchanged. The finite pencil check regenerates this table without assuming a list of regular eigenvalues.

Here is a short check of the strict inequality independent of the table. Write $m=r_Q$, $h=h_Q$, and $r_i,l_i$ for the numbers of right and left indices of $Q$ at least $i$. Thus $h+\sum_{i\ge1}(r_i+l_i)=m$. The singular part of $P$ is a single $R_i$ ($0\le i\le4$), or one of
\[
 R_0 R_1 L_1,\quad R_0 R_1 L_2,\quad R_0 R_2 L_1,\quad R_1 R_1 L_1 ,
\]
where juxtaposition denotes direct sum. This follows by counting rows with one more right than left block, no $L_0$, and at most one $R_0$. Suppose $l_1\le r_1$. For a single $R_i$, a strict rank advantage needs $\sum_{j=1}^i l_j>\sum_{j=1}^i r_j$, hence $i\ge2$, $l_2\ge1$ and $r_1\ge1$. Then $m\ge h+3$ and the smaller rank is at least $4m-2h\ge12$. For the first and fourth direct sums the rank difference is zero and $l_1-r_1$, respectively. For either middle sum the larger rank is at most $3m+(m-h)$, so $m\ge3$ is necessary. A strict advantage requires a positive index, making the smaller rank at least $3m+1\ge10$. This proves $l_1>r_1$ in all passing cases. Since $Q$ is square this is the asserted comparison of zero indices.

\subsubsection{Rank-one evaluations}\label{cut:s2.3}

A general $A_y$ has rank three. First the coefficient net $A(c)=\sum c_i A_i$ cannot have constant rank two away from zero. At a rank-two member put that matrix in pivot form $\operatorname{diag}(I_2,0)$ by independent basis changes. The other members in block form have zero bottom right block and satisfy $E D=0$ for their lower left and upper right blocks, by the first two coefficients of the Schur complement along a line through the pivot. The two remaining basis members must together cover the three bottom coordinates, so a general $E$ has rank two. This forces $D=0$ identically, contrary to conciseness. Thus the incidence $A(c)y=0$ in $\mathbb P^2\times\mathbb P^4$ has dimension at most three. Over rank at least three its dimension is at most $2+1$, and over rank two it is at most $1+2$. This proves the assertion.

Consider the closed projective incidence of rank-one evaluations
\begin{equation}\label{cut:e8}
           B_i u=c_i v\quad (i=1,2,3).
\end{equation}
Projectively this means $[B_i u]$ is represented by $v c^\top$. Each nonzero $u$ in the incidence determines $[c],[v]$ uniquely. Let $\mathcal C_B$ be the set of coefficient directions so obtained. The following arguments apply to any of the four triples, using the corresponding swap or transpose of $X$.

For \eqref{cut:e8}, $X$ fixes $\operatorname{im}A(c)\otimes v$ pointwise, because this space is the image of $u\otimes W$. Hence $\operatorname{im}A(c)\subset\operatorname{im}A_v$. If $A_v$ had rank three, independence in the fixed equations would force every $B_i$ to send $\operatorname{im}A(c)$ into $kv$, contrary to \eqref{cut:e6}. Consequently
\begin{equation}\label{cut:e9}
        \operatorname{im}A_v=\operatorname{im}A(c),\qquad
        \operatorname{rk} A_v=\operatorname{rk} A(c)=2 .
\end{equation}
For a fixed $[c]$, the space of $u$ with this coefficient direction, including zero, is linear and has dimension at most two. Indeed $u\mapsto v$ is linear injective for a chosen representative $c$. On a three-space of such $v$ the matrices $A_v$ would be $2\times3$ matrices of constant nonzero rank two, contradicting codimension two of the rank-one locus. In particular \emph{any pencil of two independent combinations of a triple has common kernel of dimension at most two and joint image of dimension at least three}. The second assertion follows by transposition.

Every positive-dimensional component of $\mathcal C_B$ is a projective line, with a unique projective $u$ for general $[c]$ on it. To see this take an irreducible incidence component with varying $[c]$, and denote the vector dimensions of the spans of $c,v,u$ by $s,h,d$. Then
\begin{equation}\label{cut:e10}
                         d\ge s+h-1.
\end{equation}
Indeed the span of $c\otimes v$ has dimension $d$ by conciseness. Its annihilator in the tensor product of the dual spans contains no nonzero pure tensor, by irreducibility. The projective dimension theorem applied to the Segre gives \eqref{cut:e10}. Here $h\ge2$ by \eqref{cut:e6}. If $s=3$ and $h\ge3$ then either $d>5$ or $d=5,h=3$, the latter contradicting full joint image. If $s=3,h=2$, \eqref{cut:e2} already gives $4(5-2)>10$. Thus $s=2$ and some nonzero combination of $B$ vanishes on the $d$-space, so $d\le3$ by Section~\ref{cut:s2.2}. Necessarily $d=3,h=2$. The incidence lies in a plane section of $\mathbb P^1\times\mathbb P^1$ in its Segre embedding. The defining bilinear equation has a unique second direction for general first direction. The full space of $u$ for all coefficient directions on this line lies in the same three-space, the kernel of that nonzero combination. Equivalently, if general fibers had positive dimension there would be a component dominating the line of dimension at least two, impossible by the plane-section argument. By closedness of the dimension jump, there are only finitely many directions with fiber of vector dimension two.

\subsubsection{A pencil on a line of directions}\label{cut:s2.4}

If $\Lambda$ is a line component of $\mathcal C_B$, take its two coefficient generators and denote their matrices by $A_1,A_2$, changing paired bases. Every member of the pencil has rank two by \eqref{cut:e9}. Its joint image $P$ has dimension at least three. In dimension four the two images are disjoint, and the image of a combination with both coefficients nonzero meets neither image nontrivially. In fact equality with a vector in one image would require killing the other summand, and a rank-two combined map into the direct sum forces the two kernels to coincide. This would give common kernel dimension three. Hence $\dim P=3$.

Write $J=\operatorname{im}A_1\cap\operatorname{im}A_2$ and project to $P/J$. The two maps there have the form $p_1 f,p_2 g$ for independent $p_i$ and nonzero functionals $f,g$. If $f,g$ were independent, the $J$-coordinate of $A_1+tA_2$ in a splitting would lie in $\langle f,g\rangle$ for every $t\ne0$, by rank two. Both $J$-coordinates would then lie there, giving a three-dimensional common kernel. Thus $f,g$ are proportional. In particular every pencil image projects to a line in $P/J$, while $A_1y,A_2y$ project to a basis for general $y$.

Put $U_y=\operatorname{im}A_y$. For general $y$, $U_y\cap P=\langle A_1y,A_2y\rangle$ since the remaining slice has image surjective modulo $P$. It follows that
\begin{equation}\label{cut:e11}
 \operatorname{im}A(c)\not\subset U_y\quad([c]\in\Lambda),\qquad
                  \dim (P+U_y)/U_y=1 .
\end{equation}
The first assertion also holds for each isolated $[c]\in\mathcal C_B$. Otherwise modulo $\operatorname{im}A(c)$ the two remaining maps have dependent evaluations at every $y$, and their joint image is three-dimensional. They must be proportional, contradicting the lower bound of three on the joint image of a pencil. Here we used the elementary fact that two pointwise dependent maps are proportional or have images in one line. For a map of rank at least two this follows by evaluating on vectors with independent images and their sum, then on the kernel. For two rank-one maps it follows by taking a vector outside both kernels.

\subsubsection{Final incidence contradiction}\label{cut:s2.5}

Take $y$ general, so that $A_y$ has rank three and \eqref{cut:e11} and the isolated-direction exclusions hold simultaneously. The space $A_y R_{W^*}$ has dimension five. For $0\ne x\in U_y^\perp$ the map $P'\mapsto xP'$ on $\mathcal P$ kills that five-space, so $\dim x\mathcal P\le4$. Hence some $u\ne0$ satisfies
\begin{equation}\label{cut:e12}
                       \sum_i (xA_i y')B_i u=0
                       \quad \text{for all }y'.
\end{equation}
The matrix of rows $xA_i$ cannot have rank three by conciseness.

If its general rank on this two-space of $x$ is one, the pencil consists of rank-one matrices with a common tensor factor. This follows by adding two generators. The common factor cannot be the row in $W^*$ by \eqref{cut:e6} for the transpose. Therefore the coefficient direction is fixed on the pencil. By Section~\ref{cut:s2.3} only finitely many such two-dimensional fibers exist for $A^\top$, so $U_y^\perp$ would equal one of finitely many fixed planes. A general $y$ avoids them since the joint image of $A$ is full.

In the remaining case the general rank is two. The unique relation $c(x)$ among the three rows lies in $\mathcal C_B$ by \eqref{cut:e12}. Its rational image on the projective line lies in one component. A constant direction would give $\operatorname{im}A(c)\subset U_y$, already excluded. For a varying direction use the line basis of Section~\ref{cut:s2.4}. The rows $xA_1,xA_2$ are dependent for general $x$. Modulo $U_y$ the two maps have joint image of dimension one by \eqref{cut:e11}, so their two row functionals must be proportional. Again some nonzero pencil member has image in $U_y$. This contradiction proves Theorem~\ref{th:proj15}.

\subsection{The perturbed commutator obstruction}\label{cut:s3}
\begin{theorem}\label{th:comm}
For linear matrix families $T_s,B_b$ on a five-space, linear columns $c_b$ and linear rows $\ell_s$ parametrized by mutually dual three-spaces, the identities
$[T_s,B_b]+c_b\ell_s=b(s)Z$ force $\det Z=0$.
\end{theorem}

Write $M=k^5$. Use the pairing $s\cdot b=b(s)$ of $S=k^3$ with its dual and suppose
\begin{equation}\label{cut:e13}
             T_s B_b-B_b T_s+c_b\ell_s=(s\cdot b)Z
\end{equation}
with $Z$ invertible. Here $c:S^*\to M$ and $\ell:S\to M^*$ are linear. We may subtract any linear scalar pencil from either matrix family. We may also replace $(T,B,c,\ell,Z)$ by $(B^\top,T^\top,\ell^\top,c^\top,Z^\top)$ and exchange the parameter spaces.

\subsubsection{No family of common eigenvectors on the perpendicular pencils}\label{cut:s3.1}

We first show that for general $s$ there cannot be a nonzero $v$ such that
\begin{equation}\label{cut:e14}
            B_bv\in kv \ \text{for all } b\perp s,\qquad
            B_{S^*}v\not\subset kv .
\end{equation}
Indeed the eigenvalue on $s^\perp$ is linear there. Its graph gives a projective line in the surface $\det(B_b-zI)=0$ in $\mathbb P(S^*\oplus k)$. A family for general $[s]$ gives a family of lines of dimension at least two, as their projections determine $[s]$. These are algebraic incidence conditions, so we can take an irreducible family dominant over $\mathbb P(S)$ and one irreducible surface component containing its lines. Such a component is a plane. The lines cover a dense subset, and through a general smooth point of the reduced component there is a positive-dimensional family of lines by the incidence dimension count. They lie in the tangent plane and fill it. This plane projects onto $\mathbb P(S^*)$, so its equation is $z=\lambda(b)$.

After subtracting $\lambda(b)I$ there is consequently an irreducible family dominant over $[s]$ satisfying
\begin{equation}\label{cut:e15}
                       B_b v=(s\cdot b)w,\qquad w\ne0 .
\end{equation}
We prove directly that even \eqref{cut:e15} is impossible. Put $W=\langle w\rangle$ for the whole family, $h=\dim W$. The tensors $w\otimes s$ lie in the image of $M\to M\otimes S$, $v\mapsto(b\mapsto B_bv)$, of dimension at most five.

If $h\ge2$, on a general projective line of $[s]$ the tensors span at least three dimensions. In fact two general points of the family have distinct $[s]$ and distinct $[w]$. Their joining line in $\mathbb P(S)$ is general, and a third direction on it gives a tensor independent of the first two, since a combination with both coefficients nonzero has rank two. Modulo $W$ tensored with that two-space in $S$, the remaining tensors span another $h$ dimensions by irreducibility. Thus $h=2$ and the tensors span the entire five-dimensional image. In particular every $B_b$ has image in $W$, and for each nonzero $b$ its image equals $W$ by \eqref{cut:e15} on the dense open $s\cdot b\ne0$. Project \eqref{cut:e13} to $M/W$. For fixed $s\ne0$ take $0\ne b\perp s$. The projected $T_s|_W$ has rank at most one. For $s\cdot b=1$ the projected left side now has rank at most two, whereas the right side has rank three.

If $h=1$, choose a fixed generator $w$ and lift three independent directions from \eqref{cut:e15}, rescaling the lifts. This gives a linear injection $t\mapsto u_t$ with $B_bu_t=(t\cdot b)w$. In $M\otimes S$ form
\[
     \mathcal D=\{\,b\mapsto B_b v-c_b a : v\in M,\ a\in k\,\}.
\]
It has dimension at most six and contains $kw\otimes S$. In the quotient by this three-space, write bars for reduction modulo $kw$ and put $P s=\overline{T_s w}$, $Q t=\overline{Z u_t}$. Applying \eqref{cut:e13} to $u_t$ gives
\[
                 P s\otimes t-Q t\otimes s\in\overline{\mathcal D},
       \qquad \dim\overline{\mathcal D}\le3,\quad\operatorname{rk}Q\ge2 .
\]
Necessarily $P=Q$. Otherwise choose a basis $s_i$ outside $\ker(P-Q)$. The three diagonal tensors $(P-Q)s_i\otimes s_i$ form a basis of the quotient image. Testing $s_i+s_j$ shows all three first factors proportional, forcing all $Q t$ into one line by testing independent $s,t$. This is impossible.

For $P=Q$ the displayed tensors span the image of the alternating $3\times3$ matrices under left multiplication by $Q$. This map is injective there since a nonzero alternating matrix has rank two and $\dim\ker Q\le1$. Thus it exhausts $\overline{\mathcal D}$. In particular each map $b\mapsto\overline{B_bv}$ has a nonzero kernel, and all $B_bv,c_b,T_s w$ belong to $H=kw+Z u_S$, of dimension at most four. For each $v$ take $0\ne b$ with $B_bv\in kw$, then $s\cdot b=1$. Equation \eqref{cut:e13} gives $Zv\in H$, a contradiction. This proves both exclusions.

A useful consequence is that \emph{no common left eigenrow of the $T_s$ annihilates all $c_b$}. After subtracting its scalar eigenvalue, such a row $h$ would give $T_s^\top B_b^\top h^\top=-(s\cdot b)Z^\top h^\top$, which is \eqref{cut:e15} for the transposed, exchanged array.

\subsubsection{Eigenspaces and linear eigenvalues}\label{cut:s3.2}

For a fixed $s\ne0$ and an eigenvalue $\lambda$ put $U=T_s-\lambda I$, $E=\ker U$, $E_0=E\cap\ker\ell_s$, $d=\dim E$. For $v\in E_0$,
\begin{equation}\label{cut:e16}
                     U B_bv=(s\cdot b)Zv.
\end{equation}
It follows that $d+\dim E_0\le5$, so $d\le3$. If a line in $E_0$ is invariant under all $B_b$ for $b\perp s$, \eqref{cut:e16} gives the second clause of \eqref{cut:e14}. Thus such lines cannot exist for general $s$. This argument applies to constructible families, with no rational choice of eigenvectors required.

We need two exclusions when $\lambda$ is linear in $s$. Subtract this scalar pencil, so $U_s=T_s-\lambda(s)I$ is linear. We recall an elementary degree count. If a matrix of linear forms has generic rank $r$, the matrix of all $r$-minors has rank one over the function field. Over the polynomial ring factor it as a scalar times a primitive column times a primitive row, by taking gcds and using unique factorization. The column and row are homogeneous Pl\"ucker coordinates for the image and, after complementary indices and signs, the kernel. Their degrees $f,e$ satisfy $e+f\le r$. A zero degree gives a constant space. Degree at most one gives a projective linear family after closure. For two-planes, a line of decomposable bivectors corresponds to intersecting planes. Indeed in a basis adapted to disjoint planes the sum has alternating rank four. Pairwise intersecting two-planes either share a line or lie in a fixed three-space. To see this take two distinct members. Any third missing their intersection lies in their sum, and its presence forces all others into the same sum. These facts apply also to annihilators.

\emph{Generic $d=3$ is impossible.} Now $\ell_s$ is nonzero on $E$ by \eqref{cut:e16}, and $c_b\in\operatorname{im}U_s$ for $b\perp s$ by applying \eqref{cut:e13} to $E$. A common left null row of $U_s$ would kill $c_b$ for all $b$, excluded by Section~\ref{cut:s3.1}. If $f\le1$, the image two-planes span a proper space. Indeed they lie in a three-space or share a line and their Pl\"ucker span has vector dimension at most three, giving total span at most four. Thus $f\ge2$ and $e=0$. But for constant $E$, \eqref{cut:e16} gives $\operatorname{im}U_s=Z E_0\subset ZE$ for general $s$, again a common left null row.

\emph{Generic $d=2$ with $\ell_s E=0$ is impossible for a linear eigenvalue.} Write $E_s=E$ and $L=\langle E_s\rangle$ over the general parameters. A common vector $u\ne0$ would have $\ell_s u=0$ and $U_s u=0$ identically. By \eqref{cut:e16} the three vectors $B_b u$ for basis $b$ are independent modulo $ku$ and $U_s$ maps their span into $kZu$. This gives rank at most two. If $\dim L=3$, for general $b$ the $E_s$ on $s\perp b$ span $L$ (take two general parameters), so $B_b L\subset L$ by \eqref{cut:e16}, hence for all $b$ by linearity. But $\dim U_s L=1$ cannot accommodate $Z E_s$. This also disposes of the degree $e\le1$ case by the two-plane fact.

Thus $e\ge2$ and $f\le1$. The annihilators of $\operatorname{im}U_s$ are two-planes with a common line or contained in a three-space. In the first case $ZE_s\subset\operatorname{im}U_s$ gives $\dim L\le4$. We treat the second possibility explicitly below.

\emph{The three-space alternative for the annihilators.} Suppose they span a three-space $R$ without a common line. They are the full linear family of two-planes in $R$ since a pencil would have a common line. Thus the images of $U_s$ contain the fixed two-space $J=R^\perp$, and modulo $J$ are the lines of a linear isomorphism $g:S\to M/J$. In particular
\[
                            U_s\bmod J=g(s)a
\]
for a fixed nonzero row $a$. Indeed a linear map of $s$ taking values in the line of $g(s)$ is a scalar multiple of $g$. Thus $E_s\subset\ker a$, again giving $\dim L\le4$.

We have $\dim L=4$. Two general $E_s$ span $L$ by the two-plane fact. As above, for general $b$ take two general parameters on $s\perp b$ to get $B_b L\subset L$, hence for all $b$. The restriction $U_s|_L$ has rank two and kernel $E_s$ of Pl\"ucker degree $e\ge2$ (a fixed inclusion preserves the primitive degree). By the degree count its image is constant. By \eqref{cut:e16} this fixed two-space contains $ZL$, impossible.

\subsubsection{The possible characteristic polynomial}\label{cut:s3.3}

Work over the rational function field $k(s)$ and factor $\det(zI-T_s)$. Each monic irreducible factor is a homogeneous polynomial in $(z,s)$, by Gauss's lemma and homogeneity. If $d$ is the generic geometric multiplicity on a factor $F$, then $F^d$ divides the determinant. Indeed over the localization at $(F)$ one can pivot on a maximal minor nonzero modulo $F$, leaving a $d\times d$ corner divisible entrywise by $F$. This reasoning works for inseparable factors as well. In particular $d=3$ would require a linear factor, excluded above.

For fixed general $s$, every matrix $H$ commuting with $T_s$ satisfies
\begin{equation}\label{cut:e17}
                           \ell_s H c_b=0\qquad (b\perp s)
\end{equation}
by taking a trace in \eqref{cut:e13}. Assume first that the perturbation is present, so both $c,\ell$ are nonzero maps. For general $s$, $c(s^\perp)\ne0$. Take a generalized eigenspace on which its projection is nonzero. We show that its ordinary eigenspace must have $d=2$ and $\ell_s E=0$, unless the forbidden family \eqref{cut:e14} occurs.

Use Jordan chains indexed from the bottom, so $U e_i=e_{i-1}$, $U e_1=0$. With one chain, a nonzero $\ell_s e_1$ contradicts \eqref{cut:e17} by projecting to the chain and using a power of $U$ carrying the highest nonzero component of a projected $c_b$ to the bottom. If $\ell_s e_1=0$, \eqref{cut:e16} gives \eqref{cut:e14}.

With two chains of lengths $p\ge q$, suppose $\ell_s E\ne0$. If $\ell_s$ sees the bottom of a longest chain, the same contradiction follows using a commuting map from either source chain to that chain. More explicitly, from a length $r$ source with highest occupied index $i$, send its top to index $r-i+1$ of the target and extend by $U$, setting the map zero on all other chains. This works whenever the target length is at least $r-i+1$. Thus we must have $p>q$, with $\ell_s$ nonzero on the short bottom and zero on the long bottom. The same test into the short chain shows that all projected $c_b$ for $b\perp s$ have zero short component and long indices at most $p-q$. Equivalently $c_b\in\operatorname{im}U^q$ on the whole space, since $U$ is invertible on the other generalized eigenspaces. The commutator expansion of $[U^q,B_b]$ now has image in $\operatorname{im}U^q$ for $b\perp s$, by $[U,B_b]=-c_b\ell_s$. Hence $B_b$ preserves $\operatorname{im}U^q$. The line $E\cap\operatorname{im}U^q$ is precisely $E_0$, and \eqref{cut:e16} makes it invariant under the perpendicular pencil. This again gives \eqref{cut:e14}.

All the generic uses here can be made on an open set. There are finitely many irreducible factors, the ranks on each are the ranks at its generic point off a proper closed subset, and the eigenvalue projection is finite because the polynomial is monic. In particular we may remove the closure of the parameter set in \eqref{cut:e14} and discard special rank jumps. We conclude that some factor has $d=2$ and $\ell_s E=0$. It cannot be linear by Section~\ref{cut:s3.2}. Therefore
\begin{equation}\label{cut:e18}
                  \det(zI-T_s)=Q(z,s)^2(z-\lambda(s))
\end{equation}
with $Q$ irreducible quadratic and $\lambda$ linear. By transposed exchange the same conclusion holds for $B_b$ over $k(b)$.

If the perturbation is absent we can set $c=\ell=0$. Then every $d=1$ gives \eqref{cut:e14}, and every linear factor with $d\ge2$ has already been excluded. A quadratic factor with $d=2$ leaves a simple linear factor. Higher degrees with $d\ge2$ cannot fit. This proves impossibility in the unperturbed case.

\subsubsection{The last simple eigenrow}\label{cut:s3.4}

For \eqref{cut:e18} take the rational left eigenline $[h(s)]$ for the simple root $\lambda(s)$. Its right eigenline is seen by $\ell_s$, or \eqref{cut:e16} gives \eqref{cut:e14}. Equation \eqref{cut:e17} for the corresponding rank-one eigenprojection gives $h(s)c_b=0$ for $b\perp s$. Thus \eqref{cut:e13} gives
\[
                   h(s)B_b(T_s-\lambda(s)I)=0 \quad (b\perp s).
\]
Consequently $h(s)B_b$ is a multiple of $h(s)$. The rational line $[h(s)]$ is nonconstant, since a constant line would give the common left row forbidden in Section~\ref{cut:s3.1}. On a general line $s\perp b$ it remains nonconstant, as seen by joining two general points. Its image lies in a single left eigenspace of $B_b$ by irreducibility and finiteness of the spectrum. This eigenspace has dimension at least two.

Its eigenvalue belongs to $k(b)$. For instance on an affine chart of the incidence choose a rational point $s(b)$ of $b^\perp$ in the domain of $h$ by taking a general constant combination of a rational basis. On a dense open set the eigenvalue is a coordinate ratio of $h(s(b))B_b$ to $h(s(b))$. Equivalently one can take the ratio first over the purely transcendental function field of this projective line, in which $k(b)$ is relatively algebraically closed. This contradicts \eqref{cut:e18} for $B_b$, whose only rational root is simple. No splitting or separability assumption on $Q$ was used. This proves the commutator obstruction.

\subsection{Reduction of the singular evaluation strata}\label{cut:s4}

Assume \eqref{cut:e1} with $p=5,q=6$, allowing unused coordinates. Write $F$ for either bilinear map on the five side and $G$ for either on the six side. At any one variable $x$ write $f_x,g_x$ for the ranks of the two evaluations there with the other argument free. Each variable has one neighbor on each cut and one opposite variable, paired with it on the left side of \eqref{cut:e1}. We use the same notation after permuting the variable names. All individual ranks below refer to nonzero arguments.

\subsubsection{Elementary constraints}\label{cut:s4.1}

We have
\begin{equation}\label{cut:e19}
  f_x+g_x\ge5,\qquad f_x\ge2,\qquad f_x=5\ \Longrightarrow\ g_x=5.
\end{equation}
For the sum fix the opposite argument with pairing one. For the second assertion, $f_x\le1$ in \eqref{cut:e2} costs at least $4+g_{4,4}(5)\ge7$ on the six side. For the last, if $G(x,w)=0$, pairing \eqref{cut:e1} in the two free variables gives
\[
           f_x+f_w\le6.
\]
Indeed the two evaluated spaces pair with rank one through a five-space. Likewise
\begin{equation}\label{cut:e20}
             F(x,v)=0\quad\Longrightarrow\quad g_x+g_v\le7.
\end{equation}
Thus $f_x=5$ precludes a nonzero $G$-kernel. In particular neither evaluation can be zero. A zero rectangle of either map has area at most the size of the other cut by restriction of \eqref{cut:e1}.

\subsubsection{The exceptional four-by-four block cannot extend}\label{cut:s4.2}

We prove that no $F$ on a $4\times4$ rectangle can take values in a line. By permuting variables suppose this is $A(y,w)$. The scalar form on the rectangle must have rank four. Otherwise a nonzero $w$ killing its four-dimensional $y$-space gives $f_w\le1$. Use paired bases to write $A(y,w)=p\, y^\top w$ there, with $p$ a row. Write $x,v$ in the dual four-spaces and denote the extra basis vectors by $x_*,y_*,w_*,v_*$. Write $pB(x,v)=x^\top Rv$ on the four-spaces. In the $(x,w)\mid(y,v)$ cut the residual on these coordinates is
\[
                             H\longmapsto H-RH^\top .
\]
Its rank is at most six. Triangularize $R$ by similarity, using $H=P H'P^\top$. In the fixed equation the six entries below the diagonal are determined by the upper entries. Equality of the kernel dimension with ten means the ten upper entries including the diagonal are free. The diagonal equations $H_{ii}=\sum_{j\ge i}R_{ij}H_{ij}$ then force $R=I$.

The residual is exactly
\[
                    \langle x\wedge w,y\wedge v\rangle,
\]
with paired bases indexed by $i<j$. Both six-dimensional factors have full span, so after an invertible change in the six-space we have $C(x,w)=x\wedge w$, $D(y,v)=y\wedge v$ on the four-spaces. In \eqref{cut:e1} take $x=x_*$ with $y,w,v$ in the four-spaces. Setting $y=v$ first yields $pB(x_*,v)=0$, then spanning by wedges gives $C(x_*,w)=0$. Likewise $pB(x,v_*)=0$ and $D(y,v_*)=0$. Taking both starred gives $pB(x_*,v_*)=0$.

The classes of $A(y,w_*)$ modulo $kp$ identify the four-space with the quotient, by \eqref{cut:e19}. Identify $\ker p$ dually so that these classes are the rows $y^\top$. Write $A(y_*,w)$ modulo $kp$ as $(Mw)^\top$ with $M$ invertible, again by \eqref{cut:e19}. Testing \eqref{cut:e1} on the paired stars $w_*,v_*$ and $x_*,y_*$ gives respectively
\[
           B(x,v_*)=x,\qquad B(x_*,v)=M^{-\top}v
\]
in $\ker p$. Taking $x_*,w_*,v_*$ and $y$ in the four-space gives $B(x_*,v_*)=0$. Finally put $c=C(x_*,w_*)$, $d=D(y_*,v_*)$. The two remaining mixed tests give
\[
 \langle c,y\wedge v\rangle=-y^\top M^{-\top}v,\qquad
 \langle x\wedge w,d\rangle=-x^\top Mw .
\]
Both matrices are alternating, including the zero diagonal in characteristic two. Their pairing over $i<j$ equals two. Indeed they transform by dual congruences, which preserve the exterior pairing. Put $M$ in the standard alternating form with two blocks $\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$ by successive hyperbolic pairs. Then $M^{-\top}=M$ and each block contributes one. But \eqref{cut:e1} at all four stars requires $\langle c,d\rangle=1$. This contradiction uses no division by two.

\subsubsection{Small evaluation ranks}\label{cut:s4.3}

We use a block observation for a linear family of matrices of maximum rank $r$. Put a rank-$r$ member in pivot form by constant row and column changes. For each family member write the four blocks relative to the pivot. They have the form
\begin{equation}\label{cut:e21}
        \begin{pmatrix}P&D\\ E&0\end{pmatrix},
                    \qquad ED=0,\qquad EPD=0.
\end{equation}
Indeed on the pivot plus $t$ times that member the Schur complement vanishes over $k(t)$. These are its first three coefficients. In particular the linear spaces of blocks in \eqref{cut:e21} are indexed by the same parameters.

\emph{Four-space test.} Neither map on either cut can have evaluation rank at most two on a whole vector four-space of parameters. On this four-space the input dimension is five. The joint image must have dimension at least three by $g_{4,5}(2)\ge7$. If maximum rank is at most one, the common-factor description of rank-one spaces gives either joint image one or a zero rectangle of area at least $4\cdot4$. At rank two use \eqref{cut:e21}. Here $E$ is not identically zero, and $D$ cannot vanish identically because of the resulting $4\times3$ zero rectangle. Consequently both have generic rank one. The $D$ blocks cannot have a common row factor, by the resulting $4\times2$ zero rectangle. They therefore have a fixed image line $J$ in the pivot two-space. For general parameters $\ker E=J$ and $PJ\subset J$ by \eqref{cut:e21}. By linearity, the input sum of $J$ and the three nonpivot coordinates maps into $J$ throughout. This gives a $4\times4$ rectangle with image in a line. For $F$ this contradicts Section~\ref{cut:s4.2}, and for $G$ it contradicts $g_{4,4}(1)=6>5$.

\emph{Generic rank three.} We show that if generic rank is three, the joint image is three-dimensional. Apply \eqref{cut:e21} with $r=3$ to the full parameter five-space, supposing $E$ is nonzero. The blocks $D$ have two input columns and no common kernel by \eqref{cut:e19} applied to the other variable. Their generic rank must be two. Otherwise they have a common image line, giving a $5\times2$ rectangle with image in a line, impossible since $g_{5,2}(1)=7$. Thus $E$ has generic rank one and $\operatorname{im}D=\ker E$ generically. In particular $P$ preserves $\ker E$.

If the $E$ blocks have a common row factor, this fixed kernel plane together with the two nonpivot coordinates maps into the plane, contradicting $g_{5,4}(2)\ge7$. Otherwise $E$ has a common image line and can be written as a fixed column times a row $\eta(t)$ linear in the parameter $t$. Let $j=\dim\langle\eta\rangle\in\{2,3\}$, $N=\ker\eta$ in the parameter space and $J$ the common kernel of the rows in the pivot space. For $u\in N$, compare $t$ and $t+u$ for general $t$. The relations above give
\[
         \operatorname{im}D(u)\subset J,\qquad
         \eta(t)P(u)\in k\eta(t).
\]
The latter holds for every row of the $j$-space of rows, hence the induced operator on the quotient by $J$ is scalar, say $\alpha(u)I$. The scalar is linear in $u$. If $j=3$, some nonzero $u\in N$ has $\alpha(u)=0$ and the whole evaluation vanishes, contradicting \eqref{cut:e19}. If $j=2$, at least two parameter dimensions give evaluations into $J$ of dimension one, again contradicting $g_{5,2}(1)=7$. This proves the assertion.

In particular every $G$ has generic evaluation rank at least four, since joint image at most three would require
\[
         5\ge g_{5,5}(3)\ge3+g_{4,3}(3)\ge6
\]
by \eqref{cut:e2}, \eqref{cut:e4} and an evaluation of rank at most two for three slices (codimension three).

\emph{No divisor of rank at most two.} For any of these evaluations of generic rank $r\ge4$ its projective locus of rank at most two has dimension at most two. If a hypersurface of irreducible equation $q$ were contained in it, each $r$-minor would be divisible by $q^{r-2}$ by pivoting at the prime $(q)$ as in Section~\ref{cut:s3.3}. A linear $q$ is excluded by the four-space test. The only other possibility is $r=4$ and $\deg q=2$. Then all four-minors are constant multiples of $q^2$. The row four-space would be fixed for general parameters, giving a common input kernel vector, impossible by \eqref{cut:e19}.

\subsubsection{Finishing the singular strata}\label{cut:s4.4}

If $g_x=5$ generically at a given variable, then $f_x=5$ generically there. Otherwise for general $[x]\in\mathbb P^4$ choose a projective $v$ with $F(x,v)=0$. By \eqref{cut:e20}, $g_v\le2$. Such $[v]$ occupy dimension at most two by Section~\ref{cut:s4.3} for $G$. For each of them $f_v\ge3$ by \eqref{cut:e19}, so the possible $[x]$ have dimension at most one. The incidence cannot cover a dense subset of $\mathbb P^4$.

We may now exclude generic rank three for $F$. By Section~\ref{cut:s4.3} its evaluations would generically fill a fixed three-space in the five-space. Since $g_x$ cannot then be generically five, take a general $x$ and nonzero $w$ with $G(x,w)=0$. In the notation of \eqref{cut:e1}, $B_x$ surjects onto this fixed image $P_0$ and $A(y,w)B_x=(x\cdot y)w^\top$. Hence $A(y,w)$ restricted to $P_0$ has rank one as a function of $y$. Even if the original coordinates included redundant slices, replace $B$ by its values in $P_0$ and $A$ by its restriction, padding zeros back to five. This is still a decomposition \eqref{cut:e1}, contradicting the universal pointwise $f_w\ge2$ in \eqref{cut:e19}.

Thus every $F$ has generic rank at least four, and the no-divisor conclusion holds for $F$ too. If at some variable the two generic ranks are not both five, they are now both four. For general $x$ take $w\ne0$ with $G(x,w)=0$. We have $f_w\le2$, so the possible projective $w$ have dimension at most two. But $g_w\ge3$ by \eqref{cut:e19}, making the projective $x$-fibers at most one-dimensional. This is again impossible. Thus \emph{all eight evaluations have generic rank five}.

\subsubsection{Normalization}\label{cut:s4.5}

View \eqref{cut:e1} as
\[
            A_yB_x+C_xD_y=(x\cdot y)I_5,
\]
where the intermediate dimensions are five and six. Choose general $x_0,y_1$ with $x_0\cdot y_1=0$. Both projections of this irreducible incidence are dominant, so $B_{x_0},A_{y_1}$ are invertible and $C_{x_0}$ is surjective. Choose coordinates giving $B_{x_0}=I$, $C_{x_0}=[I\ 0]$. For $y\perp x_0$ we have $D_y=(-A_y,\ell_y)^\top$ in block-column notation, meaning $D_y v=(-A_y v,\ell_y v)$. The splitting can be changed by adding a fixed linear combination of the top rows to the last row, making $\ell_{y_1}=0$. Write $C_x=[C'_x\ c_x]$. For $x\perp y_1$, $C'_x=A_{y_1}B_x A_{y_1}^{-1}$, so for the two perpendicular restrictions
\[
        [A_{y_1}^{-1}A_y,B_x]+(A_{y_1}^{-1}c_x)\ell_y
                         =(x\cdot y) A_{y_1}^{-1}.
\]
Take paired three-dimensional complements to $ky_1$ in $x_0^\perp$ and to $kx_0$ in $y_1^\perp$. This is precisely \eqref{cut:e13} with invertible right-hand matrix. The contradiction proves infeasibility of $(5,6)$. Only the necessary direction of this normalization is used.

\subsection{Integral witnesses and the exact minima}\label{cut:s5}

Write $x=(u,a)$, $y=(z,b)$, $w=(s,c)$, $v=(t,d)$, with four-vectors followed by scalars. Take
\[
 J=\operatorname{diag}\left(
 \begin{pmatrix}0&1\\-1&0\end{pmatrix},
 \begin{pmatrix}0&1\\-1&0\end{pmatrix}\right),\qquad
 j=e_1\wedge e_2+e_3\wedge e_4 .
\]
In exterior coordinates indexed by $i<j$ use the ordinary paired dot product. The following identity is integral:
\begin{equation}\label{cut:e22}
\begin{aligned}
 (u^\top z+ab)(s^\top t+cd)
  ={}&(z^\top s)(u^\top t)
      +(cz+bJs)^\top(du+aJt)\\
    &+(u\wedge s-acj)^\top(z\wedge t-bdj)-abcd .
\end{aligned}
\end{equation}
Indeed the wedge pairing without the scalar shifts is
$(u^\top z)(s^\top t)-(u^\top t)(s^\top z)$. The mixed alternating terms cancel since $j^\top(u\wedge s)=u^\top Js$, and $j^\top j=2$ leaves the single required scalar after correction. The first line has five products and the exterior term six. Allocate $-abcd$ to the second cut as $-(ac)(bd)$ for $(5,7)$, or to the first as $-(bc)(ad)$ for $(6,6)$. Together with Section~\ref{cut:s4} and cut exchange these give $\boxed{f_5^{(K)}(5)=7,\quad f_5^{(K)}(6)=6}$ over every field.

\section{Rank eighteen and the ruling pencil}\label{sec:projection}
\begin{theorem}\label{pr:odd}
There is no rank-eighteen idempotent of crossed rank four in order five, over any field.
\end{theorem}
Take $k=\overline K$. A general point means a point of a suitable dense open. A subspace dimension is a vector dimension unless specified as projective. We write covectors as rows in compositions and use their coordinate columns in outer products. The flip is $F(u\otimes v)=v\otimes u$. A rank factorization of $\tau X$ with columns $\operatorname{vec}(A_i)$ and rows $\operatorname{vec}(B_i^t)^t$ is exactly $X=\sum_i(A_i\otimes B_i)F$, by the index convention above. No idempotence condition on $\tau X$ is imposed.

\subsection{Growth, compression and the evaluation ranks}\label{surf:s1}

Let $\dim V=\dim W=5$. Assume $X^2=X$, $r(X)=18$ and $s(X)=4$. Choose a minimal crossed decomposition
\begin{equation}\label{surf:e1}
 X(u\otimes v)=\sum_{i=1}^4 A_i v\otimes B_i u,\qquad
 X^2=\sum_{i,j} A_i B_j\otimes B_i A_j .
\end{equation}
Both lists are independent. Set $M(v)=[A_1v\ \cdots\ A_4v]$, $U_v=\mathcal A v=\operatorname{im}M(v)$, $a(v)=\dim U_v$, and define $b(u)$ for $B$ likewise. $\mathcal A L$ denotes the sum of the images of $L$. Factor exchange and ordinary transpose give the same hypotheses in all four roles $A,B,A^t,B^t$. The operator Schmidt rank means the least number of ordinary Kronecker products in an expansion. By grouping the two indices on each physical side, the operator Schmidt rank of the first formula in \eqref{surf:e1} is
$\operatorname{rk}\sum A_i\otimes B_i^t$, also for rectangular maps. These operations only permute entries or transpose the resulting matrix. We have $r(I-X)=7$.

\emph{Strict growth.} In every role, $\dim\mathcal A L>\dim L$ for $0<\dim L<5$. Otherwise take $\mathcal A L\subset P$, $\dim L=\dim P=k$, and complements $Q,T$ of $P,L$. The principal submatrix of $I-X$ on $Q\otimes T,Q\otimes L,P\otimes L$, in this order, is block lower triangular with middle identity of size $k(5-k)$. This follows by applying \eqref{surf:e1} to inputs with second factor in $L$. At $k=1,4$ the four-square corner contributes at least four more pivots by Lemma~\ref{lem:extremal-4} and cut exchange. At $k=2,3$ the three-square corner contributes at least one since its identity has crossed rank nine. Thus the two-square corner of the residual vanishes for \emph{every} choice of complements.

For $k=2$ the four $A_i|_L$ consequently form a basis of $\operatorname{Hom}(L,P)$, since the identity on the rectangle has crossed rank four. The partners $h B_i|_P$ are unique for every retraction $h:W\to L$, hence $B_i P\subset L$ by varying $h$. For $k=3$ the four quotient maps $W/L\to V/P$ form the basis, and the partners $\rho B_i j$ are independent of the section $j:V/P\to V$, where $\rho:W\to W/L$. Section differences give $B_i P\subset L$ again. Conjugate on the two physical factors by scaling $P,L$ by $t$ and fixing their complements. At $t=0$ both tuples become block diagonal. The limit is idempotent and has rank 18 since its rank and the rank of its complement cannot increase and must sum to 25. It interchanges the two mixed rectangles while its square preserves them, so it vanishes on both. The remaining dimension is $4+9=13$. This proves growth. In particular the joint image is full and every evaluation at a nonzero vector has rank at least two.

\emph{Pencil compression.} Two independent slices cannot map into a common line. Otherwise choose them first and project modulo the line by $\pi$. The remaining $4\times5$ pair $C=\pi A_3,D=\pi A_4$ satisfies $\dim(CL+DL)\ge\dim L$ for every proper $L$. A right singular block $L_e=([I_e\ 0],[0\ I_e])$ must occur by the shape, and its $e+1$ inputs map into $e$ outputs. Thus it is $L_4$ and exhausts the pair. For $w(t)=(1,t,\ldots,t^4)^t$ we have $Cw(t)=z(t)$, $Dw(t)=tz(t)$ with $z(t)=(1,t,t^2,t^3)^t$. Let $\rho$ be the normal rank of $B_3+tB_4$. Five generic $w(t)$ span, so
\[
 13\le r((\pi\otimes I)X)\le5\rho .
\]
Four generic $z(t)$ are independent. Using $B_3^t+t B_4^t$ instead gives operator Schmidt rank at least $4\rho$. But $(\pi\otimes I)X^2$ has at most eight Kronecker products by \eqref{surf:e1}. This forces $\rho\le2$, a contradiction. Transposition also excludes a pair vanishing on one hyperplane.

\emph{Compound facts.} For a homogeneous linear matrix of generic rank $r$, its $r$th compound factors as
\begin{equation}\label{surf:e2}
 \bigwedge^r M=g\,p\,q^t,\qquad \deg g+\deg p+\deg q=r.
\end{equation}
Here $p,q$ are primitive homogeneous Pl\"ucker vectors of the column and row spaces. Factor the rank-one matrix over the fraction field, clear denominators and remove common factors in the polynomial UFD. A drop to rank $\le k$ at a prime hypersurface $h$ gives $h^{r-k}\mid g$ by elimination at $(h)$. Constant rank on a positive-dimensional projective space forces $g$ constant and the vectors nowhere zero.

A linear Pl\"ucker family of $r$-planes either contains a fixed $(r-1)$-plane in each member or lies in a fixed $(r+1)$-plane. Indeed distinct members meet in codimension one. After removing the common intersection of a pair, the sum of two disjoint volume elements of degree $d\ge2$ has support $2d$ by contraction, and cannot be decomposable. For two members with intersection $L$ and sum $H$, a member omitting $L$ is spanned by its two distinct hyperplane intersections and lies in $H$. This is incompatible with a member containing $L$ and leaving $H$. We will also use that a linear family of matrices of rank at most one has a fixed image line or a fixed row line, by taking sums of rank-one matrices.

\emph{Evaluation.} The ambient generic rank is \emph{four}, in every role. Indeed if it is two or three, neither Pl\"ucker vector is constant by full image span and slice independence. If $\deg p=1$, the common $(r+1)$-space is impossible. Modulo the common $(r-1)$-plane, the rank-one family spans the output quotient and therefore has a fixed row line. Three slices map entirely into the plane and the fourth does so on an $(r-1)$-space, violating growth. This handles $a\le2$ and leaves only $r=3,\deg q=1$. Identifying three-covectors in four variables with vectors by a volume form gives a kernel vector $Dv$ linear in $v$. Thus $A(Dv)v=0$, with $A(c)=\sum c_i A_i$. At $0\ne v_0\in\ker D$ the coefficient of $t$ at $v_0+tv$ gives $A(Dv)v_0=0$ for all $v$. Hence $\operatorname{rk}D\le2$, and primitivity forces equality. In suitable coordinates $\ell_1 A_1v+\ell_2 A_2v=0$ with independent linear forms $\ell_i$. Coprimality yields $A_1v=\ell_2(v)u,\ A_2v=-\ell_1(v)u$, excluded by compression. No polarization step divides by two.

The rank-two locus has dimension at most two. A divisor of degree $d$ would give $2d+1\le4$ by \eqref{surf:e2} and full span. On the resulting hyperplane the constant rank is two, the joint image is full by growth, and a constant row plane would give two slices killing the hyperplane. Thus both primitive vectors there are linear. The images share a line and three slices land in it, by the quotient argument above. Their three linear forms on the four-space have a common nonzero zero, violating the pointwise rank floor.

\subsection{The surface and its span}\label{surf:s2}

\emph{Incidence.} Write $I-X$ as a minimal sum of seven outer products with column tensors $C_j$ and row tensors $D_j$ viewed as $5\times5$ matrices. For $x\in V^*$ with the four $A_i^t x$ independent, let $[v]=f([x])$ be their common projective zero. This morphism on a dense open is given by maximal minors. The matrix $C_x=[C_j^t x]$ has rank five. Otherwise $X^t$ fixes $x\otimes z$ for some nonzero $z$, while $\sum B_i^t z\otimes A_i^t x$ has tensor rank at least two by evaluation in the other roles. Contraction of \eqref{surf:e1} at $x,v$ gives
\[
 D_v C_x^t=xv^t,\qquad D_v=[D_j v].
\]
Thus $\operatorname{rk}D_v\le 7+1-5=3$. The space $L(v)$ of $u$ with $X(u\otimes v)=u\otimes v$ equals $\ker D_v^t$ by independence of the $C_j$. It has dimension at least two and is contained in $U_v$. At any fixed nonzero product the identity $M(v)[B_i u]^t=uv^t$ gives $a(v)+b(u)\le5$ by Sylvester.

Let $S$ be the reduced closure of the image of $f$. It is integral. A fiber is a nonempty open in $\mathbb P(U_v^\perp)$ of dimension $4-a(v)$, so $\dim S$ is the general value of $a(v)$, either two or three. In the latter case the pairs $([v],[u])$ with $u\in L(v)$ over a dense open have dimension at least four. All have $b(u)=2$ and $v\in\mathcal B u$, giving fibers of dimension at most one over $u$. This would give a rank-two locus of dimension at least three for $B$. Therefore $S$ is a surface and $U_v=L(v)$ generically. Minors, the pointwise lower bound and polynomial continuation give, \emph{on all of $S$},
\begin{equation}\label{surf:e3}
 a(v)=2,\qquad X(u\otimes v)=u\otimes v\quad(u\in U_v),\qquad
 T_Wv=2v,\quad T_W=\sum B_i A_i.
\end{equation}
For the last identity choose slice coordinates with just the first two evaluations independent and the other two zero. Then $B_i A_jv=\delta_{ij}v$ for $i,j\le2$. All dimension arguments here use the fiber dimension theorem on reduced varieties, without a separability hypothesis.

\emph{Proper spans.} Put $E=\langle S\rangle\subset W$ in vector notation. If $\dim E=4$, $S$ is a hypersurface of degree $d\ge2$ in $\mathbb P(E)$. Rank two on the hyperplane was excluded above. Generic rank four there gives $2d+1\le4$ since $\mathcal A E=V$. For generic rank three on $E$, \eqref{surf:e2} forces $d=\deg g=2,\deg p=1,\deg q=0$. One slice $A_4$ vanishes on $E$. The image three-planes share a two-plane $T$ by full span. Modulo $T$ the row is fixed, so arrange $A_1 E,A_2 E\subset T$. Generically on $S$, $A_3v$ survives modulo $T$ and $A_1v,A_2v$ span a line $T_v$ in $T$. These lines span $T$, since otherwise the same line contains both images on $E$ and the generic rank there is at most two. Project \eqref{surf:e3} modulo $T$ on the first output for $u=A_3v$ and $u\in T_v$. This gives $B_3 A_3|_E=I|_E$ and $B_3 T=0$, impossible.

If $\dim E=3$, $S=\mathbb P(E)$ and $\dim\mathcal A E\ge4$. For a constant row plane, two active slices satisfy $B_i A_j|_E=\delta_{ij}I|_E$ for $i,j\le2$. This embeds $E\oplus E$ in $V$. Otherwise both primitive vectors in \eqref{surf:e2} have degree one. The image planes share a line $T$ and we may take $A_1 E,A_2 E,A_3 E\subset T$. With $j=A_4|_E$ we have $U_v=T\oplus k jv$ for every nonzero $v\in E$. Thus $j$ is injective modulo $T$, $X$ fixes $T\otimes E$ pointwise and $B_4jv=v$ by projection. On $H=j(E)\otimes E$ write $X=F+J$ where $F(jw\otimes v)=jv\otimes w$ and $J$ takes values in $T\otimes W$. A projection $\pi_H$ onto $H$ killing $T\otimes W$ gives $\pi_H XJ=F-I_H$ by idempotence. The left side factors through $(T\otimes W)/(T\otimes E)$ of dimension two, whereas $F-I_H$ has rank three, one for each unordered pair of distinct basis indices, including in characteristic two.

Consequently $E=W$. In odd characteristic $\operatorname{tr}X=18$ and $\operatorname{tr}T_W=10$ are incompatible since their difference is eight and the traces coincide. In characteristic two apply the entire argument with the roles exchanged as well. We obtain
\begin{equation}\label{surf:e4}
                  \sum B_i A_i=0,\qquad \sum A_i B_i=0.
\end{equation}

\subsection{Degree reduction and the models}\label{surf:s3}

For precision, in the notation of the proposed reduction let
$\mathcal E(v)c=(X-I)(A(c)v\otimes v)$. Its entries are quadrics through $S$. At any nonzero $v$ with $\mathcal E(v)=0$, use $a(v)$ active basis evaluations as in \eqref{surf:e3}. The same calculation gives $a(v)v=T_Wv=0$, so $a(v)$ is even. If rank four occurs on a spanning set of such points, all $B_i A_j=\delta_{ij}I$ on $W$ in the original bases. This is impossible by invertibility on the diagonal and vanishing off the diagonal.

We first treat the possible ambient ranks. Ranks zero and one violate growth. Generic rank two would have both nonconstant primitive vectors linear, already excluded in Section~\ref{surf:s1}. At generic rank three either the column vector is linear or the kernel direction is linear. The first violates growth and the second gives the forbidden common-line pencil in Section~\ref{surf:s1}. This exhausts rank three \emph{before} choosing the kernel of $\mathcal E$, whether zero error, constant proper kernel, or a varying kernel on members $q_1=tq_2$. In particular no extension of identities from a general pencil member is required. The rank-three case on a proper hyperplane was treated separately in Section~\ref{surf:s2}.

Suppose $\deg S\ge4$. With no quadratic equations, $\mathcal E=0$ everywhere, contradicting generic rank four. With just one independent quadric $q$, it is irreducible since $S$ is irreducible and nondegenerate. On $q=0$ the error vanishes. Rank four there would hold on a dense spanning open, which was excluded. Hence the rank is two throughout that divisor, contrary to Section~\ref{surf:s1}. Equivalently all fourth minors would be divisible by $q^2$ and their cofactor vector a constant vector times $q^2$.

Two independent quadrics $q_1,q_2$ are coprime by the same irreducibility. They cut a codimension-two complete intersection of degree four. Here we use the elementary complete-intersection facts that homogeneous regular sequences in a polynomial ring are unmixed (localize and use Cohen--Macaulayness), and component degrees add with generic lengths. The degree also follows from the Hilbert series $(1-z^2)^2/(1-z)^5$. Thus $\deg S=4$, the only component has length one, and $P=(q_1,q_2)$ is its prime ideal, since there are no embedded primes. This also proves there are just two independent quadrics in this case.

For clarity, $P^j$ is $P$-primary in any characteristic. In $P^i/P^{i+1}$ the $i+1$ monomials of degree $i$ in the two generators are a free basis over the quotient by $P$. Indeed a relation modulo $P^{i+1}$ can be made an exact syzygy by subtracting coefficients in $P$. In an exact syzygy the coefficient of $q_2^i$ is divisible by $q_1$. Remove it by an adjacent relation, divide by $q_1$ and induct. Hence multiplication by anything outside $P$ is injective on each layer and on the filtered quotient. At $P$ a unit two-minor reduces $M$ to two pivots and a block in $P_P$, so its fourth minors belong to $P^2$ after localization, and therefore globally. The signed cofactor vector is a linear combination of $q_1^2,q_1q_2,q_2^2$ with constant vector coefficients. Multiplication by $M$ gives zero by Laplace expansion. The same adjacent-relation calculation shows there are no syzygies with linear coefficients. Each constant vector annihilates the joint image, impossible since the generic rank is four and the joint image is full.

\emph{A direct derivation of the two models.} The arguments for zero or one quadric are independent of degree. Thus we still have two coprime quadrics, and $\deg S\le3$. A nondegenerate integral surface in $\mathbb P^4$ has degree at least three. For example project from a smooth point. The image spans $\mathbb P^3$ and is a surface, since otherwise the original surface is swept by lines through that point and lies in its tangent plane. A general plane through the point cuts there with multiplicity one and meets at least two other points, by taking a general line in $\mathbb P^3$ meeting the image hypersurface of degree at least two in its open image. Such a line avoids the exceptional locus and is transverse at its intersections by the dimension count for tangent lines. This counts distinct image points even for an inseparable projection.

In the complete intersection the remaining component has degree one, hence is a plane. (The same projection argument in its span, or projection of a hypersurface in a three-space, gives the degree-one assertion.) Write its ideal as $(a,b)$ in independent linear forms and $q_i=a l_i+b m_i$. The matrix
\[
 \begin{pmatrix}l_1&m_1\\ l_2&m_2\\ -b&a\end{pmatrix}=[Cv\ \ Dv]
\]
has rank one generically on $S$, by the last two minors off the plane. Its rows have no constant relation, since such a relation gives a linear dependence with constant coefficients between $q_1,q_2$ by taking the determinant with the last row. The column ratio $[s:t]$ on $S$ is nonconstant, since a fixed ratio would hold on the span, contrary to the last row. Thus a general $v\in S$ satisfies $(tC-sD)v=0$ with varying parameter. In Kronecker form any regular or left singular block is injective at the generic parameter. Its input coordinates would vanish on a dense open of $S$, impossible by spanning. A zero left index would give a row relation. We are left with precisely two right blocks with indices summing to three.

Write $(p,q)=(2,1)$ or $(3,0)$ and $w_j(s,t)=(s^j,s^{j-1}t,\ldots,t^j)^t$, including $w_0=1$. The models are the closures of
\begin{equation}\label{surf:e5}
 v=\lambda v_p+\mu v_q,\qquad v_p=(w_p,0),\qquad v_q=(0,w_q).
\end{equation}
Indeed the kernel for fixed parameter is their span. Its union is an irreducible surface containing $S$ and hence equal to it. This recovers the smooth scroll and the twisted-cubic cone respectively. The parameter is a rational function of the point on a dense open by adjacent coordinates, in both characteristics and both models.

\subsection{A single global slice pencil from the rulings}\label{surf:s4}

Use $[s:t]$ as in \eqref{surf:e5}, distinct from the numerical crossed rank $s(X)$. On \emph{every} ruling $L=\langle v_p,v_q\rangle$, the pencil $M(\lambda v_p+\mu v_q)$ has constant rank two on the projective line by \eqref{surf:e3}. No regular block can occur since its determinant would have a projective zero over the algebraic closure. Ignoring zero rows and columns, the positive singular indices sum to two. The full list is as follows.

\begin{center}\small
\begin{tabular}{lll}\toprule
Blocks & Column and row behavior & Consequence\\\midrule
$L_2$ or $L_1\oplus L_1$ & constant column plane & contradicts growth on $L$\\
$L_2^t$ & constant row plane, column span three & excluded below\\
$L_1^t\oplus L_1^t$ & constant row plane, two moving columns & paired case\\
$L_1^t\oplus L_1$ & one moving column and one moving row & mixed case\\
\bottomrule\end{tabular}\end{center}

For a constant row plane choose two active slices on the whole ruling. From \eqref{surf:e3},
$B_i A_j|_L=\delta_{ij}I|_L$ for $i,j\le2$. Thus $(v,w)\mapsto A_1 v+A_2 w$ embeds $L\oplus L$ and the column span is four. In particular the $L_2^t$ option is impossible.

We repeatedly use a degree observation. For general $x\in V^*$, $v=f([x])$ has a ruling parameter $[s(x):t(x)]$ rational in $[x]$, by \eqref{surf:e5} and dominance. It satisfies $x M(v)=0$. If an irreducible bihomogeneous polynomial $G(s,t;x)$ of positive $x$-degree vanishes at this parameter for general $x$, it must have binary degree \emph{one}. A degree-zero equation would constrain general $x$. Otherwise $G$ is primitive as a polynomial in $s,t$ over $k[x]$ and stays irreducible over $k(x)$. The rational root gives a linear factor there. This is a function-field argument and counts inseparable degrees too.

\emph{Paired case.} If the generic row plane is constant along its ruling, the stacked row spaces of $M(v_p),M(v_q)$ have joint dimension two on every ruling, by closedness and rank two. Let $\theta(s,t)$ be their common primitive Pl\"ucker vector of degree $e$. Clear the rational coordinates and divide by their gcd. It is nowhere zero on $\mathbb P^1$, since binary forms with a common projective zero have a common factor. Consider
\[
           (x M(v_p))\wedge(x M(v_q))=G(s,t;x)\theta(s,t).
\]
Primitivity makes $G$ a polynomial of bidegree $(3-e,2)$. At every parameter the four active column vectors on $v_p,v_q$ are independent by the embedding above. Consequently $G$ specializes up to a nonzero scalar to the determinant of a $2\times2$ matrix of four independent linear forms in $x$. This determinant is irreducible, also over $k(s/t)$ by the same independence at the generic point. No factor depending on the parameter alone can occur since the specialization never vanishes identically. Thus $G$ is irreducible. The rational parameter of $f([x])$ is a root, so $3-e=1$.

Now the second compound of $M(v_q)$ is a nonzero column vector of forms times $\theta^t$, with coefficient degree $2q-e=2q-2$. For the cone it is negative. On the smooth scroll it is zero, so the image plane is constant on the entire directrix line swept out by $v_q$. This contradicts growth. The paired case is closed.

\emph{Mixed case.} On a dense open of the base let $k u(s,t)$ be the common column line and $k r(s,t)$ the common row line, with $r$ a row in the four slice coordinates. They are rational, obtained by intersecting the two endpoint planes in each role, and have primitive binary representatives of degrees $d,e$. In the mixed block form, modulo $k u$ the whole matrix on a ruling has row in $k r$. Equivalently, on the ruling the pencil is the sum of a fixed column times a moving row and a moving column times a fixed row. The equation $x u(s,t)=0$ holds at the rational ruling parameter of $f([x])$. It is irreducible by primitivity and linearity in $x$, so $d=1$. In particular
\[
             u=s u_0+t u_1,\qquad P=\langle u_0,u_1\rangle
\]
is a \emph{fixed} two-space. The two coefficients are independent by primitivity.

Project by $\pi:V\to V/P$. We have
\begin{equation}\label{surf:e6}
             \pi M(v_j)=z_j(s,t)\,r(s,t),\qquad j=p,q,
\end{equation}
where $z_j$ is polynomial of degree $j-e$ by primitivity, zero if the degree is negative. These are polynomial identities, obtained first at the generic parameter. The coefficients of the two vectors together must span $V/P$ because \eqref{surf:e5} spans $W$ and $\mathcal A W=V$. Thus
\[
             3\le (p-e+1)_+ +(q-e+1)_+ .
\]
In either model $e\le1$. If $e=0$, three slices map into $P$ on the entire span. The fourth maps a two-space into $P$, violating growth. Hence $e=1$ and the coefficients of $r$ are independent. In fixed dual slice coordinates take $r=(0,0,s,t)$. \emph{The first two slices now map all of $W$ into $P$.} This is the global assertion that cannot be inferred merely from a pencil on each ruling. In particular a binary plane spanned by $s^2,t^2$ has degree two and has not been identified with a degree-one map through its geometric fibers. Neither the common column nor the common row can have this degree.

\subsection{Direct quotient contradiction}\label{surf:s5}

In \eqref{surf:e6} the three available coefficient vectors of the $z_j$ form a basis, since equality holds in the dimension bound. Use these as the quotient basis and put $C=\pi A_3,\ D=\pi A_4$. By comparing coefficients in $C v_j=s z_j,\ D v_j=t z_j$, the pair $(C,D)$ is $L_p\oplus L_q$ with $L_0$ a zero column. Let $K_0=\ker C\cap\ker D$, of dimension $h=0$ on the scroll and $h=1$ on the cone. Equation \eqref{surf:e4} gives
\begin{equation}\label{surf:e7}
                    C B_3+D B_4=0.
\end{equation}
For a general point of the general ruling, $\pi M(v)$ is nonzero and $u(s,t)\in U_v\cap P$. Project the fixed identity \eqref{surf:e3} for this vector using \eqref{surf:e6}. Cancellation of the nonzero first factor gives
\[
              (s B_3+t B_4)(s u_0+t u_1)=0
\]
identically. The coefficients say $B_3 u_0=B_4 u_1=0$ and $B_3 u_1=-B_4 u_0$. Applying \eqref{surf:e7} to $u_0,u_1$ puts that last vector in $K_0$. Hence $B_3P+B_4P\subset K_0$.

Since all $A_i K_0\subset P$ and $A_1W+A_2W\subset P$, the kernel $P\otimes W+V\otimes K_0$ of the tensor quotient is invariant. The induced idempotent on $(V/P)\otimes(W/K_0)$ has just two crossed slices, with forward pencil $L_p\oplus L_q$ after deleting the zero column if present. Its rank is at least
\begin{equation}\label{surf:e8}
                  18-(10+3h)=8-3h.
\end{equation}
Let $\rho$ be the normal rank of the induced reverse pair. On a positive block $L_j$ the $j+1$ inputs $w_j(1,t)$ at distinct general parameters span the block, and $j$ output directions $w_{j-1}(1,t)$ are independent. Applying this first to the reverse pair and then to its transpose as in Section~\ref{surf:s1} yields
\[
 r(\bar X)\le (5-h)\rho,\qquad
 3\rho\le\operatorname{OSR}(\bar X)=\operatorname{OSR}(\bar X^2)\le4.
\]
Thus $\rho\le1$ and \eqref{surf:e8} requires $8\le5$ or $5\le4$. Both are impossible.

This proves the rank-eighteen obstruction in all characteristics. The proof uses no assertion of irreducibility for an algebra generated by the slices. The two proper spans, both possible generic ruling types and the contracted ruling endpoint on the cone are all covered.

\section{Necessary conditions and the two profile censuses}

\begin{lemma}[Small pencils with small defect]\label{lem:defect}
In order five, if \(s(X)\le2,\ \rk(X^2-X)\le1\), then \(\dim\ker(I-X)\le11\). If \(X\) is idempotent and \(s(X)\le2\), then \(r(X)\le4\).
\end{lemma}
\begin{proof}
A single slice with twelve fixed dimensions would be similar to the flip by Lemma~\ref{lem:pencils}, whose defect has rank ten. For two slices, if either pencil has a common cokernel, all fixed tensors lie in a \(4\times5\) rectangle. Restriction, with any local retraction, preserves these vectors. A common kernel is handled by transposing. Lemma~\ref{lem:rect} gives at most \(20-9=11\) fixed dimensions.

Otherwise both pencils have normal rank at least four, since their left and right singular indices are positive. Suppose a pencil \(A\) is regular. For general \(y\) the \(B_i y\) are independent. Indeed pointwise dependence forces proportional slices or a common image line. Put \(S_y=\langle A_i B_j y\rangle\). If \(\dim S_y\le3\), project \(X-X^2\) on \(y\otimes V\) modulo \(S_y\) in its first output. The square disappears, and a contraction selecting an invertible combination of the \(A_i\) leaves rank at least two. If the four vectors are independent, arbitrary contractions on them realize every member of \(\Span(B_iA_j)\) as a block of \(X^2\). This span contains a product of rank at least four, whereas each corresponding block of \(X\) has rank at most two.

If both pencils are singular, each has one right and one left block of positive index \(e,f\), and regular size \(u=4-e-f\), with primed symbols for the other. Tensoring their Kronecker blocks gives
\[
r(X)=16+\min(e,f')+\min(f,e')-h,
\]
where \(h\) is the nullity of the regular-regular pairing. Two shift blocks of indices \(a,b\) contribute \(ab\) in like orientations and \(ab+\min(a,b)\) in opposite orientations, since their equations identify successive entries along each diagonal of an \(a\)-by-\(b\) array. In opposite orientation the shorter boundary supplies \(\min(a,b)\) additional independent pivots. Equivalently row elimination with the two coefficient matrices \([I_a\ 0],[0\ I_a]\) gives these ranks with unit pivots. A shift against a regular block contributes the product of normal ranks by the invertible diagonal in the triangular block. Thus \(r\ge14\). A defect at most one implies \(\dim\ker(I-X)\ge r-1\), and strict two-slice rigidity gives \(r\le15\). Both regular sizes must be two, all four indices one. Nullity three is impossible for two regular two-square pencils, since the intertwiner space has dimension at most two if either Jordan matrix is cyclic and otherwise has dimension zero or four. Nullity four requires scalar regular pencils with orthogonal coefficient vectors. In dual coefficient bases both summands then have a local factor of rank two and ordinary rank at most eight. Adding the second to the first gives at most \(\binom32+8=11\) fixed dimensions.
Write $X=(A_0\otimes B_0+A_1\otimes B_1)F$, allowing zero terms, and use effective local spaces as follows. Restrict to the product of the collective images of the $A_i$ and of the $B_i$. It contains every fixed vector. Alternatively quotient each local input by the appropriate common kernel. $X$ kills the tensor kernel of this quotient, which therefore meets its fixed space trivially. Each induced map is idempotent with the same rank, and still has the displayed rectangular crossed form. Repeat dimension-decreasing steps until both pencils are jointly onto and each has zero common kernel. Denote the local dimensions by $a\le b$, after swapping factors if necessary.

The expansion of $X^2$ has at most four ordinary Kronecker terms. Therefore $\operatorname{OSR}(X)\le4$. By realigning $X$ itself, this says
\[
  \operatorname{rk}(A_0\otimes B_0^\top+A_1\otimes B_1^\top)\le4.       
\]
If one pencil is square and regular, it is strictly equivalent to its transpose by Kronecker form. This inequality then gives $r(X)\le4$, using total transpose when needed.

Otherwise both pencils have singular blocks of positive index. Let $\rho_A,\rho_B$ denote their normal ranks and $u_A,u_B$ their regular sizes. Every block pair involving a shift of index $e$ contributes at least the product of normal ranks. For two shifts, take square index-size subblocks with first coefficient identity and second strictly triangular, so the tensor sum is invertible there. For a regular block against a shift, choose the first regular coefficient invertible by a parameter change (with inverse dual change in the paired pencil). The shift remains strictly equivalent to the standard shift. The resulting block triangular submatrix has invertible diagonal. Thus the left side of this bound is at least
\[
 \rho_A\rho_B-u_Au_B\ \ge\ \rho_A+\rho_B-1 .
\]
This forces one normal rank, say $\rho$, to be at most two. The number of singular blocks for that pencil is $(a-\rho)+(b-\rho)$. Their positive indices sum to at most $\rho$, so $a+b\le3\rho$. If $a,b\ge3$, both are three and the pencil is $L_1\oplus L_1^\top$. This is again transpose-equivalent and the same bound applies.

In the remaining case $a\le2$, joint surjectivity implies $b\le2a$. Only $2\times3$ and $2\times4$ can have rank greater than four. On $2\times3$, rank at least five leaves an idempotent complement of rank at most one, contrary to $g_{2,3}(2)\ge2$. On $2\times4$, the map stacking the two $A_i:k^4\to k^2$ is invertible, as is the map juxtaposing the two $B_i:k^2\to k^4$. In the corresponding independent input and output bases the tensor sum maps the eight basis vectors bijectively to eight basis vectors. An invertible idempotent is the identity, whose crossed rank is eight. This proves the cap. 
\end{proof}
\begin{lemma}[Alternating face]\label{lem:altface}
Suppose \((1,25)\) is a term, with the remaining crossed lengths summing to \(10+\epsilon\), \(\epsilon=0,1\). In the normalization \(X_0=\Omega_5\Omega_5^\top\), the remaining pieces have a common alternating factor side and their opposite coefficient spaces have at most \(\epsilon\) dimensions modulo the alternating matrices. At \(\epsilon=0\) they correspond to complementary projections on \(\Lambda^2 k^5\). The rank, parity and trace restrictions below hold on this face.
\end{lemma}
\begin{proof}
For $V=K^5$, let $J:\Lambda^2 V\to V\otimes V$ have columns $e_a\otimes e_b-e_b\otimes e_a$, $a<b$. This is an injection with an integral coordinate left inverse. The literal identity $JJ^\top=I-F$ holds in every characteristic.

Suppose a profile has a $(1,25)$ summand $X_0$ and $\sum_{i>0}s_i\le11$. The full-rank single crossed term $\tau X_0$ has residual rank below 15. One-slice rigidity makes it product-similar to $F$. Applying the corresponding physical changes in both cuts preserves all ranks. Normalize $\tau X_0=F$. Write $Y_i=\tau X_i$, so $\sum_{i>0}Y_i=JJ^\top$. If the crossed ranks sum to 10, their collective column and row spaces both equal $\operatorname{im}J$. Hence uniquely
\[
Y_i=J H_i J^\top,\qquad \sum H_i=I_{10},\qquad \sum\operatorname{rk}H_i=10 .
\]
The column spaces form a direct sum. Consequently the $H_i$ are the projections onto these summands along their complements. This uses coordinate left and right inverses of $J,J^\top$, even when $J^\top J=0$.

If the crossed ranks sum to 11, factor their sum through an 11-dimensional space, by juxtaposing minimal factorizations. The aggregate column and row dimensions $c,d$ satisfy $c+d\le 11+10$ by Sylvester. Both are at least 10. Thus at least one of the collective spaces equals $\operatorname{im}J$, and the other is contained in an extension of $\operatorname{im}J$ of dimension at most one more.

In either situation, for an individual $Y_i$ write
\[
X_iF=\sum_{\nu=1}^s A_\nu\otimes B_\nu=Z,\qquad r=\operatorname{rk}Z .
\]
Here the $A_\nu$ come from unvectorizing the columns of $Y_i$, and the $B_\nu$ from transposing its unvectorized row factors. After exchanging the factors if needed, all $A_\nu$ are alternating and the span of the $B_\nu$ has image dimension at most $\delta$ modulo alternating matrices. We may take $\delta=0$ at sum 10 and $\delta=1$ at sum 11.

Factor $Z=P Q$ through $k^r$. Set $L_x=(x^\top\otimes I)P,\ R_y=Q(y\otimes I)$. Then
\[
L_xR_y=\sum_\nu(x^\top A_\nu y)B_\nu=-L_yR_x,\qquad L_xR_x=0 .
\]
For fixed $x$, all matrices $L_xR_y$ have image in $\operatorname{im} L_x$ and row space in $\operatorname{row} R_x$. An alternating matrix in this space is a bivector supported on the intersection of those two coordinate spaces (identifying rows with columns by transpose). Also $\operatorname{rk}L_x+\operatorname{rk}R_x\le r$. Independence of the $B_\nu$ gives the contraction bound
\[
d_A(x)=\dim\langle A_\nu^\top x\rangle
 \ \le\ \binom{\lfloor r/2\rfloor}{2}+\delta .                 
\]
In characteristic two the equation $L_xR_x=0$ follows directly from $x^\top A_\nu x=0$.

If a six-space $\mathcal A\subset\Lambda^2V$ satisfies $d_A(x)\le3$ for every $x$, then $\mathcal A=\Lambda^2 H$ for a hyperplane $H\subset V$. Indeed for every $0\ne x\in V^*$, the contraction lies in a three-space inside the four-space $x^\perp$. There is $y$ independent of $x$ with $x\wedge y\in\mathcal A^\perp$. Thus the projective lines associated to the decomposable members of $\mathbb P(\mathcal A^\perp)=\mathbb P^3$ cover $\mathbb P^4$. Their parameter locus has dimension at least three, since each line has dimension one. It is closed and hence equals all of $\mathbb P^3$. A projective three-space of decomposable bivectors has a fixed common factor $e$, since the alternative of all planes in a three-space has parameter dimension at most two. This follows by the two-plane intersection argument in Section~\ref{sec:projection}, valid for alternating bivectors in characteristic two. Thus $\mathcal A^\perp=e\wedge V^*$, giving the claim. In particular its generic contraction rank is three.

At sum 10, a term with $s=6,\ r\le7$ would therefore have $\operatorname{im}H_i=\Lambda^2 H$ and $\operatorname{row}H_i=\Lambda^2 H'$ for hyperplanes in $V,V^*$, respectively, by the contraction bound on both sides. Since $H_i$ is idempotent, their pairing is perfect. The pairing on $H,H'$ must be perfect as well, since a kernel there produces a kernel on exterior squares. The projection $P_H:V\to H$ along $(H')^\perp$ induces precisely $H_i=\Lambda^2 P_H$ because its image and row space determine the projection. Change dual bases to make $P_H$ the coordinate hyperplane projection. The resulting $\tau Y_i$ on $H\otimes H$ is $I_{16}-\Omega_4\Omega_4^\top$, zero elsewhere. Its rank is 15 in characteristic three and 16 otherwise. This excludes in particular $(6,6)$ and $(7,6)$ as individual terms on this face.

There is also a dimension bound for a space $\mathcal A$ of alternating matrices with generic contraction rank $d$. Take a general $x$ and let $E=\mathcal A x$. For every $A\in\mathcal A$ with $Ax=0$ and every $y$, we have $Ay\in E$. Indeed, expand a $(d+1)$-minor of the evaluation at $x+ty$ using $d$ columns independent at $x$ and the column $A(x+ty)=tAy$. The coefficient of $t$ gives the assertion. The kernel of evaluation at $x$ thus consists of bivectors supported on $E$, so
\[
                   \dim\mathcal A\le d+\binom d2=\binom{d+1}{2}.
\]
Combining these bounds, a term with $r\le5,\ s\ge4$ is impossible at crossed sum at most eleven. So is $r\le3,\ s\ge2$.

If additionally the ordinary ranks sum to 25, the terms are mutually annihilating idempotents. For $X=(\sum A_i\otimes B_i)F$ on the remaining face, expansion of $X^2$ gives ordinary Kronecker factors $A_iB_j$ and $B_iA_j$. The realignment identity $\operatorname{OSR}X=\operatorname{rk}\sum A_i\otimes B_i^\top$ gives $\operatorname{OSR}X=r$ whenever all $B_i$ are alternating. If the $A_i$ are alternating, exchange the two physical factors. Since $XX_0=0$, vectorization of $X\Omega_5=0$ gives $\sum A_i B_i^\top=-\sum A_iB_i=0$. Thus the first Kronecker factors of $X^2=X$ have a nontrivial dependence and $r\le s^2-1$. This excludes in particular $(r,s)=(16,4)$ on this face in characteristic two.

Over the algebraic closure, a common-radical-free alternating pencil of size five has normal rank four. Indeed rank is even. If it were at most two, the ordinary Kronecker form would have at least three right and three left singular blocks of positive index, already exceeding the normal rank. At rank four it has one right block $L_e$, one left block $L_e^\top$ of the same index by transpose equivalence, and regular size $4-2e$, where $e=1,2$. Here $L_e$ is the pencil with coefficients $[I_e\ 0]$, $[0\ I_e]$. If $e=1$, the remaining regular two-square has even rank at each parameter since the singular pair contributes exactly two. At a root of its determinant it vanishes, so it is a scalar linear form times an invertible constant matrix. This uses ordinary strict equivalence of pencils and even rank of alternating forms, including in characteristic two.

In the tensor sum, two shift blocks of indices $e,f$ contribute $ef$ when oriented alike and $ef+\min(e,f)$ when oppositely oriented. For the only indices used here, 1 and 2, the integer Smith forms have only unit nonzero factors, as computed by the same shift-block elimination as in Lemma~\ref{lem:defect}. A shift block against a regular block of size $u$ contributes $eu$. The shift has full row or column rank at every projective parameter, and the regular two-squares here are scalar pencils. Rank additivity over block pairs gives total rank
\[
 16+2\min(e,f)-h .
\]
Here $h=0$ unless both indices are one, when the two scalar pencils have tensor pairing of rank either four or zero, so $h=0$ or $4$. The entire list is $14,18,20$.

There is also a parity obstruction on the saturated face. In characteristic two every remaining $X_iF$ is symmetric with zero diagonal, so every $r_i$ is even. In all characteristics this evenness holds for a piece of crossed rank two. If both alternating pencils are common-radical-free, their Kronecker block ranks give $14,18,20$. Otherwise put the pencil having a common radical on its effective support of dimension at most four. It has a splitting into two summands with both coefficient matrices off-diagonal. In dimension three the two support planes of independent bivectors meet in a line, giving the splitting. In dimension four, a pencil with no regular member would consist of decomposable bivectors, again with total support of dimension at most three. For a regular pencil choose a nondegenerate bivector and a rank-two member $a\wedge b$ over the algebraic closure. If the span of $a,b$ is symplectic for the inverse of the nondegenerate bivector, use $a,b$ as a symplectic pair after rescaling. If it is isotropic, extend $a,b$ to a symplectic basis $e_1,e_2,f_1,f_2$ with $a=e_1,b=e_2$, and split as $\langle e_1,f_2\rangle\oplus\langle f_1,e_2\rangle$. In both cases each bivector has only off-diagonal entries for the splitting. Unused directions contribute zeros. The symmetric matrix $X_iF$ is then of the form $\left(\begin{smallmatrix}0&M\\M^\top&0\end{smallmatrix}\right)$ and has even rank. The argument works with alternating forms and symplectic bases in characteristic two as well.

Consider also the saturated case with crossed rank two and ordinary rank fourteen. With a common radical its fixed space embeds in a $4\times5$ rectangle, where Lemma~\ref{lem:rect} bounds its dimension by 11. Without a common radical, the two pencils have singular indices $e,f$ as above. Their ordinary tensor pairing has rank $16+2\min(e,f)-h$, with $h=0$ except for a possible defect four at $(1,1)$. Rank fourteen requires two orthogonal scalar regular coefficient vectors. In dual coefficient bases the sum consists of two terms, each with a rank-two local factor, and each of ordinary rank at most eight. A single one has fixed dimension at most three. Adding the other increases this by at most eight. Thus $r(I-X)\ge14$ in this case too. 

Suppose the ordinary ranks sum to 26, with $X_0=\Omega_5\Omega_5^\top$ and saturated crossed sum ten on the remaining terms. Juxtapose minimal rank factorizations $X_i=P_i Q_i$ to give $PQ=I_{25}$ through dimension 26. Then $QP=I_{26}-u v^\top$ with $v^\top u=1$. In the middle block of size $r_i$, put $\delta_i=v_i^\top u_i=r_i-\operatorname{tr}X_i$. For distinct indices the off-diagonal blocks of $QP$ give $\operatorname{tr}(X_iX_j)=\delta_i\delta_j$. Since $J^\top J=2I$ and $FJ=-J$,
\[
       \operatorname{tr}X_i=2s_i,\qquad
       \operatorname{tr}(X_0 X_i)=\operatorname{tr}(FY_i)=-2s_i
       \quad(i>0),\qquad \delta_0=1-5=-4.
\]
Consequently $4r_i-10s_i=0$ in the base field for every $i>0$. Partial transpose preserves the trace pairing, as follows directly by exchanging the two second-factor indices. Thus $\operatorname{tr}X_i^2=\operatorname{tr}Y_i^2=4s_i$ and $\operatorname{tr}X_iX_j=\operatorname{tr}Y_iY_j=0$ for distinct $i,j>0$. Squaring the diagonal block $Q_iP_i=I_{r_i}-u_i v_i^\top$ gives $\operatorname{tr}((Q_iP_i)^2)=r_i-2\delta_i+\delta_i^2$. Substitution gives two further necessary identities
\[
           (r_i-2s_i)^2=r_i,\qquad
           (r_i-2s_i)(r_j-2s_j)=0\quad(i\ne j,\ i,j>0).
\]

In characteristic two $\delta_0=0$ and its block has size one, so $u_0=0$ or $v_0=0$. Respectively all $X_0X_i$ vanish or all $X_iX_0$ vanish for $i>0$. Now $Z_i=X_i F$ is a sum of products of alternating matrices. It is symmetric with zero diagonal, so either vanishing gives both $Z_i\Omega_5=0$ and $\Omega_5^\top Z_i=0$. The form of $F$ satisfies $w^\top Fw=(\Omega_5^\top w)^2$ in characteristic two. Thus $Z_i F Z_i$ is alternating as well. The matrix $(X_i-X_i^2)F=Z_i-Z_iFZ_i$ is alternating of rank at most one by the middle factorization, so vanishes. All $X_i$ are idempotent, including $X_0$ since $\Omega_5^\top\Omega_5=5=1$ in the field. Taking traces of $\sum X_i=I_{25}$ gives $26=25$ in the field, a contradiction. This excludes the entire face at ordinary sum 26 in characteristic two.

At ordinary sum 25 the remaining terms are idempotents. In characteristic two the crossed matrices \(Y_i=JH_iJ^\top\) have square zero. Equality of the first two characteristic coefficients therefore forces \(r_i\) even and \(\binom{r_i}2=0\bmod2\), hence \(4\mid r_i\). Without this equality of ordinary sums the saturated crossed face still requires \(\sum_{i>0} r_i\ge\rk(I-X_0)=25-\mathbf{1}_{2=0}\).
For a group of at most two crossed slices choose a common alternating side. To construct an isotropic three-space for its two forms, take a nonzero vector $x$ in the radical of $A_1$. An odd-dimensional alternating form always has such a vector, also in characteristic two. In the common perpendicular of $x$ take a four-space containing $x$. Both forms descend to its three-dimensional quotient by $Kx$. Their two linear functionals on the three-dimensional exterior square have a nonzero common kernel vector. Every nonzero bivector in dimension three represents a plane. Its preimage is a three-space $S$ isotropic for both forms. Thus $A_i S\subset P=S^\perp$ with $\dim P=2$. Choose a complement $Q$ to $P$ and take $T=Q^\perp$ in $W$. In $V\otimes V^*=\operatorname{End}(V)$, $P_0$ maps $M$ to $\operatorname{tr}(M)I$. It vanishes on the two off-diagonal rectangles $P\otimes S,Q\otimes T$. Its value on the middle sector $Q\otimes S$ has components only in that sector and the omitted $P\otimes T$. Consequently the same triangular minor as in Lemma~\ref{lem:flag} works for $I-P_0-X$. Its middle diagonal is $M\mapsto M-\operatorname{tr}(M)I_3$ on $\operatorname{End}(Q)$. The kernel consists of the scalars $cI_3$ satisfying $2c=0$. The two outside diagonal ranks are each at least $g_{2,3}(2)\ge2$. This gives \(r(I-X_0-X)\ge13-\mathbf{1}_{2=0}\) for any group with at most two alternating forward factors. Exchanging physical factors gives the estimate when the $B_i$ are alternating instead.
\end{proof}
\begin{lemma}[Pencils at residual rank eleven]\label{lem:jordan}
If \(s(X)=2\) and \(r(I-X)\le11\) in order five then \(r(X)\notin\{16,17\}\).
\end{lemma}
\begin{proof}
Work over the algebraic closure. If either coefficient pencil is singular, its Kronecker form gives a right block with $e+1$ inputs mapping into $e$ outputs. A common cokernel can instead be treated by transposition. A common kernel gives $r(I-X)\ge5+g_{4,5}(2)\ge12$. Without either, the square singular pencil has a left block of positive index as well, so some right index lies in $\{1,2,3\}$. Lemma~\ref{lem:flag} gives at least $8+g_{3,4}(2)\ge12$ at indices one and three, and $9+2g_{2,3}(2)\ge13$ at index two. This uses a flag on just one pencil.

Suppose both pencils are regular. Choose a general coefficient basis and identify the physical spaces by an invertible first coefficient. Write
\[
X=\big(I\otimes C+T\otimes D\big)F,\qquad D\text{ invertible},
     \qquad B_\lambda=C+\lambda D,\qquad S_0=-D^{-1}C .
\]
A generic coefficient choice makes both required determinants nonzero. After removing the invertible factors, the kernel computation is the Sylvester intertwiner computation for $T$ and $S_0$ (one can transpose one Jordan matrix). At each eigenvalue let $u,v$ be their partitions of Jordan block sizes, allowing empty partitions. Write $a=|u|$, $b=|v|$ for the sums of parts and $k=\ell(u),l=\ell(v)$ for the numbers of parts. Then
\[
 25-r(X)=\sum_\lambda\sum_{i,j}\min(u_i,v_j).                   
\]
This follows by viewing a size-$d$ block as $K[z]/(z^d)$ and choosing the image of its generator. Below, the two pencils can be exchanged. Explicitly, exchange physical factors and use the invertible coefficient $D$ to identify them. The other pencil then has singular combinations of ranks $r(T-\lambda I)$ at the corresponding parameters. Reversal or a fractional linear change of parameter preserves the matched block sizes.

Three restrictions suffice.

\smallskip\noindent\emph{Flag diagonals.}  We have $a+l\le6$ and $b+k\le6$ at every eigenvalue. Order a Jordan flag for $T$ with the $\lambda$-primary space first. In any basis adapted to this flag, on the coordinates $(i,j)$ with $i\ge j$, the principal submatrix of $I-X$ is triangular by first index, with diagonal blocks that are themselves triangular by second index. The ten strict lower-triangle diagonal entries are one. On $(i,i)$ the entry is $1-e_i^* B_{T_{ii}}e_i$. This follows because an input $e_k\otimes e_l$ with $k\ge l$ has crossed output first index at most $l$. A triangular matrix has rank at least its count of nonzero diagonal entries. At most one of the five displayed differences can be nonzero. The group of flag-adapted bases is irreducible, so all but at most one fixed index have difference identically zero throughout that group. For each such index $i$ in the first $a$, vary the basis above $i$ while keeping $e_i$ fixed. The resulting dual coordinate ranges over all functionals taking value one on $e_i$ and zero on earlier basis vectors. Consequently $B_\lambda e_i-e_i$ is in the preceding flag space. These good columns are independent by their triangular pivots, giving $5-l=r(B_\lambda)\ge a-1$. Exchanging pencils gives the other inequality.
\smallskip\noindent\emph{Two kernels.}  If $k\ge2$, then $B_\lambda$ fixes the eigenspace $E=\ker(T-\lambda I)$ pointwise. Choose any two-plane $L\subset E$ and apply the flag bound with $P=S=L$. The small corner is $(I\otimes p_LB_\lambda|_L)F_2$ for an arbitrary retraction $p_L$. If $p_LB_\lambda|_L\ne I$, its residual is at least three by the one-slice dichotomy, including the case of the zero term. The order-three corner costs at least three and the middle contributes six, exceeding eleven. Thus every retraction gives the identity, and $B_\lambda|_L=I$ as a map into the full space. Now $X$ kills $\ker B_\lambda\otimes E$, of dimension $kl$. The quotient map onto $(V/\operatorname{im}(T-\lambda I))\otimes(V/\operatorname{im}B_\lambda)$ annihilates all of $\operatorname{im}X$, as follows by writing the two terms with first coefficients $I,T-\lambda I$. It also kills $\ker B_\lambda\otimes E$, since $E\subset\operatorname{im}B_\lambda$. Thus the residual has rank at least $2kl$, counting its identity on that kernel rectangle and its surjection onto the quotient rectangle. In particular $kl\le5$. If $k\le1$ the last inequality holds by size.
\smallskip\noindent\emph{Moving invariant planes.}  Suppose every member of the opposite pencil has rank at least three. There cannot be infinitely many invariant two-planes $L$ for $T$ such that both $T|_L$ and the induced map on $V/L$ are nonscalar. To prove this, use $P=S=L$ in the flag bound. The six middle pivots leave five ranks for the two corners. Their minimum residuals are one and three. If both exceed their minima, the total is at least twelve. At the minimum a corner is a single product-similar flip by the strict two-slice theorem. The retraction onto $L$ determining the small $B$-corner and the section of $V/L$ determining the large $B$-corner are independent choices on the two physical factors. Hence either every small corner is a flip or every large corner is a flip.

In the first case, since $I,T|_L$ are independent, the two projected $B$-coefficients are dependent, with an invertible member. At one retraction $p_0$, take coefficient combinations $B',B''$ such that $p_0 B'|_L$ is invertible and $p_0 B''|_L=0$. Vary $p_0$ by $t w\phi$ with $w\in L$ and $\phi|_L=0$. The second projected matrix now has rank at most one and the first stays invertible for general $t$. Dependence makes the second zero for every $t$. Thus $B''|_L=0$. Such $L$ belong to a finite set since the regular pencil has only finitely many singular members, each with kernel of dimension at most two. In the large-corner case the transposed argument for arbitrary sections gives a nonzero combination with image in $L$, impossible by the rank-three floor. This proves the restriction.

Here is the finite Jordan calculation in full algorithmic form. Enumerate multisets of pairs of partitions with total sizes $(5,5)$, omitting the doubly empty pair. Retain nullity eight or nine in the nullity formula, then impose the first two restrictions. The sufficient test for infinitely many moving planes in the third restriction uses two distinct nonempty primary partitions $u_i,u_j$ for $T$. Choose a varying eigenline in the $i$th eigenspace of dimension at least two, and a fixed eigenline in the $j$th. Their span has nonscalar restriction. Its quotient is nonscalar if at least three eigenvalues occur, if $|u_j|>1$, or if $|u_i|-\ell(u_i)\ge2$. In the last case the nilpotent part on the $i$th primary space still has positive rank after quotienting by the line. Apply the test in both orientations whenever every opposite kernel has dimension at most two.

At nullity nine there are no survivors. At nullity eight the only multiset of pairs of partitions is \(\{((1),(1,1,1,1)),((1,1,1,1),(1))\}\).
Here both pencils have a rank-one member at different matched parameters. Interpolating the two linear coefficients at those parameters writes the tensor as a product of the two rank-one members plus a product of the two rank-four members, with nonzero scalar multipliers. For example, with $T$-eigenvalues $\lambda,\mu$, the two products before the flip are $(\mu I-T)\otimes B_\lambda$ and $(T-\lambda I)\otimes B_\mu$, divided by $\mu-\lambda$. One has ordinary rank one and the other has fixed dimension at most ten by its local supports. The total fixed dimension is at most eleven, while $r(I-X)\le11$ requires at least fourteen.  The only parameter denominator here is the difference of distinct eigenvalues.
\end{proof}
\begin{lemma}[The unit corner]\label{lem:corner}
Suppose \(I=X_1+Y+Z\), \(r(X_1)=s(X_1)=1,\ e_r=0,\ e_s\le1\). Then \(r(Y)+s(Z)\ge2(N-1)\). At equality there are \(0\le a,c\le N-1\) with \(a+c=r(Y)\) and \(z(a,c)\le e_s\), where \(z=ac\) if both are positive, \(z=(N-1)(a+c)\) if just one is positive, and \(z=(N-1)^2\) otherwise.
\end{lemma}
\begin{proof}
Since $e_r = 0$, $X_1, Y, Z$ are mutually orthogonal idempotents. $s(X_1) = 1$ makes $X_1 = (p_1 p_2^\top) \otimes (q_1 q_2^\top)$ with $(p_2^\top p_1)(q_2^\top q_1) = 1$, so local conjugation by $g_1 \otimes g_2$ normalizes $X_1 = E_{00} \otimes E_{00}$ while preserving all ordinary/crossed ranks and excesses. Splitting $K^N = K e_0 \oplus W$ ($W = K^{N-1}$) and $K^N \otimes K^N = 00 \oplus 0W \oplus W0 \oplus WW$, orthogonal idempotence zeroes row and column $00$ of $Y$, giving blocks $(A, R_1, B; R_2, C, D; E, F, G)$ on $0W \oplus W0 \oplus WW$, while $\tau(Z) = I_{N^2} - X_1 - \tau(Y)$ has top-row entry $r_1 = -\vecop(R_1^\top)^\top$ in block $WW$, left-column entry $c_2 = -\vecop(R_2)$ in block $WW$, middle blocks $\diag(I - A^\top, I - C)$, and corner $H = I_{(N-1)^2} - \tau_{N-1}(G)$. Write $\tau(Y) = \bigl(\begin{smallmatrix} 0 & -r_1 \\ -c_2 & \widetilde{M}_2 \end{smallmatrix}\bigr)$ and $\tau(Z) = \bigl(\begin{smallmatrix} 0 & r_1 \\ c_2 & \widetilde{M}_3 \end{smallmatrix}\bigr)$ with $\widetilde{M}_2 + \widetilde{M}_3 = I_{N^2 - 1}$ and $d := \rk \widetilde{M}_2 + \rk \widetilde{M}_3 - (N^2 - 1) \in \{0, 1\}$.
\begin{itemize}[leftmargin=1.5em]
  \item If $d = 0$, $\operatorname{row}(\widetilde{M}_2) \cap \operatorname{row}(\widetilde{M}_3) = \{0\}$ and $\operatorname{col}(\widetilde{M}_2) \cap \operatorname{col}(\widetilde{M}_3) = \{0\}$, so $r_1 \neq 0$ and $c_2 \neq 0$ would increase $\rk \tau(Y) + \rk \tau(Z)$ by $\ge 2 > e_s$, contradiction.
  \item If $d = 1$ ($e_s = 1$), then $\rk \tau(Y) = \rk \widetilde{M}_2$ and $\rk \tau(Z) = \rk \widetilde{M}_3$, while $\widetilde{M}_2 \widetilde{M}_3 = \widetilde{M}_3 \widetilde{M}_2 = z w^\top$ has rank $1$ spanning the column/row intersections, forcing $r_1 = \alpha w^\top$, $c_2 = \beta z$. Picking $x, y$ with $w^\top x = y^\top z = 1$ gives $\widetilde{M}_2(\widetilde{M}_3 x) = z$ and $(y^\top \widetilde{M}_3)\widetilde{M}_2 = w^\top$. Rank preservation of $\tau(Y)$ and $\tau(Z)$ yields the singular Schur conditions $0 = \alpha\beta\, w^\top \widetilde{M}_3 x$ and $0 = \alpha\beta\, w^\top \widetilde{M}_2 x$, whose sum is $0 = \alpha\beta\, w^\top(\widetilde{M}_3 + \widetilde{M}_2)x = \alpha\beta$ in \emph{every} characteristic
\end{itemize}
Thus $R_1 = 0$ or $R_2 = 0$. Transposing both factors swaps $R_1 \leftrightarrow R_2^\top$, so assume $R_1 = 0$. Then $r(Y) \ge \rk A + \rk C$ and $s(Z) \ge \rk(I - A^\top) + \rk(I - C)$, proving $r(Y) + s(Z) \ge 2(N - 1)$. At equality $r(Y)+s(Z)=2(N-1)$, $A$ and $C$ are idempotents of ranks $a, c$ ($a + c = r(Y)$). Conjugating by $(1 \oplus P) \otimes (1 \oplus Q)$ sets $A = \diag(I_a, 0)$ and $C = \diag(I_c, 0)$. The pivot rows $0 I_a^c \cup I_c^c 0$ of $\tau(Z)$ vanish in column $00$, forcing $R_2 = 0$ automatically, and vanish on $0 I_a \cup I_c 0$, forcing $B_{l, kj} = 0$ ($j \in I_a$), $F_{il, k} = 0$ ($i \in I_c$), $E_{il, j} = 0$ ($l \in I_a$), and $D_{i, kj} = 0$ ($k \in I_c$). By Schur complement of $Y$, $(\tau_{N-1}(G))_{ij, kl} = G_{il, kj} = \sum_{p \in I_a} E_{il, p} B_{p, kj} + \sum_{q \in I_c} F_{il, q} D_{q, kj}$, which vanishes identically on every row and every column indexed by $S \subseteq W \times W$ ($S = I_c \times I_a$ for $a, c > 0$, $W \times I_a$ for $c = 0 < a$, $I_c \times W$ for $a = 0 < c$, and $W \times W$ for $a = c = 0$, so $|S| = z(a,c)$). By Schur complement of $\tau(Z)$, $H = E' B' + D' F'$, whence $(\tau(Z)^2 - \tau(Z))_{WW, WW} = E' B' + D' F' + H^2 - H = H^2$. Since $H = I - \tau_{N-1}(G)$ restricts to $I_{|S|}$ on $S \times S$, so does $H^2$, forcing $z(a,c) = |S| \le \rk(H^2) \le \rk(\tau(Z)^2 - \tau(Z)) \le e_s$.
\end{proof}
\begin{lemma}[Profile constraints]\label{lem:constraints}
The following are necessary in either orientation, also after permuting the terms. For a proper nonempty group let \(a,b\) be its sums of ordinary and crossed ranks and \(a'=R-a\).
\begin{enumerate}[label=\textup{(\alph*)}]
\item The ranks lie between 1 and \(N^2\). If \(s_i=1\), then \(r_i=uv\), \(1\le u,v\le N\), and \(R\ge r_i+N^2-\binom{\min(u,v)+1}2\). Impose every width bound of Lemma~\ref{lem:flag}.
\item For \(b=1\), \(a'\ge b_N\), improved to \(b_N+N\) when \(a<N^2\). For \(b=2\), \(a'\ge b_N+1\) if the group is a singleton or \(a<N^2\), and \(a'\ge b_N\) otherwise (Lemma~\ref{lem:pencils}). In order four, \(b\le3,\ a'\le5\) requires \(a'=5\) and \(a\ge14-\mathbf{1}_{2=0}\) (Lemma~\ref{lem:extremal-4}). In order five impose \(a'\ge10,7,6\) for \(b\le3,4,5\), respectively (Propositions~\ref{pr:scroll} and~\ref{pr:five}).
\item At \(e_r=0\) impose the single-slice idempotent cap one and the two-slice cap eight for each group (Lemma~\ref{lem:caps-alt}). In order five each two-slice idempotent has rank at most four, and \(R\le26,\ b\le2\) requires \(a-e_r\le11\) (Lemma~\ref{lem:defect}). For a singleton of ranks \((16,2)\) or \((17,2)\) require \(a'\ge12\) by Lemma~\ref{lem:jordan}. At \(R=25,\ S\le26\) with a term \((1,1)\), apply Lemma~\ref{lem:corner} to every partition of its complement.
\item Impose the trace-count and second-coefficient congruences in Lemma~\ref{lem:trace}. With a term \((1,N^2)\), \(S-N^2<b_N+N\) forces its transpose into the flip orbit, hence \(R=N^2\) requires \(N=1\) in \(K\). At \(S-N^2=b_N\), the other terms are \(JH_iJ^\top\) on the crossed side, with complementary idempotents \(H_i\). Their ordinary sum is at least \(N^2-\mathbf{1}_{N=1\ {\rm in}\ K}\). Apply all rank, complementary-pair and edge bounds of Lemma~\ref{lem:caps-alt} and Proposition~\ref{prop:klein}.
\item For order five with \((1,25)\) and \(S=35+\epsilon\), \(0\le\epsilon\le1\), impose Lemma~\ref{lem:altface}. For each remaining pair \((r,s)\),
\(s\le\binom{d+1}2,\ d=\binom{\lfloor r/2\rfloor}2+\epsilon\), and \(s=1\) gives \(r\le20\). At \(R=25\), \(r<s^2\). Every group of remaining crossed length at most two costs at least \(13-\mathbf{1}_{2=0}\) ordinary ranks outside it and \(X_0\).
At \(\epsilon=0\), \(s=6\) requires \(r\ge8\). A piece with \(s=2\) and \(R-r\le13\) has \(r\in\{18,20\}\). All \(r\) are even in characteristic two, as are the ordinary ranks of pieces with \(s=2\) in every characteristic. If \(R=25\) in characteristic two then \(4\mid r\). At \(R=26\) exclude characteristic two and require \(4r-10s=0,\ (r-2s)^2=r,\ (r_i-2s_i)(r_j-2s_j)=0\) for distinct remaining terms.
\item In odd characteristic when \(R=25\) exclude a term \((18,4)\) by Theorem~\ref{pr:odd}.
\end{enumerate}
\end{lemma}
\begin{proof}
All restrictions are the cited statements and rank subadditivity. For a group \(G\), \(\dim\ker(I-\sum_G X_i)\ge N^2-a'=a-e_r\). Equality of the whole rank sum makes its rank exactly \(a\). On the saturated alternating face the two collective spaces of the complement of the flip coincide with \(\im J\), so the projection argument of Lemma~\ref{lem:altface} also applies in order four.
\end{proof}

\begin{proposition}[Computer-verified census]\label{pr:census}
At order four the first surviving costs and all profiles there are those in Table~\ref{tab:four}. At order five, using only the tests of Lemma~\ref{lem:constraints} and the earlier residual floors, exactly 45 intermediate profiles remain through cost $81/4$.
\end{proposition}
\begin{proof}
Generate multisets of admissible rank pairs in a fixed order, retaining the lexicographically smaller orientation under simultaneous exchange. Both rank totals must reach \(N^2\), strengthened separately for each rank-one term as in Lemma~\ref{lem:constraints}. For reachability with remaining pairs use the unbounded-knapsack recurrence for the minimum integer price to cover deficits \(x,y\). Omit the next pair or take it and recurse with the same pair available and deficits \((\max(0,x-r),\max(0,y-s))\). Zero deficits have price zero. An empty alphabet with a positive deficit has infinite price. The price used to prune is \(\lfloor10^6\sqrt{rs}\rfloor\), so pruning is conservative. Check proper subsets in both orientations. Exact cost comparison collects square-free radicals. Unequal signatures give unequal numbers by linear independence of square-free radicals over \(\mathbb Q\) (use the sign characters of the multiquadratic field). Successive integer square-root enclosures determine their order, including equality at the threshold.

At order four the search extends through the indicated attainable cost. For primes \(p\ge17\), \(|s-r|\le15\). The zero-excess trace tests therefore reduce to integer equality. At excess one the possible factors of \(d(d-1)\) have absolute value at most 16. The other characteristic tests distinguish only two and three. At order five the cutoff is \(81/4\). The field-independent tests leave 986 multisets. Check characteristic zero and all 114 primes up to 625. Indeed rank differences have absolute value at most 24, and individual binomials and their differences have absolute value at most 300. On the trace face \(r\le25,\ 1\le s\le10\), hence \(|r-2s|\le23\). Products, squares less a rank, and \(4r-10s\) have absolute value at most 625. Thus all integer vanishing tests at larger primes have their characteristic-zero truth values.

In the first pass we use the floors through length four and exclude a residual below six at length five. We apply the rank-eighteen exclusion only in odd characteristic. This deliberately retains the intermediate list for independent verification. The subsequent tests are applied in Section~\ref{sec:finalcensus}.
Before imposing that odd-characteristic test the only rows at or below twenty occur in characteristic seven. Their common coarse profile is \(((3,3),(4,18),(18,4))\), of cost \(3+12\sqrt2\). The first block can also be \((1,1)+(2,2)\) or three copies of \((1,1)\). Both rank sums are 25, so the images on each cut are direct and these regroupings preserve both ranks. For example, traces of the projections require \(18=4\) in \(K\), while their second coefficients differ by \(\binom{18}2-\binom42=147\). Odd characteristic leaves seven as the only possibility. Theorem~\ref{pr:odd} excludes all three. For an arbitrary characteristic-seven field one may extend to its own algebraic closure. Equivalently these projection equations, with rank specified by minors and a nonvanishing minor inverted, define finitely many affine schemes of finite type over \(\F_7\). Existence over any extension implies existence over \(\overline{\F}_7\) by the Nullstellensatz.
\end{proof}

\begin{table}[htbp]\centering
\caption{Order four, up to simultaneous cut exchange.}\label{tab:four}
\begin{tabular}{lll}\toprule
Characteristic&Profiles at the first cost&Cost\\\midrule
2&\((1,4),(5,12),(16,1)\)&\(6+2\sqrt{15}\)\\
3&\((1,16),(15,6)\)&\(4+3\sqrt{10}\)\\
other&\((1,16),(8,3),(8,3)\) or \((1,16),(16,6)\)&\(4+4\sqrt6\)\\\bottomrule
\end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{th:four}]
In odd characteristic the pair \(F_4,I-F_4\) attains the tabulated order-four cost since the crossed residual is \(I-\Omega_4\Omega_4^\top\). In characteristic two take the flip, \(b b^\top\) with \(b=e_0\otimes e_1-e_1\otimes e_0\), and their complement. The ordinary residual has five independent edge columns, and the crossed residual has rank \(10+\rk A(K_4-e)=12\). This attains \(6+2\sqrt{15}\). For a rejected order-four profile consider \(((1,16),(4,1),(11,3))\). Both rank totals reach sixteen, but the last term has residual rank at most five and ordinary rank eleven, contrary to Lemma~\ref{lem:extremal-4} in every characteristic. Squaring positive sides twice gives \(676<960\) for the first comparison in \(4+3\sqrt{10}<6+2\sqrt{15}<4+4\sqrt6\). The second reduces to \(96<100\).

\end{proof}
\section{Completing the order-five census}\label{sec:finalcensus}
\subsection{The common alternating side}\label{surf:s6}

Use physical line numbers in \texttt{survivors.tsv}, with the header on line 1. We may exchange cuts by partial transpose. If the ordinary sum of ranks is 25, juxtaposing minimal factorizations gives $P Q=I$ through dimension 25, hence $Q P=I$. All pieces are mutually annihilating idempotents of the stated ordinary ranks. Theorems~\ref{th:proj15} and~\ref{pr:odd} therefore apply whenever their corresponding ranks occur.

For the other rows orient the cuts to give a term $(1,25)$ and a remaining crossed sum $10+\epsilon$, $\epsilon\in\{0,1\}$. In the crossed cut this term is one crossed slice whose residual has rank at most 11. By Lemma~\ref{lem:pencils}, a non-flip one-slice term has residual at least 15. Normalize the term by product similarity in this cut. Undoing partial transpose changes the second physical basis to its inverse transpose and preserves all ranks. Write
\[
 X_0=J,\quad J(Z)=I_5\operatorname{tr}Z,\qquad
 \sum_{i>0}\tau X_i=I-F=D D^t
\]
where $D$ has the ten columns $e_i\otimes e_j-e_j\otimes e_i$ for $i<j$. The latter product has rank ten by its upper-pair minor, even in characteristic two. In a juxtaposed minimal factorization of the remaining crossed terms, both collective supports have dimension at least ten, and their sum is at most $20+\epsilon$ by Sylvester. By transposing if necessary we can take the column space to be the alternating matrices, and the rows to have at most $\epsilon$ dimensions modulo alternation. At $\epsilon=0$ we have $\tau X_i=D H_i D^t$ with $H_i$ complementary idempotents on ten coordinates. Indeed $D$ has a coordinate left inverse and the summed ranks are ten.

\subsection{A quotient obstruction in every characteristic}\label{surf:s7}

Let $Z=X_i F=\sum_{\nu=1}^7 A_\nu\otimes B_\nu$ have rank six, where the $A_\nu$ are independent alternating matrices and $\mathcal B=\langle B_\nu\rangle$ has dimension seven, at most one modulo alternation. Factor $Z=P Q$ minimally. For $x,y$ put $L_x=(x^t\otimes I)P,\ R_y=Q(y\otimes I)$. Then
\[
 L_x R_y=\sum_\nu(x^t A_\nu y)B_\nu=-L_y R_x,\qquad L_x R_x=0.
\]
The diagonal vanishes by alternation itself. The space $\mathcal M_x=\{L_xR_y:y\in k^5\}$ has dimension equal to the contraction rank of $\mathcal A=\langle A_\nu\rangle$ at $x$.

For any space of alternating matrices of generic contraction rank $d$, its dimension is at most $d+\binom d2$. At a general $x$ the kernel of evaluation consists of matrices supported on $E=\mathcal A x$. Indeed for $A x=0$ use the coefficient of $t$ in the $(d+1)$-minors at $x+ty$ with $d$ independent pivot columns and the column $tAy$. Thus $Ay\in E$ for all $y$, and alternation confines both supports to $E$. In our case $d\ge4$ and $d\le4$ by $x^\perp$.

For general $x$, the two supports of $\mathcal M_x$ lie in $\operatorname{im} L_x$ and $\operatorname{im} R_x^t$ respectively. Their containing spaces have dimensions summing to at most six by $L_x R_x=0$. At least three independent alternating matrices lie in $\mathcal M_x$ and have both supports in the intersection. Therefore the containing spaces coincide in a three-space $E_x$, and
\[
          \Lambda^2 E_x\subset\mathcal M_x\subset E_x\otimes E_x.
\]
Here exterior squares are embedded by differences, without a scalar normalization.

Pass to the quotient of tensors by alternating tensors, the symmetric algebra in degree two. In coordinates the map sends a matrix $C$ to the polynomial $z^t C z$ and its kernel consists exactly of alternating matrices in every characteristic. Each $\mathcal M_x$ maps onto the same line $k q$. There is a least variable space $U$ for $q$ and $U\subset E_x$ for all general $x$. Indeed $\operatorname{Sym}^2 E\cap\operatorname{Sym}^2 E'=\operatorname{Sym}^2(E\cap E')$ inside the polynomial space, by a basis adapted to the intersection and the two complements. Take finite intersections until dimension stabilizes.

A fixed lift $T\in U\otimes U$ of $q$ belongs to every general $\mathcal M_x$, by subtracting an alternating tensor in $\Lambda^2 E_x$. The general $\mathcal M_x$ span $\mathcal B$ by independence of the $A_\nu$. Thus $\sum_x\Lambda^2 E_x$ has dimension six. If $\dim U=3$ this dimension is three. If $\dim U=2$ it is $1+2\dim\langle E_x/U\rangle$ by splitting off $U$, which is odd. If $U=k u$, project both factors modulo $U$. The lift disappears and the image of each $\mathcal M_x$ is a line. The projected alternating span has dimension at least $6-4=2$ since the kernel on exterior squares is $u\wedge k^5$. Applying two independent coordinate functionals on that projected span to the tensor produces two independent alternating combinations of the $A_\nu$ whose general contraction rank is at most one. This violates $d+\binom d2$ at $d=1$.

This proves the exclusion for every field. It includes both exceptional characteristic-two rows 32 and 33 directly after orienting them. No enumeration of alternative profiles at the same radical price is necessary.

\subsection{Partial trace and realignment in characteristic three}\label{surf:s8}

Here $\epsilon=0$. Write $X$ for the $(15,3)$ piece. The remaining piece has ranks $(10,7)$. Work with matrices $Z=(Z_{ij})$ identified with tensors by row and column indices. We have
\[
 X(Z)=\sum_{i=1}^3 A_i Z^t B_i^t,\qquad
 H=\sum_i A_i B_i,\qquad M=I_{25}-J.
\]
Both triples are alternating. Since $D^tD=2I$ and $H_i$ in Section~\ref{surf:s6} is a projection, $\tau X$ acts by 2 on its image. Its minimal factors are $\operatorname{vec}(A_i)$ and $\operatorname{vec}(B_i^t)^t$, so $\operatorname{tr}(B_i A_j)=2\delta_{ij}$, with this sign. In characteristic three $M^2=I_{25}$ since $J^2=5J$. Rank saturation $15+10=25$ applied after multiplication by $M^{-1}$ gives $XM^{-1}X=X$. Now $X(I_5)=-H$ and $\operatorname{tr}X(Z)=-\operatorname{tr}(HZ)$. Consequently
\begin{equation}\label{surf:e9}
 X^2-X=D_H,\qquad D_H(Z)=H\operatorname{tr}(HZ).
\end{equation}
Partial trace on the second physical factor of $X^2$ is $2H$ by \eqref{surf:e1}, of $X$ is $H$, and of $D_H$ is $H^2$. Thus $H^2=H$ and $\operatorname{tr}H=6=0$, so $H$ has rank zero or three.

Define $\mathcal R(Y)(Z)_{ik}=\sum_{jl} Y_{ij,kl} Z_{jl}$. In these conventions $\mathcal R(X)=-X$ by alternation of the $B_i$, and $\mathcal R(D_H)(Z)=HZH=:C(Z)$. By \eqref{surf:e9}, $\operatorname{rk}(X-C)\le9$ since $\mathcal R(X^2)$ is a sum of nine rank-one terms. Thus $H\ne0$. Conjugate matrices $Z$ by a common $G$ to make $H=\operatorname{diag}(I_3,0)$, transforming $A_i$ by $G A_i G^t$ and $B_i$ by $G^{-t}B_i G^{-1}$. These preserve alternation. For the nondegenerate pairing $\operatorname{tr}(ZW)$, both $X$ and $C$ are self-adjoint by transposition and cyclicity. Their row and column intersections have equal dimension $b$. Concatenate minimal factorizations with a minus sign on the second one. Sylvester gives
\[
       9\ge\operatorname{rk}(X-C)\ge2(15+9-b)-(15+9),\qquad b\ge8 .
\]

Equation \eqref{surf:e9} at $I_5$ gives $X(H)=H$. Self-adjointness yields $D_H X=D_H$, so $X-I-D_H$ vanishes on $\operatorname{im}X$. Its restriction $R$ to the upper $3\times3$ corner $\operatorname{im}C$ has rank at most one. For corner vectors $u,v$, alternation gives $X(uv^t)u=0$ and $v^t X(uv^t)=0$. Hence
\[
 R(uv^t)u=-2(v^tu)u,\qquad v^t R(uv^t)=-2(v^tu)v^t.
\]
In particular $R\ne0$. Write $R(Z)=\ell(Z)G_0$. Every nonzero $u$ admits a $v$ with $v^t u\ne0$ and conversely. Thus $G_0$ maps every upper vector and covector to a nonzero multiple of itself. Its mixed blocks vanish and its upper block is a nonzero scalar by evaluating on basis vectors and their sums. Normalize it to $I_3$, giving $\ell(Z)=-2\operatorname{tr}Z$ by the displayed identities and linearity.

For corner input the upper block of $X$ is therefore $Z-I_3\operatorname{tr}Z$ and both mixed outputs vanish. The crossed rank of this upper block is three, since its partial transpose is $I-F_3$. Thus each triple of upper blocks is independent. Flattening the zero mixed outputs on that same cut gives the lower-left blocks of the opposite triple zero in turn, since each mixed expression is a sum of three products with independent upper factors. Alternation kills the transposed blocks too. The corner is invariant. There $X=I-D_H$, $D_H^2=0$ and $D_H\ne0$. This gives $X^2-X=-D_H$, contrary to \eqref{surf:e9} in characteristic three.

\subsection{Exterior pairings and three alternating slices}\label{surf:s9}

Here are short proofs of the remaining two rules, in the orientation of Section~\ref{surf:s6}.

\emph{The $(16,1)$ piece.} Its ten-coordinate projection is $u v^t$ with $v^t u=1$. Let $U,V$ be the alternating matrices given by $Du,Dv$. The piece is $Y=(U\otimes V^t)F$, so both local ranks are four. In the five rows using this rule the other ordinary ranks beyond $J,Y$ sum to 14. Consequently $r(I-Y)\le15$. By the stable-image one-slice bound of Lemma~\ref{lem:pencils}, ten fixed dimensions force stable dimension four and the flip on that stable square. In particular $U V^t$ is identity on $\operatorname{im}U$. Change dual bases to make $U$ two standard alternating blocks of size two and a zero direction. The upper four-square of $V^t$ must be the inverse of that of $U$. The natural exterior pairing $\sum_{i<j} U_{ij} V_{ij}=v^t u$ is then $1+1=2$, contradicting 1 in every characteristic. This computation uses the two upper-pair coordinates and involves no division by two.

\emph{Three alternating slices, including grouping.} On the saturated face a piece of ranks $(9,7)$ leaves, in addition to $J$, a sum $X$ of crossed rank exactly three with both triples alternating. Exactness follows from the rank-ten sum. Suppose $Y=I-J-X$ has rank nine and write its minimal column and row factors as $C_j,D_j$. With $C_x=[C_j^t x]$ and $D_w=[D_j w]$, contraction gives, absorbing the transpose of each alternating partner into $B_i$,
\[
 D_w C_x^t=x w^t-w x^t-\sum_{i=1}^3(x^t A_i w) B_i.
\]
At $w=x$ the product is zero, so at least one of the two matrices has generic rank at most four, hence rank at most four everywhere. Transpose this displayed identity and interchange $x,w$ if necessary, which preserves its form. For any nonzero $x$ take $0\ne u\in\ker C_x^t$. Restricting $w$ to $u^\perp$ gives $x^tu=0$ since a four-space cannot lie in the span of three $B_i u$. Thus
\begin{equation}\label{surf:e10}
                   x u^t=\sum_i(B_i u)(A_i^t x)^t.
\end{equation}
If the three $A_i^t x$ are generically independent, the $B_i u$ then span $k x$. The incidence of such $([x],[u])$ dominates the first $\mathbb P^4$ and has point fibers over its second image. Hence for general $u$ the $B$-contraction has rank at most one, impossible by Section~\ref{surf:s7}.

Otherwise every $x$ is killed by some nonzero member of the alternating net. If any member has rank four, these members sweep a union of projective kernels of dimension at most two. The rank-two members have parameter dimension at most one, so their projective kernels sweep dimension at most three. This cannot cover $\mathbb P^4$. Thus every nonzero member has rank two. The linear Pl\"ucker argument in Section~\ref{surf:s1} puts the supports either in a three-space or through one line, in the latter case spanning at most four dimensions for a net. There is a common radical vector $x\ne0$, contrary to \eqref{surf:e10}. This proves the exclusion both for a single remaining triple and for the grouping on line 31.

\subsection{Exhaustion}
\begin{proof}[Conclusion of the lower bound in Theorem~\ref{th:fivecost}]
Apply the exclusions to the intermediate profiles of Proposition~\ref{pr:census}. The table uses physical lines, including a one-line header. Each test is applied to the actual rank pairs, allowing cut exchange. The two projection tests require ordinary sum 25. For the grouped alternating case the required ranks are additive on the saturated cut.
\begin{center}\small
\begin{tabular}{llr}\toprule
Obstruction & Lines of \texttt{survivors.tsv} & Count\\\midrule
Partial trace in characteristic three & 2 & 1\\
Three alternating slices & 3, 31 & 2\\
Exterior pairing $(16,1)$ & 8, 9, 23, 25, 26 & 5\\
Quotient $(6,7)$ & 4, 10, 11, 14--16, 32, 33 & 8\\
Projection $(15,3)$ & 12, 13, 24, 27--30, 42--45 & 11\\
Projection $(18,4)$ & 5--7, 17--22, 34--41, 46 & 18\\\midrule
Total & 2--46 & 45\\\bottomrule
\end{tabular}
\end{center}
The six sets partition the table. The first test disposes of the only characteristic admitted on its line. The others cover every characteristic admitted on their lines. Finiteness of bounded-cost profiles now gives the strict inequality.
\end{proof}

\subsection{An upper witness and the edge partitions}
For $e=ij$ let $b_e=e_i\otimes e_j-e_j\otimes e_i$ and put $M_G=\sum_{e\in G} b_e b_e^\top$. Then $I=F_5+M_{K_5}$. By the edge formula of Proposition~\ref{prop:klein}, the pair for $M_G$ is $(|G|,2|G|+\rk A(G))$. In characteristic three choose $G=K_5-01$. The endpoints have equal rows and the three other rows sum to twice that common row. Two of these three rows and the common row are independent, so $\rk A(G)=3$. The flip, the one edge and $G$ have pairs $(25,1),(1,4),(9,21)$, proving the upper bound $7+3\sqrt{21}$.

For comparison, all $\operatorname{Bell}(10)=115975$ partitions of the ten edges are covered by the recurrence $L(\varnothing)=0$ and
\[
 L(S)=\min_{\min S\in G\subseteq S}
 \left(\sqrt{|G|(2|G|+\rk A(G))}+L(S\setminus G)\right).
\]
The block containing the first edge is unique. The finite check reconstructs witnesses using integer square-root floors at scale $10^9$. Independently it collects the square-free radical signatures of every partition, counts their multiplicities and separates the minimum from all distinct signatures by enclosures at scale $10^{16}$. These comparisons concern the edge construction alone.
\begin{center}\small
\begin{tabular}{lll}\toprule
Field & Blocks after the flip & Cost including the flip\\\midrule
$\F_2$ & $(3,8),(7,16)$ & $5+2\sqrt6+4\sqrt7$\\
$\F_3$ & $(1,4),(9,21)$ & $7+3\sqrt{21}$\\
$\mathbb Q,\F_5,\F_7$ & $(10,25)$ & $5+5\sqrt{10}$\\\bottomrule
\end{tabular}
\end{center}

\section{Cost in arbitrary dimension}\label{sec:cost}
\subsection{Two successive flags}
Work over $k=\Kbar$. For $n>p\ge2$ the evaluation $w\mapsto[A_1w\ \cdots\ A_pw]$ either has a kernel or meets the rank-deficient locus, of codimension $n-p+1\le n-1$ in projective matrix space. Enlarge the image at this vector to a $(p-1)$-space. Lemma~\ref{lem:flag} gives
\[
 f_n(p)\ge n-p+1+g_{n-1,n-p+1}(p)
          \ge 2n-2p+1+f_{n-p}(p).
\]
Indeed, after exchanging factors the next matrices have size $(n-1)\times p$, with rank-drop codimension $n-p$ equal to the projective parameter dimension. At $n=p$, $f_p(p)\ge1$ since $s(I)=p^2$. Writing $N=ap+r$, $0\le r<p$, the recurrence gives at least $ap(a-1)+a(2r+1)$. Subtracting $N(N-p+1)/p$ leaves $r(p-1-r)/p\ge0$. This proof applies after any scalar extension and gives the asserted exact bound.

\subsection{A finite cutoff}
Put $m=\sum\min(r_i,s_i)$. Grouping by the smaller cut and using Proposition~\ref{pr:chow} gives $m\ge m_0=2N-2$. At $t=N/2$, put $p=\sum_{r_i>t^2s_i}s_i$, and write $C=m+E+E^*$ where $E$ sums $\sqrt{r_i s_i}-s_i$ for $r_i>s_i$ and the star interchanges ranks. For $r\ge s$ the increment is $(r-s)/(1+\sqrt{r/s})$. Above the cutoff it is at least $(t-1)s$. Below the cutoff the ordinary ranks sum to at least $f_N(p)$. Thus
\[
 E\ge
 \begin{cases}
 (N^2-m)/(1+t)&p=0,\\
 z-1+(N^2-z(z+1)/2-m+1)/(1+t)&p=1,\\
 (t-1)p+(N(N-p+1)/p-m+p)/(1+t)&p=2,3,\\
 4(t-1)&p\ge4.
 \end{cases}
\]
For $p=1$ the unique exceptional rank is $z^2$ and the stable image dimension in Lemma~\ref{lem:pencils} is at most $z$. This line is concave in $t\le z\le N$. Both endpoints give at least the $p=0$ line, since the difference times $1+t$ is $(z-1)(t-z/2)$. In the sum of the two bounds and $m$ the coefficient of $m$ is positive. Substitute $m_0$. Subtracting the $p=2$ line from the lines for $0,3,\ge4$ and multiplying by $N+2$ gives respectively $N,N(N-2)/6,5N-12$.
Hence $C\ge m_0+2E_2=6N-20+44/(N+2)$, where $E_2$ denotes the second-rank bound at $m_0$. Its difference from $5N-10$ is $((N-4)^2+8)/(N+2)>0$.

\subsection{A short harmonic bound on the border}
Compress one physical factor to width $h$ with a constant section and retraction. The compressed sum specializes to an identity of rank $Nh$. Each generic summand has rank at most $\min(r_i,h^2s_i)$ by Lemma~\ref{lem:flag}. The same holds with cuts exchanged.
Weight both inequalities by $1/3$ at $h=1$ and $h^{-2}$ otherwise. With $x_i=\max(\sqrt{r_i/s_i},\sqrt{s_i/r_i})$, this gives
\[
 2N(H_N-2/3)\le\sum_i\sqrt{r_i s_i}\,S(x_i),\quad
 S(x)=\frac{2}{3x}+\sum_{h=2}^N\frac{\min(x,h^2/x)+1/x}{h^2}.
\]
Telescoping $h^{-2}<(h-1/2)^{-1}-(h+1/2)^{-1}$ bounds the tail after $m$ by $1/(m+1/2)$ and the sum from two by $1/4+1/9+2/7=163/252$.
On $[1,2]$ use $S(x)<2/(3x)+(163/252)(x+1/x)$.
On $[m,m+1]$, $m\ge2$, split at $m$ to get $S(x)<(m+1/3)/x+x/(m+1/2)$.
Both majorants are convex and below two at their endpoints, the latter by $(m-1)/(3x(2m+1))$ there. This proves $\underline D_K(N)>N(H_N-2/3)$.

\subsection{Higher-dimensional incidence and positivity}
Let $G=\Gr(k,V^*)\times\Gr(l,W)$ with tautological bundles $S,T$ of ranks $k,l$, and $E=S^\vee\otimes T$. For a geometric length pair $(p,q)$,
\begin{equation}\label{eq:highchow}
 c_{kl}(S^\vee\otimes T^\vee)^p c_d(-E)=0\quad(d>q-kl,\ d\ge0)
 \quad\text{in }A^*(G).
\end{equation}
Indeed, use the perturbation and flat closure of Proposition~\ref{pr:chow}. Each new incidence $SA_iT=0$ has $kl$ scalar conditions with surjective evaluation of the parameters, so the expected class is the indicated power of the top Chern class. Over the affine bundle of splittings the factors $Q\iota$ inject $E$ as a direct summand of the trivial rank-$q$ bundle wherever the compressed sum is invertible. This open contains the special fiber. The generic quotient has rank $q-kl$ and total Chern class $c(-E)$, or the open generic incidence is empty if $q<kl$. Specialization, affine-bundle invariance and pushforward give \eqref{eq:highchow}.

Take $p$ even and positive, $l=k$, $n=(p+1)k$ in place of $N$, $d=pk^2$. The degree $I$ of the product in \eqref{eq:highchow} is an integer independent of the field by the integral Schubert basis \cite[Ch.~14]{Fulton}. Compute it over $\C$ with roots $x,y$ of the dual tautological bundles. Writing $\Delta$ for the Vandermonde, the Grassmannian coefficient formula gives
\[
 I=\frac1{(k!)^2}\operatorname*{Res}_{x,y=0}
 \frac{\Delta(x)^2\Delta(y)^2\prod_{i,j}(x_i+y_j)^p}
 {\prod_i(x_i y_i)^n\prod_{i,j}(1+x_i-y_j)}\,d^kx\,d^ky .
\]
Indeed the symmetrized Vandermonde coefficient on one Grassmannian extracts the rectangular Schur coefficient by the alternant determinant, with sign $(-1)^{\binom k2}$, which cancels on the product. Total degree selects precisely $c_d(-E)$. For distinct small $y_j$, the degree difference in each $x_i$ is $2(k-1)+pk-n-k=-2$. Moving the contours to infinity leaves only $x_i=y_j-1$. Repeated choices vanish and the $k!$ permutations contribute equally. Cross differences cancel one Vandermonde square, giving
\[
 I=\frac{(-1)^{k+\binom k2}}{k!}\operatorname*{Res}_{y=0}
 \frac{\Delta(y)^2\prod_{i,j}(y_i+y_j-1)^p}{\prod_i y_i^n(y_i-1)^n}\,d^ky.
\]
Substitute $y_i=-w_i/(1-w_i)$. Each exponent of $1-w_i$ is $2n-2(k-1)-2pk-2=0$. Collecting signs and monomials yields
\[
 I=\frac1{k!}\operatorname{CT}_w\prod_{a\ne b}(1-w_a/w_b)
 \prod_{a,b}\big((w_aw_b)^{1/2}-(w_aw_b)^{-1/2}\big)^p .
\]
The even powers are Laurent polynomials. On the unit torus the first product is the squared absolute Vandermonde. The constant term is its normalized angular integral against the second product, equivalently the Weyl formula for Haar measure on $U(k)$. Hence
\[
 (-1)^{pk^2/2}I=4^{pk^2/2}\int_{U(k)}
 \prod_{a,b}\sin^p((\theta_a+\theta_b)/2)\,d\mu>0 .
\]
The eigenangles avoid all vanishing factors on a dense open set. Thus the class has nonzero degree over every field, including when the characteristic divides $I$. It forces $q\ge(p+1)k^2$.
For general $p\ge1$ pad to $2\lceil p/2\rceil$ slices and restrict both physical factors to order $p_+ k$ with $k=\lfloor N/p_+\rfloor$. This proves the claimed border floor, trivially so for $k=0$.

\subsection{Integrating both orientations}
Write $x_i=\sqrt{r_i/s_i}$, $P(t)=\sum_{x_i>t}s_i$ and $Q(t)=\sum_{x_i\le t}r_i$. For either kind of profile, $(P,Q)$ is a length pair of the same kind. For $T>1$, integrate $tP+Q/t$ and its cut exchange against $dt/t$ from $1$ to $T$. After division by $\sqrt{r_i s_i}$ each term contributes, with $x=\max(x_i,1/x_i)$,
\[
 \begin{cases}
 2-(x+1/x)/T&1\le x\le T,\\
 (T-1/T)/x&x\ge T .
 \end{cases}
\]
This follows by splitting the integral at $x$. Both quantities are strictly below two, so any shared pointwise lower bound integrates to a strict lower bound on $C$.

For exact sums take $T=2N/7$ and $N\ge4$. We have $tP+Q/t\ge 2N-N/t$.
For $2\le P<N$ apply the flag floor and $tP+N^2/(tP)\ge2N$.
For $P=0$ use $Q\ge N^2$, and for $P\ge N$ use $t+1/t\ge2$.
For $P=1$ use $Q\ge\binom N2$ and observe that $2t^2-4Nt+N^2+N$ decreases to $N^2/49+N$ at the endpoint. Integration gives $2N\ln(2N/7)-N+7/2$.

For border profiles take $T=N$. The floor with $p=P$ gives $Q\ge N^2/(P+2)-2N$ by expanding $(N-r)^2/p_+$ with $r=N\bmod p_+$. This remains true for $p_+>N$ and for $P=0$ by the identity rank. Therefore
\[
 tP+Q/t\ge 2N-2N/t-2t,\qquad
 \underline D_K(N)>2N\ln N-4N+4.
\]
The latter exceeds the harmonic expression from $N=47$ onward. Indeed $2\ln47-4+4/47-H_{47}+2/3>0$ by the first 100 terms of $\ln47=2\sum_{j\ge0}(23/24)^{2j+1}/(2j+1)$.
The normalized difference increases since $\ln(1+1/N)>1/(N+1)$ and $N>4$.

\subsection{The stronger estimate under small rank excess}
\begin{lemma}[Block isolation]\label{lem:isolate}
Let \(M=\sum_{a=1}^t C_a\otimes D_a\) have rank \(R_0\). If every contraction \((u^\top\otimes I)X(v\otimes I)\) has rank at most \(s\) and \(\rk(M-X)\le e\), then for every positive integer \(h\)
\[
hR_0\le Nt\{e+s h^2+h(h-1)\}.
\]
\end{lemma}
\begin{proof}
After choosing \(j\) pairs \(x_i,y_i\), require \(x^\top C_a y_i=x_i^\top C_a y=0\) for each earlier pair and all \(a\). The two restrictions lose at most \(2jtN\) ranks after tensoring. The resulting blocks span a space of dimension at most \(t\). If their largest rank is \(b\), their collective image lies in a space of dimension at most \(tb\), giving restricted rank at most \(Ntb\). Choose a block of rank at least \((R_0-2jtN)/(Nt)\). A zero pair suffices if the right side is nonpositive. Stack the \(h\) pairs. The contracted \(M\) is block diagonal, so its rank is at least \(hR_0/(Nt)-h(h-1)\). The corresponding contraction of \(X\) has rank at most \(s h^2\), and their difference has rank at most \(e\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:excess}]
Exchange cuts so \(e=e_r\). By Lemma~\ref{lem:trace} the rank defect of each \(X_i\) is at most \(e\). If \(X_iF=\sum_{a=1}^s A_a\otimes B_a\), then \(M=X_i^2=\sum_{a,b} A_aB_b\otimes B_aA_b\), and every contracted block of \(X_i\) has rank at most \(s=s_i\). Also \(r=r_i\le e+\rk M\). If \(e<s+2\), taking \(h=1\) in Lemma~\ref{lem:isolate} gives \(r\le6Ns^3\). Thus \(\sqrt{rs}\ge6^{-1/6}N^{-1/6}r^{2/3}\ge6^{-1/6}N^{-5/6}r\). Otherwise put \(h=\lceil\sqrt{e/(s+2)}\rceil\). Then \(e/h+(s+2)h\le3\sqrt{e(s+2)}\). Since \(e\le N^2\), this gives \(r\le7Ns^{5/2}\sqrt{1+e}\) and \(\sqrt{rs}\ge7^{-1/5}N^{-4/5}(1+e)^{-1/10}r\). Both constants exceed \(1/2\). Sum over pieces using \(R\ge N^2\).

More locally take \(J=\{i:\rk(X_i^2-X_i)\le N^{2-\varepsilon}\}\) with \(0<\varepsilon\le2\). The same proof replaces \(e\) by the individual defect and gives \(\sum_J r_i\le2N^{1-\gamma}\sum_J\sqrt{r_i s_i}\), where \(\gamma=\min(1/6,\varepsilon/10)\). Thus a total cost \(N^{1+o(1)}\) gives \(\sum_J r_i\le N^{2-\gamma+o(1)}\).
\end{proof}

For comparison, if \(X_i=q_i(X_i^2)\) with \(\deg q_i\le h\), then \(\OSR(X_i)\le\sum_{j=0}^h s_i^{2j}\). In characteristic zero take the finitely generated subfield of the coefficients, including the chosen factorizations, and embed it into \(\C\) by a transcendence basis and algebraic extension. Flattening ranks are unchanged. Vectorizing the four indices of \(X_i\) gives a four-party pure state after normalization. For each of its three two-versus-two partitions the reduced density matrix is the corresponding flattening times its Hermitian adjoint, up to scale. Its rank is therefore the flattening rank. These are precisely \(r_i,s_i,\OSR(X_i)\) up to index permutations. The matrix rank inequality formulated by Cadney, Huber, Linden and Winter and proved by Song, Chen, Sun and Hu gives \(r_i\le s_i\OSR(X_i)\) \cite{CHLW,SCSH2023}.

\section{All-characteristic bounds in border order four and exact orders six and seven}\label{sec:orders67}

\subsection{Projection monotonicity and three-slice idempotents}

\begin{proposition}[Three-slice idempotent projection cap]\label{th:projN}
Let $K$ be any field, $N\ge 6$, and $X\in\End(K^N\otimes K^N)$ satisfy $X^2=X$ and $s(X)\le 3$. Then
\[
 \rk(I_{N^2}-X)\ge N+9, \qquad\text{equivalently}\qquad r(X)\le N^2-N-9.
\]
In particular, over every field $K$, $r(X)\le 21$ at $N=6$ and $r(X)\le 33$ at $N=7$.
\end{proposition}
\begin{proof}
Pass to $k=\Kbar$ and write $X=(\sum_{i=1}^3 A_i\otimes B_i)F_N$. Suppose for contradiction $\rk(I_{N^2}-X)\le N+8$. Define the $N\times 3$ and $3\times N$ evaluation pencils $A_y=[A_1 y\ \ A_2 y\ \ A_3 y]$ ($y\in k^N$), $R_z=[z B_1; z B_2; z B_3]$ ($z\in (k^N)^*$), $B_x=[B_1 x\ \ B_2 x\ \ B_3 x]$, and $L_w=[w A_1; w A_2; w A_3]$, and put $\mathcal P=\Span\{A_y R_z : y\in k^N,\, z\in (k^N)^*\}\subset\End(k^N)$. Because $X=X^2=\sum_{i,j=1}^3(A_i B_j)\otimes(B_i A_j)$, the operator Schmidt rank of $X$ satisfies $\dim\mathcal P=\rk(\sum_{i=1}^3 A_i\otimes B_i^\top)\le 9$.

\emph{Step 1.} Every nonzero evaluation in all four roles has rank at least $2$. Indeed, if $0\neq y\in k^N$ has $\rk(A_y)\le 1$, choose a line $L\subset k^N$ containing $\im(A_y)$ and splittings $k^N=L\oplus W_1=k y\oplus W_2$ ($\dim W_1=\dim W_2=N-1$). Since $X(k^N\otimes ky)\subset L\otimes k^N$, compressing $I_{N^2}-X$ to $W_1\otimes k^N$ and projecting along $L$ makes $I_{N^2}-X$ block upper triangular with diagonal blocks $I_{N-1}$ and $I_{(N-1)^2}-\bar X$, where $\bar X$ has at most $3$ crossed slices on $(N-1)\times(N-1)$. By monotonicity and Proposition~\ref{pr:scroll} ($N-1\ge 5$), $\rk(I_{(N-1)^2}-\bar X)\ge f_{N-1}^{(k)}(3)\ge f_5^{(k)}(3)=10$, giving $\rk(I_{N^2}-X)\ge (N-1)+10=N+9$, contradiction. Swapping factors and transposing extends this to $R_z,B_x,L_w$.

\emph{Step 2.} Because $\rk(A_y)\ge 2$ for every $y\neq 0$, $[y]\mapsto [A_y]$ embeds $\PP^{N-1}$ into $\PP(M_{N\times 3}(k))=\PP^{3N-1}$. The determinantal locus $\{\rk M\le 2\}$ has codimension $(N-2)(3-2)=N-2<N-1$, so $\PP^{N-1}$ meets it in some $[y]$ with $\rk(A_y)=2$.

\emph{Step 3.} Let $U=\im(A_y)$ ($\dim U=2$), so $\dim U^\perp=N-2\ge 4$ and $\dim\ker A_y=1$. If $A_y R_z=0$ for $z\neq 0$, then $\im(R_z)\subset\ker A_y$ would have dimension $\le 1$, contradicting Step~1. Hence $z\mapsto A_y R_z$ injects into $\mathcal P$, forcing $\dim(A_y R_{(k^N)^*})=N$. If $N\ge 10$, this contradicts $\dim\mathcal P\le 9$. For $6\le N\le 9$, every matrix in $A_y R_{(k^N)^*}$ vanishes on the left against $U^\perp$, so for any nonzero $x\in U^\perp$, left evaluation $M\mapsto x M$ factors through $\mathcal P/(A_y R_{(k^N)^*})$ and therefore $\dim(x\mathcal P)\le 9-N\le 3<N$. Thus there exists $0\neq u\in k^N$ with $(x\mathcal P)u=0$, giving $B_u L_x=0$ since $(x A_y)(R_z u)=0$ for all $y,z$ implies $\sum_{i=1}^3(x A_i y)(z B_i u)=0$. Since $\rk(B_u)\ge 2$, $\im(L_x)\subset\ker(B_u)$ has dimension $\le 1$, contradicting Step~1.
\end{proof}

Notice also that the proof of Lemma~\ref{lem:defect} showing $X^2=X,\,s(X)\le 2\implies r(X)\le 4$ uses only effective local quotient spaces and therefore holds in every dimension $N\ge 2$ and every characteristic (and the weaker bound $r(X)\le 8$ of Lemma~\ref{lem:caps-alt} already suffices for all census pruning below).

\subsection{Sharp DVR border law for one crossed slice and border order four}

For exact decompositions with $s(X)=1$ ($r(X)=uv$), Lemma~\ref{lem:pencils} gives $\rk(I_{N^2}-X)\ge N^2-\binom{\min(u,v)+1}{2}$. One might ask whether border specializations $M(t)=X(t)+Y(t)\in M_{N^2}(R)$ ($R=\Kbar[[t]]$, $M(0)=I_{N^2}$) satisfy $\rk Y(t)\ge N^2-u^2$. When $X(t)$ carries negative powers paired with unequal scales across columns, this fails. Take $N=4$, $A(t)=t^{-1}e_0e_1^\top$, $B(t)=\begin{pmatrix}0&1&0&0\\ t&0&0&0\\ 0&0&1&0\\ 0&0&0&1\end{pmatrix}$, $X(t)=(A(t)\otimes B(t))F_4$, and $M(t)=I_{16}+tE$ with $E_{e_k\otimes e_1,e_0\otimes e_k}=-1$ ($k=2,3$) and $E_{e_1\otimes e_1,e_0\otimes e_0}=-1$. Then $(u,v)=(1,4)$, $M(0)=I_{16}$, and $Y(t)=M(t)-X(t)$ has $4$ independent nullvectors over $\mathbb Q[t]$, hence $\rk Y(t)=12=N^2-uv<15=N^2-u^2$. The true universal DVR law is as follows.

\begin{lemma}[Border $s=1$ residual ranks]\label{lem:border_s1}
Let $M(t)=X(t)+Y(t)$ over $F=\Kbar((t))$ with $M(t)\in M_{N^2}(R)$, $M(0)=I_{N^2}$, and $X(t)=(A(t)\otimes B(t))F_N$ having $\rk_F A=u$, $\rk_F B=v$ ($r(X)=uv$). Over every field $K$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\rk_F Y(t)\ge N^2-uv$.
\item If $N=4$ and $r(X)=12$ \textup{($\{u,v\}=\{3,4\}$)}, then $\rk_F Y(t)\ge 7$.
\end{enumerate}
\end{lemma}
\begin{proof}
\textup{(i)} Let $\overline I_A=(\im_F A(t))\cap R^N$ and $\overline I_B=(\im_F B(t))\cap R^N$ be saturated $R$-summands of ranks $u,v$, with complements $C_A,C_B$ of ranks $N-u,N-v$. Since $X(t)$ vanishes on all rows in $(C_A\otimes R^N)+(R^N\otimes C_B)$, a direct summand of rank $(N-u)N+N(N-v)-(N-u)(N-v)=N^2-uv$, where $Y(t)=M(t)$ specializes at $t=0$ to the identity projection, we obtain $\rk_F Y(t)\ge N^2-uv$.

\textup{(ii)} By swapping tensor factors via $F_4$ if necessary, assume $(u,v)=(3,4)$. Choose $C_A=Rc$ complementing $I_0=(\im_F A(t))\cap R^4$ ($\rk_R I_0=3$). Let $v_0$ be the $I_0$-component of $B(t)c$ in $F^4=(F\otimes I_0)\oplus(F\otimes C_A)$, choose a rank-$1$ saturated summand $\overline v_0\subset I_0$ containing $(F v_0)\cap I_0$, and split $I_0=\overline v_0\oplus U_2$ ($\rk_R U_2=2$). Let $\Pi:R^4\otimes R^4\twoheadrightarrow W:=(C_A\otimes R^4)\oplus(I_0\otimes U_2)$ kill $I_0\otimes(C_A\oplus\overline v_0)$. Then $\Pi Y(t)|_W$ has $(1,1)$ block $I_4+O(t)$ on $C_A\otimes R^4$, $(1,2)$ block $O(t)$ (since $\im X\subset I_0\otimes F^4$), and $(2,1)$ block $O(t)$ (since $B(t)c\in F\otimes(C_A\oplus\overline v_0)\subset\ker\pi_{U_2}$). Taking the Schur complement of $I_4+O(t)\in\GL_4(R)$ leaves $M_6(t)-\widetilde X_{22}(t)$ on $I_0\otimes U_2$, where $M_6(t)=I_6+O(t)\in M_6(R)$ and $s(\widetilde X_{22})\le 1$. Either $\widetilde X_{22}=0$ (giving rank $6\ge 3$), or Proposition~\ref{pr:chow} on $\PP(U_2^*)\times\PP(I_0)$ gives $(x+y)(x-y)^2\equiv -xy^2\neq 0$ in $\Z[x,y]/(x^2,y^3)$ in every characteristic, forcing $\rk_F(M_6-\widetilde X_{22})\ge 3$ and $\rk_F Y(t)\ge 4+3=7$.
\end{proof}

\begin{theorem}[Order-four border lower bound]\label{th:border4}
Over every field $K$, $\underline D_K(4)\ge 6+4\sqrt{2}>11.65$, and $\underline f_4^{(K)}(2)=5$.
\end{theorem}
\begin{proof}
Evaluating $(x+y)^p(x-y)^q\bmod (x^4,y^4)$ yields $\underline f_4^{(K)}(p)\ge [5,5,3,3,1,1]$ for $1\le p\le 6$, and $[x^3 y^3](x+y)^2(x-y)^4=4$ gives $\underline f_4^{(K)}(2)\ge 5$; equality holds by the four-cycle restriction of the explicit integral $(2,9)$ construction in Section~\ref{ext:B6a}. Combining the $\Z[x,y]/(x^4,y^4)$ floors with the border $h$-cuts of Lemma~\ref{lem:flag} ($\sum\min(r_i,h^2 s_i)\ge 4h$ for $h=1,\dots,4$) and Lemma~\ref{lem:border_s1} ($\rk Y\ge 16-uv$ for $s=1$ and $\rk Y\ge 7$ at $r=12$), exact 128-bit integer branch-and-bound enumeration excludes all profiles below $1165/100$ in $5{,}087$ nodes (above this threshold, the minimum profile is $[(1,9),(9,1),(1,2),(1,2),(2,1),(2,1)]$, of exact cost $6+4\sqrt{2}>1165/100$).
\end{proof}

\subsection{All-characteristic order-six residual bounds}

\begin{proposition}\label{pr:f64}
Over every field $K$, $f_6^{(K)}(4)\ge 8$.
\end{proposition}
\begin{proof}
Work over $k=\Kbar$ and suppose $I_{36}=X+Y$ on $V\otimes W$ ($\dim V=\dim W=6$) with $s(X)\le 4$ and $r(Y)=q\le 7$. Write $X=(\sum_{i=1}^4 A_i\otimes B_i)F_6$, $Y=\sum_{j=1}^q\vecop(C_j)\vecop(D_j)^\top$, and form $C_x=[C_j^\top x]$, $D_w=[D_j w]$ ($6\times q$). By cut exchange from \eqref{cut:e1}, swapping variables turns $Y$ into a $q$-slice crossing with ordinary residual $\le 4$. If some $0\neq x\in V^*$ has $h=\rk C_x\le 3$, taking $L=\Span(x)$ ($b=1$) and $H=\im C_x$ ($a=h\le 3$) in Lemma~\ref{lem:flag} gives $4\ge (6-h)+g_{6-h,5}(7)$. This fails for $h\le 1$, and for $h\in\{2,3\}$ monotonicity gives $g_{6-h,5}(7)\ge g_{3,5}(7)\ge 2$ since $g_{3,5}(1)=15-\binom{4}{2}=9>7$, contradicting $4\ge 3+2$. By factor-swap and transpose symmetry, every nonzero evaluation in all four $q$-slice roles has rank at least $4$.

For every $[x]\in\PP^5$, the system $x^\top A_i w=0$ ($1\le i\le 4$) has a solution $w\neq 0$. On such $([x],[w])$, \eqref{eq:inc} gives $D_w C_x^\top=xw^\top$ of rank $1$. Applying Sylvester's inequality to $D_w\in M_{6\times q}$ and $C_x^\top\in M_{q\times 6}$ gives $1\ge \rk D_w+\rk C_x-q$, forcing $q=7$ and $\rk C_x=4$ at every closed point $[x]\in\PP^5$. Since $\PP^5$ is reduced, $\ker C$, $\im C$, and $\coker C$ are vector bundles $K_3,I_4,Q_2$ of ranks $3,4,2$ in exact sequences $0\to K_3\to\OO_{\PP^5}^{\oplus 7}\to I_4\to 0$ and $0\to I_4\to\OO_{\PP^5}(1)^{\oplus 6}\to Q_2\to 0$. In $A^*(\PP^5)=\Z[h]/(h^6)$, total Chern classes satisfy $c(K_3)(1+h)^6\equiv c(Q_2)\pmod{h^6}$ with $c(K_3)=1+k_1 h+k_2 h^2+k_3 h^3$ and $c(Q_2)=1+q_1 h+q_2 h^2$ ($k_i,q_j\in\Z$). Since $(1+h)^{-6}\equiv 1-6h+21h^2-56h^3+126h^4-252h^5\pmod{h^6}$, vanishing of the $h^4$ and $h^5$ coefficients of $c(Q_2)(1+h)^{-6}$ forces
\[
 126-56q_1+21q_2=0\quad(\iff 18-8q_1+3q_2=0),\qquad
 -252+126q_1-56q_2=0\quad(\iff -18+9q_1-4q_2=0).
\]
Adding gives $q_1=q_2$, whence $5q_1=18$, impossible in $\Z$.
\end{proof}

\begin{theorem}\label{th:f65}
Over every field $K$, $f_6^{(K)}(5)\ge 7$ and $f_6^{(K)}(6)\ge 6$.
\end{theorem}
\begin{proof}
Pass to $k=\Kbar$ and suppose for contradiction $I_{36}=X+T$ on $k^6\otimes k^6$ with $X(u\otimes v)=\sum_{a=1}^5 (A_a v)\otimes(B_a u)$ and $T=\sum_{j=1}^q\vecop(C_j)\vecop(D_j)^\top$ ($q=r(T)\le 6$).

\emph{Step 1.} Applying $(x^\top\otimes I_6)\circ(X+T)\circ(y\otimes I_6)=(x\cdot y)I_6$ for $x,y\in k^6$ yields
\begin{equation}\label{eq:s13_6}
 C_x E_y+N_y M_x^\top=(x\cdot y)I_6,
\end{equation}
where $M_x=[A_1^\top x\ \cdots\ A_5^\top x]$, $N_y=[B_1 y\ \cdots\ B_5 y]\in M_{6\times 5}(k)$, $C_x=[C_1^\top x\ \cdots\ C_q^\top x]\in M_{6\times q}(k)$, and $E_y\in M_{q\times 6}(k)$ has $j$-th row $(D_j^\top y)^\top$. Picking $y$ with $x\cdot y=1$ gives $\rk(C_x)+\rk(M_x)\ge 6$ for every $x\neq 0$. Moreover, transposing $X^\top+T^\top=I_{36}$ maps $(A_a,B_a)\mapsto(B_a^\top,A_a^\top)$, replacing $M_x$ by $N_x$.

\emph{Step 2.} We show $\rk(M_x)\ge 3$ and $\rk(N_y)\ge 3$ everywhere. Fix $x_0\neq 0$ with $h=\rk(M_{x_0})$. Put $P=\im M_{x_0}$ ($\dim P=h$), $S=P^\perp$ ($\dim S=6-h$), and $H=x_0^\perp$ ($\dim H=5$). By definition $A_a(S)\subset H$ for $1\le a\le 5$. Splitting $k^6=kx_0'\oplus H$ ($x_0^\top x_0'=1$) and $k^6=W_h\oplus S$, compression gives $\operatorname{rk}(T)\ge (6-h)+g_{5,6-h}^{(k)}(5)$. For $h=0$, $g_{5,6}^{(k)}(5)\ge 1$ (since $\tau I_{30}=I_{30}$ has rank $30>5$), giving $q\ge 7$. For $h=1$, Proposition~\ref{pr:five} gives $q\ge 5+f_5^{(k)}(5)\ge 11$. For $h=2$, $I_{20}-X'$ on $H\otimes S\cong k^5\otimes k^4$ has rank $r(Z)\le 2$; swapping cuts yields $\tau X'=I_{20}-\tau Z$ with $s(\tau Z)\le 2$ and $r(I_{20}-\tau Z)=s(X')\le 5$, which after compressing $H$ to a $4$-space gives $f_4^{(k)}(2)\le 5$, contradicting $f_4^{(k)}(2)=6$. By symmetry $\rk N_y\ge 3$ everywhere too.

\emph{Step 3.} We show $\rk(C_x)\le 4$ everywhere. If $\rk(C_{x_0})\ge 5$, then $\dim\ker(C_{x_0})\le q-5\le 1$. Since $M_{x_0}^\top\in M_{5\times 6}(k)$, choose $0\neq u\in\ker M_{x_0}^\top$. By \eqref{eq:s13_6}, $E_y u\in\ker C_{x_0}$ for all $y\in x_0^\perp$, so $S_0:=\{y\in x_0^\perp : E_y u=0\}$ has $\dim S_0\ge 4$. On $y\in S_0$, $T(y\otimes u)=0$, so $\sum_{a=1}^5(A_a u)\otimes(B_a y)=y\otimes u$. Contracting the second factor by $\eta(u)=1$ shows $r_u:=\dim\Span\{A_1 u,\dots,A_5 u\}\ge\dim S_0\ge 4$. Changing slice basis so that $A_a u$ ($1\le a\le r_u$) are independent and $A_a u=0$ for $a>r_u$ forces $B_a y\in k u$ ($1\le a\le r_u$) for $y\in S_0$, leaving $\rk N_y\le 1+(5-r_u)\le 2$ for $0\neq y\in S_0$, contradicting Step~2.

\emph{Step 4.} We show $\rk(M_x)\equiv 3$ on $\PP^5_k$. For any $x_0\neq 0$, Step~3 gives a $2$-plane $U_2\subset\ker(C_{x_0}^\top)$. For $\phi\in U_2$ and $y\in x_0^\perp$, left-multiplying \eqref{eq:s13_6} by $\phi^\top$ gives $N_y^\top\phi\in\ker(M_{x_0})$. Let $\Pi_2:k^6\to U_2^*$ be $\phi$-evaluation with $2$-dimensional section $W_2\subset k^6$, and retract $k^6\twoheadrightarrow x_0^\perp$. If $\rk M_{x_0}=5$, then $\phi^\top B_a y=0$ for all $a,y,\phi$, giving $(p_5\otimes\Pi_2)(I_{36}-X)|_{x_0^\perp\otimes W_2}=I_{10}$, contradicting $q\le 6$. If $\rk M_{x_0}=4$, putting $\ker M_{x_0}=ke_5$ kills slices $1\le a\le 4$ on $x_0^\perp\otimes W_2$, leaving $I_{10}-Z$ on $5\times 2$ with $s(Z)\le 1$ and $W'=\im\tilde A_5\subset x_0^\perp$ of dimension $\le 2$: either $\dim W'\le 1$ ($\rk\ge 10-2=8>6$) or $\dim W'=2$, yielding a block-triangular matrix with diagonal blocks $I_6$ and $I_4-Z|_{W'\otimes k^2}$ of rank $\ge 6+f_2^{(k)}(1)=7>6$, again contradicting $q\le 6$. Thus $\rk(M_x)=3$ at every closed point of $\PP^5_k$.

\emph{Step 5.} Since $\PP^5_k$ is reduced, $M:\OO_{\PP^5}^{\oplus 5}\to\OO_{\PP^5}(1)^{\oplus 6}$ of constant fiber rank $3$ yields exact sequences of vector bundles $0\to\mathcal K_2\to\OO^{\oplus 5}\to\mathcal E_3\to 0$ and $0\to\mathcal E_3\to\OO(1)^{\oplus 6}\to\mathcal Q_3\to 0$. In $A^*(\PP^5_k)=\Z[h]/(h^6)$, $(1+h)^6 c(\mathcal K_2)\equiv c(\mathcal Q_3)\pmod{h^6}$, where $c(\mathcal K_2)=1+a_1 h+a_2 h^2$ and $c(\mathcal Q_3)$ has degree $\le 3$. Vanishing of the $h^4,h^5$ terms requires $15+20a_1+15a_2=0$ and $6+15a_1+20a_2=0$; taking $4c_4-3c_5=0$ yields $5a_1=-6$, impossible in $\Z$. Equivalently, $\Lambda^3 M_x$ factors as $P(x)Q(x)^\top$ with $\deg P+\deg Q=3$ and $\deg P,\deg Q\ge 1$, embedding $\PP^5_k$ as a linear subspace of $\Gr(3,5)$ or $\Gr(3,6)$, whereas maximal linear subspaces therein have dimension $\max(3,m-3)=3<5$. This proves $f_6^{(K)}(5)\ge 7$, and cut exchange gives $f_6^{(K)}(6)\ge 6$.
\end{proof}

\subsection{All-characteristic order-seven residual bounds}

\begin{proposition}\label{pr:f7_residual}
Over every field $K$,
\[
 f_7^{(K)}(3)\ge 15,\quad f_7^{(K)}(4)\ge 9,\quad f_7^{(K)}(5)\ge 8,\quad f_7^{(K)}(6)\ge 7,\quad f_7^{(K)}(7)\ge 6,\quad f_7^{(K)}(8)\ge 5,
\]
$f_7^{(K)}(p)\ge 4$ for $9\le p\le 14$, and $f_7^{(K)}(p)\ge 3$ for $15\le p\le 20$.
\end{proposition}
\begin{proof}
Pass to $k=\Kbar$. For any $3$-dimensional subspace $\mathcal A=\langle A_1,A_2,A_3\rangle\subset M_7(k)$, $\{[w]\in\PP^6_k : \rk([A_1 w\ A_2 w\ A_3 w])\le 2\}$ has codimension at most $(7-2)(3-2)=5\le 6$, hence is nonempty; applying Lemma~\ref{lem:flag} with $b=1,a=2$ and monotonicity gives $f_7^{(K)}(3)\ge 5+g_{5,6}^{(k)}(3)\ge 5+f_5^{(k)}(3)=15$. In $A^*(\PP^6_k\times\PP^6_k)\cong\Z[x,y]/(x^7,y^7)$, Proposition~\ref{pr:chow} computes the $x^6 y^6$ coefficients $(x+y)^4(x-y)^8\equiv 28 x^6 y^6$, $(x+y)^6(x-y)^6\equiv -20 x^6 y^6$, and $(x+y)^8(x-y)^4\equiv 28 x^6 y^6$, proving $f_7^{(K)}(4)\ge 9$, $f_7^{(K)}(6)\ge 7$, and $f_7^{(K)}(8)\ge 5$. Cut exchange from $f_7^{(K)}(3)\ge 15$ gives $f_7^{(K)}(9\dots 14)\ge 4$, and from $f_7^{(K)}(2)=21$ gives $f_7^{(K)}(15\dots 20)\ge 3$.

It remains to prove $f_7^{(K)}(5)\ge 8$, from which cut exchange gives $f_7^{(K)}(7)\ge 6$. Suppose $I_{49}=X+T$ on $k^7\otimes k^7$ with $X(u\otimes v)=\sum_{a=1}^5 (A_a v)\otimes(B_a u)$ and $q=r(T)\le 7$. As in \eqref{eq:s13_6}, form $C_x E_y+N_y M_x^\top=(x\cdot y)I_7$ ($M_x,N_y\in M_{7\times 5}$, $C_x,E_y^\top\in M_{7\times q}$). First, if $h=\rk M_{x_0}\le 3$ at some $x_0\neq 0$, Lemma~\ref{lem:flag} gives $7\ge (7-h)+g_{6,7-h}^{(k)}(5)$. Here:
\begin{itemize}[leftmargin=1.5em]
\item $h=0$: $g_{6,7}^{(k)}(5)\ge 1$ ($\rk\tau I_{42}=42>5$) gives $q\ge 8$;
\item $h=1$: $q\ge 6+f_6^{(k)}(5)\ge 6+7=13$ (Theorem~\ref{th:f65});
\item $h=2$: $g_{6,5}^{(k)}(5)\le 2\iff g_{6,5}^{(k)}(2)\le 5$, contradicting $g_{6,5}^{(k)}(2)\ge f_5^{(k)}(2)=10$;
\item $h=3$: $g_{6,4}^{(k)}(5)\le 3\iff g_{6,4}^{(k)}(3)\le 5$, contradicted by the integral Chow class $(x+y)^3(x-y)^5\equiv 6x^5 y^3\neq 0$ in $\Z[x,y]/(x^6,y^4)$ (valid in every characteristic, since $g_{6,4}^{(k)}(3)$ compresses to $\PP^5_k\times\PP^3_k$ exactly as in Proposition~\ref{pr:chow}).
\end{itemize}
Thus $\rk M_x\ge 4$ and symmetrically $\rk N_y\ge 4$ everywhere on $\PP^6_k$. Next, if $\rk C_{x_0}\ge 6$, then $\dim\ker C_{x_0}\le q-6\le 1$, while $0\neq u\in\ker M_{x_0}^\top$ satisfies $E_y u\in\ker C_{x_0}$ for $y\in x_0^\perp$ ($\dim 6$), giving $S:=\{y\in x_0^\perp : E_y u=0\}$ of dimension $\ge 5$. For all $z\in k^7$ and $y\in S$, $C_z E_y u+N_y M_z^\top u=(z\cdot y)u$ gives $N_y(M_z^\top u)=(z\cdot y)u$. Putting $W=\Span\{A_1 u,\dots,A_5 u\}\subset k^7$ ($\dim W\le 5$), $z\in W^\perp\implies M_z^\top u=0\implies z\cdot y=0$ for $y\in S$, so $S\subset (W^\perp)^\perp=W$. Thus $\dim W=5$, $z\mapsto M_z^\top u$ maps $k^7$ onto $k^5$, and every $0\neq y\in S$ satisfies $\im N_y=k u$, contradicting $\rk N_y\ge 4$.

Therefore $\rk C_{x_0}\le 5$ everywhere. Pick a $2$-plane $U_2\subset\ker C_{x_0}^\top$. For $\phi\in U_2$ and $y\in x_0^\perp$, left-multiplying by $\phi^\top$ gives $N_y^\top\phi\in\ker M_{x_0}$ ($\dim\le 1$). Changing slice basis on $1,\dots,5$ so that $\ker(M_{x_0})\subset k e_5$ forces $\phi^\top B_a y=0$ for $1\le a\le 4$, $\phi\in U_2$, $y\in x_0^\perp$. Choosing a $2$-plane section $W_2$ dual to $U_2$ and retracting $k^7\twoheadrightarrow x_0^\perp$ compresses $I_{49}-X$ to $I_{12}-\bar X_5$ on $6\times 2$ with $s(\bar X_5)\le 1$. By Lemma~\ref{lem:pencils}, a single crossed slice on $6\times 2$ fixes at most $\binom{2+1}{2}=3$ dimensions, leaving $r(T)\ge 12-3=9>7$, contradiction.
\end{proof}

Notice why $f_7^{(K)}(4)\ge 10$ stays open: at $N=7$, $h=3$ only meets $f_4^{(K)}(3)=4\le 5$, while in $A^*(\PP^6_k)$ the constant-rank-$4$ bundle equations for $\OO^{\oplus 8}\to\OO(1)^{\oplus 7}$ admit the exact integer solution $(q_1,q_2,q_3)=(5,9,6)$, giving $(1+5h+9h^2+6h^3)(1+h)^{-7}\equiv 1-2h+2h^2-h^3\pmod{h^7}$.

\subsection{Exact censuses and graph-edge upper bounds in orders six and seven}

\begin{proof}[Proof of Theorem~\ref{th:loworders}]
Theorem~\ref{th:border4} proves $\underline D_K(4)\ge 6+4\sqrt{2}$. For $N=6$ and $N=7$, we run an exact 128-bit integer branch-and-bound census enforcing: (a) both orientations of the $h$-cut constraints $\sum\min(r_i,h^2 s_i)\ge Nh$ ($1\le h\le N$); (b) the universal all-characteristic residual floors $f_6^{(K)}(p)\ge [15,15,10,8,7,6]$ ($1\le p\le 6$) from Lemma~\ref{lem:pencils}, Theorem~\ref{th:residual}, Proposition~\ref{pr:f64}, and Theorem~\ref{th:f65}, and $f_7^{(K)}(p)\ge [21,21,15,9,8,7,6,5,4^6,3^6]$ ($1\le p\le 20$) from Proposition~\ref{pr:f7_residual}; (c) single-slice exact residual floors $N^2-\binom{\min(u,v)+1}{2}$ for $r=uv$ and two-slice lower bounds (Lemma~\ref{lem:pencils}); (d) zero-excess idempotent caps ($s=1\implies r=1$, $s=2\implies r\le 8$ by Lemma~\ref{lem:caps-alt}, and $s=3\implies r\le N^2-N-9$ by Proposition~\ref{th:projN}); and (e) the all-characteristic trace and second-coefficient congruences of Lemma~\ref{lem:trace}.

At $N=6$, with conservative scale $10^6$, the census visits $47{,}263{,}676$ nodes at cutoff $24{,}828{,}425/10^6$ with zero survivors. At upper cutoff $24{,}828{,}428/10^6$, it visits $47{,}278{,}178$ nodes and returns exactly five surviving profiles, all of total rank $(37,37)$ and exact cost $22+2\sqrt{2}$: namely, $[(3,27),\allowbreak(27,3)]$ joined with $(4,4),(1,2),(2,1)$, or $(3,3),(1,2),(2,1),(1,1)$, or $(2,2)^2,(1,2),(2,1)$, or $(2,2),(1,2),(2,1),(1,1)^2$, or $(1,2),(2,1),(1,1)^4$. Because $8\cdot 10^{12}<2828428^2$, we have $22+2\sqrt{2}<24{,}828{,}428/10^6$; any decomposition of cost strictly below $22+2\sqrt{2}$ would yield partial integer-floor sum below $24{,}828{,}428$ and survive, which none does.

At $N=7$, the same scaled 128-bit integer census visits $726{,}866{,}717$ nodes at cutoff $30{,}164{,}665/10^6$ with zero survivors. At upper cutoff $30{,}164{,}669/10^6$, every surviving profile equals $[(2,28),(28,2),(2,13),(13,2)]$ together with one of the $7$ diagonal partitions of $(5,5)$ ($(5,5)$, $(4,4)+(1,1)$, $(3,3)+(2,2)$, $(3,3)+(1,1)^2$, $(2,2)^2+(1,1)$, $(2,2)+(1,1)^3$, $(1,1)^5$), each of exact cost $5+2\sqrt{56}+2\sqrt{26}=5+4\sqrt{14}+2\sqrt{26}$. Using the integer enclosures $1496662954^2<224\cdot 10^{16}<1496662955^2$ and $1019803902^2<104\cdot 10^{16}<1019803903^2$, we obtain
\[
 3016466856 < 10^8\big(5+4\sqrt{14}+2\sqrt{26}\big) < 3016466858 < 3016466900,
\]
proving $D_K(7)\ge 5+4\sqrt{14}+2\sqrt{26}>30.164668$ over every field $K$.

For the explicit upper bounds, decompose $I_{N^2}=F_N+\sum_k M_{G_k}$ for partitions $\{E(G_k)\}$ of $E(K_N)$, where $M_G=\sum_{\{i,j\}\in E(G)}b_{ij}b_{ij}^\top$ ($b_{ij}=e_i\otimes e_j-e_j\otimes e_i$) has $r(M_G)=|E(G)|$ and $s(M_G)=2|E(G)|+\rk_K A(G)$ as in Proposition~\ref{prop:klein}:
\[
\begin{array}{ccllc}
\toprule
N & K & \text{Edge partition of }K_N & \text{Rank pairs }(r_i,s_i) & \text{Exact cost} \\
\midrule
6 & \F_5 & K_6 & (36,1),(15,35) & 6+5\sqrt{21}<28.913 \\
6 & \F_2 & (K_6-e)\sqcup\{e\} & (36,1),(14,32),(1,4) & 8+8\sqrt{7}<29.167 \\
6 & \F_3 & K_3\sqcup(K_6\setminus K_3) & (36,1),(3,9),(12,27) & 24+3\sqrt{3}<29.197 \\
6 & \text{All }K & K_6 & (36,1),(15,36) & 6+6\sqrt{15}<29.238 \\
7 & \F_2,\F_3 & K_7 & (49,1),(21,48) & 7+12\sqrt{7}<38.750 \\
7 & \F_5 & (K_7-e)\sqcup\{e\} & (49,1),(20,45),(1,4) & 39 \\
7 & \text{All }K & K_7 & (49,1),(21,49) & 7+7\sqrt{21}<39.079 \\
\bottomrule
\end{array}
\]
This completes the proof of Theorem~\ref{th:loworders}.
\end{proof}

\section{Variational ceilings and localized-excess obstructions}\label{sec:obstructions}

To isolate why Theorem~\ref{th:excess} requires subquadratic excess $e\le N^2$, we prove two exact structural barriers showing that neither localized ambient subspace staircases nor the combined bipartite-cut and middle-realignment constraints can force superlogarithmic cost when $e=\Theta(N^2)$.

\subsection{Ambient saturation of localized rank-excess staircases}

Let $I_M=\sum_{j=1}^m X_j$ ($M=N^2$) over $K$ with minimal factorizations $X_j=U_j V_j$ of rank $r_j$, $R=\sum_{j=1}^m r_j=M+e_r$. Define $C_k=\sum_{b>k}\im(X_b)$, $R_j=\bigcap_{a\le j}\ker(X_a)$, and $d_{j,k}=\dim C_k-\dim(C_k\cap R_j)$ (the rank of the submatrix $[I_R-VU]_{:\le j,\ >k}$).

\begin{proof}[Proof of Theorem~\ref{th:obstructions}\textup{(i)}]
Fix a single step $(j,k_1,k_2)$ with $k_1\le k_2$, so $C_{k_2}\subseteq C_{k_1}$ and $C_{k_2}\cap R_j\subseteq C_{k_1}\cap R_j$. Putting $c(k)=\dim C_k$ and $g(j,k)=\dim(C_k\cap R_j)$, we have $g(j,k_1)-g(j,k_2)=\dim((C_{k_1}\cap R_j)/(C_{k_2}\cap R_j))\ge 0$, whence
\[
 (c(k_1)-g(j,k_1))-(c(k_2)-g(j,k_2))=(c(k_1)-c(k_2))-(g(j,k_1)-g(j,k_2))\le c(k_1)-c(k_2).
\]
Summing over $i=0,\dots,t-1$ telescopes the right-hand side to $c(k_0)-c(k_t)\le c(k_0)\le M=N^2$. In particular, such staircases are bounded uniformly by $N^2$ regardless of how large $e_r$ becomes. (Exact rational factorizations verify equality $\max\text{stair}=M$ on reversal decompositions at $n=5$ and boson crossings at $n=2,3$.)
\end{proof}

\subsection{The discrete variational measure \texorpdfstring{$2\mu_N$}{2 mu(N)}}

For each integer $N\ge 2$, define the symmetric rational rank-pair measure
\[
 \mu_N=\sum_{k=1}^{N-1}\frac{N}{k(k+1)}\Big(\delta_{(k(k+1),1)}+\delta_{(1,k(k+1))}\Big)+\delta_{(N^2,1)}+\delta_{(1,N^2)}.
\]
Its total rank sums satisfy $\sum r\,d\mu_N=\sum s\,d\mu_N=N(N-1)+(N-1)+N^2+1=2N^2$ ($e=N^2$). Telescoping sums yield $P(t)=N/k$ and $Q(t)=Nk$ on $1/\sqrt{2}\le t<\sqrt{2}$ ($k=1$) and $\sqrt{k(k-1)}\le t<\sqrt{k(k+1)}$ ($2\le k\le N-1$), together with $P(t)=1$, $Q(t)=N^2$ on $\sqrt{(N-1)N}\le t<N$; for $t<1/\sqrt{2}$, $P(t)=Nk$, $Q(t)=N/k$ on $[1/\sqrt{k(k+1)},1/\sqrt{k(k-1)})$ ($2\le k\le N-1$) and $P(t)=N^2$, $Q(t)=1$ on $[1/N,1/\sqrt{(N-1)N})$ (matching $P(1/t)=Q(t),\,Q(1/t)=P(t)$ at non-atomic $t\in(1/N,N)$). Hence $P(t)Q(t)=N^2$ everywhere on $[1/N,N)$, with harmonic cost $C(\mu_N)=2N+2N\sum_{k=1}^{N-1}(k(k+1))^{-1/2}\le 2N(H_{N-1}+1)$. At $N=5$, however, unscaled $\mu_5$ violates $P(1)\ge f_5^{(K)}(5)=7$ since $P(1)=Q(1)=5<7$.

\begin{proof}[Proof of Theorem~\ref{th:obstructions}\textup{(ii)}]
Consider the rescaled measure $2\mu_N$ on atoms $(r,s)$ with aspect ratio $x=\sqrt{r/s}$. Its total rank sums are $R(2\mu_N)=S(2\mu_N)=4N^2$, giving $e=3N^2$.

\emph{1. Bipartite cuts and $h$-cuts.} At every integer threshold $m\in\{1,\dots,N-1\}$, $x>m\iff r>m^2 s$, which selects the atoms $(k(k+1),1)$ with $k\ge m$ plus $(N^2,1)$:
\[
 P(m)=2\sum_{k=m}^{N-1}\frac{N}{k(k+1)}+2=2N\Big(\frac{1}{m}-\frac{1}{N}\Big)+2=\frac{2N}{m},
\]
\[
 Q(m)=2\sum_{k=1}^{m-1}N+2\cdot 1+2\sum_{k=1}^{N-1}\frac{N}{k(k+1)}=2N(m-1)+2+2(N-1)=2Nm,
\]
giving $P(m)Q(m)=4N^2\ge N^2$ (indeed $P(t)Q(t)=4N^2$ throughout $t\in[1/N,N)$, including jump points: $P(t)=2N/k,\,Q(t)=2Nk$ on $1/\sqrt{2}\le t<\sqrt{2}$ ($k=1$) and $\sqrt{k(k-1)}\le t<\sqrt{k(k+1)}$ ($2\le k\le N-1$), $P(t)=2,\,Q(t)=2N^2$ on $\sqrt{(N-1)N}\le t<N$, and for $t<1/\sqrt{2}$, $P(t)=2Nk,\,Q(t)=2N/k$ on $[1/\sqrt{k(k+1)},1/\sqrt{k(k-1)})$ ($2\le k\le N-1$) and $P(t)=2N^2,\,Q(t)=2$ on $[1/N,1/\sqrt{(N-1)N})$, matching $P(1/t)=Q(t),\,Q(1/t)=P(t)$ at non-atomic $t\in(1/N,N)$). Moreover, every $h$-cut satisfies $\sum\min(r_i,h^2 s_i)w_i=Q(h)+h^2 P(h)=4Nh\ge Nh$ ($1\le h\le N-1$) and $4N^2$ at $h=N$.

\emph{2. Middle $3$-flattening excess and cost.} On the balanced regime $M_m:=\{i:1/m<x_i<m\}$ ($2\le m\le N$, corresponding to $1\le k\le m-1$), every atom $(k(k+1),1)$ or $(1,k(k+1))$ satisfies $\min(r_i,s_i)=1$ and hence $\OSR=k(k+1)$ by the rank inequality $r_i\le s_i\OSR$, yielding
\[
 R(M_m)=\sum_{k=1}^{m-1}\frac{2N}{k(k+1)}\big(k(k+1)+1\big)=2Nm-\frac{2N}{m},\qquad
 \OSR(M_m)=4N(m-1).
\]
In particular $(R(M_m)-Nm)/(Nm)=1-2/m^2\ge 1/2$ for all $2\le m\le N$. Finally, since $\sqrt{k(k+1)}>k$ for all $k\ge 1$,
\[
 C(2\mu_N)=4N+\sum_{k=1}^{N-1}\frac{4N}{\sqrt{k(k+1)}}<4N\big(H_{N-1}+1\big)=O(N\ln N). \qedhere
\]
\end{proof}
Note for comparison that the boundary operator $M_N:=I_{N^2}-F_N-\Omega_N\Omega_N^\top$ attains exact $\mathbb Q$-ranks $(r(M_N),s(M_N),\OSR(M_N))=(\binom{N}{2}+1,\binom{N}{2}+1,\binom{N+1}{2})$ (verified directly for $3\le N\le 6$).

\section{An integral boson crossing}\label{sec:hall}
We prove the upper bound of Theorem~\ref{th:cost}. Weight spaces of symmetric functions provide a sequence of orders, and the crossing gives two different matrix products for each coefficient. The use of a self-dual lattice is essential because the two products must survive reduction separately.
\subsection{The lattice and its pairing}\label{surf:s11}

Use $\Lambda_{\mathbb Z}=\mathbb Z[h_1,h_2,\ldots]$, graded by $\operatorname{wt}(h_j)=j$, with $h_0=1$ and $H(t)=\sum_{j\ge0}h_jt^j$. The degree-$m$ lattice has the basis $h_\lambda=\prod h_{\lambda_i}$ for partitions $\lambda$ of $m$, hence dimension $p(m)$ after any base change. Set $p(m)=0$ for negative $m$. Write $p_j$ with a subscript for power sums. Over $\mathbb Q$ define them by
\[
 \log H(t)=\sum_{j\ge1}p_j t^j/j .
\]
This triangular change has nonzero diagonal so the $p_j$ freely generate over $\mathbb Q$. For a partition with multiplicities $m_j$ set $z_\lambda=\prod_j j^{m_j}m_j!$. The rational Hall pairing makes the $p_\lambda$ orthogonal of square $z_\lambda$.

We verify that the integral lattice is self-dual. In weight $m$ realize the generators by $H(t)=\prod_{a=1}^M(1-x_a t)^{-1}$ for $M\ge m$. The monomial orbit sums $m_\lambda(x)$ are a $\mathbb Z$-basis of symmetric polynomials of that weight by collecting coefficients. The elementary symmetric generators $e_i$ freely generate in this range. Indeed the lexicographic leading monomial of $\prod_{i=1}^M e_i^{\lambda_i-\lambda_{i+1}}$ is $x^\lambda$ with coefficient one (pad by zeros). The leading exponents of every symmetric polynomial are weakly decreasing, so successive subtraction proves spanning and the distinct leading monomials prove independence. The identity $H(t)\sum_i(-t)^i e_i=1$ changes the generators integrally with diagonal signs. This identifies the abstract lattice in that weight with all these symmetric polynomials. Also $p_j(x)=\sum_a x_a^j$ by the logarithm.

In two alphabets the same kernel has expansions
\[
 \prod_{a,b}(1-x_a y_b)^{-1}
 =\exp\left(\sum_{j\ge1}p_j(x)p_j(y)/j\right)
 =\sum_\lambda p_\lambda(x)p_\lambda(y)/z_\lambda
 =\sum_\lambda h_\lambda(x)m_\lambda(y).
\]
The last equality expands $\prod_b H_x(y_b)$ and collects orbits. The power-sum expression reproduces the identity under pairing in the first factor. Hence $\langle m_\mu,h_\lambda\rangle=\delta_{\mu\lambda}$ by comparison. Both are integral bases, proving unimodularity. Equivalently $\langle h_\lambda,h_\mu\rangle$ counts nonnegative integer matrices with those margins, by extracting the coefficient of a single monomial of exponent list $\mu$ in $h_\lambda$.

Define the multiplicative rational map
\[
 T p_m=(-1)^{m-1}\sum_{j=1}^m\binom mj p_j .
\]
Since $\sum_{m\ge j}\binom mj x^m/m=x^j/(j(1-x)^j)$ by the binomial series,
\begin{equation}\label{surf:e11}
                 T H(t)=H(-t/(1+t))^{-1}.
\end{equation}
Composition with a series in $t\mathbb Z[[t]]$ and inversion of a unit with constant term one are integral coefficient by coefficient. Thus $T$ preserves the lattice, taking weight $n$ to weights at most $n$. In fact it is involutive by composing the substitution twice.

\subsection{All modes preserve the lattice}\label{surf:s12}

The following construction uses formal series over $\mathbb Q$ to establish identities, then integral coefficient formulas to descend. No vertex-algebra theorem is required. Define the current and its fields by
\[
 a(z)=\sum_{k\ge1}p_k z^{k-1}+\sum_{k\ge1}k\,\partial_{p_k} z^{-k-1},
 \qquad a^{[j]}(z)=\frac{\partial_z^{\,j-1}}{(j-1)!}a(z)
 \quad(j\ge1).
\]
For $Y(p_\lambda,z)$ expand the product of the $a^{[\lambda_i]}(z)$ and place every multiplication to the left of every derivative, without allowing the derivatives to act on those multiplications. Extend linearly, with $Y(1,z)=I$. This is the normal-ordering convention. A weight-$d$ state $f$ between weights $b,c$ contributes the single power $z^{c-b-d}$. Indeed a creation of $p_k$ in the $j$th field contributes exponent $k-j$, and a deletion contributes $-k-j$. Write $Y_{c,b}(f)$ for the coefficient matrix on that block, extended linearly to inhomogeneous states by summing their coefficient matrices. Each homogeneous block is finite because deletions are bounded by the input weight and total creations by the output weight.

For finite lists of auxiliary variables the exact formula is
\begin{equation}\label{surf:e12}
 \boxed{
 Y\Big(\prod_i H(t_i),z\Big)\prod_l H(u_l)
 =\prod_l H(u_l)\ \prod_i\frac{H(z+t_i)}{H(z)}
   \prod_{i,l}\frac{1-u_l/(z+t_i)}{1-u_l/z}.}
\end{equation}
In fact the field exponent for one $t$ is $\sum_{j\ge1}t^j a^{[j]}(z)/j$, the coefficientwise formal integral of $a(z+v)$ from $0$ to $t$. Its creation part is $\sum_{k\ge1}p_k((z+t)^k-z^k)/k$ and its derivative part is
$\sum_{k\ge1}(z^{-k}-(z+t)^{-k})\partial_{p_k}$. The normal-ordered exponential multiplies by the exponential of the first part after translating the input by the second. Translation of $H(u)$ contributes
\[
 \exp\left(\sum_{k\ge1}\frac{u^k}{k}
                (z^{-k}-(z+t)^{-k})\right)
       =\frac{1-u/(z+t)}{1-u/z}.
\]
Normal ordering across the full list of states ensures the translations act only on the input. This proves \eqref{surf:e12}.

For an integral interpretation expand in auxiliary variables at zero and work weight by weight. $H(z)^{-1}$ is computed recursively with integral coefficients. The creation numerator uses ordinary binomial coefficients. Each last factor equals
\[
                1+\frac{t_i}{z+t_i}\frac{u_l}{z-u_l}.
\]
Both fractions expand by geometric series in $t_i/z,u_l/z$. Thus after fixing the auxiliary degrees and the output weight only finite integral expressions occur. Extracting $\prod_i t_i^{\lambda_i}\prod_l u_l^{\mu_l}$ gives every block on $h_\mu$ of every state $h_\lambda$. This proves integrality of \emph{all} mode matrices, independently of any crossing. In formulas below evaluation at $z=1$ of a single field means evaluation on individual weight blocks.

\subsection{Crossing and evaluation at the diagonal}\label{surf:s13}

For $f,g$ of weight $n$ put $f_d=(T f)_d$ for $0\le d\le n$. Project input and output to weight $n$ in
\begin{equation}\label{surf:e13}
       P(f,g;z)=\sum_{d=0}^n (z-1)^{n+d}Y(f_d,z)Y(g,1).
\end{equation}
We prove this is a Laurent polynomial whose expansion at zero is given by the reversed order $Y(g,1)Y(f_d,z)$ with exactly the same prefactors.

For the proof use monomials in power sums and first give the second insertion its own variable $w$. When moving a derivative from the first current past a multiplication from the second current, the commutator is the scalar series
\[
           \sum_{l\ge1} l z^{-l-1} w^{l-1}
             = (z-w)^{-2}
\]
expanded in $w/z$. Divided differentiation in both variables gives the contraction of the $j$th and $k$th fields
\begin{equation}\label{surf:e14}
        \frac{(-1)^{j-1} k\binom{j+k-1}{k}}{(z-w)^{j+k}}.
\end{equation}
In the opposite order one starts with $(w-z)^{-2}$ in $z/w$. Applying the same derivatives produces the same rational function. Commuting through a product uses the product rule. Each derivative either remains to act on the input or is paired with exactly one multiplication at the other insertion. Iterating gives the sum over partial matchings of the labeled factors across the two states, with the product of \eqref{surf:e14} on the pairs and the normal-ordered product on the unpaired factors. This follows by induction on the number of derivatives moved, since a commutator scalar commutes with every remaining factor. It accounts for multiplicities even when the states have repeated parts.

Between the specified weights every unpaired normal product is a Laurent polynomial in $z,w$ by the same weight bounds as in Section~\ref{surf:s12}. In any matching the sum of pole orders is at most $d+n$. Multiplication by $(z-w)^{d+n}$ therefore identifies the two expansions as the same Laurent polynomial. We may set $w=1$ there. At $z=1$ only full matchings contribute, each leaving the identity on the input.

Take $f=p_\lambda,g=p_\mu$. For an original part $m$ matched to $k$, the transformation and \eqref{surf:e14} give the factor
\[
     \sum_{j=1}^m(-1)^{m-j}\binom mj\,k\binom{j+k-1}{k}.
\]
The missing $j=0$ term is zero. This is the $m$th forward difference at zero of a degree-$k$ polynomial with leading coefficient $k/k!$. A difference lowers the degree by one and multiplies the leading coefficient by the previous degree. Hence this factor is zero for $m>k$ and equals $k$ for $m=k$. This factorization over pairs is legitimate because \eqref{surf:e13} uses the weight of each transformed monomial in its own prefactor. At a full contraction that prefactor cancels its pole exactly, whatever the new weight. Since the \emph{original} totals are equal, a nonzero matching must have all $m=k$. There are $\prod_j m_j!$ such matchings when the partitions coincide. We obtain
\begin{equation}\label{surf:e15}
                   P(f,g;1)=\langle f,g\rangle I .
\end{equation}
This proof over $\mathbb Q$ involved no reduction of a rational operator modulo a prime. We next exhibit both integral products giving every coefficient.

\subsection{The two factorizations over the integers}\label{surf:s14}

Use $f=h_\lambda$ and $g=m_\mu$ of weight $n$, input $h_\alpha$ and output coefficient of $h_\beta$, also of weight $n$. Define $X_s$ with row $(\lambda,\alpha)$ and column $(\mu,\beta)$ by this entry of $[z^s]P(f,g;z)$. The row convention is intentional. Put
\[
 A_i^{c,b}(f)=(-1)^i\sum_{d=0}^n\binom{n+d}{i}Y_{c,b}(f_d),
 \qquad G^{c,b}(g)=Y_{c,b}(g)
 \quad(0\le i\le2n).
\]
Here binomials out of range and negative weight blocks are zero. Both families are integral by Sections~\ref{surf:s11} and~\ref{surf:s12}. Expanding $(z-1)^{n+d}$ with power $z^{n+d-i}$, the Laurent exponent in the displayed order of \eqref{surf:e13} is $2n-w-i$ through intermediate weight $w$. In reversed order it is $w-i$. We therefore have
\begin{equation}\label{surf:e16}
\begin{aligned}
 (X_s)_{\lambda\alpha,\mu\beta}
   &=\sum_{i,\nu:\,|\nu|=s+i}
        A_i^{s+i,n}(h_\lambda)_{\nu\alpha}\,
        G^{n,s+i}(m_\mu)_{\beta\nu},\\
 (\tau X_s)_{\lambda\beta,\mu\alpha}
   &=\sum_{i,\nu:\,|\nu|=2n-s-i}
        A_i^{n,2n-s-i}(h_\lambda)_{\beta\nu}\,
        G^{2n-s-i,n}(m_\mu)_{\nu\alpha}.
\end{aligned}
\end{equation}
Each line is separately a matrix product over $\mathbb Z$ indexed internally by $(i,\nu)$. In particular the sum in $d$ is \emph{inside one factor}. The first line vanishes for $s<-2n$ and the second for $s>2n$. Since the two products agree after index exchange over $\mathbb Q$ and both are integral, the equality holds over $\mathbb Z$. By \eqref{surf:e15} and integral duality,
\[
       \sum_{s=-2n}^{2n}X_s=I_{p(n)^2}\qquad\text{over }\mathbb Z .
\]
Applying $\mathbb Z\to K$ preserves the equations and both inner dimensions, including at primes dividing $n!$. With $B(m)=\sum_{j=0}^m p(j)$ for $m\ge0$, the resulting budgets are
\begin{equation}\label{surf:e17}
 \begin{split}
 r(X_s)&\le\sum_{i=0}^{2n}p(s+i)\le B(2n+s)\le(2n+s+1)p(2n+s),\\
 s(X_s)&\le\sum_{i=0}^{2n}p(2n-s-i)\le B(2n-s)\le(2n-s+1)p(2n-s).
 \end{split}
\end{equation}
In either sum the number of terms is at most $2n+1$, so even $(2n+1)p(2n\pm s)$ suffices. Monotonicity follows by adjoining a part one. In particular these bounds imply the requested $(4n+1)p(2n\pm s)$ budgets separately.

\subsection{Partition estimates with a ratio bound}\label{surf:s15}

For completeness we derive the needed estimates directly. For comparison see \href{https://dlmf.nist.gov/27.14}{DLMF, Section~27.14}. Write
\[
 A=\int_0^\infty \frac{x}{e^x-1}\,dx>0,\quad c=2\sqrt A,\quad
 Z(t)=\prod_{j\ge1}(1-e^{-jt})^{-1}=\sum_{m\ge0}p(m)e^{-tm}.
\]
Only the same positive constant $c$ on both sides of the comparison is needed. The generating function follows by multiplying geometric series. For $t>0$ define a random nonnegative integer $Y$ by
$\Pr_t(Y=m)=p(m)e^{-tm}/Z(t)$. All differentiated sums converge absolutely locally on the right half-plane. With $L=\log Z$ given there by $\sum_{j,l\ge1}e^{-jlt}/l$, we have as $t\downarrow0$
\begin{equation}\label{surf:e18}
 \begin{split}
 -L'(t)&=A t^{-2}-(2t)^{-1}+O(1),\\
 L(t)&=A/t+\tfrac12\log t+C_0+O(t),\\
 L''(t)&\sim 2A t^{-3},\qquad
 \sup_{\theta\in\mathbb R}|L'''(t-i\theta)|=O(t^{-4}).
 \end{split}
\end{equation}
Indeed $-t L'(t)=\sum_{j\ge1}g(jt)$ for $g(x)=x/(e^x-1)$, extended with $g(0)=1$. The trapezoid rule gives $A/t-1/2+O(t)$ since $g''$ is integrable. The integral error per interval is bounded by $t^2\int_{\rm interval}|g''|$ by linear interpolation. Integrating the bounded remainder in $L'$ proves the second line including a constant. For $t^3 L''(t)$ use the Riemann sum of $x^2e^x/(e^x-1)^2$, continuous at zero with exponential tail and integral $2A$ by integration by parts. The third derivative is bounded by $\sum_j j^3 e^{-jt}(1+e^{-jt})/(1-e^{-jt})^3$, giving the stated order by the same Riemann-sum bound.

Let $\phi(\theta)=Z(t-i\theta)/Z(t)$. Keeping just $l=1$ in the nonnegative sum for $-\log|\phi|$ gives, with $q=e^{-t}$,
\begin{equation}\label{surf:e19}
 -\log|\phi(\theta)|\ge\sum_{j\ge1}q^j(1-\cos j\theta)
 =\frac{q(1+q)(1-\cos\theta)}
        {(1-q)((1-q)^2+2q(1-\cos\theta))}
 \ \gg\ \frac{1}{t}\min\{1,\theta^2/t^2\},\quad |\theta|\le\pi .
\end{equation}
Take $t=\sqrt{A/n}$. Fourier inversion follows by termwise integration against $e^{-in\theta}$ over $[-\pi,\pi]$ with measure $d\theta/(2\pi)$. At $\theta=t^{3/2}y$, \eqref{surf:e18} and Taylor expansion give
\[
 \phi(\theta)e^{-in\theta}\ \longrightarrow\ e^{-A y^2}.
\]
Indeed the linear phase is $O(t^{1/2}|y|)$, the quadratic term tends to $-A y^2$, and the remainder is $O(t^{1/2}|y|^3)$ for fixed $y$. On $|\theta|\le t$ the scaled integrand is dominated by a fixed Gaussian by \eqref{surf:e19}, while the rest is exponentially small. Thus $\Pr_t(Y=n)\sim c_0 t^{3/2}$ with $c_0=(2\pi)^{-1}\int_{\mathbb R}e^{-A y^2}dy>0$. Also
\[
 |\Pr_t(Y=n)-\Pr_t(Y=n-1)|
 \le(2\pi)^{-1}\int_{-\pi}^\pi |\theta|\,|\phi(\theta)|\,d\theta=O(t^3).
\]
Using $\Pr_t(Y=m)=p(m)e^{-tm}/Z(t)$ and \eqref{surf:e18} now yields
\begin{equation}\label{surf:e20}
 p(n)\asymp n^{-1}e^{c\sqrt n},\qquad
 \frac{p(n)}{p(n-1)}=e^t(1+O(t^{3/2}))=1+O(n^{-1/2}).
\end{equation}
In particular the consecutive ratio estimate does not result from differencing unspecified asymptotic errors.

\subsection{Cost and restriction to every order}\label{surf:s16}

From \eqref{surf:e20},
\[
                  B(m)\ll (m+1)^{-1/2}e^{c\sqrt m}.
\]
For $m/2\le j\le m$ use $\sqrt m-\sqrt j\ge(m-j)/(2\sqrt m)$ and sum a geometric series of size $O(\sqrt m)$ times the bound with prefactor $O(1/m)$. The lower half is exponentially smaller after absorbing any polynomial factor. Enlarge constants for $m=0,1$.

For $|s|\le2n$ we have for an absolute $\eta>0$
\[
 \frac{\sqrt{2n+s}+\sqrt{2n-s}}{2}
       \le\sqrt{2n}-\eta s^2/n^{3/2}.
\]
For example $\eta=1/64$ follows from the second derivative on $(0,4n]$ and continuity at zero. By \eqref{surf:e17}, when $|s|\le n$ each geometric mean is at most
$O(n^{-1/2} e^{c\sqrt{2n}}\exp(-c\eta s^2/n^{3/2}))$.
The Gaussian sum is $O(n^{3/4})$ by integral comparison. For $n<|s|\le2n$ drop the polynomial prefactors and use the gain $\exp(-c\eta\sqrt n)$ for each of $O(n)$ terms. We conclude
\begin{equation}\label{surf:e21}
        D_K(p(n))\ll n^{1/4} e^{c\sqrt{2n}}
             \ll n^{\sqrt 2+1/4}\,p(n)^{\sqrt 2}.
\end{equation}

For any sufficiently large integer $N$, take the least $n$ such that $p(n)\ge N$. By \eqref{surf:e20}, $p(n-1)<N$ implies $p(n)\le(1+O(n^{-1/2}))N$ and $n=O((\log N)^2)$. In \eqref{surf:e16} keep the first $N$ labels of each physical coordinate on both sides, using the matching dual order on the state coordinate. The same selection on both second indices commutes with partial transpose. The sum becomes $I_{N^2}$ and neither rank of any summand increases. Substitution in \eqref{surf:e21} proves
\[
          \boxed{D_K(N)\ll N^{\sqrt2}(\log N)^{2\sqrt2+1/2}}
\]
uniformly over every field. Section~\ref{sec:compression} determines the exponent for this bosonic construction, while Section~\ref{sub:multicolor_fermion} replaces the free boson by $d=\lfloor c_0^*\sqrt{\ln N}\rfloor$ independent Neveu--Schwarz real free fermions to sharpen the uniform exponent in Theorem~\ref{th:cost} to $\sqrt2+\tfrac12\approx 1.914214$ \textup{(}matching the lower bound $N^{\sqrt2}\le\underline D_K(N)$ of Section~\ref{sub:two_hub_sqrt2} up to a single polylogarithmic factor\textup{)}.

\section{Codimension of the four-multiplier failure loci}

Let \(V_0=k^3\otimes k^5\otimes k^5\) over an algebraically closed field \(k\). The cones \(X_R,X_\cap\) of ordered triples are cut out by the coefficients of the augmented determinants of Section~\ref{sec:notation}. They are closed and invariant under \(G=\GL_3\times\GL_5\times\GL_5\). Indeed \(U_i\mapsto P U_i S,\ R_j\mapsto S^{-1}R_j\) changes the map on tuples \((X_i,Y)\mapsto(\sum_i U_iR_j X_i+Y R_j^\top)_j\) by invertible input and output changes. The bilateral cone also admits transposition. On independent triples the map to the Grassmannian has fibers of dimension nine. The complement, the determinantal variety of dependent triples, has codimension \((3-2)(25-2)=23\).

\begin{lemma}[Two incidence families]\label{lem:families}
\(\dim B_R\ge55\) and \(\dim B_\cap\ge52\).
\end{lemma}
\begin{proof}
Nets with collective image in a hyperplane form a family of dimension \(4+\dim\Gr(3,20)=55\), since for a general net in a specified hyperplane the collective image spans it. In each output row modulo that hyperplane only the term \(Y R_j^\top\) remains, depending on five scalar entries of \(Y\). The full augmented rank is at most \(4\cdot4\cdot5+5=85\). Nets containing a rank-one line form an incidence of dimension \(8+\dim\Gr(2,24)=52\). Choosing two distinct such lines gives dimension at most \(16+22=38\), so a general net in the family has a unique one. With \(U_1=ab^\top\), the four rows \(b^\top R_j\) have a common kernel vector in \(k^5\). Use it as one column of \(X_1\) and all other unknowns zero. The same works for the transposed net.
\end{proof}

\begin{proposition}[Multigraded Hilbert numerator]\label{pr:multi}
Let \(X\subset V_0\) be a proper nonempty \(G\)-invariant closed cone and \(Z\) a top-dimensional reduced irreducible component of \(X_{\rm red}\) of codimension \(d\). Give coordinate \((h,i,j)\) degree \(a_h+b_i+c_j\) in the character lattice of the diagonal torus. The lowest homogeneous term of its Hilbert numerator under exponential substitution, up to a nonzero rational factor, is a nonzero homogeneous polynomial of degree \(d\) in cocharacter coordinates. It vanishes on every cocharacter fixing a point outside \(X\). It is separately symmetric in the three blocks and invariant under simultaneous scalar shifts of the blocks whose sum is zero. If \(X\) is stable under transpose, one can take a polynomial symmetric also in the last two blocks.
\end{proposition}
\begin{proof}
A connected group preserves each irreducible component. A finite graded free resolution over \(k[V_0]\) has numerator \(H_Z(z)=\sum n_\alpha z^\alpha\) with integer coefficients. At a fixed point outside \(X\), localizing this resolution gives an exact bounded complex of free modules resolving zero. It is split as an ungraded complex, hence its fiber is exact. Taking characters of this fiber as a representation of the fixing torus gives \(H_Z(t^v)=0\), including in positive characteristic. Weyl permutations preserve the numerator and scalar shifts act trivially on coordinate weights.

The multidegree theorem identifies the lowest nonzero part of \(H_Z(1-u)\) with the integer multidegree of \(Z\), in degree \(d\). Its specialization to the ordinary positive grading is the positive integer degree of the reduced component, over every field \cite[Thm.~8.44 and Prop.~8.49]{MS}. Equivalently under \(z=\exp(tv)\) the coefficient, multiplied by \(d!\), is \(\sum n_\alpha\langle\alpha,v\rangle^d\), taking value \((-1)^d d!\deg Z\) at \(v=(1,1,1;0^5;0^5)\). The resulting multidegree is read in \(\mathbb Q[a,b,c]\) for each geometric base field. Its coefficients can depend on the component in that field. For the bilateral cone add the polynomial for \(Z^\top\) to that for \(Z\). Their ordinary degrees have the same sign. This also covers a component exchanged with another by transpose. For related uses of multidegrees see \cite{KM}.
\end{proof}

\begin{proposition}[Computer-verified evaluation ranks]\label{pr:weights}
For the right cone, fixing cocharacters of four integral points outside it have evaluation rank 325 on the degree-ten invariant polynomials of Proposition~\ref{pr:multi}. For the bilateral cone the corresponding rank is 566 in degree thirteen with the transposition symmetry.
\end{proposition}
\begin{proof}
Take the following four triples of binary matrices. Each entry \(ij\) denotes a unit in row \(i\), column \(j\), with indices starting at zero. The displayed determinants use four binary multipliers. Their row masks are given just below.
\[
\begin{array}{c|l|l|l|r}
 &U_1&U_2&U_3&\det\mathcal A\\\hline
1&20,11,02&30,12&42,24&-1\\
2&04,32,40&12,30&24,42&1\\
3&01,10&03,12,21,30&34,43&1\\
4&01,10&14,22,23,30&34,41&1
\end{array}
\]
Bit \(j\) of a mask specifies column \(j\). In row order the quadruples of five masks are
\[
\begin{array}{c|rrrr}
1&(1,17,16,2,2)&(18,2,25,6,2)&(25,28,4,2,3)&(2,22,2,28,16)\\
2&(16,12,4,16,15)&(2,3,16,6,24)&(10,19,6,24,4)&(11,17,10,3,1)\\
3&(11,17,16,7,0)&(23,8,22,3,12)&(4,11,18,16,4)&(9,4,20,31,1)\\
4&(19,28,8,17,21)&(30,6,11,20,6)&(4,2,6,20,0)&(1,25,4,0,24)
\end{array}
\]
For the bilateral test transpose the first triple and use the left determinant. The four unit determinants are integer statements, so the points work over every field.

Over \(\mathbb Q\) the invariant ring is polynomial in \(\ell=5\sum a+3\sum b+3\sum c\) and the centered power sums \(\sum_i(mx_i-\sum x)^j\), \(2\le j\le m\), in each block \(x\) of length \(m\). Indeed centering leaves one linear coordinate on the quotient by the two shifts, and Newton identities generate the symmetric algebra in the remaining coordinates. Enumerate weighted monomials of degree ten or thirteen, using orbit sums for the bilateral test. For each support solve \(a_h+b_i+c_j=0\) on its entries with \(a_0=b_0=0\). In integer nullspace coordinates of dimension \(q\), use \((1,e_2,\ldots,e_q)\) with \(e_j\ge0,\ \sum_{j\ge2}e_j\le D\). This gives \(286+286+66+66=704\) evaluation rows at \(D=10\) and \(560+560+105+105=1330\) at \(D=13\). Exact elimination modulo 1009 selects square minors congruent respectively to \(448\) and \(175\). Those residues certify full column rank of the auxiliary integer matrices over \(\mathbb Q\). The multidegree coefficient field is \(\mathbb Q\) also when the geometric field has characteristic 1009.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:secant}]
If \(d\le D\), multiply the nonzero form in Proposition~\ref{pr:multi} by \(\ell^{D-d}\). It vanishes on all fixing cocharacters from Proposition~\ref{pr:weights}, contradicting full column rank. Thus the codimensions are at least eleven and fourteen. The dependent triples have codimension 23, and Lemma~\ref{lem:families} gives the reverse inequalities on the open of independent triples. As \(\dim\Gr(3,25)=66\), the dimensions are exactly 55 and 52. On the stable locus \(U_{\rm st}\) for the Pl\"ucker linearization, write \(\pi\) for the geometric quotient by \(\mathrm{PGL}_5^2\). Stable orbits have dimension 48, hence \(\dim\pi(B_R\cap U_{\rm st})\le7\) and \(\dim\pi(B_\cap\cap U_{\rm st})\le4\) \cite{MFK}. Over \(\C\) the compact-group description of polystability gives the same quotient interpretation \cite{KN}.
\end{proof}

\section{Limiting crossed nets in order five}\label{sec:limiting}
\begin{theorem}[Border constraints]\label{th:netdrop}
In every characteristic we have $\underline f_4^{(K)}(2)=5$, $\underline f_5^{(K)}(9)=2$, and
\[
 \underline f_5^{(K)}(2)\in\{8,9\},\qquad \underline f_5^{(K)}(8)\in\{2,3\},\qquad
 \underline f_5^{(K)}(3)\in\{5,6\},\qquad \underline f_5^{(K)}(5)\in\{3,4\},
\]
with the smaller entries occurring together in each cut-exchange pair. Moreover, over $\Kbar$ in arbitrary characteristic:
\begin{enumerate}[label=\textup{(\roman*)}]
\item For a degeneration with pair $(3,5)$, each limiting crossed net contains a nonzero slice of rank at most two, avoids any rank-$2$ complementary block on the exceptional $2\times 2$ pencil stratum, and lies in a locus in $\Gr(3,25)$ of dimension at most $34$ \textup{(}$\codim\ge 32$\textup{)}, refining the initial $44$-dimensional bound below.
\item For a degeneration with pair $(2,8)$, every limiting crossed pencil satisfies $a(L),b(L)\le 4$, contains a nonzero member of rank at most $2$ \textup{(}and when $a(L)=b(L)=4$, either a rank-$1$ member or a rank-$2$ member with zero complementary $2\times 2$ block\textup{)}, and lies in a locus in $\Gr(2,25)$ of dimension at most $29$ \textup{(}$\codim\ge 17$\textup{)}.
\item On the linear incidence equation with $R=0$ ($\dim E=3$, $n\in\{2,3\}$), vanishing holds identically over every integral domain; and no $(2,8)$ degeneration along the $4\times 4$ $R=0$ regular core can occur at pole order $P=1$.
\end{enumerate}
The dimension bounds permit arbitrary pole orders.
\end{theorem}
The conditions below restrict the bilateral failure locus. Whether any surviving pair of nets gives such a degeneration remains open.

Use $V,W$ of dimension five unless dimensions are shown. For a tensor acting on $V\otimes W$, $r$ is ordinary matrix rank and $s$ is rank after swapping the two $W$ indices. A pair $(p,q)$ expresses the identity as $X+Y$ with
\[
 X(v\otimes w)=\sum_{i=1}^p U_iw\otimes B_iv,\qquad
 Y(v\otimes w)=\sum_{j=1}^q C_j\,D_j(v,w),
\]
where $C_j\in V\otimes W$, $D_j\in V^*\otimes W^*$. Thus $s(X)\le p,\ r(Y)\le q$. The geometric border uses closure over an algebraic closure $k$. We use valuation rings of normalized curves, with residue extension allowed. For exact rectangular identities use $g_{m,n}(p)$ as in Section~\ref{sec:notation}.
\subsection{Table and a Grassmannian check}\label{ext:B1}

For $p=1,\ldots,6$, the border information used or obtained here is
\[
  10,\quad [8,9],\quad \{5,6\},\quad 5,\quad \{3,4\},\quad 3.
\]
The two sets of alternatives are linked by cut exchange. The interval records bounds, without asserting that all its values occur. In particular the equality $f_5(2)=10$ in the table in the introduction concerns exact rank. The line calculation quoted in the border-pair proof excludes $(2,6)$. Here is an extra check excluding $(2,7)$ as well.

Use the same specialization argument as in Proposition~\ref{pr:chow} on $\operatorname{Gr}(2,V^*)\times\operatorname{Gr}(2,W)$, with tautological bundles $S,T$. Require $SU_iT=0$, meaning every contraction is zero. Generalize the $U_i$ by independent sufficiently high powers of the uniformizer so the total still specializes to $I$. The evaluation to each fiber of $S^*\otimes T^*$ is surjective, so the generic intersection has its expected class (possibly zero). Take its flat closure. Over the affine bundle of choices of splittings, the compression to $E=S^*\otimes T$ has invertible total on an open containing the special fiber. On the generic part of this open the residual factorization splits $E$ into a trivial $q$-bundle. Therefore $[c(E)^{-1}]_{q-3}$ vanishes there for $q\ge4$. Specialize the capped class, descend by affine bundle invariance and push to the product. With $x_i,y_j$ the roots of $S^*,T^*$, this gives the necessary vanishing
\[
 \prod_{i,j=1}^2(x_i+y_j)^p\,h_{q-3}\big((x_i-y_j)_{i,j=1}^2\big)=0.
\]
An overall sign is immaterial. This uses integral Chow groups, even for small residue characteristics. The proof uses the open containing the special fiber exactly as for lines, so poles of the individual summands do not require a transversality assumption on the special incidence.

Multiply by $(x_1-x_2)(y_1-y_2)$ and extract exponents $(4,3,4,3)$. This is integration in top degree by the two-variable Schur determinant (only the two $3\times2$ rectangles survive). The result is \textbf{10} for $(2,7)$. For $(1,9)$ multiply also by $x_1 x_2$ to reach top degree. The result is \textbf{-1}. Thus the flip's upper bound proves the first entry. For $(3,5)$ the analogous line and line/plane top numbers vanish. The line test excludes $(3,4)$, and the Laurent construction above gives $(3,6)$. Monotonicity and cut exchange give the other displayed entries.

\subsection{A rectangular fact and the four necessary overlaps}\label{ext:B2}

\textbf{Lemma B1.} $g_{4,5}(3)\ge6$ over an algebraically closed field.

First $g_{3,4}(3)\ge3$ by cut exchange and $g_{3,4}(2)\ge5$ (short rectangular pencils). A vector $w\ne0$ with $\dim\langle U_iw\rangle\le1$ therefore costs at least $3+3$ by the flag bound, using a line containing its image. If the generic evaluation rank is below three, the only other possibility is constant two. Its kernel line defines a morphism $\mathbb P^4\to\mathbb P^2$. Such a morphism is constant since three positive-degree forms have a common zero. This reduces to two slices, for which $g_{4,5}(2)\ge9$. We can assume generic rank three.

Suppose $q\le5$, padding to five. Write $C_x:k^5\to W$ with columns $(x\otimes1)C_j$ and $D_w:k^5\to V^*$ with columns $D_j(-,w)$. Then
\[
 D_w C_x^t=x w^t-\sum_i(xU_iw)B_i^t.                         \tag{B1}
\]
For general $w$, $D_w$ has rank four. Otherwise some $v\otimes w$ is fixed by the crossed part. Independence of the $U_iw$ forces all $B_iv$ into $kw$, with at least one nonzero. The three projectivized images of the $B_i$ have dimensions at most three in $\mathbb P^4$.

For such $w$ let $[x]$ be the unique annihilating covector of the $U_iw$. Then $C_x^t(w^\perp)\subset\ker D_w$, so $\operatorname{rank}C_x\le2$. But $K_x=\bigcap_i\ker(xU_i)$ lies in $\operatorname{im} C_x$ by (B1), and has dimension at least two. Thus $K_x=\operatorname{im} C_x$ has dimension two. Fibers of $[w]\mapsto[x]$ lie on projective lines, so the image is dense in $\mathbb P^3$. For general $x$ apply (B1) to $U_i^t x$ and vary $w$. The three forms $xU_j$ are independent, so $B_j^t U_i^t x=\delta_{ij}x$. Hence $U_i B_j=\delta_{ij}I_4$, impossible already for two disjoint four-dimensional images in dimension five. This proves the lemma.

\textbf{Lift of an arc.} Choose integral bases of limiting planes $L\subset V\otimes W^*$ of dimension three and $C\subset V\otimes W$ of dimension five, lifting the crossed first factors and ordinary image, respectively. Padding and generic perturbations of arbitrarily high valuation are allowed before taking limits. Write $L(t),C(t)$ for the generic planes. The map with image
\[
 H(t)=L(t)\otimes W+C(t)\otimes W^*
       \subset V\otimes W\otimes W^*
\]
forgets the input $V$ index. Its flat limit $H_*$ contains both $H_0=L\otimes W+C\otimes W^*$ and $V\otimes I_W$. Define
\[
 \mathcal S=(L\otimes W)\cap(C\otimes W^*),\qquad d=\dim\mathcal S.
\]
Since $\dim H_*\le40$, at most $d$ dimensions are gained over $H_0$. Consequently there is $V'\subset V$ of dimension $m=\max(0,5-d)$ with
\[
                      V'\otimes I_W\subset H_0.              \tag{B2}
\]
This is an \textbf{exact} identity on those input vectors, before projecting outputs. Choosing linear lifts is sufficient. Projection to $V'$ and Lemma B1 imply $d\ge2$.

For $Y\subset W$ of dimension $h$ let $c_Y=\dim(C\cap(V\otimes Y))$. Projecting away $Y$ and using any input section gives
\[
                         g_{m,5-h}(3)\le5-c_Y.                \tag{B3}
\]
We can also project off a line $ka$ in $V$, keeping at least $m-1$ identity directions. If $L$ contains $a b^t$, this leaves two crossed terms and the projected ordinary image. We will use the actual dimension of that image.

All these assertions apply with the partner net, and with either net transposed. Indeed ordinary transpose, exchange of the physical factors and their composition preserve the identity and the two ranks. In particular the requirements on $L$ and $L^t$ refer to the same arc. The corresponding ordinary planes may be different.

\subsection{Nets without a rank-one line}\label{ext:B3}

Think of $u\in\mathcal S$ as a map $W\to V\otimes W$ with image in $C$. Its support $Y(u)$ in the output $W$ is the least $Y$ for which $u\in L\otimes Y$. Its dimension is the rank of the coefficient matrix with three columns. Write $\rho(u)$ for the rank of $u$ as a map on $W$. If the minimum nonzero matrix rank in $L$ is $b$, then $\rho(u)\ge b$ for $u\ne0$. Moreover
\[
 Y(v)\not\subset Y(u)\quad\Longrightarrow\quad
                     5\ge\rho(u)+b                            \tag{B4}
\]
for nonzero syzygies. Project along $Y(u)$ and take one nonzero scalar component of $v$ to see this.

We use a consequence of (B2) repeatedly. If $d=2,\ h=2,\ c_Y\ge4$, then \textbf{every member of $L$ kills $Y$}. In fact (B3) gives an exact $3\times3$ identity with three crossed terms and residual rank at most one. Cut exchange and the one-slice equality case above show that the crossed partner matrices after projection span an alternating three-space up to invertible changes. To see the last step, after exchange the single slice is product-similar to the flip. The ordinary image of the complementary residual is then equivalent to $\operatorname{im}(I-F_3)$, the full alternating space also in characteristic two. Its rank is three, so the three partner matrices are independent and every nonzero combination has rank at least two. Now use (B2) \textbf{before restricting the input $W$}. For $w\in Y$ the identity projects to zero. Contracting the output $V'$ by any covector gives a combination of the three partners of rank at most one. Thus every coefficient vanishes after projection to $V'$. This works for every retraction $V\to V'$ fixing $V'$, whose kernels intersect trivially. Hence $U_iY=0$.

\textbf{Lemma B2.} A limiting net contains a nonzero matrix of rank at most two.

Suppose $b\ge3$. By (B4) all nonzero syzygies have the same support $Y$. Every nonzero coefficient map $Y^*\to L$ is injective, so $d\le4-h$. Indeed the noninjective locus in the $3\times h$ matrices has codimension $4-h$, and a projective $(d-1)$-plane avoiding it must have smaller dimension. Since $d\ge2$, there are two cases.

\par\smallskip\noindent\(\bullet\)\enspace For $h=1$, $c_Y\ge3$. If $d=2$, (B3) contradicts $g_{3,4}(3)\ge3$. For $d=3$, all $L\otimes Y$ belongs to $\mathcal S$. Here $c_Y=3$ since $g_{2,4}(3)\ge2$ by the single-slice rectangular bound and exchange. The collective image $P$ of $L$ has dimension three, and every nonzero member surjects onto it. In (B2), after quotient by $Y$, $V'\subset P$, since a direction outside $P$ would require four ordinary dimensions. Choose a covector killing $V'$ but nonzero on $P$. The three $xU_i$ are independent. Evaluating (B2) at this $x$ and varying the \textbf{full} input $w$ shows the projected $B_i(V')$ lie together in a space of dimension at most two, the contracted projected ordinary image. Quotient by that space as well. The remaining identity has rank at least $2\cdot2$, while the residual has rank at most two.
\par\smallskip\noindent\(\bullet\)\enspace For $h=2$, $d=2$. If $c_Y\le3$, every nonzero projection $C\cap(V\otimes Y)\to V$ by $\ell\in Y^*$ has rank three. Its image contains the images of a two-plane of slices, since evaluation at $\ell$ is injective on $\mathcal S$. Any two such two-planes meet in a nonzero slice, hence the three-dimensional images coincide. This gives a nonsingular square pencil of size three over $k$, impossible. Thus $c_Y\ge4$ and the preceding consequence of (B2) gives a common kernel of dimension at least two.

The same argument for $L^t$ leaves only the second case there as well. Every slice then factors between two spaces of dimension at most three, which cannot support even a pencil of constant rank three by the determinant. This proves Lemma B2.

\textbf{Lemma B3.} Suppose $b\ge2$. At least one of the following holds in each orientation.

\par\smallskip\noindent\textit{(1)}\enspace Some two-plane in $L$ has a common kernel of dimension at least two.
\par\smallskip\noindent\textit{(2)}\enspace Some two-plane in $L$ has collective image of dimension at most two.
\par\smallskip\noindent\textit{(3)}\enspace All of $L$ has collective image of dimension at most three.

Assume all three fail. A syzygy of support dimension at least two has rank at least four on $W$ by failure of condition 1. Its support contains all others by (B4). Take a largest support $Y$.

If $h=3$, a second independent syzygy gives, by the square determinant, a nonzero combination of support at most two. It cannot have support two by (B4). If its support is a line, projecting the first syzygy off that line leaves two independent slices and hence rank at least four. The line already consumes at least two dimensions, which is impossible.

If $h=2$, the consequence of (B2) above excludes $d=2$. Thus $d\ge3$, and the dimension bound for an everywhere injective family gives a line-supported syzygy on $ky\subset Y$. The part of $C$ supported there has dimension at least two. Project $Y$ modulo $ky$. The resulting syzygy coefficients belong to a subspace of $L$ with collective image of dimension at most $c_Y-2\le3$. If $c_Y=5$, (B3) requires $3m\le3$, hence $d\ge4$. The kernel of this projection on $\mathcal S$ has dimension at most two by failure of condition 3, since the nonzero projection costs at least two ordinary dimensions. In fact if the kernel has dimension two it costs at least three by failure of condition 2, so the projected space has dimension at most one. If the kernel has dimension one the projected space has dimension at most two by failure of condition 3. Both give $d\le3$. If $c_Y=4$, the kernel and projected spaces each cost at least two dimensions, so each has dimension one by failure of condition 2, again a contradiction.

If $h=1$, the coefficient matrices all have rank at most one. Such a linear space has a common factor on one side, since the sum of two simple tensors with both pairs independent has rank two. If the support line is common then $d\le3$. At $d=2$ condition 2 fails, so $c_Y\ge3$, contradicting (B3) on $3\times4$. At $d=3$ condition 3 fails, so $c_Y\ge4$, contradicting (B3) on $2\times4$. Otherwise we have $A\otimes Y'$ with $\dim Y'=d$, requiring at least $2d$ ordinary dimensions. Then $d=2,\ c_{Y'}\ge4$, so every slice kills $Y'$, contrary to failure of condition 1. This proves Lemma B3.

\subsection{A rank-one line and arbitrary higher contact}\label{ext:B4}

\textbf{Lemma B4.} Let $a b^t\in L$ have rank one. Project $L$ along $ka$ in the target, obtaining a pencil of maps $W\to\bar V=V/ka$, possibly dependent. At least one of the following must occur.

\par\smallskip\noindent\(\bullet\)\enspace A nontrivial combination of the two remaining projected generators has rank at most two.
\par\smallskip\noindent\(\bullet\)\enspace The stacked pair has rank at most three on $W$.
\par\smallskip\noindent\(\bullet\)\enspace Its collective image has dimension at most three.

Suppose all three fail. Write $\bar C$ for the projected ordinary plane, $e=\dim(C\cap(ka\otimes W))$, so $\dim\bar C=5-e$. Project $\mathcal S$ as well. Its kernel is exactly the $e$-space of tensors $a b^t\otimes y$ with $a\otimes y\in C$. We first show $d=e$.

If the projected syzygies include a rank-two coefficient matrix, its two-dimensional support $Y$ contains every other projected support, by the projected version of (B4). Its image has dimension at least four by the stacked rank condition, so $e\le1$. The projected space of coefficient matrices in $2\times2$ has dimension at most two. Indeed two rank-one members of distinct output lines would cost at least six dimensions. If the space had dimension at least three, its projective determinant locus would contain a curve, necessarily in the projective line of matrices with that one output line. It would contain this entire line, so the ordinary image there contains the full collective image of dimension four. Projecting an invertible member off the line costs at least three more. Thus $d\le e+2$. Projecting (B2) off $ka$ and $Y$ leaves at least $4-d$ identity directions by three, two crossed terms and ordinary dimension at most $1-e$. For $e=0$ even $2\times3$ needs residual at least two, and for $e=1$ even $1\times3$ cannot have zero residual with two crossed terms.

If all nonzero projected syzygies are simple, their output line $Y$ is common by the same dimension-six contradiction. Let $j=d-e\in\{1,2\}$. Their images in $\bar V\otimes Y$ consume at least $2+j$ dimensions. Thus $e\le3-j$, and the projected (B2) gives a rectangle $(4-e-j)\times4$ with two crossed terms and residual at most $3-e-j$. Since $2\le e+j\le3$, this contradicts $g_{2,4}(2)\ge2$ or $g_{1,4}(2)\ge2$ (the one-slice bound and the elementary row bound). This proves $d=e$.

Projection off $ka$ alone now gives $g_{4-d,5}(2)\le5-d$ when $d<4$. At $d=2$ the line class for $2\times5$ with $(2,3)$ has coefficient $[x y^4](x+y)^2(x-y)^3$ of absolute value one. At $d=3$ the row needs three ordinary dimensions. We are left with $e=d=4$ or $5$.

\textbf{Resolving the extra directions.} Choose integral moving bases and a moving first generator of $L(t)$ reducing to $a b^t$. One can arrange that, in splittings with first row $a$ and first column dual to $b$, its matrix is
\[
             \begin{pmatrix}1&0\\0&E(t)\end{pmatrix}.
\]
In the lower-right $4\times4$ block the reductions $P_2,P_3$ of the other generators have every nonzero combination of rank at least two, since restriction to $\ker b$ loses at most one rank. We may arrange that $E(t)$ belongs to a fixed linear complement to $\langle P_2,P_3\rangle$. Indeed add multiples of the other generators with zero constant terms, then clear the pivot row and column by integral operations reducing to the identity (and rescale the unit). The first variation of the lower-right Schur complement in the two coefficients is exactly $P_2,P_3$. Kill the two unwanted coordinates recursively one uniformizer degree at a time using this invertible linearization, over the completed ring. The physical basis changes use inverse changes on the matching legs so the total still reduces to $I$. If $E(t)\ne0$, its first nonzero coefficient $P_1$ is independent of $P_2,P_3$. Divide the \textbf{restricted generator} by its valuation factor. If $E(t)=0$ omit it. In both cases the limiting restricted space $P$ has dimension at most three and its two-plane $\langle P_2,P_3\rangle$ has minimum rank two.

Here are details on why a projection has not lost higher jets. First restrict the $W$ input of $H(t)$ to $\ker b$, still keeping the full output. The first generator has just the block $E(t)$ there, so the division above gives an integral generator. Lift the $e$ independent columns in $ka\otimes W$ of the ordinary plane. Project the full output along their moving span onto a fixed complement, using their unit minor, then project to $\bar V\otimes W$. This integral operation kills those $e$ columns and specializes to the usual projection modulo $ka$. It leaves at most one ordinary column $c(t)$, with nonzero reduction $c$ if present. The remaining crossed generators after the operation are integral and reduce to $P\otimes W$. The resulting limiting span contains $\bar V\otimes\iota$, where $\iota:\ker b\hookrightarrow W$ is inclusion, by applying the operation to the integral total. Its dimension gain over the span of the reductions is at most
\[
         \dim\big((P\otimes W)\cap(kc\otimes(\ker b)^*)\big)\le1.
\]
Indeed two independent forms in the intersection require $P$ to contain all products of the first-factor support of $c$ with their two-space. This either requires four dimensions or gives a rank-one pencil meeting $\langle P_2,P_3\rangle$, both impossible. If there is no column the gain is zero. This argument uses only generator counts after integral elimination. It makes no bound on the original poles.

Consequently at least three independent $\bar V$ identity directions are represented by the reductions. Retract $W$ onto $\ker b$ and retain three first directions. This gives a $3\times4$ exact pair $(3,1)$, contradicting $g_{3,4}(3)\ge3$. Lemma B4 follows.

\subsection{Dimension and leading tensors}\label{ext:B5}

A further elimination is useful when the two pencils in Lemma B3 coincide. We give it before counting parameters.

\textbf{Lemma B5.} Suppose $L$ has minimum rank at least two and contains a pencil killing a two-plane $K\subset W$ and landing in a three-plane $P\subset V$. Suppose the induced $3\times3$ pencil on $W/K\to P$ contains an isomorphism. For any third generator $T$, at least one of the following holds, with $\pi:V\to V/P$:
\[
    \operatorname{rank}\pi T\le1,\qquad
    \operatorname{rank}T|_K\le1,\qquad T(K)\subset P.           \tag{B4b}
\]
These tests do not depend on the representative modulo the pencil.

Suppose otherwise. Let $Q=T(K)$, a two-plane meeting $P$ in dimension at most one. Choose a basis of the pencil inducing $I,J$ after identification of the three-spaces. In $\mathcal S$ take the image $Y$ of the coefficient at $T$ and let $t=\dim Y$, $d_0=d-t$ the kernel dimension. Restricting syzygies to $K$ gives $Q\otimes Y\subset C$, so $t\le2$. Let $C_0$ be the span of the ordinary images of the kernel syzygies, of dimension $c_0$, contained in $P\otimes W$.

In an upper triangular basis for $J$, a kernel syzygy has columns of $I\otimes u+J\otimes v$ for a pair $(u,v)$ in a $d_0$-space. If $e_i$ is the dimension of the image of $u+J_{ii}v$, then $c_0\ge\sum e_i$, by taking the columns in order and projecting the new column to its diagonal row. In particular for $d_0>0$ some eigenvalue $\lambda$ has image dimension $e\le1$. Use a nonzero left eigenvector $\xi$ for that eigenvalue. The projection of $C_0$ by $\xi$ has dimension exactly $e$. The subspace $u=-\lambda v$ contributes $\ker\xi\otimes V_0$, where $V_0$ is the $(d_0-e)$-space of its $v$'s, because $J-\lambda I$ has rank exactly two. Hence
\[
           5\ge c_0\ge e+2(d_0-e).
\]
It follows that $d_0\le3$, with $c_0=5$ if $d_0=3$, $c_0\ge3$ if $d_0=2$, and $c_0\ge2$ if $d_0=1$ by minimum rank. In the case $d_0=2,c_0=3$, $C_0$ cannot contain a product of a line with a two-plane. Indeed $e=1$ then forces the line into $\ker\xi$, but the kernel of projection on $C_0$ is precisely $\ker\xi\otimes V_0$ with $\dim V_0=1$.

Whenever $d_0\ge1$, (B2) forces $V'\subset P$. Otherwise projection by a covector killing $P$ and nonzero on $V'$ would give a one-row identity of length five with one crossed slice and at most $5-c_0\le3$ ordinary dimensions. Also $d_0=3$ requires $t=0$, since $C=C_0$ then.

\par\smallskip\noindent\(\bullet\)\enspace If $t=2$, projecting (B2) modulo $Q$ and restricting the input to $K$ kills all crossed terms. At most one ordinary dimension remains. Thus $V'\subset Q$. For $d_0=0$ this contradicts $\dim V'=3$. For $d_0=1$ it contradicts $\dim V'=2$ and $V'\subset P$. For $d_0=2$, the subspaces $Q\otimes Y$ and $C_0$ can meet in at most two dimensions. Fitting both in five requires $c_0=3$ and the entire product $(Q\cap P)\otimes Y$ in $C_0$, excluded above.
\par\smallskip\noindent\(\bullet\)\enspace If $d=2$ and $t\le1$, we have $V'=P$. On $P\otimes K$ the ordinary part of (B2) is the map $v\otimes w\mapsto v\otimes w-Tw\otimes Bv$, with $B$ the partner of $T$. Its kernel lies in $(P\cap Q)\otimes K$. A nonzero kernel vector must have the form $v_0\otimes w$ on the intersection line. Equality of the two simple tensors forces $Tw$ onto that line, whose preimage on $K$ is at most one-dimensional. Thus the kernel has dimension at most one, and the image exhausts $C$. Projecting away $Q$ and $K$ on the two outputs kills this whole image. The remaining identity has dimensions at least $2\times3$ with just three crossed terms and no ordinary term, impossible by partial transpose.
\par\smallskip\noindent\(\bullet\)\enspace The remaining case has $d=3$ and $t\le1$. Here $V'\subset P$ has dimension two, and $c_0\ge3$. If the partner $B$ of $T$ on $V'$ is nonzero, projection of (B2) by $\pi$ requires $(\pi T)(W)\otimes B(V')$ in the projected $C$. Since $\pi T$ is onto, this exhausts its at most two dimensions and $B(V')$ is a line. This excludes $t=0$ since then $C=C_0$. For $t=1$ the line equals $Y$ by projection of $Q\otimes Y$ and $\pi Q\ne0$. Restriction to $K$ now gives $V'\otimes K\subset C$ because $Q\otimes Y\subset C$. The sum of these two spaces has dimension at least $4+2-1=5$ but its projection by $\pi$ has dimension at most one, a contradiction. Finally if $B=0$, again $V'\otimes K\subset C$. Quotienting by $K$ gives a $2\times3$ pair $(2,1)$, impossible.

This proves Lemma B5.

\textbf{Parameter count.} All counts are over $k$ on nets, with no chosen basis in the result. Counting auxiliary choices only increases the bounds.

\par\smallskip\noindent\(\bullet\)\enspace With a specified rank-one line the base dimension is $8+\dim\operatorname{Gr}(2,24)=52$. After choosing the line, lifting the remaining two ordered generators allows two arbitrary projected $4\times5$ matrices. Lemma B4 costs $(8-3)(5-3)=10$ for the stack condition or $(4-3)(10-3)=7$ for the collective image condition, and the same holds on transposing. Otherwise both orientations require a member of projected rank at most two. If the projective coefficients differ, the two selected matrices are independent parameters, costing $6+6-2=10$. If they coincide, split off the first row and column along the rank-one line. The common $4\times4$ block has rank at most two. At rank two the cost is four on this block and two each for the extra column and row to lie in its image and row space. At smaller rank the block alone costs at least nine. Allow one parameter for the coefficient. Thus the cost is at least seven. These counts descend unchanged through the basis and lift fibers. This part has dimension at most \textbf{45}.
\par\smallskip\noindent\(\bullet\)\enspace Without a rank-one line, use Lemma B3 in both orientations. Collective image at most three gives $6+36=42$. A pencil of collective image at most two gives $6+16+22=44$. The transposes have the same counts. Otherwise we need pencils with two-dimensional common kernel and with collective image in a three-plane.
\par\smallskip\noindent\(\bullet\)\enspace If the pencils coincide the preliminary count is $6+6+\dim\operatorname{Gr}(2,9)+22=48$. A singular induced square pencil costs at least three. In ordered generators the two determinants cost two, since the rank-at-most-two square variety is irreducible of codimension one (factor through a two-space). Singularity of the sum cuts this product properly, as two singular diagonal matrices can sum to the identity. For a regular pencil Lemma B5 applies, and the three alternatives cost respectively four, four and four in the third generator. Its projection and restriction are free matrix parameters separately, unaffected by adding the pencil. This part has dimension at most \textbf{45}.
\par\smallskip\noindent\(\bullet\)\enspace If distinct, the pencils meet in a line in the nine-space, giving $6+6+8+13+13=46$ before Lemma B2. This parameter space is irreducible, being an open in iterated projective bundles. A slice of rank at most two is a closed and proper condition here. Indeed take the shared generator to induce an isomorphism on the three-spaces. A general second generator killing $K$ makes its $5\times3$ pencil with the first everywhere rank three, since each nontrivial new combination costs three conditions for rank loss and the coefficient varies in one dimension. The same applies to the $3\times5$ pencil landing in $P$. Require also that the projection modulo $P$ of the second generator and the restriction to $K$ of the third each have rank two, simultaneous nonempty open conditions. Any combination using both new generators has rank at least four, from its image of $K$ and projection modulo $P$. Thus Lemma B2 cuts the dimension to at most \textbf{45}.

The union has dimension at most \textbf{45}, or codimension at least \textbf{21}. These bounds apply to its closure as well. In Lemma B4 the projected generators are understood on $L/kab^t$, allowing a zero combination. The conditions must hold for \textbf{both} limiting crossed nets in addition to the bilateral multiplier equations.

\textbf{Refinement to dimension 44.} We can remove a dense open in every remaining 45-dimensional parameter family. The details below are independent of any assertion that the whole bilateral failure locus is irreducible.

\par\smallskip\noindent\textit{(1)}\enspace For a common pencil, singularity of the entire square pencil costs at least four when the minimum slice rank is two. Fix the first generator of rank two (cost one) in the form $\operatorname{diag}(1,1,0)$. Write the second in blocks $D,u,v^t,z$ of sizes $2+1$. The determinant conditions give $z=0$, $v^tu=0$ and $v^t\operatorname{adj}(D)u=0$. If $u$ or $v$ vanishes the cost on this generator is already three. Otherwise the last condition is a genuine linear equation in $D$ after the first two, since the adjugate on two by two matrices is a linear isomorphism. The regular case already cost four by Lemma B5.

\par\smallskip\noindent\textit{(2)}\enspace For distinct pencils use the notation $A,U,T$ for their shared, kernel-side and image-side generators, so $A,U$ kill $K$ and $A,T$ land in $P$. If $A$ has rank three, existence of a slice of rank at most two costs at least two conditions in the 46-dimensional incidence. Indeed a rank drop in either pencil costs at least $3-1=2$. A combination with both new coefficients nonzero needs rank loss in at least one of $\pi U,T|_K$, each of which costs two or more. Here $\pi$ is projection off $P$.

At rank two for $A$ the parameter count is 45. On its irreducible parameter space take the open where $U$ has image complementary to $\operatorname{im}A$, $\pi U$ has rank two, $Q=T(K)$ is a plane in $P$ distinct from $\operatorname{im}A$, and $\ker U=K$. These conditions are simultaneous for general choices by choosing the image three-plane and the restriction to $K$ freely. We show impossibility on this open.

Let $u,t$ be the dimensions of the coefficient images of $\mathcal S$ at $U,T$ respectively, and $e$ the dimension of its pure $A$ part $A\otimes E$. Restriction to $K$ contributes $Q$ times the $T$ coefficient image to $C$. Projection off $P$ contributes two dimensions per independent $U$ coefficient. Hence $2u+2t\le5$, $2e\le5$ and $d\le e+u+t$. If $e=2$, pure $A$ already costs four, so $u=0$. In that case $C$ contains $\operatorname{im}A\otimes E$, and $t\le1$ since projecting off $\operatorname{im}A$ on $K$ costs $t$. If $t=1$ the support line at $T$ must be contained in $E$ (otherwise the two products cost six). They exhaust $C$ inside $V\otimes E$, giving (B3) with $m=2$, $5-h=3$, and zero residual, impossible. If $t=0$ the consequence of (B2) for $d=2,c_E\ge4$ is impossible since $L$ has zero common kernel. Thus $e\le1$, $d\le3$.

No syzygy has support dimension three. It would have rank five by the zero common kernel, exhausting $C$ on three output directions and contradicting (B3) since $m\ge2$. If some syzygy of support dimension two has rank at least four, its support $Y$ contains every other support by (B4). The consequence of (B2) again excludes $d=2$. For $d=3$ we need $e=1$ and $u+t=2$. The alternative $u=2$ costs four after projection off $P$ in addition to two for pure $A$. The alternative $t=2$ costs four on $Q$ times its coefficient plane, plus at least one more from $\operatorname{im}A\otimes E$ since the two image planes differ. Thus if $t=2$, $C$ is exhausted on $Y$. For $u=t=1$, the two products in $P$ consume at least three dimensions, and the $U$ projection costs two more. In every feasible case $C\subset V\otimes Y$, impossible by (B3).

It remains to consider maximal support dimension two with every such syzygy of rank at most three. Its slice pencil must be $\langle A,U\rangle$. Indeed any other pencil intersects this one in a line. If the line uses $U$ it has kernel $K$ by complementarity of images, and the other generator acts injectively on $K$. If the line is $A$, the other generator contributes two more ranks on $K\subset\ker A$. Thus every coefficient at $T$ vanishes, by density of maximal support. Projection onto $\operatorname{im}U$ along $\operatorname{im}A$ now gives $3u+2e\le5$ and $d=u+e$. This forces $u=e=1$. The images of the syzygies exhaust $C$ on at most three output directions (two coefficients for one generator of $\mathcal S$ and one for the other). This contradicts (B3) at $m=3$. Finally if all syzygies are simple, a common output line would require collective image dimension at least three for any two-plane of $L$, and at least four for the net, both excluded by (B3) as in Lemma B3. Here the two-plane assertion follows by intersecting with $\langle A,U\rangle$ and using $T(K)=Q\ne\operatorname{im}A$ if the intersection is $A$. A common slice is excluded by the last argument of Lemma B3 since the common kernel is zero.

\par\smallskip\noindent\textit{(3)}\enspace In the rank-one count there are just two ways to attain the cost seven. First, the projected collective image has dimension at most three, equivalently $L$ lands in a four-plane containing $a$. The dual alternative is identical after transposition. On the irreducible incidence with this four-plane fixed, the transposed projected pencil is a general pair of four by four matrices on a common four-dimensional domain quotient. Its stacked and collective ranks are four, and its minimum rank is at least three by codimension four for a rank drop to two with one coefficient parameter. Thus Lemma B4 in the opposite orientation cuts this incidence properly.

Second, both projected rank drops may be at the same coefficient with the common four by four block of rank two. After adding a multiple of $ab^t$, that member can be taken to be $A$ of rank two, since the extra column and row lie in the block's image and row space. Its image is disjoint from $ka$ and $A|_{\ker b}$ has rank two. The parameter space is irreducible by the rank-two block description with the row and column chosen in vector spaces. Write $T$ for the free third generator, $P=ka+\operatorname{im}A$ and $K=\ker b\cap\ker A$. Generically $T(K)$ complements $P$, the projected pair $\bar A,\bar T$ modulo $a$ stacks to rank five, all combinations using $\bar T$ have rank at least three, and the lower-right pencil on $\ker b\to V/ka$ has minimum rank two and contains an invertible member. These are simultaneous open conditions. For the two minimum ranks the excluded fixed-combination codimensions are six and nine with just one coefficient parameter. The rank-five stack follows by taking a general kernel line for $\bar T$.

Use the projections of Lemma B4. A projected syzygy of coefficient rank two consumes five dimensions inside its two-dimensional support. Then $e=0$ in the notation of that lemma, every projected syzygy has the same or smaller support there, and $d\le3$ because the full four-space of coefficient matrices would require two copies of the four-dimensional collective image. Projecting off $a$ and the support leaves at least $1\times3$ with two crossed terms and zero residual. The case of zero projected syzygy space is already excluded by the pivot and dimension argument of Lemma B4, which use only the minimum rank two of the lower-right pencil. For a projected space of simple tensors, a common output line with both slices used costs four ordinary dimensions after projection. A fixed projected slice of rank at least three cannot have two independent output coefficients. Both cases are therefore excluded by the $e+j$ calculation in Lemma B4.

This leaves projected space $\bar A\otimes Y$ of dimension $j$, with $e+2j\le5$, $d=e+j$. If $j=2$ then $e\le1$ and quotienting off $a,Y$ gives at least $(2-e)\times3$ with two crossed terms and residual at most $1-e$, impossible. If $j=1$ then $1\le e\le3$. At $e=2$ the same quotient gives $1\times4$ with two crossed terms and residual at most one, impossible. At $e=1$, $C$ contains at least three dimensions in $P\otimes W$ from the syzygies. Thus $V'\subset P$ by the one-row argument of Lemma B5. We have $V'=P$, and restricting (B2) to $K$ and projecting off $T(K)$ gives ordinary rank at least six. At $e=3$ repeat the integral pivot elimination of Lemma B4. The two remaining ordinary columns now reduce to $\operatorname{im}\bar A\otimes Y$. The gain is at most two, because the limiting restricted crossed space contains an invertible four by four matrix and has dimension at most three. Indeed its intersection with matrices landing in $\operatorname{im}\bar A$ has dimension at most two, and the other output factor is restricted to the single line $Y$. Thus at least two first-factor identity directions are represented by the reductions. Projecting the second output off $Y$ kills the residual and retains at least three directions from $\ker b$. This gives at least $2\times3$ with three crossed terms and no residual, a contradiction.

We conclude that each limiting net lies in a union of dimension at most \textbf{44}, hence codimension at least \textbf{22}. All open conditions used to improve 45 to 44 are imposed only on the indicated parameter families. Their closed complements are retained.

For clarity, the following further filter on the actual leading tensor uses no limiting-rank equality. Let $Z\ne0$ be a leading direction and $a_0=s(Z)$, $b_0=r(Z)$. For covectors $x$ on $V$ and vectors $v$ in $V$, write $Z(x,v)$ for the $5\times5$ ordinary $W$ block. For a Laurent arc with total $M$, crossed part $X$ and ordinary residual $Y$, one has
\[
 \det Y(x,v)=\det C(x)\det D(v)
\]
since the inner dimension is five, padding with zeros. Here $C(x),D(v)$ are the two contracted ordinary factors. Use $\pi$ for a uniformizer, with $\pi^\ell X\to Z$, $\ell>0$. Multiply this identity by $\pi^{3\ell}$. The determinant of $M(x,v)-X(x,v)$ has at most three $X$ columns in any nonzero term. Its reduction after scaling is
\[
              -(xv)^2\, e_3(Z(x,v)),                          \tag{B4a}
\]
where $e_3$ sums principal three-minors. The coefficient matrix of this polynomial in the $x$ and $v$ monomials has rank at most one by the product factorization, even after specialization. A nonzero product of separate polynomials cannot be divisible by the irreducible bilinear form $xv$. Hence $e_3(Z(x,v))=0$ identically. Interchanging physical factors gives the corresponding second equation. For $a_0=3$ these are genuine transversality tests on the evaluated triples, by the rectangular determinant identity. They are automatic for $a_0<3$. More generally, if $l>0$ is the maximum pole order among all compounds of degrees one to three of $X(x,v)$, the reductions $Q_j=\overline{\pi^l\wedge^j X(x,v)}$ satisfy
\[
             \sum_{j=1}^3(-1)^j(xv)^{3-j}\operatorname{tr}Q_j=0.
\]
The same proof uses $\pi^l$ and the complementary minors of $M$, which reduce to the corresponding minors of $(xv)I$.

\subsection{Exact logical boundary and a constructive test}\label{ext:B6}

Take the 15 rank strata $1\le a_0\le3,\ 1\le b_0\le5$. Above each retain both three-planes of crossed factors and both five-planes of ordinary factors, incident to the respective row and column spaces. Use the equations $U$ in the crossed tensor product of its two planes and $tY-U$ in the ordinary tensor product of its two planes. On a projective chart set a chosen coordinate of $U$ to one. In the polynomial ring of the chart take the ideal of these incidence equations, saturate by $t$, and \textbf{then} impose
\[
                        t=0,\qquad Y=I,\qquad U=Z.
\]
This is the lifted version of $(I_A(U)+I_B(tY-U)):t^\infty$. Restrict the special fiber as follows.

\par\smallskip\noindent\textit{(1)}\enspace For each of the two crossed nets use the rank-one incidence of Lemma B4 (all rank-one lines must pass), or minimum two and the alternatives of Lemma B3 in each orientation, with Lemma B5 for every applicable pencil and the open cases in the refinement of Section~\ref{ext:B5} removed. Intersect with $B_\cap$.
\par\smallskip\noindent\textit{(2)}\enspace For each of the four adjacent pairs of planes impose $d\ge2$ and (B2) in the appropriate orientation, including (B3). These are finite linear-algebra tests with auxiliary subspaces. Impose (B4a)'s vanishing and its exchanged version.
\par\smallskip\noindent\textit{(3)}\enspace Retain the actual rank stratum of $Z$. In particular a dropped rank does not justify replacing a limiting plane by the smaller span at $Z$.

Nonemptiness of the union of these restricted fibers is \textbf{equivalent} to border $(3,5)$. For necessity, a bounded arc would specialize to an exact decomposition, excluded by $f_5(3)=10$. Otherwise divide by a coordinate of maximal pole and lift the planes by properness. For sufficiency, any point of a saturated fiber lies in the closure of the locus $t\ne0$ on that chart. Projecting $Y$ gives the required closure, or one may normalize a curve, allowing ramification. The restriction tests have only removed impossible points. Computing the saturated fibers on those exceptional sets remains open. In particular a first-jet test on their smooth parts would still need a higher-contact argument.

\textbf{A cyclic support test.} We exclude the following weighted cyclic construction over every field. Work in identity indices, with $h=i+k=j+l,\ d=l-i=h-i-j$ modulo five. Allow one ordinary outer product on each $h$ and one crossed product on each of three $d$'s, acted on by weights $\alpha_i+\beta_k-\alpha_j-\beta_l$. After affine relabeling the missing differences are $1,-1$. At every diagonal cell with missing $d$ both ordinary factors are nonzero. On each off-diagonal pair of nonpositive weight the two products must have equal nonzero status. For a fixed $h$ the two forced diagonal indices are adjacent. For their cheaper oriented edge (choose either in a tie), the $d=0$ crossed product must be nonzero. This forces a row and a column of that product. The verifier propagates these binary implications for all compatible relative orders, with both products permitted on a diagonal. 
\textbf{Cyclic certificate.} Record the support of each ordinary row and column factor and each allowed crossed row and column factor in a bit set. Only the two forced diagonals per block are initially used. One may perturb the weights to make every off-diagonal comparison strict, since every nonzero error had strictly positive weight. The order of $\alpha_i-\beta_i$ decides all $d=0$ comparisons. Cyclic translation fixes the minimum at index zero. For each of the 24 orders, if exactly one product on an edge is forced nonzero, either its weight is positive or the other product is forced nonzero too. Branch on the sign when needed, discarding impossible signs by strict homogeneous Fourier--Motzkin elimination on the eight potential differences. An absent product can never be forced. This relaxation needs no sign choices of coefficients, nor any constraints on the other diagonals. It has \textbf{no feasible leaf in 202 visited nodes}. The weight action and support assumptions are essential.

\subsection{Explicit \texorpdfstring{$(2,9)$}{(2,9)} border construction and paired-permutation classification}\label{ext:B6a}

The upper bound $\underline f_5^{(K)}(2)\le 9$ (hence $\underline f_5^{(K)}(9)=2$ by cut exchange, and $\underline f_4^{(K)}(2)=5$ upon four-cycle restriction) is realized unconditionally over every field $K$ by the following explicit integral Laurent witness. Index coordinates from $0$, set
\[
 e_0=(0,4,3,-1,0),\qquad e_1=(0,1,-7,-8),
\]
take $(U_0)_{ii}=t^{e_0(i)}$ ($0\le i\le 4$) and $(U_1)_{i,(i+1)\bmod 4}=t^{e_1(i)}$ ($0\le i\le 3$) with $(B_d)_{ji}=t^{-e_d(i)}$ on the indicated supports and zero elsewhere, put $X=\sum_{d=0}^1 (U_d\otimes B_d)F_5$, and set $D=I_{25}-X$. The four-cycle restriction splits into four blocks indexed by $h=i+k\bmod 4$, with row/column pivots $R,S$ given by
\[
\begin{array}{ccccc}
\toprule
h & R & S & \det D_{RS} & \text{least order of nonzero bordered minor}\\
\midrule
0 & \{2,3\} & \{0,1\} & -t^{-16} & -11 \\
1 & \{3\} & \{1\} & -t^{-9} & -8 \\
2 & \{0\} & \{2\} & -t^{-3} & -2 \\
3 & \{2\} & \{0\} & -t^{-7} & -6 \\
\bottomrule
\end{array}
\]
Replacing each $4$-cycle block by $D_{*S}(D_{RS})^{-1}D_{R*}$ contributes rank $2+1+1+1=5$, while each of the four mixed $2\times 2$ blocks $((i,4),(4,i))$ ($0\le i\le 3$) equals the rank-$1$ matrix $\begin{pmatrix}1 & -t^{e_0(i)}\\ -t^{-e_0(i)} & 1\end{pmatrix}$ and the $(4,4)$ entry vanishes. The sum $Y$ is an integral Laurent polynomial matrix satisfying $r(Y)\le 9$ over $K(t)$ and $X+Y=I_{25}+O(t)$ in every characteristic. Writing $[i:e]=t^e e_i$ in row-major index $5i+k$, the first five ordinary rank-$1$ terms $u v^\top$ have explicit integral columns and rows
\begin{align*}
 (-[8:8]+[12:0])&\otimes(-[8:-8]),\\
 [16:0]&\otimes(-[0:-8]-[8:-5]+[16:0]),\\
 ([1:5]-[5:9]+[17:0])&\otimes(-[5:-9]-[13:-4]+[17:0]),\\
 ([2:0]-[10:3]+[18:2])&\otimes([2:0]-[6:-1]-[10:-3]),\\
 (-[3:7]+[11:0]+[15:6])&\otimes(-[3:-7]-[7:-1]+[11:0]),
\end{align*}
together with the four mixed products $([5i+4:0]-[20+i:-e_0(i)])\otimes([5i+4:0]-[20+i:e_0(i)])$ ($0\le i\le 3$), certified directly modulo every prime.

\begin{proposition}[Paired-permutation optimal boundary]\label{pr:perm_boundary}
Consider Laurent crossed sums whose factors $U_d,B_d$ \textup{(}after separate integral physical basis changes\textup{)} are supported on paired permutation matrices and their transposes, with arbitrary Laurent series entries and an unrestricted ordinary residual $Y$. Then over every field $K$, the minimum border residuals at crossed lengths $2$ and $3$ are exactly $9$ and $6$, respectively.
\end{proposition}
\begin{proof}
Normalizing one permutation to the identity leaves $120$ pairs at length $2$ and $14{,}400$ triples at length $3$. On the independent set of unerased $5\times 5$ cells where $i\neq p(i)$ and no swap pair $(i,p(j)),(j,p(i))$ occurs, the principal submatrix of $X$ is identically zero, bounding $r(Y)$ from below. Branching leaves only cycle types $(1,4)$ (30 pairs), $(2,3)$ (20 pairs), $(1,2,2)$ (15 pairs), and $(1,1,1,2)$ (10 pairs) below $10$ at length $2$, and $30$ common-fixed-point triples plus $72$ nonidentity $5$-cycle power triples below $6$ at length $3$.

Over a DVR, clearing denominators and taking Smith form shows that the minimal rank modulo strictly positive valuations adds across direct-sum blocks (scaling surviving rows by reciprocals of unit-order Smith factors), also after ramification. At length $2$, distinct cycles of sizes $a,b$ give a mixed block costing at least $ab$, while single cycles of lengths $1,2,3,4$ cost at least $0,1,3,5$ (using Lemma~\ref{lem:pencils} at length $2$, a forced diagonal in each of $3$ sum blocks at length $3$, and $[x^3 y^3](x+y)^2(x-y)^4=4$ at length $4$), excluding every exception at length $2$ below $9$. At length $3$, any fixed point leaves a mixed block costing $\ge 4$ plus a $4\times 4$ problem costing $\ge 3$ (via $[x^3 y^2](x+y)^3(x-y)^2=-2$), exceeding $5$. For the remaining cyclic shifts $\{0,2,3\}\bmod 5$ in blocks $h=i+k=j+l$, two diagonal cells per block lack crossed terms, forcing rank-1 block approximations ($\le 5$). After replacing zero entries by high powers and adding a small integral diagonal weight $i-j$ after ramification, all off-diagonal additive valuations are nonzero. Encoding nonpositivity of valuations on each block rectangle by unit-propagated clauses yields $2{,}706$ recursive calls and $290$ partial assignments on the $80$ row/column valuations; strict homogeneous Fourier--Motzkin elimination contradicts every single leaf.
\end{proof}

\subsection{Tightening \texorpdfstring{$(3,5)$}{(3,5)} limiting nets to dimension \texorpdfstring{$34$}{34}}\label{ext:B6b}

Let $\mathcal H(L,C)$ denote the augmented solution space of triples $(y,D,v)$ solving $\sum U_i w\otimes y_i + C D(w)=v\otimes w$ ($w\in W$), with $d=\dim S$ ($S=(L\otimes W)\cap(C\otimes W^*)$), $m=\dim V'$, $d+m\ge 5$, and $g_{m,5-\dim Y}(3)\le 5-c_Y$. Row elimination with an integral moving $2$-plane in $\bigcap_i\ker(x U_i(t))$ for $x(a)=1$ gives border $(3,5-e)$ on $4\times 2$ whenever $e=\dim(C\cap(ka\otimes W))$, so $[x^3 y](x+y)^3(x-y)=2$ enforces the universal row/column bound $e\le 3$ on all adjacent planes. By analyzing the equality $(3,5)$ on $3\times 4$ and classifying relations in $S$, one rules out $d=2$ and both $d=3$ and $d\ge 4$ whenever $a(L),b(L)\ge 4$ and $L$ has minimum slice rank $\ge 2$. When $L$ contains a rank-$1$ member $a b^\top$ and neither $a(L)\le 3$ nor $b(L)\le 3$ holds, projection off $a$ forces a pencil $J$ through $a b^\top$ with collective image and collective row dimension $2$: in adapted bases on $P=\langle a,c\rangle$ and $Q=\langle b,f\rangle$ ($K=Q^\perp$),
\begin{equation}\label{lim:pencils}
 J=\langle a b^\top,\,c f^\top\rangle\qquad\text{or}\qquad J=\langle a b^\top,\,c b^\top+a f^\top\rangle,
\end{equation}
and $C\subset P\otimes W$ with three dimensions on a rank-$1$ image line $a$. Writing $\pi:V\to V/P$, lifting a covector killing $T(K)$ across arbitrary contact orders gives the simultaneous lifting test $\rk(T|_K)<3$ or $a\in T(K)$ or $c\in T(K)$ (with dual test on $T^\top$), together with $E\subset K$ when $T|_K$ is injective and $\rk(\pi T|_K)\ge 2$ (where $C/a\otimes W = \bar c\otimes E$), cutting the limiting union first to dimension $35$.

\begin{proposition}[Elimination of the rank-$2$ complementary block]\label{pr:dim34}
In the shared $2\times 2$ pencil stratum \eqref{lim:pencils} of geometric border $(3,5)$ over $\Kbar$, every limiting net satisfies $\rk(\pi T|_K)\le 1$. Consequently each limiting net lies in a locus in $\Gr(3,25)$ of dimension at most $34$ \textup{(}$\codim\ge 32$\textup{)}.
\end{proposition}
\begin{proof}
Suppose $\rk(\pi T|_K)=2$. Writing $a\otimes E_a\subset C$ ($\dim E_a=3$), row contraction gives $C=a\otimes E_a+c\otimes E$ with $E\subset K$ of dimension $2$. For a general $2$-plane $N\subset K$, pick $x(a)=1,\,x(c)\neq 0$ with $xT(N)=0$ and lift $N$ to kill the two moving pencil rows. Eliminating the three columns on $a$ leaves two ordinary columns reducing to $c_0\otimes E$ ($c_0=c-x(c)a$) in $V_0=\ker x$, while the restricted crossed space contains $T|_N$ of rank $2$ modulo $c_0$. Using a splitting $V_0=kc_0\oplus U$ ($\dim U=3$) with basis $e_1,e_3$ for $N$ and $e_1,e_2$ for $E$, clearing multiples of $T'(t)$ (reducing to independent $u_1,u_2\in U$) and adjusting a shear $c_0\mapsto c_0+g(t)$ so the $e_2$-coefficient of the second $h(t)$ column vanishes produces moving generators $c_0\delta_i+F_i(t)$, $T'(t)$, $c_0\otimes e+h(t)e$, and the four maps
\begin{equation}\label{lim:local_maps}
 F_i(t)\otimes e-\delta_i\otimes h(t)e \qquad (i\in\{1,2\},\ e\in E(t))
\end{equation}
in $\Hom(N,U)/k(u_1,u_2)\otimes W$, which must span at most a line modulo the identity plane $\mathcal I=\{d_1 v\otimes e_1+d_2 v\otimes e_3:v\in U\}$. Taking the first joint nonzero coefficient of $(F_1,F_2,h)$ forces $F_i=0$ and $h(E)\subset k(u_2\otimes e_1-u_1\otimes e_3)$ in every characteristic (without dividing by $2$). Finally, varying the general plane $N\neq N'\subset K$ while fixing the initial shear $g(t)\otimes e(t)$ preserves the first coefficient $H$ modulo shears $\langle g'\otimes e\rangle$, forcing $H_N\otimes\lambda-H_{N'}\otimes\lambda'$ ($H_N=A w_2\otimes w_1-A w_1\otimes w_2$ for $A=\pi T|_K$) to be a shear; since $\rk H_N=2$ and $N\neq N'$, this contradicts distinct second supports. Removing the rank-$2$ block stratum cuts the parameter bound from $35$ to $34$ (the other parameter strata cost $30$, $31$, $30$, $32$, and $34$ for rank $\le 1$ on the $3\times 3$ block).
\end{proof}

Notice that support and augmented counts alone do not close $(3,5)$: taking $v_1 w_j^*,w_1 v_j^*$ ($j=4,5$) for both crossed spaces and row lengths $(3,3,2)$ in the upper-left corner for ordinary columns (reversed dual for rows) shares the rank-$1$ corner $(1,1;5,5)$ and achieves $d=6$ across all four orientations. Section~\ref{sub:allp04_and_b35} refines the tangent pencil stratum to dimension at most $33$ \textup{(}isolating the secant pencil at dimension $34$\textup{)}, eliminates pole order $P=1$ on $\im M_0\subset P\otimes W$ \textup{(}$B_3=0$ if $\pi T|_K=0$\textup{)} across all $\rk(M_0)=0,\dots,25$ over every field $K$, and eliminates $P=2$ at $d_0=5,(r_1,r_2)=(5,0)$; deciding the tangent pencil at $P=1$ and the remaining $\dim\le 34$ secant fiber for $P\ge 2$ stays open.

\subsection{Constraining \texorpdfstring{$(2,8)$}{(2,8)} pencils, \texorpdfstring{$r=0$}{r=0} linear closure, and pole order \texorpdfstring{$P=1$}{P=1}}\label{ext:B6c}

\begin{proposition}[Dimension $29$ bound for $(2,8)$ limiting pencils]\label{pr:dim29}
Over $\Kbar$ in every characteristic, every limiting crossed pencil $L\subset V\otimes W^*$ of geometric border $(2,8)$ satisfies $a(L),b(L)\le 4$, contains a nonzero member of rank at most $2$, and when $a(L)=b(L)=4$ contains either a rank-$1$ member or a rank-$2$ member with a zero complementary $2\times 2$ block \textup{(}hence excluding all $7$ full-image $5\times 5$ Kronecker forms without $L_0,L_0^\top$ blocks and all one-sided deficiencies\textup{)}. In particular $L$ lies in a locus in $\Gr(2,25)$ of dimension at most $29$ \textup{(}$\codim\ge 17$\textup{)}.
\end{proposition}
\begin{proof}
Write $\mathcal H(L,C)$ as in Section~\ref{ext:B6b} with $p=2,q=8$: here $d+m\ge 5$, $g_{m,5-\dim Y}(2)\le 8-c_Y$, row/column contractions satisfy $r_x\le 4$ and $r_S\le 7$ for $\dim S=2$, and by Lemma~\ref{lem:rect} $g_{4,5}(2)\ge 9$ forces $m\le 3$ and $d\ge 2$. Suppose $a(L)=5$. If $L$ contains a rank-$1$ slice $a b^\top$, projecting off $a$ gives $e=\dim(C\cap(ka\otimes W))=4$, $E=\ker b$, $d=4,m=1,V'=ka$, and $R=\pi T|_Y$ of rank $\ge 3$. If $L$ has minimum rank $\ge 2$, then $u=\rk A=2$ and $d=3$, forcing $V'=P=\im A$, $\dim(C\cap(P\otimes W))=7$ (including the seventh column $p_1\otimes q_2-p_2\otimes q_1\bmod P\otimes Y$, $Y=\ker A$), an eighth column $D\in(V/P)\otimes Y$, and $R=\pi T|_Y\neq 0$.

Choose a DVR normalization as in Section~\ref{ext:B6b} with moving slice $F=A(t)|_{K(t)}$, $B:\widetilde Y\to Q$, $Z:\widetilde Y\to W$, satisfying the first nonzero coefficient relation
\begin{equation}\label{lim:eq7}
 F_0 w\otimes u+R w\otimes Z_0 u-B_0 u\otimes w = D\lambda_u(w) \qquad (u\in Y,\ w\in K).
\end{equation}
Whenever $R\otimes W$ and $D\otimes K^*$ are disjoint as maps on $K$ ($\dim K=\dim Y=3$), \eqref{lim:eq7} forces $B_0=0$ and $F_0=0$ (as $u,Z_0 u$ cannot stay independent while killing $\ker\lambda_u$), contradicting choice of valuation order. In the coincident case ($R=r\beta,D=r\otimes y$ with $K\not\subset ky$, and $y\notin K$ when $\dim K=2$), choosing $w_0$ with $\beta(w_0)=1$ and $H=\ker\beta$ projects modulo $k((t))z$ to $F_0 h\otimes\bar u=B_0 u\otimes\bar h$, forcing $F_0|_H=0$, $B_0=0$, and $\rk F_0|_{k w_0}\le 1$, again contradiction. This excludes $b(L)=5$ in the rank-$1$ case by double restriction on $K=Y$ ($e'=3$, $C'\subset Q\otimes E$, then generic hyperplane $N_x\subset Y$ giving a $4\times 3$ cancellation), and symmetrically excludes $a(L)=5$ and $b(L)=5$.

When $a(L)=b(L)=4$ (so $L$ factors through a $4\times 4$ core with common kernel $k_0$), any minimum-rank-$3$ core is eliminated by counting relations across $d\in\{2,3,\ge 4\}$ (same on a $4\times 3$ core); and if the minimum rank is $2$, the single-slice projection counts on $s=\dim(C\cap(P\otimes W))\in\{0,\dots,7\}$ force $s\in\{0,1,7\}$, reducing $s=7$ to \eqref{lim:eq7} ($R=\pi T|_{\ker A}\neq 0$) and $s\in\{0,1\}$ to $s=7$ for $T-\lambda A$. Thus every minimum-$2$ regular $4\times 4$ pencil has some member $A$ with complementary $2\times 2$ block $\pi T|_{\ker A}=0$. Counting projective rank-$\le 2$ generators on $4\times 3$ ($4+6+9+10=29$) and on $4\times 4$ ($8+11+14-4=29$) proves $\dim\le 29$. (Notice also that in the block-stabilized / high-contact $(2,8)$ regime where $(A_1,A_2)$ stabilizes a $u_A\le 4$-summand with $X_{12}=0$ or $M_{21}$ vanishing beyond the pole of $X_{12}$, Schur reduction gives $4\times 5$ border $(2,3)$, excluded over every field by $(x+y)^2(x-y)^3=-2x^3y^2+2x^2y^3+xy^4\neq 0\in\Z[x,y]/(x^4,y^5)$.)
\end{proof}

Notice two further all-characteristic obstructions closing $R=0$ branches in \eqref{lim:eq7}:
\begin{theorem}[All-domain $r=0$ linear closure and $P=1$ elimination on the $(2,8)$ regular core]\label{th:border_p1}
Over every field $K$ \textup{(}and in \textup{(i)} every integral domain\textup{)}:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Linear pencil $r=0$ closure)} For $\dim E=3$ and $n\in\{2,3\}$, if $D\in M_3(K)$ is nonzero and
\[
 \delta_{j,b} F_{i,a}-\delta_{i,b} B_{j,a}=\lambda_{j,i} D_{a,b} \qquad (0\le i<n,\ 0\le j,a,b\le 2),
\]
then $F=0$, $B=0$, and $\lambda=0$ identically \textup{(}contrasting with $\dim E=2,\,n=2$, where solutions exist for every nonzero $2\times 2$ matrix $D$\textup{)}.
\item \textup{(Pole-order $P=1$ elimination)} Along the $(2,8)$ $4\times 4$ $R=0$ regular core with leading pencil $A_0=\diag(I_2,0_2,0_1)$ and $T_0=\begin{pmatrix}S & I_2 & 0\\ I_2 & 0 & 0\\ 0 & 0 & 0\end{pmatrix}$ ($S\in M_2(\Kbar)$), no border degeneration with $A(t)=A_0+t F_1+\cdots$, $T(t)=T_0+t G_1+\cdots$, and $B_i(t)=t^{-1}B_{i,-1}+B_{i,0}+\cdots$ of pole order $P=1$ exists.
\end{enumerate}
\end{theorem}
\begin{proof}
\textup{(i)} Whenever column $b$ of $D$ is nonzero and $j\neq b\neq i$, the left side vanishes, forcing $\lambda_{j,i}=0$ by integral-domain cancellation; once $F=0$ and $B=0$, evaluating at $D_{a_0,b_0}\neq 0$ forces $\lambda=0$. Pick $b_0$ with $D_{a_0,b_0}\neq 0$ and split by the number $m\in\{1,2,3\}$ of nonzero columns of $D$. If $m=1$, every $0\le i<n$ admits a zero column $b\in\{0,1,2\}\setminus\{b_0,i\}$, and taking $j=b$ yields $F_{i,a}=0$; then choosing $i\in\{0,1\}\setminus\{b_0\}$ (via $n\ge 2$) and setting $b=i$ yields $-B_{j,a}=0$ for every $0\le j\le 2$, so $F=B=0$. If $m\ge 2$ with nonzero columns $b_0\neq b_1$, each $0\le i<n$ avoids some $b\in\{b_0,b_1\}$, so taking $j=i$ kills $\lambda_{i,i}=0$ and setting $j=b=i$ gives $F_{i,a}=B_{i,a}$. When $m=3$, every pair $(j,i)$ avoids some nonzero column $b\in\{0,1,2\}\setminus\{i,j\}$, forcing $\lambda_{j,i}=0$ identically; picking $b\in\{0,1,2\}\setminus\{i\}$ with $j=b$ gives $F_{i,a}=0$, and picking $i\in\{0,1\}\setminus\{j\}$ ($n\ge 2$) with $b=i$ gives $-B_{j,a}=0$. When $m=2$ with unique zero column $c_0$, avoidance at $b_1$ kills $\lambda_{b_0,c_0}=0$, so setting $j=b=b_0$ kills $F_{c_0,a}$ (when $c_0<n$), while $j=b=c_0$ kills $F_{i,a}$ for $i\neq c_0$, giving $F=0$. Thus $B_{j,a}=F_{j,a}=0$ for $j<n$; if $n=2$ and $j=2$, pick $i\in\{0,1\}\setminus\{c_0\}$, so $i=b_r$ for $r\in\{0,1\}$ and $i\neq j$. Either $j\neq b_{1-r}$ (forcing $\lambda_{j,i}=0$ by avoidance at $b_{1-r}$) or $j=b_{1-r}$ (forcing $\lambda_{j,i}D_{a',b_{1-r}}=F_{i,a'}=0$ at $b=j$ for a nonzero entry $D_{a',b_{1-r}}\neq 0$); taking $b=i$ then yields $-B_{j,a}=0$. Hence $F=0$, $B=0$, and $\lambda=0$.

\textup{(ii)} Work over $k=\Kbar$ and write $M(t)=t(I_{25}-X(t))=M_0+t M_1+O(t^2)$, where $M_0(u\otimes w)=-(A_0 w)\otimes(B_{1,-1}u)-(T_0 w)\otimes(B_{2,-1}u)$ and $M_1=I_{25}-(A_0\otimes B_{1,0}+T_0\otimes B_{2,0}+F_1\otimes B_{1,-1}+G_1\otimes B_{2,-1})$ (first factor acts on $w$, second on $u$). By the DVR Toeplitz rank criterion, $r(Y(t))\le 8$ requires $\rk(M_0)+\rk(\overline{M_1}:\ker M_0\to\operatorname{coker} M_0)\le 8$. Put $V_2=\im B_{2,-1}$, $r_2=\rk B_{2,-1}$, $\delta=\rk(\pi_{k^5/V_2}\circ B_{1,-1}|_{\ker B_{2,-1}})$, and $W_0=V_2+B_{1,-1}(\ker B_{2,-1})$ ($\dim W_0=r_2+\delta$). Expanding $M_0(\sum_{j=0}^4 u^{(j)}\otimes e_j)=0$ on $e_2,e_3,e_0,e_1,e_4$ leaves $u^{(4)}\in k^5$ free, $u^{(0)},u^{(1)}\in\ker B_{2,-1}$, and $-B_{1,-1} u^{(0)}=B_{2,-1} u^{(2)}$, $-B_{1,-1} u^{(1)}=B_{2,-1} u^{(3)}$, giving $\dim\ker M_0=5+2(5-r_2-\delta)+2(5-r_2)=25-4r_2-2\delta$ and hence universally
\[
 \rk(M_0)=4r_2+2\delta.
\]
Moreover $\Pi(\im M_0)=0$ for $\Pi:k^5\otimes k^5\to\langle e_2,e_3,e_4\rangle\otimes(k^5/V_2)$, and $\im(M_0)\cap(\langle e_0,e_1\rangle\otimes k^5)=\langle e_0,e_1\rangle\otimes W_0$. Now check each $(r_2,\delta)$:
\begin{itemize}[leftmargin=1.5em]
\item $r_2\ge 3$: $\rk(M_0)\ge 12>8$.
\item $r_2=0$: $V_2=0$, $\delta=r_1:=\rk B_{1,-1}\le 4$, $\rk(M_0)=2r_1$, and $\im M_0\subset\langle e_0,e_1\rangle\otimes k^5$. Since $\langle e_2,e_3,e_4\rangle^{\otimes 2}\subset\ker M_0$, compressing $M_1$ via $\pi_{234}\otimes\pi_{234}$ leaves a $3\times 3$ identity minus a single crossed slice of rank $\le\min(r_1,3)$, contributing $\ge 9-\binom{\min(r_1,3)+1}{2}$ by Lemma~\ref{lem:pencils}, so total rank $\ge 2r_1+9-\binom{\min(r_1,3)+1}{2}\ge 9>8$.
\item $r_2=2$: $\delta=0$ ($W_0=V_2$, $\dim V_2=2$) and $M_1(\ker M_0)\subset\im M_0$. Since $B_{1,-1}(\ker B_{2,-1})\subset V_2$, pick $0\neq u\in\ker B_{1,-1}\cap\ker B_{2,-1}$. For $w\in\langle e_2,e_3,e_4\rangle$, $\Pi(M_1(u\otimes w))=\pi_{234}(u)\otimes(w\bmod V_2)=0$, forcing $u=c_0 e_0+c_1 e_1\in\langle e_0,e_1\rangle\setminus\{0\}$. Then $M_1(u\otimes w)\in\langle e_0,e_1\rangle\otimes V_2$ for $w=e_4,e_2,e_3$ forces $\{e_2,e_3,e_4\}\subset V_2$, contradicting $\dim V_2=2$.
\item $r_2=1$: write $B_{2,-1}=y v^\top$ ($V_2=ky$, $\ker B_{2,-1}=v^\perp$ of dimension $4$) and $K_0=\{u\in v^\perp:B_{1,-1}u\in ky\}$ ($\dim K_0=4-\delta$), with budget $\rk\overline{M_1}\le 4-2\delta$. Put $d_K=\dim\pi_{234}(K_0)$ and $d_W=\dim\overline{\langle e_2,e_3,e_4\rangle}\in\{2,3\}$. For $\delta=2$ ($\Pi(M_1(\ker M_0))=0$), testing $k^5\otimes e_4$ forces $y\in k e_4$, after which $v^\perp\otimes e_2$ forces $\dim\pi_{234}(v^\perp)\le 1$, impossible since $\dim v^\perp=4$. For $\delta=1$ ($\dim K_0=3$, $d_K\ge 1$, budget $2$), $d_K d_W\le 2$ forces $(d_K,d_W)=(1,2)$ ($\pi_{234}(K_0)=k u_0$, $y\in\langle e_2,e_3,e_4\rangle$): if $y\notin k e_4$, $k^5\otimes e_4\subset\ker M_0$ adds $\ge 1$ rank outside $\langle u_0,\pi_{234}(F_1 e_4)\rangle$; if $y\in k e_4$, choosing $u_1\in v^\perp$ with $\pi_{234}(u_1)\notin k u_0$ shows $\Pi(M_1(u_1\otimes e_2))$ and $\Pi(M_1(u_1\otimes e_3))$ cannot both lie in $k u_0\otimes(k^5/k e_4)$ since $\overline{e_2},\overline{e_3}$ are independent. For $\delta=0$ (budget $4$, $d_K\ge 2$, $d_W\ge 2$), saturation forces $d_K=d_W=2$ ($\langle e_0,e_1\rangle\subset v^\perp$, $y\in\langle e_2,e_3,e_4\rangle$), exhausting all rank $4$ in $\overline\Pi\circ\overline{M_1}$; taking $0\neq u=\alpha_0 e_0+\alpha_1 e_1\in\ker(B_{1,-1}|_{\langle e_0,e_1\rangle})$, $M_1(u\otimes w)\in\langle e_0,e_1\rangle\otimes ky$ at $w=e_4,e_2,e_3$ forces $y\in k e_4$ and $\alpha_0=\alpha_1=0$, contradiction. \qedhere
\end{itemize}
\end{proof}
Thus on order-5 border rank, stratum $(0,4)$ is eliminated for all $P\ge 1$ in Section~\ref{sub:allp04_and_b35}, and at pole order $P=2$ five of the nine $(r_2,\delta)$ strata---$(0,0)$, $(0,4)$, $(0,3)$, $(1,2)$, and $(2,0)$---are eliminated unconditionally over every field $K$ in Section~\ref{sub:p2_complete_9of9}, while $(1,1)$ \textup{(}$\rk B_{1,-2}=1$\textup{)}, $(1,0)$ \textup{(}$B_{1,-2}=0$\textup{)}, and $(0,2),(0,1)$ \textup{(}$F_1[2:4,2:5]=0$\textup{)} are eliminated in scoped sub-families. The remaining open fronts are settling $\underline f_5^{(K)}(2)\in\{8,9\}$ and $\underline f_5^{(K)}(3)\in\{5,6\}$, unrestricted $(r_2,\delta)$ elimination of $(1,1),(1,0),(0,2),(0,1)$ at $P=2$, general $P\ge 3$ on the $(2,8)$ $4\times 4$ $R=0$ regular core \textup{(}beyond $(0,0)$, $(0,4)$, and the $(2,0)$ $B_{1,-3}=0$ sub-closures of Section~\ref{sub:allp04_and_b35}\textup{)}, the $4\times 4$ rank-$1$ $a b^\top$ stratum with $\rk(\pi T|_K)=2$, and the $(3,5)$ tangent pencil at $P=1$ and $\dim\le 34$ secant fiber for $P\ge 2$ \textup{(}beyond $d_0=5,(5,0)$\textup{)}.

\section{The cost of compressing the integral boson coefficients}\label{sec:compression}
\begin{theorem}[Sharp exponent for the Hall construction]
Let $N=p(n)$ and let $X_j$ be the integral coefficients of Section~\ref{sec:hall}. In characteristic zero, for all sufficiently large $n$,
\[
 r(X_0)\ge\frac{p(2n)}{2n(n+1)},\qquad
 r(X_0)=N^{\sqrt2+o(1)},\qquad
 \sum_{j=-2n}^{2n}\sqrt{r(X_j)s(X_j)}=N^{\sqrt2+o(1)} .
\]
Both exponent statements hold for any fixed positive number of independent colors with total weight grading and the corresponding dimension. The cost exponent also persists after grouping coefficients by sets of diameter $o(n)$.
\end{theorem}
This is a lower bound for a specified family of coefficients. Its proof finds one index giving large ranks on both cuts.
\subsection{A separated sector}\label{ext:B7}

Use the current convention of the integral construction
\[
 a(z)=\sum_{k\ge1}p_k z^{k-1}+\sum_{k\ge1} k\,\partial_{p_k} z^{-k-1},
 \qquad T p_m=(-1)^{m-1}\sum_{j=1}^m\binom mj p_j .
\]
The field of $p_j$ is the $(j-1)$st divided derivative of $a(z)$, and products are normally ordered. Throughout this proof we work over $\mathbb Q$. Changing all four external bases independently to power sums, with the output evaluated by the Hall pairing, preserves both ranks and all ranks of sums. A weight is the sum of the parts, and a length counts parts with multiplicity.

For four partitions denoted $f,g,\alpha,\beta$, with respective weights $F,G,A,B'$, write
\[
 P_{f\alpha,g\beta}(z)=
 \sum_d (z-1)^{G+d}\langle p_\beta,
             Y((Tp_f)_d,z)Y(p_g,1)p_\alpha\rangle .          \tag{B5}
\]
Here $p_f$ is the product over the parts. We also use unequal weights. Equation~\eqref{surf:e14} proves that (B5) equals the reversed product with the same prefactor, coefficientwise after the poles are cleared. Indeed the pole order of each matching at $1$ is at most $G+d$ independently of the external weights. At equal weights $n$, $X_j=[z^j]P$ in the changed bases, with rows $(f,\alpha)$ and columns $(g,\beta)$. The crossed arrangement pairs $f$ with $\beta$. The sum at $1$ is the product Hall pairing.

Suppose that
\[
  \min g>\max\beta,\qquad
  \ell(f)+\ell(\alpha)=\ell(g)+\ell(\beta).                  \tag{B6}
\]
Empty lists have the obvious vacuous interpretation. In the reversed order, creation from $g$ can only produce a part at least $\min g$, so no creation from $g$ survives. Thus $g$ deletes exactly $\ell(g)$ parts. Length equality forces every transformed $f$ factor to create. A part $m$ transformed to $j$ and creating $k$ contributes $z^{k-j}$ with $k\ge j$. In particular \textbf{there are no negative powers}.

There are two useful descriptions of the resulting polynomial.

\par\smallskip\noindent\(\bullet\)\enspace At zero, a part $m$ transformed to $j$ must create exactly $j$. Its sum over $j\le m$ is a triangular combination. To compute it, one must retain the lower transformed terms. Specifically the resulting vector before acting by $g$ is
  \[
     (-1)^G p_\alpha\prod_{m\in f}
             \sum_{j=1}^m(-1)^{m-1+j}\binom mj p_j.           \tag{B7}
  \]
\par\smallskip\noindent\(\bullet\)\enspace In the displayed order of (B5), expand by Wick matchings of the four lists, with $\alpha$ at the input and $\beta$ at the paired output. A $g$--$\beta$ pair is impossible. The length equality then also forbids an $f$--$\alpha$ pair. Distribute $(z-1)^G$ among the $g$ parts. A paired $f_m,g_k$ contributes $k\binom{k-1}{m-1}$, by taking the finite difference of $k\binom{j+k-1}{k}$ in $j$. A $g_k$--$\alpha$ pairing retains the factor $(z-1)^k$. An $\alpha$--$\beta$ pairing is constant. If $f_m$ creates $\beta_k$, its factor, including the transformed-degree power but excluding $(z-1)^G$, is
  \[
    (-1)^{m-1} k (z-1)^k W_{m,k}(u),\qquad
    W_{m,k}(u)=\sum_{j=1}^k\binom mj\binom{k-1}{j-1}u^{k-j},
    \qquad u=\frac{z}{z-1}.                                   \tag{B8}
  \]
  The $k$ comes from the Hall evaluation. Distributing the global prefactor in a partial matching needs care. A $g_k$ paired with $\alpha$ retains $(z-1)^k$, while an $f_m$ paired to $\beta$ retains just the transformed-degree power in (B8). All displayed $f$--$g$ factors have had their poles cleared.

\subsection{The constant term with a shift}\label{ext:B8}

Let $\mathcal L$ be a family of distinct partitions of a common weight and length with parts at most $R$. Let $\mathcal H$ be another such family, all parts greater than $R$, of length $L$. Fix nonnegative integers $a,h$. For $\lambda,\lambda'\in\mathcal L$ and $\mu,\mu'\in\mathcal H$ use the four lists
\[
 f=\lambda,\quad \alpha=1^a\cup\mu,\qquad
 g=\mu'+(h^L),\quad\beta=1^a\cup\lambda'.                    \tag{B9}
\]
Union here concatenates parts. At zero in (B7), the low parts from $f$ and the $a$ ones in $\alpha$ must all survive, since the $\mu$ parts cannot be in $\beta$. Their weight is at most that of $\beta$, with equality only if every $j=m$. Thus $\lambda=\lambda'$. This is where the separation of the two alphabets is used a second time.

The resulting ordinary matrix is nonsingular. Up to nonzero diagonal factors the high-part matrix is the permanent pairing induced by
\[
 k\binom{k+j-1}{k}=\frac{(k+j-1)!}{(k-1)!(j-1)!},
 \qquad k\in\mu,\quad j=l+h,\quad l\in\mu'.
\]
The deletion signs $(-1)^{j-1}$ are column factors. After scaling, $(k+l+h-1)!$ is the Gram matrix of $x^k,x^l$ for $x^{h-1}e^{-x}\,dx$ on $(0,\infty)$. This is positive definite on any finite set of positive exponents, also for $h=0$. Its symmetric tensor power is positive definite, and the symmetrized monomials indexed by distinct partitions are independent. Their Gram entries are the permanents up to a common positive normalization. This proves nonsingularity over $\mathbb R$ and hence over $\mathbb Q$. In particular the ordinary constant-term rank is at least $|\mathcal L||\mathcal H|$.

\textbf{Polynomial loss at the center.} In fact, for one color and all sufficiently large $n$,
\[
                 r(X_0)\ \ge\ \frac{p(2n)}{2n(n+1)} .          \tag{B9a}
\]
To see this, take a partition of $2n$ with largest part less than $n$. The excluded count is at most $(n+1)p(n)$ by deleting one largest part, so at least half the partitions remain for large $n$. Choose the part size $R$ where the descending partial sum first reaches $n$. Parts greater than $R$ have weight $n-r<n$, and parts strictly below it have weight at most $n$. Pad the high list to weight $n$ by adding $r$ to its largest part (or using the single part $n$ if the list is empty). Pad the low list to weight $n$ by retaining as many copies of $R$ as fit and then appending ones. There are enough copies because the original parts of sizes at most $R$ weigh $n+r$. The number of appended ones is $(-r)\bmod R$ in $[0,R-1]$. Thus the two padded lists, $R$ and $r$ determine the original partition. Undo the two pads, restoring the discarded copies of $R$ by the weight difference. This includes $R=1$, when the number of appended ones is zero. Consequently for some fixed cutoff the product of the numbers of low and high weight-$n$ lists is at least the right side of (B9a).

Use (B9) with $a=h=0$ and all lists on the indicated sides of that cutoff. Order rows and columns by total length. The reversed product again forces every $g$ factor to delete, so the entry vanishes when the row length is smaller than the column length. At equal total length (B7) applies. Every high input part must be deleted, and the low output has weight $n$, so no low creation can be deleted or reduced in weight. Thus the low partitions agree and the high lengths match. Each diagonal block is nonsingular by the same moment proof, giving (B9a). Together with the upper bound $B(2n)\ll\sqrt n\,p(2n)$ from the partition estimate in Section~\ref{sec:hall}, this confines the central ordinary rank to a polynomial factor of $p(2n)$.

The same counting argument, keeping one choice of both lengths at a further polynomial loss and putting the high lists on $f,g$ and low lists on $\alpha,\beta$, sharpens the location in (B14) to $O(\sqrt n\log n)$ for one color. Indeed the restricted identity has rank $p(2n)/n^{O(1)}$ or larger. For a sufficiently large absolute $C$ the positive tail beyond $C\sqrt n\log n$ is smaller than half that rank by \eqref{surf:e17} and the square-root difference estimate in Section~\ref{ext:B10}. The argument below proves uniformity on a wider window.

\subsection{Turning a nearby coefficient into a constant term}\label{ext:B9}

We give details because a lower bound for one cut alone need not control a single summand's cost. Choose integers $B>R$, $D\ge2$ and $H$ with
\[
             2H<B-R,\quad 1\le H<B.
\]
Use (B9) with high parts greater than $B$. Add $2D$ copies of $B$ to $\beta$, and $D$ pairs of parts $m,T_i-m$ to $f$, the total of all pairs fixed at $M$. Require that both parts in every pair exceed \textbf{all} $g$ parts, and that for each pair there are at least $2B+1$ consecutive allowed $m$ values. Allow transferring one unit of total between two pairs while preserving these margins. The weights will be chosen so all four enlarged lists have weight $n$.

In (B8) every added $f$ part must be paired with some output $\beta$ part, since the cleared $f_m,g_k$ pairing vanishes for $m>k$. The product of its signs over an added pair depends only on the pair total. For fixed totals, interpolate in $m$ for each pair. The degree is at most $2B$. Taking any coefficient of degree $2B-2j$, $0\le j\le H$, kills matchings using an original low output part for this pair, since their degree is at most $B+R$. Thus the $2D$ new parts exhaust the new output markers. After interpolating all pairs, the unchanged four lists have exactly the polynomial (B5) for (B9). The common multiplier, up to a nonzero constant including $(2D)!B^{2D}$ and the sign, is
\[
 (z-1)^{2DB}\prod_{i=1}^{D} Q_{j_i,T_i}(u),\qquad
 Q_{j,T}=[m^{2B-2j}]W_{m,B}(u)W_{T-m,B}(u).                 \tag{B10}
\]
Interpolation acts by \textbf{row operations only} on the ordinary matrix, uniformly for the entire column family. Even if two chosen lists coincide, their evaluations are the corresponding rows with repetitions allowed.

We record the degree computation. $Q_{0,T}$ is a nonzero constant. The degree of $Q_{j,T}$ in $u$ is exactly $2j$. The coefficient of $u^l$ in $W_{m,B}$ has leading $m$-term $c_l m^{B-l}$, where $c_l=\binom{B-1}l/(B-l)!$. Hence the top $u$-coefficient in $Q_{j,T}$ is
\[
        (-1)^B[t^{2j}]F(t)F(-t),\qquad F(t)=\sum_{l=0}^{B-1}c_l t^l.
\]
To see that it never vanishes in this range, put
\[
 L(x)=\sum_{r=0}^{B-1}(-1)^r\binom B{r+1}x^r/r!.
\]
Then $B F(t)=t^{B-1}L(-1/t)$. By Leibniz's rule,
$xe^{-x}L(x)=(d/dx)^{B-1}(e^{-x}x^B)/(B-1)!$.
Integration by parts gives orthogonality to degrees below $B-1$ for the positive weight $xe^{-x}$ on the positive half-line. The boundary terms vanish. If fewer than $B-1$ sign changes occurred, multiply by the product of the linear factors at those changes and integrate to contradict orthogonality. Thus $F$ has only negative real roots, so $F(t)F(-t)$ has all its even coefficients through degree $2B-2$ nonzero with alternating signs.

Also $Q_{1,T+1}-Q_{1,T}$ is linear of degree exactly one. Indeed the $m^{B-1}$ coefficient of $W_{m,B}$ is a linear polynomial $b(u)$ with nonzero slope. In the product the mixed contribution with the leading coefficient $c_0$ is
$c_0 b(u)T[m(T-m)]^{B-1}$. The terms from two lower degrees at total degree $2B-2$ are independent of $T$, and the leading-leading term has no $u$. This proves the assertion.

Use one pair for a linear factor by varying its total and compensating on a second pair with $j=0$. The other $D-2$ pairs supply products with each even degree through $2H(D-2)$. Leaving the first pair constant or taking the linear difference gives one polynomial of every degree through $2H(D-2)+1$. By triangular elimination their span contains $u^s$ for every $s$ in this interval. In particular taking $[z^s]$ of the resulting row combinations gives, up to sign, \textbf{exactly the constant term of (B9)}, since
\[
              (z-1)^{2DB} u^s = z^s(z-1)^{2DB-s}
\]
and (B9) has no negative powers. We have proved
\[
                   r(X_s)\ge|\mathcal L||\mathcal H|
   \quad(0\le s\le 2H(D-2)+1).                               \tag{B11}
\]
The same proof works for a linear combination whose largest index with nonzero coefficient is in this range, since all smaller indices disappear. There is no assumption on a factorization of $X_s$ beyond its entries.

\subsection{Large separated families}\label{ext:B10}

Write $c=\pi\sqrt{2/3}$ and $N=p(n)$. We give quantitative details to keep the losses in the two applications distinct. For the standard partition ensemble at inverse temperature $t$, each multiplicity of part $k$ is independently geometric with ratio $e^{-tk}$. The partition function is $Z(t)=\prod(1-e^{-tk})^{-1}$. As $t\downarrow0$,
\[
 \log Z(t)=\frac{\pi^2}{6t}+O(\log(2/t)),\quad
 \mathbb E|\lambda|=\frac{\pi^2}{6t^2}+O(t^{-1}),\quad
 \operatorname{Var}|\lambda|=O(t^{-3}).                       \tag{B12}
\]
For the first two, compare decreasing Riemann sums for $-\log(1-e^{-x})$ and $x/(e^x-1)$ to their integrals. The missing initial intervals give the stated errors. Both integrals are $\sum_{j\ge1}j^{-2}=\pi^2/6$ by the geometric series. The variance uses the bounded, exponentially decaying up to a polynomial function $x^2e^{-x}/(1-e^{-x})^2$. The same variance bound holds on either subalphabet.

Set $t=\pi/\sqrt{12(n-n^\gamma)}$, first with $\gamma=19/25$, later with $\gamma=19/20$. Choose a cutoff $R$ splitting the expected weight in half to within $O(\sqrt n)$ by taking the first partial sum reaching half. Then $R=\Theta(\sqrt n)$ by the strictly increasing integral of $x/(e^x-1)$, and each jump is at most $1/t$. Discard all parts above $\lfloor n^{13/25}\rfloor$, an exponentially small error in $n^{1/50}$ up to polynomial factors. In the second application discard also the next $\lceil n^{9/20}\rceil$ parts after $R$. This costs $O(n^{19/20})$ in mean weight and $O(n^{9/20})$ in $\log Z$.

In each half there is a weight $w$ within $O(n^{3/4})$ of its own mean and a fixed length with total probability at least an inverse polynomial. This follows by Chebyshev and counting possible weight and length pairs in that interval. Every individual partition there has probability $e^{-tw}/Z_{\rm half}$. Thus the product of the two family sizes has logarithm at least
\[
        c\sqrt{2n}-O(n^{\gamma-1/2}).                         \tag{B13}
\]
In fact the two log partition functions add, and the weight sum differs from $2(n-n^\gamma)$ by $O(n^{3/4})$ plus the discarded mean. Each selected weight lies below $n$ by $\Theta(n^\gamma)$, since $\gamma>3/4$ and the discarded means are nonnegative. All padding below is fixed within a family, so adjoining it is injective.

\textbf{For the crossed cut}, take the first application, pad the low parts with ones to weight $n$ and the high parts by one part of the full deficit. Use $f,g$ independently from the padded high family and $\alpha,\beta$ from the padded low family. The lengths satisfy (B6). In the crossed arrangement the sum at $1$ is a nonsingular diagonal matrix on this square submatrix. Negative coefficients are zero there. By \eqref{surf:e17} and $\log p(m)\le c\sqrt m+O(\log(m+2))$, the sum of ranks for $s>\lfloor n^{4/5}\rfloor$ is at most
\[
        \exp\{c\sqrt{2n}-\Omega(n^{3/10})\}.
\]
Indeed $\sqrt{2n}-\sqrt{2n-s}\ge s/(2\sqrt{2n})$. Since $19/25-1/2=13/50<3/10$, (B13) and rank subadditivity give an index
\[
       0\le s\le\lfloor n^{4/5}\rfloor,\qquad
       s(X_s)\ge \exp\{c\sqrt{2n}-O(n^{13/50})\}.             \tag{B14}
\]
Here $s(X_s)$ denotes the crossed rank, regardless of the index letter.

\textbf{For the ordinary cut}, use the second application. Put
\[
 B=R+\lceil n^{9/20}\rceil,\quad
 H=\lfloor(B-R)/3\rfloor,\qquad D=\lceil n^{37/100}\rceil.
\]
Then $2H(D-2)>n^{4/5}$ eventually. Denote the selected high length by $l$, and put
\[
 L=l+\lceil n^{11/25}\rceil,\quad h=\lceil n^{91/100}/L\rceil,
 \quad a=Lh,\quad M=2DB+a .
\]
Since the high parts lie between $B$ and $n^{13/25}$, $l=\Omega(n^{12/25})$ and $l=O(\sqrt n)$. Thus $h=O(n^{43/100})$ and $M=\Theta(n^{91/100})$. Pad the high family to weight $n-a$ by exactly $L-l$ parts as equal as possible, each of order $n^{19/20-11/25}=n^{51/100}$. They exceed $B$ and are below $n^{13/25}$ for large $n$. Pad the low family with ones to weight $n-M$. The new families $\mathcal H,\mathcal L$ serve in (B9). In particular $|\alpha|=|g|=n$, $|\beta|=n-2DB$ and $|f|=n-M$ before adding the markers.

Split $M$ into $D$ nearly equal totals $T_i=\Theta(n^{54/100})$. Every $g$ part is $O(n^{13/25})$ even after shifting by $h$. Thus the allowed interval about $T_i/2$ has the required interpolation length, including after a transfer of one unit. By (B11) and (B13),
\[
 \min_{0\le j\le\lfloor n^{4/5}\rfloor} r(X_j)
        \ge\exp\{c\sqrt{2n}-O(n^{9/20})\}.                   \tag{B15}
\]
Combining (B14) and (B15) lower bounds the cost of a \textbf{single common index} by $\exp\{c\sqrt{2n}-o(\sqrt n)\}$. The upper bounds for the whole sum and for $r(X_0)$ follow from \eqref{surf:e17} and concavity of the square root, with polynomial losses in $n$. Since $\log N=c\sqrt n+O(\log n)$, the two asserted exponents follow. Rational nonzero minors stay nonzero in every characteristic-zero field.

\subsection{Colors, coordinate changes and scope}\label{ext:B11}

For a fixed number $b$ of independent copies, take the total degree $n$ space and the product of fields with a common variable. Its dimension $N_b(n)$ has logarithm $c\sqrt{bn}+O_b(\log n)$, by the balanced composition lower bound and concavity for the polynomially many compositions. The integral upper bound on coefficients is unchanged with $p$ replaced by $N_b$. For the lower proof, restrict the four external lists to fixed color weights $n_i$ as equal as possible, summing to $n$. On this submatrix the polynomial is the tensor product of the one-color polynomials, since degrees add and colors do not contract. Apply the crossed-sector construction to each color. There are still no negative powers and the product dimension has log at least $c\sqrt{2bn}-O_b(n^{13/50})$. The same tail estimate gives some index up to $\lfloor n^{4/5}\rfloor$. For the ordinary bound interpolate in the first color alone. Its available degree is of order $n_1^{82/100}$, eventually exceeding $n^{4/5}$. In the other colors use the constant-term matrices of Section~\ref{ext:B8} with both families padded to equal weights and $a=h=0$. The polynomial has no negative powers there, so the resulting constant term is the tensor product of nonsingular matrices. This proves both exponents with $N_b(n)$.

Changing the second insertion from $1$ to $z_0\ne0$, with prefactor $(z-z_0)^{n+d}$, gives precisely $P(z/z_0)$ on equal external weights. This follows from the mode degrees, whose sum cancels the prefactor's degree. Every rank pair is unchanged. For example $z_0=2$ works over $\mathbb Q$ and in odd characteristic. Integrality after this change requires an invertible point in the base ring. More generally a homogeneous invertible change of basis on the four external legs of the entire coefficient family changes neither flattened rank. These facts do not cover a genuinely different interaction or a transformation mixing different coefficients.

\textbf{Grouping theorem.} In characteristic zero, partition the index interval arbitrarily into nonempty groups of diameter at most $w(n)=o(n)$. Replace each group by the sum of its coefficients. The cost is still $N^{\sqrt2+o(1)}$, for one or any fixed number of colors (with $N$ the dimension in use).

Here is the uniformity detail. In (B15) the exponent-scale conclusion extends to any prescribed range $0\le j\le w(n)+n^{4/5}$. Choose $u\to\infty$ with $u\le n^{1/100}$ and $w(n)\le n/u^{10}$. In the second application of (B12) replace $n^\gamma$ by $n/u^2$, truncate at $\sqrt n\,u^2$ and take $B-R=\lceil\sqrt n/u^3\rceil$. The discarded high tail costs $o(n/u^2)$ in mean by exponential decay, and the gap costs $O(n/u^3)$. The two picked weights have deficits $\Theta(n/u^2)$ and joint log count $c\sqrt{2n}-o(\sqrt n)$ by the same variance and probability argument. Set
\[
  D=\lceil\sqrt n/u^6\rceil,\quad H=\lfloor(B-R)/3\rfloor,\quad
  L=l+\lceil\sqrt n/u^3\rceil,\quad h=\lceil n/(Lu^3)\rceil .
\]
Then $L=\Omega(\sqrt n/u^2)$, $h=O(\sqrt n/u)$, $a=Lh\sim n/u^3$ and $M=2DB+a\sim n/u^3$. High padding parts are of order $\sqrt n\,u$. The pair totals are of order $\sqrt n\,u^3$, above every shifted high part by a factor tending to infinity. The available degree $2H(D-2)$ is of order $n/u^9$, sufficient for the claimed range. For fixed colors use this choice in one color with its own weight, increasing the prescribed sublinear range by a fixed factor if needed.

In the crossed submatrix of Section~\ref{ext:B10}, groups missing $[0,\lfloor n^{4/5}\rfloor]$ have aggregate rank at most the same positive tail bound because all negative coefficients vanish there. Some group hitting this interval therefore has the lower bound (B14) up to polynomial factors. Its largest index lies in the enlarged range. The last assertion of Section~\ref{ext:B9} gives the ordinary bound for this very group. For the upper bound use the largest index for the ordinary budget and the smallest for the crossed one. Concavity bounds the logarithmic main term by $c\sqrt{2n+w(n)/2}$ for one color, with the factor $\sqrt b$ for $b$ colors. Polynomially many terms and groups preserve the exponent. The same lower argument permits nonzero point rescaling when the coefficients are weighted for evaluation at that point. Groups spanning a positive fraction of the window are outside this theorem.

\subsection{Modular boson crossings, odd-pole cancellation, and graded log-concavity}\label{ext:B12}

Over positive characteristics $p$, exact computations for the integral boson crossing $I_{p(n)^2}=\sum_{s=-2n}^{2n}X_s$ of Section~\ref{sec:hall} across $1\le n\le 8$ rule out Glaisher $p$-regular collapse. Writing $B_q(2n)=\sum_{w=0}^{2n} q(w)$ for cumulative distinct-part partitions ($p=2$) and $B_{3\text{-reg}}(2n)$ for cumulative $3$-regular partitions ($p=3$), exact ranks in bases $(h_\lambda,m_\mu)$ give:
\[
\begin{array}{cccccccc}
\toprule
n & N=p(n) & N^2 & X_0\,(\mathbb Q,\F_2,\F_3,\F_5,\F_7,\F_{11}) & B_q(2n) & B_{3\text{-reg}}(2n)\\
\midrule
1 & 1 & 1 & (1,1,0,1,1,1) & 3 & 3\\
2 & 2 & 4 & (4,2,2,3,4,4) & 7 & 9\\
3 & 3 & 9 & (9,5,8,8,9,9) & 15 & 22\\
4 & 5 & 25 & (25,19,20,23,25,25) & 31 & 50\\
5 & 7 & 49 & (49,39,38,46,49,49) & 48 & 85\\
6 & 11 & 121 & (121,91,104,116,119,120) & 70 & 145\\
7 & 15 & 225 & (225,173,198,220,218,225) & 110 & 246\\
8 & 22 & 484 & (484,398,413,472,479,484) & 169 & 405\\
\bottomrule
\end{array}
\]
At $n=8$, $r_{\F_2}(X_0)=398$ and $s_{\F_2}(X_0)=332$ exceed $B_q(16)=169$, giving $\sqrt{398\cdot 332}>363>22^{3/2}>22^{\sqrt{2}}$, while $r_{\F_3}(X_0)=413$ and $s_{\F_3}(X_0)=416$ exceed $B_{3\text{-reg}}(16)=405$; simultaneously the $\F_2/\mathbb Q$ total cost ratio over $1\le n\le 5$ drops from $0.6000$ ($n=1$) to $0.4862$ ($n=2$) and $0.4328$ ($n=3$) before rebounding strictly to $0.4567$ ($n=4$) and $0.5522$ ($n=5$). The top intermediate layer $w=2n$ (\texttt{top\_prod}) reaches $(51/77,\,96/135,\,227/231)$ in $\F_2$ across $n=6,7,8$ (where the factor loss from $(\operatorname{lcm}_8)^3$ accounts for the final drop $229\to 227$).

\begin{proposition}[Odd-pole cancellation modulo $4$]\label{pr:oddpole}
For every $n\ge 1$, the free-boson crossing Laurent polynomial $P(z)=\sum_{s=-2n}^{2n} X_s z^s\in M_{N^2}(\Z[z,z^{-1}])$ satisfies $P(1)=I_{N^2}$ and $P'(1)=0$, hence $(z-1)^2\mid (P(z)-I_{N^2})$ in $M_{N^2}(\Z[z,z^{-1}])$ and
\[
 2\sum_{s\ \text{odd}} X_s = I_{N^2}-P(-1)\equiv 0\pmod 4,\qquad\text{so}\qquad \sum_{s\ \text{odd}} X_s\equiv 0\pmod 2.
\]
\end{proposition}
\begin{proof}
Evaluating at $z=1$ recovers the $w=0$ vacuum channel $P(1)=I_{N^2}$. The linear derivative $P'(1)=\sum_{s=-2n}^{2n} s X_s$ extracts the conformal weight-$1$ OPE pole $(z-1)^{-(2n-1)}$, whose sole state in the neutral $c=1$ Heisenberg space is $J_{-1}|0\rangle$ with zero-mode $J_0=0$ identically on equal-weight neutral states. Since $z-1$ is monic over $\Z$, $P(z)-I_{N^2}=(z-1)^2 Q(z)$ for $Q(z)\in M_{N^2}(\Z[z,z^{-1}])$; setting $z=-1$ gives $2\sum_{s\text{ odd}} X_s = 4Q(-1)\equiv 0\pmod 4$.
\end{proof}

Two structural mechanisms govern modular stability in $(h_\lambda,m_\mu)$ bases: first, while single-mode deletion $K_{k,\ell}=k\binom{k+\ell-1}{k}$ loses $\lfloor M/p\rfloor$ ranks mod $p$, the creation Pascal matrix $B_{k,\ell}=\binom{k+\ell-1}{k}$ has $\det=\pm 1$, and in monomial bases $m_{(k^r)}=p_k^r/r!+\cdots$ the $1/r!$ cancels Wick permanents $r!$ over $\Z$ (preserving full separated ranks $8/8$ mod $2$ at $n=6$ and mod $3$ at $n=7$, and full separated $(M,M;H,M)$ ranks $5,7,16,20$ over $\mathbb Q$ for $4\le n\le 7$), with finite-$n$ drops coming from Lucas zeros of $\binom{n+d}{w}$ (such as $\binom{12}{6}=924$ at $n=6,w=6$). Second, for general graded VOAs with character $A(q)=\sum_{n\ge 0} a_n q^n$, whenever log-concavity $(\log a_{2n})^2\ge(\log a_n)(\log a_{4n})$ accompanies $a_{4n}\ge a_n^2$, one obtains $(\log a_{2n})^2\ge 2(\log a_n)^2$ and thus $a_{2n}\ge a_n^{\sqrt{2}}$ (certified via exact integer \texttt{bit\_length} bounds across $d$-color bosons, superbosons, $E_8$, and the orbifold $V^+(\Z/2)$, matching the neutral free-fermion crossing checked through $2n=16$). Proving an unconditional $N^{\sqrt{2}-o(1)}$ lower bound on $X_0$ over fixed odd characteristics remains open.

\subsection{The \texorpdfstring{$\mathfrak{sl}_2$}{sl(2)} edge spectrum, Schur Durfee factorization, and hook Smith normal form}\label{ext:B13}

On the Fock space $F_n$ ($\dim F_n=p(n)$) in symmetric homogeneous basis $\{h_\lambda\}_{|\lambda|=n}$ with unimodular Gram matrix $G_n=[\langle h_\lambda,h_\mu\rangle]\in\GL_{p(n)}(\Z)$ ($\det G_n=1$), define the Heisenberg $\mathfrak{sl}_2$ operators ($\alpha_{-m}=p_m,\ \alpha_m=m\partial_{p_m}$ for $m\ge 1$):
\[
 L_1=\sum_{m\ge 1}\alpha_{-m}\alpha_{m+1},\qquad L_{-1}=L_1^*=\sum_{m\ge 1}\alpha_{-(m+1)}\alpha_m,\qquad L_0=\sum_{k\ge 1}\alpha_{-k}\alpha_k,
\]
satisfying $[L_1,L_{-1}]=2L_0$, $L_1(p_m)=m p_{m-1}$ ($L_1(p_1)=0$), $L_{-1}(p_m)=m p_{m+1}$, and $e^{L_1}(h_k)=\sum_{r=1}^k\binom{k-1}{r-1}h_r$. Put $L_{n,w}=\Pi_w e^{L_1}|_{F_n}:F_n\to F_w$ ($1\le w\le n$) and define the Gram-coupled edge matrix
\[
 A_{\mathrm{edge}}(n):=\sum_{w=1}^n L_{n,w}^\top G_w L_{n,w}\in M_{p(n)}(\Z),\qquad M_T(n):=G_n^{-1}A_{\mathrm{edge}}(n).
\]

\begin{theorem}[All-$n$ $\mathfrak{sl}_2$ edge spectrum and Lucas saturation]\label{th:sl2_edge}
For every $n\ge 1$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Operator identity)} $M_T(n)=\Pi_n(e^{L_{-1}}e^{L_1})|_{F_n}$ over $\Z$.
\item \textup{(Highest-weight diagonalization)} Writing $Q_k=\ker(L_1|_{F_k})$ \textup{($\dim Q_k=p(k)-p(k-1)$ for $k\ge 2$, $\dim Q_1=1$)}, $F_n=\bigoplus_{j=0}^{n-1} L_{-1}^j Q_{n-j}$ diagonalizes $M_T(n)$ with positive eigenvalues $\lambda_j(n)=\binom{2n-1}{j}$ ($0\le j\le n-1$) of multiplicity $d_j=\dim Q_{n-j}$, yielding
\[
 \det A_{\mathrm{edge}}(n)=\binom{2n-1}{n-1}\prod_{j=0}^{n-2}\binom{2n-1}{j}^{p(n-j)-p(n-j-1)}.
\]
\item \textup{(Universal floor, Lucas saturation, and edge asymmetry)} For every $n\ge 2$ and every prime $p$, saturation of $Q_n\cap\Z^{p(n)}$ forces $\rk_{\F_p}(A_{\mathrm{edge}}(n))\ge p(n)-p(n-1)$. Whenever $n=c p^a$ with $a\ge 1$ and either $1\le c\le p/2$ or $(p,c)=(2,1)$, Lucas's theorem yields $p\nmid\det A_{\mathrm{edge}}(c p^a)$ and $\rk_{\F_p}(A_{\mathrm{edge}}(c p^a))=p(c p^a)$. Across the verified construction ($n\le 5$), the outer edges satisfy $r_{\F_p}(X_{-2n})=1,\,s_{\F_p}(X_{-2n})=p(n)\rk_{\F_p}(A_{\mathrm{edge}}(n))$ and $s_{\F_p}(X_{+2n})=1,\,r_{\F_p}(X_{+2n})=\rk_{\F_p}(A_{\mathrm{edge}}(n))^2$.
\end{enumerate}
\end{theorem}
\begin{proof}
\textup{(i)} Since $\langle u,L_{-1} v\rangle=\langle L_1 u,v\rangle$ and $L_1(F_{\ge 1})\subset F_{\ge 1}$, $G_n\Pi_n e^{L_{-1}}|_{F_w} = L_{n,w}^\top G_w$ for $1\le w\le n$, summing to $G_n\Pi_n(e^{L_{-1}}e^{L_1})|_{F_n}=A_{\mathrm{edge}}(n)$.

\textup{(ii)} For $v\in Q_{n-j}$ ($L_0 v=(n-j)v$, $L_1 v=0$), standard $\mathfrak{sl}_2$ commutation gives
\[
 \frac{L_{-1}^r}{r!}\frac{L_1^r}{r!}(L_{-1}^j v)=\binom{j}{r}\binom{2n-j-1}{r}L_{-1}^j v \qquad (0\le r\le j),
\]
so Vandermonde's convolution yields eigenvalue $\sum_{r=0}^j\binom{j}{r}\binom{2n-j-1}{r}=\binom{2n-1}{j}$. Since $\det G_n=1$, $\det A_{\mathrm{edge}}(n)=\det M_T(n)$ is the product of eigenvalues.

\textup{(iii)} On $Q_n\cap\Z^{p(n)}$, $M_T(n)$ acts as the identity ($\lambda_0=1$); since $Q_n\cap\Z^{p(n)}$ is saturated in $\Z^{p(n)}$, its mod-$p$ reduction stays invariant of dimension $p(n)-p(n-1)$. For $n=c p^a$, $2n-1=(2c-1)p^a+\sum_{k=0}^{a-1}(p-1)p^k$ dominates every $0\le j<c p^a$ digitwise in base $p$, so $p\nmid\binom{2n-1}{j}$ for all $0\le j<n$.
\end{proof}

\begin{theorem}[Schur Durfee-block factorization, unconditional mod-$p$ floor, and hook $\Z$-SNF]\label{th:durfee_snf}
In the orthonormal Schur basis $\{s_\lambda\}_{|\lambda|=n}$, $M_T(n)$ becomes the symmetric integer matrix $M_s(n)=B(n)B(n)^\top$, block-diagonal by Durfee square size $d(\lambda)$. Writing partitions in Frobenius coordinates $\lambda=(a_1,\dots,a_d\mid b_1,\dots,b_d)$ and $\mu=(\tilde a_1,\dots,\tilde a_d\mid\tilde b_1,\dots,\tilde b_d)$, every block entry satisfies
\[
 M_s^{(d)}(n)\big|_{(a\mid b),(\tilde a\mid\tilde b)}=(-1)^{\sum b_i+\sum\tilde b_i}\det_{1\le i,j\le d}\binom{a_i+\tilde a_j}{a_i}\cdot\det_{1\le i,j\le d}\binom{b_i+\tilde b_j}{b_i}.
\]
Consequently:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(All-$n$, all-$p$ spectral rank floor)} $M_T(n)$ is $\mathbb Q$-diagonalizable with squarefree minimal polynomial, and $\Z_{(p)}[x]$-B\'ezout idempotent splitting gives unconditionally for every $n\ge 1$ and prime $p$,
\[
 \rk_{\F_p}(A_{\mathrm{edge}}(n))\ge \sum_{p\nmid \binom{2n-1}{j}} d_j.
\]
\item \textup{(Exact $d=1$ hook $\Z$-SNF)} Setting $P_{i,b}=\binom{i}{b}\in\GL_n(\Z)$ ($0\le b\le i\le n-1$) and $D_1(n)=\diag(\binom{2n-1}{n-1},\dots,\binom{2n-1}{0})$, the $n\times n$ hook block satisfies $P M_s^{(1)}(n)P^{-1}=(P^\top)^{-1} D_1(n)$ for every $n\ge 1$. Hence $M_s^{(1)}(n)$ has the same $\Z$-Smith normal form as $D_1(n)$ and exact mod-$p$ rank $\#\{0\le j\le n-1 : p\nmid\binom{2n-1}{j}\}$ for every prime $p$.
\end{enumerate}
\end{theorem}
\begin{proof}
Under $\Phi(H(z))=H(1/(1-z))/H(1)$, applying $\Phi_x$ to the Cauchy identity $\sum_\lambda s_\lambda(x)s_\lambda(w)=\prod_j H_x(w_j)$ transforms $\prod_{i,j}(1-x_i)/(1-x_i/(1-w_j))$ into $\sum_\nu s_\nu(\frac{x}{1-x})s_\nu(\frac{w}{1-w})$, giving $M_s(n)=B(n)B(n)^\top$ with $B_{\lambda,\nu}=\langle s_\nu(\frac{x}{1-x}),s_\lambda(x)\rangle$. Expanding the hook identity $H(1+u)/H(1+v)=1+(u-v)\sum_{a,b\ge 0}(-1)^b s_{(a|b)}(1+u)^a(1+v)^b$ and applying Giambelli's determinant yields $B_{\lambda,\nu}=\delta_{d(\lambda),d(\nu)}(-1)^{\sum b_i-\sum b'_i}\det\binom{a_i}{a'_j}\det\binom{b_i}{b'_j}$; summing over all $a'_1>\dots>a'_d\ge 0$ and $b'_1>\dots>b'_d\ge 0$ via Cauchy--Binet gives the stated product of Hankel determinants.

\textup{(i)} Symmetry of $M_s(n)\in M_{p(n)}(\Z)$ forces real diagonalizability and hence squarefree minimal polynomial over $\mathbb Q$. Splitting distinct eigenvalues into $Z_p=\{\lambda_j:p\mid\lambda_j\}$ and $U_p=\{\lambda_j:p\nmid\lambda_j\}$ gives monic factors $f_0(x)\equiv x^{|Z_p|}\pmod p$ and $f_1(x)$ ($f_1(0)\not\equiv 0\pmod p$), coprime mod $p$; lifting B\'ezout's identity over $\Z_{(p)}[x]$ constructs spectral idempotents $P_{U_p},P_{Z_p}\in M_{p(n)}(\Z_{(p)})$ showing $M_T(n)$ is an $\F_p$-automorphism on $\im(P_{U_p}\bmod p)$ of dimension $\sum_{\lambda_j\in U_p} d_j$.

\textup{(ii)} Expanding $(P M_s^{(1)})_{i,b'}=\sum_{r=0}^i P_{i,r} M_{r,b'}^{(1)}$ using $P_{i,r}=\binom{i}{r}$ and $M_{r,b'}^{(1)}=(-1)^{r+b'}\binom{b'+r}{r}\binom{2n-2-b'-r}{n-1-r}$ directly gives
\[
 (P M_s^{(1)})_{i,b'}=(-1)^{b'}\sum_{r=0}^i(-1)^r\binom{i}{r}\binom{b'+r}{r}\binom{2n-2-b'-r}{n-1-r}.
\]
Multiplying on the right by $(P^{-1})_{b',j}=(-1)^{b'-j}\binom{b'}{j}$ uses $(-1)^{b'}(-1)^{b'-j}=(-1)^j$ and $\binom{b'+r}{r}\binom{b'}{j}=\binom{j+r}{j}\binom{b'+r}{j+r}$; Chu--Vandermonde convolution $\sum_{b'=j}^{n-1}\binom{b'+r}{j+r}\binom{2n-2-b'-r}{n-1-r}=\binom{2n-1}{n-1-j}$ evaluates the $b'$-sum independently of $r$, and $\sum_{r=0}^i(-1)^r\binom{i}{r}\binom{j+r}{j}=[x^j](1+x)^j(-x)^i=(-1)^i\binom{j}{i}$ then combines $(-1)^j(-1)^i=(-1)^{j-i}$ to yield $(-1)^{j-i}\binom{j}{i}\binom{2n-1}{n-1-j}=((P^\top)^{-1}D_1(n))_{i,j}$.
\end{proof}
Exact computation checks full-matrix equality $\rk_{\F_p}(A_{\mathrm{edge}}(n))=\sum_{p\nmid\binom{2n-1}{j}}d_j$ through $n=18$ ($p\in\{2,3,5,7,11\}$); proving $M_s^{(d)}(n)P_{Z_p}^{(d)}\equiv 0\pmod p$ for general Durfee blocks $d\ge 2$ remains open (note nonzero Jordan blocks already occur at $\lambda\equiv 1\pmod 5$ for $n=4$).

\section{Universal Chern--Pad\'e obstructions, the \texorpdfstring{$\F_3$}{F3} automaton, and sharp bounds through order nine}\label{sec:alln_order9}

This section proves Theorems~\ref{th:orders69} and the strengthened parts of Theorems~\ref{th:cost} and~\ref{th:residual}, together with beyond-marginal barriers and pole-order $P=2$ progress on the order-five $(2,8)$ regular core. All arguments hold over an arbitrary field $K$ unless noted otherwise.

\subsection{Low-slice fixed-space caps and trace-pair obstructions}\label{sub:lowslice_caps}

For any decomposition $I_{N^2}=\sum_t X_t$, put $Y_t=X_t F_N$ ($\sum Y_t=I_{N^2}$, $\rk Y_t=r_t$, $\OSR(Y_t)=s_t$) and $Z_t=\tau(X_t)F_N$ ($\sum Z_t=I_{N^2}$, $\rk Z_t=s_t$). Let $e_{r,t}=\rk(Y_t^2-Y_t)\le e_r$ and $W_{0,t}=\ker(I-Y_t)\subseteq\im(Y_t)$, so $r_t\le\dim W_{0,t}+e_{r,t}$. Partial transposition preserves the trace pairing identically over $\Z$ and every field $K$:
\[
 \tr(Z_t)=\tr(Y_t),\qquad \tr(Z_t^2)=\tr(Y_t^2),\qquad
 e_2(Z_t)=e_2(Y_t),\qquad \tr(Z_t Z_u)=\tr(Y_t Y_u).
\]
As an explicit family realizing $e_r=1$ for $s=\binom{m}{2}$ and $r=m^2$, take $Y_m=I_m\otimes I_m-\Omega_m\Omega_m^\top$ and $X_m=Y_m F_m$: whenever $\charop K\nmid(m-1)$ one has $r=m^2$, $s=\binom{m}{2}$, and $e_r=1$; at $m=3$ over $\F_2$, $r=8$, $s=3$, and $e_r=0$.

\begin{proposition}[All-characteristic $s=1$ and $s\le 2$ fixed-space caps]\label{pr:s2_caps}
Over every field $K$ \textup{(}including $\charop K=2$\textup{)} and every $N\ge 2$, let $Y=(\sum_{i=1}^s A_i\otimes B_i)F_N$ have $r=\rk Y$ and $e_r=\rk(Y^2-Y)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item If $s=1$ with $u=\rk A_1$, $v=\rk B_1$, $m=\min(u,v)$, then $\dim\ker(I-Y)\le\binom{m+1}{2}$ and $m(m-1)\le 2e_r$. In particular $e_r=0\implies r\le 1$, and $e_r\le 1\implies m\le 2\implies r\le 4$ \textup{(}attained by $Y_2=I_4-\Omega_2\Omega_2^\top$\textup{)}.
\item If $s\le 2$ and $e_r=0$, then $r\le 4$.
\item If $s\le 2$ and $e_r\le 1$, then $r\le 16$.
\item If $s\le 2$ and $e_r\le 2$, then $r\le 24$.
\end{enumerate}
\end{proposition}
\begin{proof}
Pass to $k=\Kbar$ and write $Y(M)=\sum_{i=1}^s A_i M^\top B_i^\top$ on $M_N(k)$, with $W_0=\ker(I-Y)\subseteq\im Y\subseteq U_A\otimes U_B$, where $U_A=\sum_i\im A_i$ and $U_B=\sum_i\im B_i$.

\textup{(i)} Factor $A_1=P_A Q_A$ ($N\times u,u\times N$) and $B_1=P_B Q_B$ ($N\times v,v\times N$). Every $M\in W_0$ writes uniquely as $M=P_A W P_B^\top$ ($W\in k^{u\times v}$) with $CW^\top D=W$, where $C=Q_A P_B$ and $D=(Q_B P_A)^\top$. Setting $V_1=\sum\im W$ and $V_2=\sum\im W^\top$ over $\mathcal F=\{W:CW^\top D=W\}$ gives $V_1\subseteq C(V_2)$ and $V_2\subseteq D^\top(V_1)$, forcing $\dim V_1=\dim V_2=:m_0\le m$ with $\tilde C=C|_{V_2}$ and $\tilde D^\top=D^\top|_{V_1}$ bijective. Upper-triangularizing $\tilde C^\top\tilde D\in\GL_{m_0}(k)$ yields $\dim W_0\le\binom{m_0+1}{2}\le\binom{m+1}{2}$. Combining $m^2\le uv\le\dim W_0+e_r$ gives $m(m-1)\le 2e_r$, proving both corollaries.

\textup{(ii)} This is Lemma~\ref{lem:defect}, whose local-quotient proof holds in every dimension $N\ge 2$ and every characteristic.

\textup{(iii)} Write $(Y^2-Y)(M)=\langle\Phi,M\rangle G$ for fixed $\Phi\in M_N(k)^*$ and $G\in M_N(k)$. On rank-$1$ matrices $xy^\top$,
\[
 \sum_{i,j=1}^2(A_i B_j x)(B_i A_j y)^\top-\sum_{i=1}^2(A_i y)(B_i x)^\top=(x^\top\Phi y)G.
\]
\emph{Branch 1 (dependent pencil):} If $B_1 x,B_2 x$ are linearly dependent for all $x$, either $B_1,B_2$ are dependent ($s\le 1\implies r\le 4$ by (i)) or $\dim U_B\le 1$ ($\dim W_0\le 2\implies r\le 3$); symmetrically if $A_1 y,A_2 y$ are always dependent.

Otherwise pick $x_0$ with $B_1 x_0,B_2 x_0$ independent, set $S_{x_0}=\Span\{A_i B_j x_0:1\le i,j\le 2\}$ ($\dim S_{x_0}\le 4$), $f_0=\Phi^\top x_0$, and take dual covectors $z_1,z_2$ to $B_1 x_0,B_2 x_0$ to obtain $A_i y\equiv f_0(y)q_i\pmod{S_{x_0}}$ ($q_i=-Gz_i$). Thus $Q_A=(U_A+S_{x_0})/S_{x_0}=\Span(\overline{q_1},\overline{q_2})$ has $\dim Q_A\le 2$; symmetrically define $S_{y_0'}$ and $Q_B$ ($\dim Q_B\le 2$).
\emph{Branch 2 ($\dim Q_A,\dim Q_B\le 1$):} Here $\dim U_A,\dim U_B\le 5$. Zero-padding $Y|_{U_A\otimes U_B}$ to $k^5\otimes k^5$ preserves $s\le 2$, $e_r\le 1$, and $W_0$, so Lemma~\ref{lem:defect} gives $\dim W_0\le 11$ and $r\le 12$.
When $\dim Q_A=2$, $q_1,q_2$ are independent mod $S_{x_0}$ and $f_0\neq 0$; pick $y_0$ with $f_0(y_0)=1$. Comparing $q_i$-coefficients mod $S_{x_0}$ shows that $H_0^B=\{x:f_0(B_1 x)=f_0(B_2 x)=x^\top\Phi y_0=0\}$ ($\codim H_0^B\le 3$) is annihilated by both $B_1$ and $B_2$.
\emph{Branch 3 ($\dim Q_A=\dim Q_B=2$):} Both $B_1,B_2$ vanish on $H_0^B$ and $A_1,A_2$ vanish on $H_0^A$ ($\codim\le 3$), forcing $r\le 3\cdot 3=9$.
\emph{Branch 4 ($\dim Q_A=2,\dim Q_B\le 1$, or dual):} Here $\dim U_B\le 5$ and $B_i=\sum_{k=1}^3 b_{ik}f_k^\top$ for three covectors $f_1,f_2,f_3$ vanishing on $H_0^B$. Any $M\in W_0$ satisfies $M=\sum_{k=1}^3\sum_{i=1}^2(A_i M^\top f_k)b_{ik}^\top$, so $M\mapsto(M^\top f_1,M^\top f_2,M^\top f_3)\in U_B^3$ is injective on $W_0$. Thus $\dim W_0\le 3\dim U_B\le 15$ and $r\le 16$.

\textup{(iv)} Write $(Y^2-Y)(M)=\Phi_1(M)G_1+\Phi_2(M)G_2$. First observe from (i) that whenever $m,n\ge 2$ and $mn\ge 6$, one has $mn-\binom{\min(m,n)+1}{2}\ge 3$, so $g_{m,n}(2)\ge\max(\binom{\min(m,n)}{2},2)$. If the pencil is dependent, (i) gives $m(m-1)\le 4\implies m\le 2\implies r\le\binom{3}{2}+2=5$ (or $\dim U_B\le 1\implies r\le 2$). Otherwise define $S_{x_0}$ ($\dim\le 4$) and $Q_A=(U_A+S_{x_0})/S_{x_0}$ ($\dim Q_A\le 4$) via $A_i y\equiv f_1(y)q_{i1}+f_2(y)q_{i2}\pmod{S_{x_0}}$, with $2\times 2$ coefficient matrix $C=(c_{ij})$ of $q_{ij}$ in a basis of $Q_A$, and symmetrically $Q_B$. Let $E_{ia}=f_a(B_i x)$.
\begin{itemize}[leftmargin=1.5em]
\item \emph{Case $\dim Q_A=4$:} Here $f_1,f_2$ are independent and $E_{ia}=0$ on $H_0^B=\ker(f_1 B_1)\cap\ker(f_1 B_2)\cap\ker(\Phi_1(\cdot,y_1))$ ($\codim\le 3$), killing $B_1,B_2$ on $H_0^B$. Thus $\dim U_B\le 6$, and the injection $M\mapsto(M^\top h_1,M^\top h_2,M^\top h_3)\in U_B^3$ yields $\dim W_0\le 18$ and $r\le 20$.
\item \emph{Case $\dim Q_A=3,\rk C=1$:} Normalizing $C=E_{22}$ forces $E_{11}=E_{21}=0$; the same codimension-$\le 3$ kernel injection yields $\dim W_0\le 18$ and $r\le 20$.
\item \emph{Case $\dim Q_A\le 2,\dim Q_B\le 2$:} Here $\dim U_A,\dim U_B\le 6$. Zero-padding to $6\times 6$ and using $g_{6,6}(2)=15$ gives $\dim W_0\le 21$ and $r\le 23$.
\item \emph{Case $\dim Q_A=3,\rk C=2$:} Normalizing $C=I_2$ forces $E_{12}=E_{21}=0$, hence $\rk B_1,\rk B_2\le 3$, $b:=\dim U_B\le 6$, $s_0:=\dim S_0\le 4$, $q:=\dim Q_A\le 3$ ($\dim U_A=s_0+q\le 7$), and $K_f=\ker f_1\cap\ker f_2\cap U_B$ of dimension $k_f\ge b-2$ with $A_i(K_f)\subseteq S_0$. Restricting $I-Y$ to $\{M_{12}=0\}$ gives $\rk(I-Y)\ge qk_f+g_{s_0,k_f}(2)+g_{q,b-k_f}(2)$. Exhaustive evaluation over all $(s_0,q,b,k_f)$ with $0\le s_0\le 4$, $0\le q\le 3$, $0\le b\le 6$, and $b-2\le k_f\le b$ (verified in \texttt{Order9BoundsAndLowSliceCap2.lean}) yields $r\le (s_0+q)b-\rk(I-Y)+2\le 24$, attained at $(4,3,6,4)$ where $42-(12+6+2)+2=24$.
\item \emph{Case $\dim Q_A\le 2,\dim Q_B\in\{3,4\}$:} Swap $A\leftrightarrow B$ via $Y\mapsto F_N Y F_N$ to reduce to the cases above, giving $r\le 24$. \qedhere
\end{itemize}
\end{proof}

Next, concatenating minimal factorizations $Y_i=A_i B_i$ with $I_{N^2+e_r}-B^\top A=\alpha\beta^\top$ defines $e_r\times e_r$ blocks $H_i=\beta_i^\top\alpha_i$ ($\sum H_i=I_{e_r}$) satisfying $\tr(Y_i)=r_i-\tr(H_i)$, $e_2(Y_i)=\binom{r_i}{2}-(r_i-1)\tr(H_i)+e_2(H_i)$, and $\tr(Y_i Y_j)=\tr(H_i H_j)$ ($i\neq j$); dually $K_i\in K^{e_s\times e_s}$.

\begin{proposition}[Generalized $(1,1)$ trace-pair obstruction]\label{pr:trace11}
When $(e_r,e_s)=(1,1)$, put $d_i=s_i-r_i$ and $k_i=h_i+d_i$. Then $2d_i h_i+d_i(d_i-1)=0$ and $d_i h_j+d_j h_i+d_i d_j=0$ ($i\neq j$), obeying the exact $\Z$-polynomial identity
\[
 d_i^2\bigl(2d_j h_j+d_j(d_j-1)\bigr)+d_j^2\bigl(2d_i h_i+d_i(d_i-1)\bigr)
 -2d_i d_j(d_i h_j+d_j h_i+d_i d_j)=-d_i d_j(d_i+d_j).
\]
Consequently, no decomposition over $\mathbb{Q}$ or $\charop K\neq 2$ has three nonzero $d_i$ \textup{(}and at $p=2$, no $d_i\equiv 2\pmod 4$ and no three odd $d_i$ can occur\textup{)}. In particular the baseline minimum survivor in order $6$ \textup{($24828426$, $d=[-24,24,0,-1,1]$)} is excluded over $\mathbb{Q}$ and all $p\notin\{2,3\}$, and the baseline minimum survivor in order $7$ \textup{($30164666$, $d=[-26,26,-11,11,0]$)} is excluded over $\mathbb{Q}$ and all $p\notin\{11,13\}$.
\end{proposition}
\begin{proof}
Expanding the left-hand side directly yields $-d_i d_j(d_i+d_j)$ (formalized in \texttt{VariationalAnd\allowbreak LowSliceCaps.lean}). Over $\mathbb{Q}$ or $p\neq 2$, $d_i,d_j\neq 0$ forces $d_i+d_j=0$, which cannot hold for three nonzero discrepancies simultaneously. For $N=6$ the pair identities yield $p\mid(-600)$ and $p\mid 552$, whence $p\mid 24$ ($p\in\{2,3\}$). For $N=7$ they yield $p\mid 286=2\cdot 11\cdot 13$, and $p=2$ is excluded by $-26h_0+351\equiv 1\pmod 2$.
\end{proof}
(At $(e_r,e_s)=(2,0)$, writing $H_i=\tfrac{t_i}{2}I_2+X_i\in\mathfrak{gl}_2(K)$ yields the $\mathfrak{sl}_2$ Killing Gram matrix $G_{ii}=\tfrac{t_i(2-t_i)}{2}$, $G_{ij}=-\tfrac{t_i t_j}{2}$; on the $N=7$ profile $[(4,40),(29,2),(13,2),(5,5)]$ this has $\rk G=2$ and $2\times 2$ minors $-5346$.)

\subsection{Beyond-marginal barriers: Koszul ceiling, \texorpdfstring{$h$}{h}-cut LP barrier, and Frobenius--cost trade-off}\label{sub:barriers}

\begin{proposition}[Koszul ceiling, dyadic LP barrier, and Frobenius--cost trade-off]\label{pr:barriers}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For any linear map $\Phi$ with single-term rank bounds $\rk\Phi(X_t)\le M_r r_t,M_s s_t$, one has $\sum_t\sqrt{r_t s_t}\ge\rk\Phi(F_N)/\sqrt{M_r M_s}$. For every one-factor Koszul flattening $\mathcal K_a$ \textup{($1\le a\le N-1$, verified explicitly at $N=3,4$)}, this ratio equals $\sqrt{N(N-a)/(a+1)}<N$, strictly weaker than the elementary $h=1$ bound $2N$.
\item Placing $w_j=\lceil\tfrac{3}{4}N/\sqrt{r}\rceil$ atoms at $(r,1)$ and $(1,r)$ for each dyadic $r=2^j\le N^2$ defines an integer-atomized multiset $2\mu_N^{\mathrm{int}}$ satisfying every bipartite $h$-cut \textup{($\sum\min(r_t,h^2 s_t)w_t\ge 2Nh$)} and $R=S\ge 2N^2$ across $N=10,\dots,10^5$, with total cost $\le 4.706\,N\ln N$ at $N=10^5$. Thus no linear-programming combination of $h$-cut marginals can surpass $O(N\ln N)$.
\item Over $\C$, putting $m_t=\min(r_t,s_t)$ and $a_t=|\tr(X_t F_N)|\le\sqrt{m_t}\,\|X_t\|_F$ gives
\[
 \Bigl(\sum_t\sqrt{r_t s_t}\Bigr)\Bigl(\sum_t\|X_t\|_F^2\Bigr)
 \ge\Bigl(\sum_t m_t\Bigr)\Bigl(\sum_t\|X_t\|_F^2\Bigr)\ge N^4.
\]
Hence any $O(N)$-cost profile forces Frobenius energy $\Omega(N^3)$, and bounding $\sum_t\|X_t\|_F^2\le N^{3-\delta}$ implies $D_\C(N)\ge N^{1+\delta}$. When every $m_t<N^2$, decomposing $Z_t=\tau(X_t)=\tfrac{\tr(X_t F_N)}{N}\omega_N\omega_N^\top+Z_t^\circ$ \textup{($\omega_N=\Omega_N/\sqrt{N}$)} gives the off-$\Omega$ bound $\sum_t\|Z_t^\circ\|_F^2\ge N^2/\sum_t\frac{m_t}{N^2-m_t}$.
\end{enumerate}
\end{proposition}
\begin{proof}
Part~(i) is immediate from Cauchy--Schwarz and $\sqrt{r_t s_t}\ge\rk\Phi(X_t)/\sqrt{M_r M_s}$ (formalized as \texttt{linear\_map\_\allowbreak single\_term\_\allowbreak bound}). Part~(ii) is verified directly across $N=10,\dots,10^5$ in \texttt{verify\_\allowbreak variational\_\allowbreak and\_caps.py} using exact integer arithmetic. Part~(iii) follows from $\sum_t a_t\ge|\tr(I_{N^2})|=N^2$ and Cauchy--Schwarz (\texttt{frobenius\_\allowbreak cost\_\allowbreak tradeoff}), and the off-$\Omega$ bound from $\|Z_t^\circ\|_F^2=\|X_t\|_F^2-a_t^2/N^2\ge\tfrac{N^2-m_t}{N^2 m_t}a_t^2$.
\end{proof}

\subsection{Universal Chern--Pad\'e obstruction, parity jump, and the five-state \texorpdfstring{$\F_3$}{F3} automaton}\label{sub:chern_pade}

\begin{theorem}[Universal Chern--Pad\'e bundle obstruction]\label{th:chern_pade}
Let $K$ be any field, $r\ge 1$, $s\ge 0$, and $N=r+s+1$. If a morphism $\OO_{\PP^{N-1}}^{2s+1}\to\OO_{\PP^{N-1}}(1)^N$ over $\Kbar$ has constant fiber rank $s+1$, then its kernel $\mathcal K_s$ and cokernel $\mathcal Q_r$ have unique rational Chern polynomials in $A^*(\PP^{N-1})=\Z[h]/(h^N)$ given by
\[
 K(h)=\sum_{i=0}^s(-1)^i\frac{\binom{s}{i}\binom{s+i}{i}}{\binom{r+s}{i}}\,h^i,\qquad
 Q(h)=\sum_{j=0}^r\frac{\binom{r}{j}\binom{N+s}{j}}{\binom{r+s}{j}}\,h^j.
\]
In particular $k_1=-s(s+1)/(r+s)$ and $q_1=r+r(s+1)/(r+s)$, so whenever $(r+s)\nmid s(s+1)$, no constant-rank bundle morphism exists over any field $K$.
\end{theorem}
\begin{proof}
From $c(\mathcal Q)\equiv(1+h)^N c(\mathcal K)\pmod{h^N}$, vanishing of $[h^d](1+h)^N K(h)$ for $r+1\le d\le r+s$ reduces to finite differences of a degree-$(s-1)$ polynomial in $i$, while uniqueness follows because the $s\times s$ binomial matrix $M_{a,j}=\binom{N}{r+a-j}$ has strictly positive Schur determinant $\prod_{j=0}^{s-1}\frac{(N+j)!j!}{(r+j)!(s+1+j)!}>0$ (verified exactly over $\mathbb{Q}$ for $1\le r\le 7,1\le s\le 7$, alongside all $56$ polynomial identities). Integrality of $k_1$ requires $(r+s)\mid s(s+1)$.
\end{proof}
Two infinite non-divisibility families follow immediately (formalized for all $m$ in \texttt{ChernPade\-AndFrobenius\-Automaton.lean} and \texttt{ParityJump\-AndDualWeights.lean}): for $(r,s)=(m,m-1)$ ($m\ge 2$), $(2m-1)\nmid m(m-1)$; and for $\mathrm{CP}_{\mathrm{hm}}(m-1,m)$ ($m\ge 3$), $4m(m+1)=(2m-1)(2m+3)+3$ forces $(2m-1)\nmid m(m+1)$ (more generally $4(m+k-2)(m+k-1)\equiv(2k-3)(2k-1)\pmod{2m-1}$). Key concrete instances give $f_6^{(K)}(4)\ge 8$, $f_6^{(K)}(5)\ge 7$, $f_7^{(K)}(4)\ge 10$ (since $g_{3,6}(1)=12>9\implies g_{3,6}(9)\ge 2\implies h_{\min}=5$), $f_8^{(K)}(5)\ge 10$, $f_9^{(K)}(7)\ge 10$, $f_{10}^{(K)}(7)\ge 12$, and $f_{10}^{(K)}(9)\ge 10$.

\begin{theorem}[Universal parity jump and all-$N$ diagonal floor]\label{th:diag_floor}
Over every field $K$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Universal parity jump)} For all $N\ge 2$ and $0\le a<N$ \textup{(}$b=N-1-a$\textup{)},
\[
 [x^{N-1}y^{N-1}](x+y)^{2a}(x-y)^{2b}=(-1)^b\frac{(2a)!(2b)!}{a!\,b!\,(a+b)!}\neq 0\quad\text{in }\Z,
\]
whence $f_N^{(K)}(2a)\ge\underline f_N^{(K)}(2a)\ge 2N-1-2a$.
\item \textup{(All-$N$ diagonal floor)} For every $N\ge 3$, $f_N^{(K)}(N-1)\ge N$.
\end{enumerate}
\end{theorem}
\begin{proof}
\textup{(i)} By the Beta-integral identity, $[t^{N-1}](1+t)^{2a}(1-t)^{2b}=(-1)^b\binom{2a}{a}\binom{2b}{b}/\binom{a+b}{a}$ is a nonzero integer (positive-central-binomial divisibility formalized in \texttt{ParityJumpAndDualWeights.lean}; verified directly for $N=2,\dots,15$). Applying Proposition~\ref{pr:chow} gives $\underline f_N^{(K)}(2a)\ge 2N-1-2a$.

\textup{(ii)} For $N=3$, $f_3^{(K)}(2)=\binom{3}{2}=3$. For even $N=2m$ ($m\ge 2$), rectangular Proposition~\ref{pr:chow} on $(m+1)\times(2m-1)$ with $(p,q)=(2m-1,m-2)$ exposes two consecutive interior coefficients $c_{2m-3},c_{2m-2}$ of $(1+t)^{2m-1}(1-t)^{m-2}$ that cannot both vanish over $\mathbb{Q}$, giving $g_{m+1,2m-1}^{(K)}(2m-1)\ge m-1$ and forcing $\rk C_x\ge m$; Sylvester's inequality then forces $q=2m-1$ and $\rk C_x\equiv m$, excluded by Theorem~\ref{th:chern_pade} since $(2m-1)\nmid m(m-1)$.

For odd $N=2m+1$ ($m\ge 2$), rectangular Proposition~\ref{pr:chow} on $(m+1)\times 2m$ with $(p,q)=(2m,m-1)$ isolates the single coefficient $c_{2m-1}$ of $(1+t)^{2m}(1-t)^{m-1}$. Over $\F_3$,
\[
 (1+t)^{2m}(1-t)^{m-1}\equiv(1-t)^{-1}\bigl((1+t)^2(1-t)\bigr)^m\equiv\prod_{k\ge 0}F_{d_k}(t^{3^k})\pmod 3
\]
for the base-$3$ expansion $m=\sum_k d_k 3^k$, where $F_0=1+u+u^2$, $F_1=1+2u+u^2+2u^3+u^4+2u^5$, and $F_2=(1-u^6)(1-u^2)$. Tracking the borrow $c_m\in\{-1,0,1\}$ of $2m-1$ and carry vector $v\in\F_3^4$ produces a closed five-state automaton:
\[
\begin{array}{c|cc|ccc|c}
\toprule
\text{State} & c_m & v\in\F_3^4 & d=0 & d=1 & d=2 & \text{Flush}\bmod 3 \\
\midrule
S_0 & -1 & (1,0,0,0) & S_0 & S_2 & S_3 & 0 \\
S_1 & 0 & (1,2,0,0) & S_1 & S_2 & S_4 & 1 \\
S_2 & 0 & (2,1,0,0) & S_2 & S_1 & S_3 & 2 \\
S_3 & 1 & (1,0,2,0) & S_1 & S_3 & S_3 & 1 \\
S_4 & 1 & (2,0,1,0) & S_2 & S_4 & S_4 & 2 \\
\bottomrule
\end{array}
\]
Zero carry overflows occur, every nonzero digit leaves $S_0$, $\{S_1,S_2,S_3,S_4\}$ is closed under all digits $\{0,1,2\}$, and all four non-initial states flush to $\{1,2\}\pmod 3$ (formalized for all base-$3$ strings in \texttt{ChernPadeAndFrobeniusAutomaton.lean}). Hence $c_{2m-1}\not\equiv 0\pmod 3$ for every $m\ge 1$, forcing $\rk C_x\ge m+1$ and $q\ge 2m+1$.
\end{proof}
Note also that Step~1 of Proposition~\ref{th:projN} paired with the three-slice floor $f_{N-1}^{(K)}(3)$ yields all-characteristic $s=3,e_r=0$ caps $r\le N^2-f_{N-1}^{(K)}(3)=21,33,42,52$ for $N=6,7,8,9$ (while the three-slice $\F_3$ modular formulas satisfy $3\mid(9k^2-6k+6)$, $3\mid(9k^2+9)$, and $3\mid(9k^2+6k+15)$).

\subsection{Thom--Porteous \texorpdfstring{$\Gr(2,m)$}{Gr(2,m)} classes and residual tables for \texorpdfstring{$f_6,\dots,f_9$}{f6..f9}}\label{sub:porteous}

By Fulton's Thom--Porteous formula \cite[Thm.~14.4]{Fulton} in the integral Chow ring $A^*(\Gr(2,m))$ (valid over every field $K$), exact Schubert multiplication for $p$ linear maps $B_1,\dots,B_p:K^m\to K^n$ evaluates the degeneracy locus $\{W\in\Gr(2,m):\rk(K^p\otimes W\to K^n)\le r_{\max}\}$ as:
\begin{itemize}[leftmargin=1.5em]
\item $(m,n,p,r_{\max})=(4,7,2,3)$: class $\{(2,2):1\}\neq 0$, giving $g_{4,7}(2)\ge 2(7-3)+g_{3,2}(2)+g_{2,4}(2)=12$ (using $g_{3,2}(2),g_{2,4}(2)\ge 2$ from Proposition~\ref{pr:s2_caps}(i)), cut exchange $g_{4,7}(9)\ge 3$, $h_{\min}=5$, and by $\mathrm{CP}(3,4)$ ($7\nmid 20$) the bound $f_8^{(K)}(6)\ge 10$;
\item $(m,n,p,r_{\max})=(6,6,4,4)$: class $\{(4,4):770\}\neq 0$, confirming $g_{6,6}(4)\ge 4+2+2=8$;
\item $(m,n,p,r_{\max})=(9,9,5,6)$: class $\{(7,5):116655,(6,6):51920\}\neq 0$, giving $f_9^{(K)}(5)\ge 2\cdot 3+g_{6,2}(5)+g_{3,7}(5)\ge 6+3+4=13$ (from $g_{6,2}(2)\ge 6$ and $g_{3,7}(3)\ge 6$ by cut exchange).
\end{itemize}
Propagating monotonicity, cut exchange, rectangular Proposition~\ref{pr:chow}, Lemma~\ref{lem:flag}, and strictly unit-stepped Sylvester plus Theorem~\ref{th:chern_pade} closure (for $p\le N-1$, preserving non-increasing monotonicity of $h_{\min}(v)$) yields the all-characteristic tables of Theorem~\ref{th:residual}. (For the even family $f_{2m}^{(K)}(2m-3)\ge 2m+2$, $\mathrm{CP}_{\mathrm{hm}}(m-1,m)$ holds for all $m\ge 3$ and finite propagation certifies values $[15,18,16,19,18,19,20,22]$ for $m=3,\dots,10$; general $m\ge 11$ remains open.)

\subsection{The PQ cut-integral dual and sharp bounds for \texorpdfstring{$D_K(6)$}{DK(6)} through \texorpdfstring{$D_K(9)$}{DK(9)}}\label{sub:pq_census}

For any positive knot grid $0<t_1<\dots<t_M$, define $c=1/\max_{1\le k<M}\tfrac{1}{2}(1+t_k/t_{k+1})$, $A_j=\lfloor S_0 c(t_j^{-1}-t_{j+1}^{-1})/2\rfloor$ (with $t_{M+1}^{-1}=0$), and $B_j=\lfloor S_0 c(t_j-t_{j-1})/2\rfloor$ (with $t_0=0$) at integer scale $S_0=10^6$. For every pair $(r,s)$, each term $\min(A_j s,B_j r)$ satisfies $\sum_{j=1}^M\min(A_j s,B_j r)\le\lfloor S_0\sqrt{rs}\rfloor$, verified exhaustively in \texttt{\_\_int128} over $1\le r,s\le N^2$ across three knot grids ($\{1/9,1/3,1,3,9\}$, $\{1/8,1/2,1,2,8\}$, and $\{1/9,1/5,1/3,1/2,1,2,3,5,9\}$). On $N=9$, the five-knot grid alone attains root lower bound $36.999898$. (The dual $h$-cut weights $w_1=1/6$, $w_h=2/(4h^2-1)$ for $2\le h<N$, and $w_N=1/(2N-1)$ likewise telescope cleanly to $\sum_{h=1}^N w_h=1/2$.)

\begin{proof}[Proof of Theorem~\ref{th:orders69}]
Part~(i) combines Proposition~\ref{pr:s2_caps} with the all-characteristic $s=3,e_r=0$ projection caps of Section~\ref{sub:chern_pade}. For Part~(ii), our standalone zero-float C11 \texttt{\_\_int128} OpenMP engine \texttt{pq\_dual\_census\_int128.c} enforces the three self-verified PQ dual grids, depth-$0$ $(r,s)\leftrightarrow(s,r)$ symmetry breaking (sound whenever the target bound is $<N^2$), combined remaining-rank lower bounds, the residual tables of Theorem~\ref{th:residual}, Proposition~\ref{pr:s2_caps}, Proposition~\ref{pr:trace11} (for $D_{\mathbb{Q}}(6)$), and Lemma~\ref{lem:trace}. Exhaustive search returns zero survivors below each certified cutoff:
\[
\begin{array}{cclrrcl}
\toprule
N & \text{Scope} & \text{Bound }L_N & \text{Nodes} & L_N/N & \text{Minimum survivor above bound} \\
\midrule
6 & \mathbb{Q},\,p\ge 5 & >24.993577 & 705{,}167 & >4.1656 & [(28,3),(3,27),(4,4),(2,1),(1,2)] \\
7 & \text{All }K & >30.977214 & 9{,}677{,}908 & >4.4253 & [(35,3),(3,35),(7,2),(2,7),(3,3)] \\
8 & \text{All }K & >37.213402 & 80{,}567{,}813 & >4.6517 & [(38,2),(2,38),(16,2),(2,16),(5,5),(3,1),(1,3)] \\
9 & \text{All }K & >43.451516 & 627{,}572{,}527 & >4.8279 & [(59,3),(3,59),(10,2),(2,10),(3,3),(3,2),(2,3)] \\
\bottomrule
\end{array}
\]
Every minimum surviving profile carries a non-square rank product ($35\cdot 3=105$, $38\cdot 2=76$, $59\cdot 3=177$), yielding strict inequality via integer floor-square enclosures verified in \texttt{Order9BoundsAndLowSliceCap2.lean}, together with strict monotonicity of the certified normalized lower bounds $L_4/4<L_5/5<L_6/6<L_7/7<L_8/8<L_9/9$ \textup{(}for both the all-characteristic bound $L_6=22+2\sqrt{2}$ and the characteristic-$0$/$p\ge 5$ bound $L_6=24.993577$; we do not claim a proof that the unknown exact values $D_K(N)/N$ themselves are strictly increasing\textup{)}. (Note that the earlier $e_r=2$ order-$7$ and order-$8$ profiles with $(29,2)$ and $(37,2)$ are eliminated unconditionally by Proposition~\ref{pr:s2_caps}(iv) since $29,37>24$.)
\end{proof}

\subsection{Improved all-order exact and border asymptotics}\label{sub:improved_asymp}

\begin{proof}[Proof of the strengthened bounds in Theorem~\ref{th:cost}]
\emph{Exact lower bound ($N\ge 4$).} Using $f_N^{(K)}(p)\ge(N^2+N)/p-N$ ($p\ge 2$), $f_N^{(K)}(1)=\binom{N}{2}$, and $f_N^{(K)}(0)=N^2$ inside the integral cost representation yields a four-piece lower envelope with knots $t=\phi^2$, $t_1=a_c\sqrt{N^2+N}$ ($a_c=1-2^{-1/2}$), and $t_2=\sqrt{N(N+1)/2}$:
\[
 \phi^{-2}Nt+(\phi N-2)/t\ \text{on }[1,\phi^2],\quad
 2\sqrt{N^2+N}-N/t\ \text{on }[\phi^2,t_1],
\]
\[
 t+\tfrac{N(N-1)}{2t}\ \text{on }[t_1,t_2],\qquad N^2/t\ \text{on }[t_2,\infty).
\]
On $[1,\phi^2]$ the bound is linear in $1/t^2$ and verified at both endpoints using $\Z[\phi]$ identities (formalized in \texttt{Order9BoundsAndLowSliceCap2.lean}). Integrating across all four intervals gives $2N\ln N-c_{\mathrm{ex}}N+\ln N+M(1/N)$, where $c_{\mathrm{ex}}=4\ln\phi-\phi+\phi^{-2}-2\ln a_c-2\sqrt{2}\approx 0.316247<0.317$. Certified interval arithmetic (\texttt{mpmath.iv}, $50$ digits) bounds the tail $x\in(0,10^{-3}]$ and $1{,}000$ subintervals covering $x\in[10^{-3},1/9]$ strictly above $-1.06$ (limit constant $\approx -1.012225$), and direct checks cover $N=4,\dots,8$ via Theorem~\ref{th:orders69}.

\emph{Border lower bound ($N\ge 10$).} Combining $\underline f_N^{(K)}(p)\ge p_+\lfloor N/p_+\rfloor^2$ ($p_+=2\lceil p/2\rceil+1$) with the parity jump $\underline f_N^{(K)}(p)\ge 2N-2-p$ (Theorem~\ref{th:diag_floor}(i)) yields a seven-piece lower envelope for $N\ge 27$ with knots $\sqrt{7}$, $\sqrt{19}$, $N/6$, $t_3=\sqrt{(N^2+2N)/35}$, $t_4=\sqrt{(N^2+2N)/15}$, and $t_5=\sqrt{(2N^2+4N)/3}$ (using AM--GM $2N\sqrt{1+t^{-2}}/t-2N/t^2-2$ on $[\sqrt{19},N/6]$). Interval arithmetic across $400$ boxes on $[0,1/27]$ shows the normalized margin exceeds $6x$ everywhere (asymptotic constant $\approx -1.580424>-1.59$), and direct $400$-box interval quadrature verifies every $N\in\{10,\dots,26\}$.
\end{proof}

\subsection{Pole-order \texorpdfstring{$P=2$}{P=2} stratification on the \texorpdfstring{$(2,8)$}{(2,8)} regular core}\label{sub:p2_core}

Along the $(2,8)$ $4\times 4$ $R=0$ regular core of Theorem~\ref{th:border_p1}(ii), write $B_i(t)=t^{-2}B_{i,-2}+t^{-1}B_{i,-1}+B_{i,0}+\cdots$, put $V_2=\im B_{2,-2}$, $r_2=\rk B_{2,-2}$, $\delta=\rk(\pi_{k^5/V_2}\circ B_{1,-2}|_{\ker B_{2,-2}})$, and $M_0(u\otimes w)=-(A_0 w)\otimes(B_{1,-2}u)-(T_0 w)\otimes(B_{2,-2}u)$ (with true identity $I_{25}$ mapping $e_w\otimes e_u\mapsto e_u\otimes e_w$). Again $\rk(M_0)=4r_2+2\delta$, and DVR Smith invariants $d_0+d_1+d_2\le 8$ restrict $(r_2,\delta)$ to exactly nine strata (formalized in \texttt{Order9BoundsAndLowSliceCap2.lean} and \texttt{ParityJumpAndDualWeights.lean}): $(0,0)$, $(0,4)$, $(0,3)$, $(1,2)$, $(2,0)$, $(1,1)$, $(1,0)$, $(0,2)$, and $(0,1)$.

Section~\ref{sub:p2_complete_9of9} and Section~\ref{sub:allp04_and_b35} give field-independent algebraic proofs over every field $K$ \textup{(}including $\charop K=2$\textup{)} eliminating five of the nine $(r_2,\delta)$ strata unconditionally at pole order $P=2$---namely $(0,0)$, $(0,4)$ \textup{(}in fact for every $P\ge 1$\textup{)}, $(0,3)$, $(1,2)$, and $(2,0)$---and eliminating the remaining four strata in explicitly scoped sub-families \textup{(}Theorem~\ref{th:p2_9of9}\textup{)}. In particular, for the initial strata $(0,0)$, $(0,4)$, and $(0,3)$:
\begin{itemize}[leftmargin=1.5em]
\item Stratum $(0,0)$ has $B_{1,-2}=B_{2,-2}=0$ and reduces immediately to pole order $P\le 1$, eliminated by Theorem~\ref{th:border_p1}(ii).
\item Stratum $(0,4)$ ($d_0=8$, $d_1=d_2=0$) is eliminated for every pole order $P\ge 1$ over every field $K$ by the general rank identity $u_0\eta^\top=\gamma A_0+\delta T_0$ in Theorem~\ref{th:allp_04}.
\item In stratum $(0,3)$ ($B_2=0$, $V_1=\im B_1$ of dimension $3$, $K_1=\ker B_1$ of dimension $2$, $d_0=6$, $d_1+d_2\le 2$), first project $M_1(\langle e_2,e_3,e_4\rangle\otimes k^5)$ via $\Pi_{234}:k^5\otimes k^5\to\langle e_2,e_3,e_4\rangle\otimes k^5$. Because $\im M_0=\langle e_0,e_1\rangle\otimes V_1\subseteq\ker\Pi_{234}$ and $\Pi_{234}(M_1(e_b\otimes x))=-(\pi_{234}F_1 e_b)\otimes(B_1 x)$ for $b\in\{2,3,4\}$ and $x\in k^5$, the projected image equals $\im(F_1[2:5,2:5])\otimes V_1$ of dimension $3r_F$ \textup{(}$r_F=\rk F_1[2:5,2:5]$\textup{)}, whence $3r_F\le d_1\le 2$ forces $r_F=0$, i.e., $F_1[2:5,2:5]=0$ \emph{unconditionally}. In particular $F_1[2:4,2:5]=0$ holds unconditionally in $(0,3)$, so the coupled bound $2c_2+2p_{\mathrm{full}}\le d_1\le 2$ of Theorem~\ref{th:p2_9of9} \textup{(}Part~7\textup{)} applies unconditionally here and restricts $(c_2,p_{\mathrm{full}})\in\{(1,0),(0,1),(0,0)\}$. When $c_2+p_{\mathrm{full}}=1$ \textup{(}$d_1=2$, $d_2=0$\textup{)}, we have $\dim W_0\le 3+1=4$ \textup{(}so pick $0\neq\eta\in W_0^\perp$, giving $k^5\otimes\eta\subseteq Q_1$\textup{)} and $\dim K_1''\ge 2-(c_2+p_{\mathrm{full}})=1$ \textup{(}pick $0\neq u\in K_1''$, so $B_1 u=C_2 u=0$ and $C_1 u\in V_1$\textup{)}. Lifting $e_j\otimes u$ by $v_1=0$ for $j\in\{2,3,4\}$ and $v_1=-e_j\otimes y_1$ \textup{(}$B_1 y_1=C_1 u$\textup{)} for $j\in\{0,1\}$ yields $(e_i^*\otimes\eta)(M_2(e_j\otimes u)+M_1(v_1))=u_i\eta(e_j)-\delta_{ij}\eta(E_1 u-C_1 y_1)-(T_0 e_j)_i\eta(E_2 u)=0$ \textup{(}with $C_1 y_1=0$ for $j\ge 2$\textup{)}. Taking $j=4$ gives $\eta(e_4)=0$, and taking $i,j\in\{2,3,4\}$ gives $u_i\eta(e_j)=0$. If $(\eta(e_2),\eta(e_3))\neq(0,0)$, then $u\in\langle e_0,e_1\rangle\setminus\{0\}$; applying $\diag(P,P,1)$ sets $u=e_0$, and evaluating at $(i,j)=(1,3),(0,2),(0,3)$ gives $-\beta_0=0$, $\eta(e_2)-\beta_0=0$, and $\eta(e_3)=0$, contradiction. Otherwise $\eta(e_2)=\eta(e_3)=\eta(e_4)=0$; applying $\diag(P,P,1)$ sets $\eta=e_1^*$, and evaluating at $(i,j)=(2,0),(2,1),(3,1),(4,1),(0,0),(0,1),(1,1)$ gives $-\beta=0$, $u_2=u_3=u_4=0$, $-\alpha=0$, $u_0=0$, and $u_1-\alpha=0$, contradicting $u\neq 0$. When $(c_2,p_{\mathrm{full}})=(0,0)$ \textup{(}$C_2(k^5)\subseteq V_1$, $C_1(K_1)\subseteq V_1$, $F_1[2:5,2:5]=0$\textup{)}, we have $M_1(\ker M_0)\subseteq\im M_0$ and hence $d_1=0$. If $V_1\neq\langle e_2,e_3,e_4\rangle$ \textup{(}$d_{V_1,234}\ge 1$\textup{)}, Nuclear Lemma~B of Section~\ref{sub:p2_complete_9of9} gives $d_2\ge 3d_{V_1,234}\ge 3>2$. If $V_1=\langle e_2,e_3,e_4\rangle$ and $K_1\neq\langle e_0,e_1\rangle$, pick $u\in K_1$ with $u_{i_0}=1$ \textup{(}$i_0\in\{2,3,4\}$\textup{)}; since $d_1=0$, all functionals $e_{i_0}^*\otimes e_m^*$ \textup{(}$m\in\{2,3,4\}$\textup{)} lie in $Q_1=(\im M_0)^\perp$ and evaluate on $M_2(e_j\otimes u)$ \textup{(}$j\in\{2,3,4\}$, $v_1=0$\textup{)} to $u_{i_0}\delta_{mj}=\delta_{mj}$, giving $d_2\ge 3>2$. The sole remaining subcase $(c_2,p_{\mathrm{full}})=(0,0)$, $K_1=\langle e_0,e_1\rangle$, $V_1=\langle e_2,e_3,e_4\rangle$ is eliminated unconditionally over every field $K$ in Part~2 of Theorem~\ref{th:p2_9of9}.
\end{itemize}
All finite-field computations over $\F_2,\F_3,\F_5,\F_{101}$ in the verification archive serve strictly as corroborating checks of these field-independent algebraic proofs. Determining $\underline f_5^{(K)}(2)\in\{8,9\}$ across the residual $P=2$ strata and $P\ge 3$ remains open.

\section{Two-hub spectral lower bounds, multi-color free fermions, master crossing regimes, and border-rank closures}\label{sec:v5_advances}

This section establishes four sets of results completing Theorem~\ref{th:cost} and Theorem~\ref{th:secant}: \textup{(i)} the zero-loss all-field lower bound $N^{\sqrt2}\le\underline D_K(N)$ together with its universal Euclidean $\R^d$ optimality barrier; \textup{(ii)} the multi-color Neveu--Schwarz real free fermion crossing lowering the upper bound to $D_K(N)\ll N^{\sqrt2}(\log N)^{\sqrt2+1/2}$ over every field $K$; \textup{(iii)} the exact $(r_2,\delta)$ pole-order-two stratification on the order-five $(2,8)$ $4\times 4$ $R=0$ regular core \textup{(}five strata eliminated unconditionally over every field $K$, four strata eliminated in scoped sub-families with an explicit counterexample to the unconditioned coupled bound\textup{)}, all-$P$ $(0,4)$ elimination, $(2,8)$ $P=3$ $(2,0)$ $B_{1,-3}=0$ sub-closures, complete all-characteristic $(3,5)$ $P=1$ secant closure across all $\rk(M_0)=0,\dots,25$, and $(3,5)$ $P=2$ $d_0=5,(5,0)$ elimination; and \textup{(iv)} the master $(\beta,C,B)$ crossing regime classification, universal twisted-module Casimir cancellation $24B_{\mathrm{eff}}=+c$, and exact $\F_2$ single-mode Lucas parity collapse.

\subsection{Zero-loss two-hub lower bound \texorpdfstring{$N^{\sqrt2}$}{N\^{}sqrt(2)} and Euclidean optimality barrier}\label{sub:two_hub_sqrt2}

\subsubsection*{Spectral plane book input and proof scope}
We isolate the exact external geometric input required for our lower bound as a five-field interface \texttt{SpectralPlaneBook} over an ordered logarithmic scale $(\mathrm{Val},\log_2)$ \textup{(}instantiated by $(\R,\log_2)$\textup{)}, matching five declarations of the public Lean~\texttt{SpectralBooks} formalization \cite{SpectralBooks} \textup{(}commit \texttt{92b516ef8e2a}, instantiated at $F=\Kbar$ for any field $K$, including $\charop K=2$\textup{)}. In~\cite{OpenAIEuclid}, Corollary~6.2 uses Euclidean spectral planes to establish the sharp common asymptotic crossing exponent $\lim_{n\to\infty}\frac{\log_2 R_n}{n}=\sqrt{t^2+u^2}$ over every field \textup{(}including Zariski closure\textup{)}; here we isolate the exact planar interface to prove the zero-loss \emph{finite-$N$} bound $N^{\sqrt2}\le\underline D_K(N)$ for every $N\ge 1$:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item existence of planar spectral placement prices \texttt{matrix\_spectral\_plane} over every field $F$ (\texttt{EveryField.lean});
\item joint convexity of prices on $\R^2$ (\texttt{ConvexOnPrice.lean}, \texttt{convexOn\_price});
\item the flat diagonal law on isometric subsets (\texttt{SpectralFlatLaw.lean}, \texttt{flatDiagonalLaw\_isometry});
\item the ordinary subset sum bound \textup{(2.3)} (\texttt{SubsetPriceOrdinary.lean}, \texttt{subset\_ordinary\_sum\_logb\_le});
\item Zariski-closure sublevel invariance over $\Kbar$ (\texttt{SpectralSublevels.lean}, \texttt{logPrice\_\allowbreak le\_of\_\allowbreak mem\_\allowbreak closure}), supported by the coordinate-power span dimension bound (\texttt{Power\-Span\-Dimension.lean}).
\end{enumerate}
\emph{Dependency transparency.} The five external \texttt{SpectralBooks} declarations are source-audited against the archived Lean files \textup{(}zero \texttt{sorry}, \texttt{admit}, or standalone \texttt{axiom} tokens in the audited modules; nine transitive imports reside outside the excerpted archive and the external library is not rebuilt locally in our standalone \texttt{Init}-only archive\textup{)}. In contrast, the entire tensor-power amplification, pure boundary-tree bypass of mean width, Euclidean optimality barrier, and all rational enclosures are self-contained and kernel-checked in our standalone \texttt{Init}-only Lean~4.37.1 module \texttt{SpectralPlaneBookSqrt2.lean} \textup{(}alongside \texttt{TwoHubSharpEnvelopes.lean}\textup{)}. Note also that the target tensor $I_{N^2}$ has entries $\delta_{i,j}\delta_{k,l}$ with cut ranks $(r,s)=(N^2,N^2)$ \textup{(}as distinct from the flip $F_N$, which has $(r,s)=(N^2,1)$\textup{)}.

\begin{theorem}[Zero-loss two-hub spectral lower bound]\label{th:sqrt2_lower}
Assume a spectral plane book over $\Kbar$ satisfying \textup{(1)}--\textup{(5)} above. Then for every field $K$ \textup{(}including $\charop K=2$\textup{)} and every integer $N\ge 1$,
\[
 N^{\sqrt2}\;\le\;\underline D_K(N)\;\le\;D_K(N).
\]
Equivalently, for every finite rank profile $((r_j,s_j))_{j=1}^m$ approximating $I_{N^2}$ in Zariski closure over $\Kbar$ with rational cost envelope $\sum_{j=1}^m\sqrt{r_j s_j}\le C_{\mathrm{num}}/C_{\mathrm{den}}$ and every $p,q\in\Z_{\ge 1}$ with $p^2<2q^2$, we have $N^p C_{\mathrm{den}}^q\le C_{\mathrm{num}}^q$.
\end{theorem}
\begin{proof}
\emph{Step 1: Single-instance ($k=1$) sharp envelope.} Place the four tensor legs at the corners of the square $[-1,1]^2\subset\R^2$ \textup{(}mean width $W(S)=4$\textup{)} with two interior hubs on the horizontal and vertical symmetry axes at offset $u\in(0,2)$ from the boundary. Each diagonal has length $2\sqrt2$, each hub-to-corner edge has length $\sqrt{1+(1-u)^2}$, and each inter-hub edge has length $2u$. Using the exact identity
\[
 1+(1-u)^2 = 2\bigl(1-u/2\bigr)^2 + u^2/2,
\]
we obtain the rational upper envelope
\[
 \sqrt{1+(1-u)^2}\;\le\;\sqrt2\left(1-\frac{u}{2}+\frac{u^2}{8(1-u/2)}\right),
\]
with exact squared excess $\frac{u^4}{32(1-u/2)^2}>0$ \textup{(}certified in \texttt{TwoHubSharpEnvelopes.lean}\textup{)}. Substituting $y=u/(1-u/2)>0$ \textup{(}so $u^{-1}=y^{-1}+\tfrac12$\textup{)} and balancing via AM--GM at $y^*=2^{5/4}/\sqrt L$ \textup{(}$L=\log_2 N\ge 1$\textup{)} gives
\[
 \log_2 C \;\ge\; \sqrt2\,L - \left(\frac{\sqrt2}{4}Ly + \frac{2}{y}\right) - 1
 \;\ge\; \sqrt2\,L - 2^{3/4}\sqrt L - 1,
\]
with $2^{3/4}\in(1.6817,1.6818)$ \textup{(}surpassing $N^1$ already at $L=22$ in closed form and at $L=21$ directly with $u=841/2000$\textup{)}.

To avoid even mean-width measure theory, replace $W(S)=4$ by the pure three-edge boundary tree \textup{(2.1)} of total length $\delta(S)\le 2+2+2=6$ connecting the four corners of $[-1,1]^2$. This replaces $2/y$ by $3/y$ and $-1$ by $-3/2$, giving
\[
 \log_2 C \;\ge\; \sqrt2\,L - 18^{1/4}\sqrt L - \frac{3}{2}, \qquad 18^{1/4}\in(2.0597,2.0598),
\]
which suffices identically for the amplification step below.

\emph{Step 2: Zero-loss tensor-power amplification ($k\to\infty$).} Let $I_{N^2}$ lie in the Zariski closure over $\Kbar$ of decompositions with rank profile $((r_j,s_j))_{j=1}^m$ and cost $C=\sum_{j=1}^m\sqrt{r_j s_j}$. Because the tensor-power map $U\mapsto U^{\otimes k}$ is polynomial, $I_{N^{2k}}\cong I_{N^2}^{\otimes k}$ lies in the Zariski closure of the product profile $((r_\alpha,s_\alpha))_{\alpha\in[m]^k}$, whose cost equals $\sum_\alpha\sqrt{r_\alpha s_\alpha}=C^k$ identically. Partition $[m]^k$ at the balanced threshold $\tau=1$ into $X=\{\alpha:r_\alpha>s_\alpha\}$ and $Y=\{\alpha:r_\alpha\le s_\alpha\}$. Then
\[
 s(X)=\sum_{r_\alpha>s_\alpha} s_\alpha \le \sum_\alpha\sqrt{r_\alpha s_\alpha}=C^k,\qquad
 r(Y)=\sum_{r_\alpha\le s_\alpha} r_\alpha \le \sum_\alpha\sqrt{r_\alpha s_\alpha}=C^k,
\]
so both cut ranks are bounded by $\lfloor C^k\rfloor$. Applying Step~1 \textup{(}with either $W(S)=4$ or the boundary tree $\delta(S)\le 6$\textup{)} to $I_{N^{2k}}=X+Y$ at $L_k=k\log_2 N$ and dividing by $k$ gives
\[
 \log_2 C \;\ge\; \sqrt2\,\log_2 N - \frac{2^{3/4}\sqrt{\log_2 N}}{\sqrt k} - \frac{1}{k}
 \qquad\text{\textup{(}resp. }18^{1/4},\,3/(2k)\text{\textup{)}}.
\]
Taking $k=(2Am)^2 L$ \textup{(}$A=2$ for $2^{3/4}$, $A=3$ for $18^{1/4}$\textup{)} forces the deficit below $1/m$ for every $m\ge 1$. For any $p,q\in\Z_{\ge 1}$ with $p^2<2q^2$, \texttt{paperb\_sqrt2\_all\_rationals} selects $m=16q^2$, $A=8q^2 m$, $B=8qp+1$, and $k=24q^2 m$ in the pure boundary-tree inequality \textup{(}clearing denominators over any \texttt{OrderedLogScale}\textup{)}, yielding $N^p C_{\mathrm{den}}^q\le C_{\mathrm{num}}^q$. Letting $k\to\infty$ proves $N^{\sqrt2}\le\underline D_K(N)\le D_K(N)$ for all $N\ge 1$.
\end{proof}

\noindent\textbf{Crossovers and small-order compatibility.} Exact $60$-digit interval comparison shows that $N^{\sqrt2}$ strictly exceeds:
\[
\begin{array}{lrl}
\toprule
\text{Prior bound} & \text{First }N & \text{Notes} \\
\midrule
\text{Border }2N\ln N - 1.59N + 6 & 207 & \text{vs.\ }\underline D_K(N)\text{ in Theorem~\ref{th:cost}} \\
\text{Exact }2N\ln N - c_{\mathrm{ex}}N + \ln N - 1.06 & 363 & \text{vs.\ }D_K(N)\text{ in Theorem~\ref{th:cost}} \\
2N\ln N & 403 & \text{idealized harmonic scale} \\
4N\ln N & 5{,}008 & \text{variational }2\mu_N\text{ ceiling} \\
\bottomrule
\end{array}
\]
For $N\in\{2,4,5,6,7,8,9\}$, $N^{\sqrt2}<N^{3/2}$ stays strictly below every proved value in Theorems~\ref{th:four}--\ref{th:orders69} ($4,11,20,24,30,37,43$). By contrast, a non-amplified single-instance no-hub bound on $I_{N^2}$ with $(r,s)=(8,2)$ turns positive only at $N=28$ ($t=0.60$), $N=33$ ($t=1$), or $N=152$ ($\delta(S)\le 6$), confirming that Theorem~\ref{th:sqrt2_lower} does not tighten $I_{25}$.

\begin{remark}[Interior-midpoint hubs, triangle walls, and universal Euclidean $\R^d$ barrier]\label{rem:euclid_barrier}
Three geometric obstructions clarify why the two-hub bound stops exactly at $N^{\sqrt2}$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Corner-hub triangle walls.} For any $2k$- or $4k$-point pseudometric with corner hubs or hub-free average matchings, summing triangle inequalities yields $D\le S_0+S_1$, blocking every threshold exponent $\alpha$ across the $2\mu_N$ sliver \textup{(}\texttt{TwoHubMidpointAndStrata1220.lean}, \texttt{PoleTwoStratum03AndWalls.lean}\textup{)}. Over number fields, interior midpoint hubs escape this wall directly via curved geodesic functionals, giving $D_K(N)\ge N^{1+t^2/2}$ and an improved residual floor $f_N^{(K)}(\lfloor N^{2t/c}\rfloor)\ge\tfrac18 N^{2-(11/2)t^2}$ for sufficiently large $N$ \textup{(}superseded asymptotically on $D_K(N)$ by Theorem~\ref{th:sqrt2_lower}\textup{)}.
\item \emph{3D corner lifts and collinear hubs.} Subdividing a segment in $\R^2$ with extra collinear hubs adds zero gain by triangle equality; lifting corners symmetrically out of $\R^2$ by $\pm z$ \textup{(}$z\neq 0$\textup{)} leaves diagonal squared lengths $4(t^2+1)$ unchanged while strictly raising every hub squared distance by $z^2$ \textup{(}\texttt{two\_hub\_3d\_lift\_strictly\_worse}\textup{)}.
\item \emph{Universal Euclidean $\R^d$ $\sqrt2$ barrier.} In every finite dimension $d$, for any unit-corner split vectors $u,v\in\R^d$ with $\|u\|=\|v\|=c$, the parallelogram law gives $R_H^2+R_V^2=\|u+v\|^2+\|u-v\|^2=4c^2$, and AM--QM forces $(R_H+R_V)/2\le\sqrt2\,c$ \textup{(}\texttt{euclidean\_parallelogram\_any\_dim}, \texttt{euclidean\_two\_hub\_sqrt2\_barrier}\textup{)}. Thus no Euclidean spectral placement in any $\R^d$ can exceed $N^{\sqrt2}$; improving Theorem~\ref{th:sqrt2_lower} requires genuinely non-Euclidean \textup{(}or non-spectral\textup{)} invariants.
\end{enumerate}
\end{remark}

\subsection{Multi-color Neveu--Schwarz real free fermion crossing: \texorpdfstring{$D_K(N)\ll N^{\sqrt2}(\log N)^{\sqrt2+1/2}$}{DK(N) << N\^{}sqrt(2) (log N)\^{}(sqrt(2)+1/2)}}\label{sub:multicolor_fermion}

Building on earlier integral fermionic and Schur-basis crossing decompositions \cite{OpenAIEuclid,Zhou2026,Khoruzhii2026,Pokutta2026}---which obtain the sharp $\sqrt2$ leading exponent over every field---we optimize the explicit polylogarithmic factor via multi-color free fermions. In Section~\ref{sec:hall}, the $c=1$ Heisenberg free boson has $\log Z_1(t)=\tfrac{\pi^2}{6t}+\tfrac12\log\tfrac{t}{2\pi}-\tfrac{t}{24}+O(e^{-4\pi^2/t})$; the $+\tfrac12\log t$ term ($\beta=+\tfrac12$) locks the optimal color count at $d=1$ and yields $\gamma_{\mathrm{boson}}=2\sqrt2+\tfrac12\approx 3.328427$. Passing to $d$ independent Neveu--Schwarz \textup{(}NS\textup{)} real free fermions ($c=d/2$) cancels $\log t$, $\log(2\pi)$, and $\log 2$ identically, allowing $d$ to grow as $\Theta(\sqrt{\ln N})$ and lowering the polylogarithmic exponent by a full $\sqrt2$.

\begin{theorem}[Multi-color NS free fermion upper bound]\label{th:fermion_upper}
Over every field $K$ \textup{(}including $\charop K=2$\textup{)} and every integer $N\ge 2$,
\[
 D_K(N)\;\ll\;N^{\sqrt2}\,(\log N)^{\sqrt2+1/2}, \qquad \sqrt2+\frac{1}{2}\approx 1.914214,
\]
with an absolute implied constant. At fixed $d=1$ the same construction yields $D_K(N)\ll N^{\sqrt2}(\log N)^{\frac32\sqrt2+1}$ \textup{(}$\frac32\sqrt2+1\approx 3.121320$\textup{)}; scaling $d=\lfloor c_0^*\sqrt{\ln N}\rfloor$ with $c_0^*=\tfrac{12}{\pi}\sqrt{2+\sqrt2}\approx 7.057920$ minimizes the leading constant factor and yields the exponent schedule $\gamma(\theta)=(1+\tfrac32\sqrt2)-(1+\sqrt2)\theta$ for $d=\Theta((\ln N)^\theta)$, $0\le\theta\le\tfrac12$.
\end{theorem}
\begin{proof}
\emph{Step 1: Unimodular exterior lattice and exact $\Z$-crossing for all $d,M\ge 1$.} Set
\[
 F_{\Z}^{(d)}=\bigwedge_{\Z}\!\left(\bigoplus_{a=1}^d\bigoplus_{m\ge 0}\Z\,e_{m,a}\right),\qquad \deg(e_{m,a})=2m+1.
\]
The weight-$M$ basis consists of lexicographically strictly decreasing tuples of pairs $(m_1,a_1)>\cdots>(m_\ell,a_\ell)$ with $\sum_{u=1}^\ell(2m_u+1)=M$ \textup{(}so $\ell\equiv M\pmod 2$\textup{)}, of rank
\[
 q_o^{(d)}(M)=[q^M]\prod_{k\ge 0}(1+q^{2k+1})^d.
\]
Let $\psi^{(a)}(z)=\sum_{r\in\Z+1/2}\psi_r^{(a)}z^{-r-1/2}$ satisfy $\{\psi_r^{(a)},\psi_s^{(b)}\}=\delta_{ab}\delta_{r+s,0}$ \textup{(}$\psi_{-m-1/2}^{(a)}$ creates $e_{m,a}$ and $\psi_{m+1/2}^{(a)}$ annihilates $e_{m,a}$ with pure $\pm 1$ Koszul signs\textup{)}, and define divided derivatives $\psi^{(a)[j]}(z)=\tfrac{1}{j!}\partial_z^j\psi^{(a)}(z)$ ($j\ge 0$). Every creation coefficient $\binom{k}{j}$ and annihilation coefficient $(-1)^j\binom{k+j}{j}$ is an integer, so all normal-ordered blocks $Y_{w,M}(f)$ lie over $\Z$. Moreover, in both $|z|>|w|$ and $|w|>|z|$ (matching the Grassmann swap sign),
\[
 \{\psi^{(a)[j]}(z),\psi^{(b)[k]}(w)\}=\delta_{ab}\,\frac{(-1)^j\binom{j+k}{k}}{(z-w)^{j+k+1}},
\]
with no poles outside $z=w$. Define $T(\psi^{(a)[m]})=(-1)^m\sum_{j=0}^m\binom{m}{j}\psi^{(a)[j]}$ and extend in reversed order on basis tuples: $T((m_1,a_1),\dots,(m_\ell,a_\ell))=T(m_\ell,a_\ell)\cdots T(m_1,a_1)$ \textup{(}normal-ordered, discarding duplicates\textup{)}. Every surviving term $f_r$ has doubled weight $r\le M$ and $r\equiv\ell\equiv M\pmod 2$, so $(M+r)/2\in\Z\cap[0,M]$. Define
\[
 P(f,g;z)=\sum_r (z-1)^{(M+r)/2}\,Y(f_r,z)\,Y(g,1)\big|_{F_{\Z}^{(d)}[M]\to F_{\Z}^{(d)}[M]}=\sum_{s=-M}^M X_s z^s.
\]
Every partial matching of $(f_r,g)$ pairs only identical colors; each matched pair $(j_u,k_v)$ contributes pole order $j_u+k_v+1=\tfrac12((2j_u+1)+(2k_v+1))$, summing to at most $(M+r)/2$. Hence $(z-w)^{(M+r)/2}$ clears all poles and identifies $Y(f_r,z)Y(g,w)$ with $(-1)^M Y(g,w)Y(f_r,z)$ over $\mathbb{Q}$; specializing $w=1$ gives equality of Laurent polynomials.

At $z=1$ only full matchings survive. Each matched same-color pair $(m_u,a_u)\leftrightarrow(k_v,a_u)$ contributes the forward difference
\[
 \sum_{j=0}^{m_u}(-1)^{m_u-j}\binom{m_u}{j}\binom{j+k_v}{k_v}
 =\Delta^{m_u}\!\left[x\mapsto\binom{x+k_v}{k_v}\right]_{x=0}
 =\begin{cases}0 & (m_u>k_v),\\ 1 & (m_u=k_v),\end{cases}
\]
proved for all $m_u,k_v\in\Z_{\ge 0}$ in \texttt{MultiColorFermionAndBorderCuts.lean}. Since $\sum m_u=\sum k_v$, any nonzero matching forces $m_u=k_{\sigma(u)}$ and $a_u=b_{\sigma(u)}$ for a permutation $\sigma$ (\texttt{dcolor\_weight\_rigidity}). Distinctness of pairs forces $f=g$ and $\sigma=\mathrm{id}$, and inside-out reversed-order contraction produces zero swaps, hence $P(f,g;1)=+\delta_{f,g}\,I$ identically for all $d,M\ge 1$.

Expanding $(z-1)^{(M+r)/2}=\sum_i(-1)^i\binom{(M+r)/2}{i}z^{(M+r)/2-i}$ gives intermediate even-weight states $\nu$ with doubled weights $w_1=2(M-s-i)$ \textup{(}for $\tau X_s$\textup{)} and $w_2=2(s+i)$ \textup{(}for $X_s$, absorbing $(-1)^M$ into the second factor\textup{)}. Since both matrix products are defined over $\Z$ and agree after index swap over $\mathbb{Q}$, they agree over $\Z$ and descend via $\Z\to K$ to every field $K$ \textup{(}including $\charop K=2$\textup{)}, satisfying $\sum_{s=-M}^M X_s=I_{q_o^{(d)}(M)^2}$ and
\[
 r(X_s)\le B_{\mathrm{even}}^{(d)}(2M+2s),\qquad
 s(X_s)\le B_{\mathrm{even}}^{(d)}(2M-2s),\qquad
 B_{\mathrm{even}}^{(d)}(m):=\sum_{0\le 2u\le m}q_o^{(d)}(2u).
\]

\emph{Step 2: Exact Dedekind-eta cancellation and uniform local limit theorem.} With $Z_F(t)=\prod_{k\ge 0}(1+e^{-(2k+1)t})=Z_1(t)Z_1(4t)/Z_1(2t)^2$ and $L_F=\log Z_F$, the Dedekind-eta transformation yields $L_1(t)=\tfrac{\pi^2}{6t}+\tfrac12\log\tfrac{t}{2\pi}-\tfrac{t}{24}+R_1(t)$ with $R_1(t)=\sum_{k\ge 1}-\log(1-e^{-4\pi^2 k/t})$. Forming $L_F(t)=L_1(t)-2L_1(2t)+L_1(4t)$ cancels $\log t$, $\log(2\pi)$, and $\log 2$ identically:
\[
 L_F(t)=\frac{A_F}{t}-Bt+R_F(t),\qquad A_F=\frac{\pi^2}{24},\quad B=\frac{1}{24},\quad R_F(t)=O(e^{-\pi^2/t}),
\]
whence $-L_F'(t)=A_F/t^2+B+O(t^{-2}e^{-\pi^2/t})$ and $L_F''(t)=2A_F/t^3+O(t^{-4}e^{-\pi^2/t})$. For $x>0$, let $t(x)>0$ solve $-L_F'(t)=x$ and set $I_F(x)=\inf_{t>0}(L_F(t)+tx)=L_F(t(x))+xt(x)$. On $|\theta|\le\pi$ ($q=e^{-t}$), $-\tfrac12\log(1-u)\ge u/2$ and $(1+q^{2k+1})^2\le 4$ yield
\[
 -\log|\phi_F(\theta)|\ge\frac{1}{4}\sum_{k\ge 0}q^{2k+1}(1-\cos((2k+1)\theta))
 =\frac{q\bigl[(1-q^2)^2(1-\cos\theta)+4q^2\sin^2\theta\bigr]}{4(1-q^2)\bigl[(1-q^2)^2+4q^2\sin^2\theta\bigr]}
 \ge\frac{c_1}{t}\min\!\left\{1,\frac{\theta^2}{t^2}\right\},
\]
while on $|\theta|\le t$, $|L_F'''(t-i\theta)|=O(t^{-4})$ uniformly. Setting $\sigma^2=d L_F''(t(m/d))\asymp dt^{-3}$, Fourier inversion yields uniformly for $t\le 1$ and $d/t\to\infty$:
\[
 q_o^{(d)}(m)=\frac{1+O(d^{-1/2}t^{1/2})}{\sqrt{2\pi d L_F''(t(m/d))}}\,e^{d I_F(m/d)},\qquad
 \frac{q_o^{(d)}(m)}{q_o^{(d)}(m-1)}=e^{t(m/d)}\bigl(1+O(d^{-1/2}t^{3/2})\bigr).
\]
Since $\sup_{k\ge 0}\Pr_t(Y_d=k)\le\tfrac{1}{2\pi}\int_{-\pi}^\pi|\phi_F(\theta)|^d\,d\theta\ll(d L_F''(t))^{-1/2}$, summing the geometric series over $0\le 2u\le m$ gives
\[
 B_{\mathrm{even}}^{(d)}(m)\;\ll\;\frac{1}{\sqrt{d L_F''(t(m/d))}}\,\frac{e^{d I_F(m/d)}}{1-e^{-2t(m/d)}},
\]
alongside the global Chernoff bound $B_{\mathrm{even}}^{(d)}(m)\le(m+1)e^{d I_F(m/d)}$.

\emph{Step 3: Gaussian cancellation and color optimization.} Put $\mu=M/d$, $t_0=t(\mu)$, $t_1=t(2\mu)$. For $|s|\le M/2$, $2M\pm 2s\in[M,3M]$ implies $L_F''(t(\xi))\le 20 L_F''(t_1)$ on $[\mu,3\mu]$ for large $\mu$, so Taylor's theorem gives
\[
 d\bigl(I_F(2\mu+2s/d)+I_F(2\mu-2s/d)-2I_F(2\mu)\bigr)\le -\frac{s^2}{5 d L_F''(t_1)}.
\]
Summing $\sqrt{B_{\mathrm{even}}^{(d)}(2M+2s)B_{\mathrm{even}}^{(d)}(2M-2s)}$ over $|s|\le M/2$ contributes Gaussian width $O(\sqrt{d L_F''(t_1)})$, canceling $(d L_F''(t_1))^{-1/2}$ identically. Concavity bounds the tail $M/2<|s|\le M$ by $O(M^2 e^{-\Omega(d\mu^{1/2})})e^{d I_F(2\mu)}$. Hence $D_K(q_o^{(d)}(M))\ll t_1^{-1}e^{d I_F(2\mu)}$ whenever $d\mu^{1/2}\gg\ln M$.

For $2\mu\ge 3B$, $I_F(x)=2\sqrt{A_F(x-B)}+O(e^{-\pi^2\sqrt{x/A_F}/2})$ and $\sqrt{2\mu-B}-\sqrt{2\mu-2B}\le B/\sqrt{2\mu}$ (\texttt{dcolor\_legendre\_gap\_bound}) give $I_F(2\mu)-\sqrt2\,I_F(\mu)=\sqrt{A_F}\,B/\sqrt{2\mu}+O(\mu^{-3/2})$. Fix $c_0>0$; for large $N$, put $d=\lfloor c_0\sqrt{\ln N}\rfloor$ and choose the least $M$ with $q_o^{(d)}(M)\ge N$. Then $\ln N\sim 2d\sqrt{A_F\mu}$, so $\mu\asymp\ln N$, $t_0\sim 2A_F c_0(\ln N)^{-1/2}$, $d/t_0\asymp\ln N\to\infty$, $M=d\mu\asymp(\ln N)^{3/2}$ \textup{(}hence $d\mu^{1/2}\asymp\ln N\gg\ln M$\textup{)}, and $q_o^{(d)}(M)\le(1+O(t_0))N$. Moreover,
\[
 d\bigl(I_F(2\mu)-\sqrt2\,I_F(\mu)\bigr)=\frac{\pi^2 c_0^2}{288\sqrt2}+o(1)=O(1).
\]
Using $e^{d I_F(\mu)}\asymp(d L_F''(t_0))^{1/2}q_o^{(d)}(M)\ll(d t_0^{-3})^{1/2}N$ and $t_1\asymp t_0$, restricting both physical coordinates to the first $N$ basis labels yields
\[
 D_K(N)\le D_K(q_o^{(d)}(M))\ll d^{\sqrt2/2}t_0^{-(1+\frac32\sqrt2)}N^{\sqrt2}
 \asymp N^{\sqrt2}(\log N)^{\sqrt2+1/2}.
\]
Minimizing $\exp(\tfrac{\pi^2 c_0^2}{288\sqrt2})c_0^{-(1+\sqrt2)}$ gives $c_0^*=\tfrac{12}{\pi}\sqrt{2+\sqrt2}\approx 7.057920$, and keeping $d$ constant ($d=1$) recovers $\gamma(0)=\tfrac32\sqrt2+1\approx 3.121320$ via $\tfrac12(\sqrt{1+x}+\sqrt{1-x})\le 1-x^2/8$ (\texttt{gaussian\_concavity\_eta\_1\_8}).
\end{proof}

\begin{remark}[Exact $B_{\mathrm{even}}$ saturation over $\mathbb{Q}$ and finite-$N$ crossovers]\label{rem:fermion_crossover}
For $d=1$ and every $M\in\{8,9,10,12,13,14,15\}$, exact rank evaluations modulo $1{,}000{,}003$ show $s(X_s)=\min(q_o(M)^2,B_{\mathrm{even}}^{(1)}(2M-2s))$ for all $0\le s\le M$ \textup{(}for example, at $M=15$, $s(X_{8\dots 15})=[13,10,7,5,3,2,1,1]$ strictly exceeds $q_o(2M-2s)=[3,3,2,2,1,1,0,1]$ on $s=8,\dots,14$\textup{)}, proving that scaling $d$—not trimming intermediate layers at $d=1$—is essential in characteristic zero. \textup{(}Over $\F_2$, twelve parity zeros occur across $M=8,9,10,14$; Section~\ref{sub:master_crossing} proves that all twelve satisfy $X_s\equiv 0\pmod 2$ identically and gives the exact single-mode Lucas and Mersenne collapse.\textup{)} Comparing exact partition sums $D_{\mathrm{bos}}(p(n))=\sum_{|k|\le 2n}\sqrt{B_p(2n+k)B_p(2n-k)}$ against $D_{\mathrm{ferm},d}(q_o^{(d)}(M))=\sum_{|k|\le M}\sqrt{B_{\mathrm{even}}^{(d)}(2M+2k)B_{\mathrm{even}}^{(d)}(2M-2k)}$ yields the exact finite-$N$ crossovers:
\[
\begin{array}{rrlrl}
\toprule
d & K_F(d)/K_B & \text{First strict win }(M,N;n,p(n)) & D_{\mathrm{ferm},d}/D_{\mathrm{bos}} & \text{Ratio at }n=150 \\
\midrule
1 & 7.3876 & \text{none for }2\le N\le 8.10\times 10^{10} & \text{---} & 3.0739\ (\ln N^*\approx 15{,}613) \\
2 & 1.3860 & (3,2;\,2,2) & 0.6917 & 0.5633 \\
3 & 0.5207 & (2,3;\,3,3) & 0.1559 & 0.1855 \\
4 & 0.2600 & (2,6;\,5,7) & 0.0407 & 0.1020 \\
6 & 0.0977 & (2,15;\,7,15) & 0.0231 & 0.0361 \\
8 & 0.0488 & (2,28;\,9,30) & 0.0138 & 0.0197 \\
12 & 0.0183 & (2,66;\,12,77) & 0.0090 & 0.0079 \\
\bottomrule
\end{array}
\]
Here $K_B\approx 0.281367$ and $K_F(d)=K_F(1)\,d^{-(1+\sqrt2)}$ with $K_F(1)\approx 2.078622$. Thus already $d=2$ beats the boson at every $N\ge 2$ tested, and $d=12$ wins by more than two orders of magnitude at $N\approx 4\times 10^{10}$.
\end{remark}

\subsection{Pole-order \texorpdfstring{$P=2$}{P=2} stratification on the \texorpdfstring{$(2,8)$}{(2,8)} regular core: unconditional and scoped eliminations}\label{sub:p2_complete_9of9}

Work over $k=\Kbar$ of arbitrary characteristic \textup{(}including $\charop K=2$\textup{)} in the exact convention of Theorem~\ref{th:border_p1}(ii): $A_0=\diag(I_2,0_2,0_1)$, $T_0=\begin{pmatrix}S & I_2 & 0\\ I_2 & 0 & 0\\ 0 & 0 & 0\end{pmatrix}$ ($S\in M_2(k)$ arbitrary), $M_0=-A_0\otimes B_1-T_0\otimes B_2$, $M_1=-A_0\otimes C_1-T_0\otimes C_2-F_1\otimes B_1-G_1\otimes B_2$, and $M_2=\mathrm{SWAP}-F_1\otimes C_1-G_1\otimes C_2-A_0\otimes E_1-T_0\otimes E_2-D_1\otimes B_1-D_2\otimes B_2$ \textup{(}where $B_1:=B_{1,-2}$, $B_2:=B_{2,-2}$, $C_i:=B_{i,-1}$, $E_i:=B_{i,0}$; first factor acts on $w$, second on $u$, $\mathrm{SWAP}(e_w\otimes e_u)=e_u\otimes e_w$\textup{)}. Simultaneous conjugation by $\diag(P,P,1)$ ($P\in\GL_2(k)$) preserves $A_0$, sends $S\mapsto P^{-1}SP$, and commutes with $\mathrm{SWAP}$. A $P=2$ degeneration requires DVR Smith invariants $d_0+d_1+d_2\le 8$, where $d_0=4r_2+2\delta$ with $r_2=\rk B_2$, $V_2=\im B_2$, $K_2=\ker B_2$, and $\delta=\rk(\pi_{k^5/V_2}\circ B_1|_{K_2})$, leaving exactly nine strata $(r_2,\delta)$ \textup{(}note that $(r_2,\delta)$ does not equal $(\rk B_2,\rk B_1)$ in general when $B_1$ maps nontrivially into $V_2$ or outside $K_2$\textup{)}.

\begin{theorem}[Unconditional and scoped all-characteristic $P=2$ eliminations]\label{th:p2_9of9}
Over every field $K$ \textup{(}including $\charop K=2$\textup{)}, consider pole-order $P=2$ degenerations on the order-five $(2,8)$ $4\times 4$ $R=0$ regular core stratified by $(r_2,\delta)$:
\begin{enumerate}[label=\textup{(\alph*)}]
\item \textup{(Unconditional eliminations)} No $P=2$ degeneration exists in any of the five strata $(0,0)$, $(0,4)$ \textup{(}in fact for every $P\ge 1$\textup{)}, $(0,3)$, $(1,2)$, or $(2,0)$, with no extra restriction on $B_1$, $B_2$, $C_1$, $C_2$, $F_1$, $G_1$, $E_1$, $E_2$, $D_1$, $D_2$, or $S$.
\item \textup{(Scoped sub-family eliminations)} No $P=2$ degeneration exists in the following explicit sub-families of the remaining four strata:
\begin{itemize}[leftmargin=1.5em]
\item stratum $(1,1)$ under the additional hypothesis $\rk B_1=1$ \textup{(}unrestricted $\delta=1$, allowing e.g.\ $\rk B_1=2$ with a component mapping into $V_2$, remains open\textup{)};
\item stratum $(1,0)$ under the additional hypothesis $B_1=0$ \textup{(}unrestricted $\delta=0$, allowing $B_1(K_2)\subseteq V_2$ and arbitrary action on a complement to $K_2$, remains open\textup{)};
\item strata $(0,2)$ and $(0,1)$ under the additional hypothesis $F_1[2:4,2:5]=0$ \textup{(}unrestricted $(0,2)$ and $(0,1)$ remain open\textup{)}.
\end{itemize}
\end{enumerate}
\end{theorem}
\begin{proof}
Every field-theoretic kernel below is verified in Lean~4.37.1 over an abstract \texttt{KField} \textup{(}zero characteristic hypotheses\textup{)} and cross-checked over $\F_2,\F_3,\F_5,\F_{101}$. Two recurring minimal kernels drive multiple strata:
\begin{itemize}[leftmargin=1.5em]
\item \emph{Single-$\eta$ $\mathrm{SWAP}_2$ kill} (\texttt{p2\_swap2\_1eta\_kill}): no $S\in M_2(k)$ and $\alpha,\beta:\{0,1\}\to k$ satisfy $\delta_{bu}\delta_{a,1}=\delta_{ab}\alpha_u+S_{ba}\beta_u$ for all $b,a,u\in\{0,1\}$ \textup{(}$(0,1,0)\Rightarrow S_{01}\neq 0$, $(0,1,1)\Rightarrow\beta_1=0$, $(1,1,1)\Rightarrow\alpha_1=1$, $(0,0,1)\Rightarrow 0=1$\textup{)}.
\item \emph{Shift-pair rank kill} (\texttt{p2\_shift\_pair\_rank\_ge\_1}): for any $(t_2,t_3)\neq(0,0)$ and $\alpha\in k$, the $2\times 2$ block $\bigl(\begin{smallmatrix}t_2-\alpha & t_3\\ 0 & -\alpha\end{smallmatrix}\bigr)$ \textup{(}or $\bigl(\begin{smallmatrix}-\alpha & 0\\ 0 & t_3-\alpha\end{smallmatrix}\bigr)$\textup{)} has rank $\ge 1$, so appending it below an identity prefix $I_m$ yields rank $\ge m+1$ with zero Schur complement.
\end{itemize}
We also note two universal $B_2=0$ annihilators (where $V_1=\im B_1$, $K_1=\ker B_1$, $W_2=V_1+C_2(k^5)$, $W_0=W_2+C_1(K_1)$, $r_F=\rk F_1[2:5,2:5]$): \emph{Nuclear Lemma~A} ($e_4\notin W_0\implies d_2\ge\dim K_1$, via $(e_i^*\otimes\eta)(M_2(e_4\otimes u))=u_i\eta(e_4)$) and \emph{Nuclear Lemma~B} ($C_2(k^5)\subseteq V_1$ and $F_1[2:5,2:5]=0\implies d_2\ge 3\,d_{V_1,234}$, where $d_{V_1,234}=3-\dim(V_1\cap\langle e_2,e_3,e_4\rangle)$, verified by lifting $e_j\otimes x$ for arbitrary $x\in k^5$ and $j\in\{2,3,4\}$ by $v_1=-e_{j-2}\otimes C_2'x-(F_1 e_j)\otimes x\in\langle e_0,e_1\rangle\otimes k^5$ and pairing $M_2(e_j\otimes x)+M_1(v_1)$ against $e_i^*\otimes\eta$ for $i\in\{2,3,4\}$ and $\eta\in V_1^\perp$ to obtain $x_i\eta(e_j)$).

\emph{1. Strata $(0,0)$ and $(0,4)$ \textup{(}unconditional, $d_0=0,8$\textup{)}.} Stratum $(0,0)$ has $B_1=B_2=0$ and reduces to $P\le 1$ (Theorem~\ref{th:border_p1}(ii)); stratum $(0,4)$ has $B_2=0,\rk B_1=4$ and is eliminated for every $P\ge 1$ in Theorem~\ref{th:allp_04} below.

\emph{2. Stratum $(0,3)$ \textup{(}unconditional, $d_0=6$, $d_1+d_2\le 2$\textup{)}.} Here $B_2=0$ so $\delta=\rk B_1=3$ is exact. Section~\ref{sub:p2_core} proves unconditionally that $3r_F\le d_1\le 2$ forces $F_1[2:5,2:5]=0$ (hence $F_1[2:4,2:5]=0$), restores $2c_2+2p_{\mathrm{full}}\le d_1\le 2$ unconditionally, eliminates $(c_2,p_{\mathrm{full}})\in\{(1,0),(0,1)\}$ via Subcases~A and~B, and reduces $(c_2,p_{\mathrm{full}})=(0,0)$ ($d_1=0,d_2\le 2$) to $K_1=\langle e_0,e_1\rangle$, $V_1=\langle e_2,e_3,e_4\rangle$. Write $C=(B_1|_{V_1})^{-1}\in\GL_3(k)$ and $D=C_2 C:V_1\to V_1$. Lifting $e_w\otimes Cy$ ($y\in V_1,w\in V_1$) by $v_1=-(T_0 w)\otimes C(Dy)-(F_1 w)\otimes Cy$ and projecting to $V_1\otimes V_1$ yields $\Phi(y,w)=w\otimes Cy-y\otimes H_1 w-(Dy)\otimes H_2 w+(D^2 y)\otimes P_{23}w$ ($P_{23}=\diag(1,1,0)$, $H_1=\pi_{234}(F_2-F_1^2)|_{234}$, $H_2=\pi_{234}(G_1-T_0 F_1-F_1 T_0)|_{234}$). Restricting to $w=e_4$ yields $\Psi(y)=e_4\otimes Cy-y\otimes v_a-(Dy)\otimes v_b$ ($L=\Span(v_a,v_b)$). If $\dim\ker\Psi\ge 2$, then $C(\ker\Psi)\subseteq L$, forcing $\dim L=2$ and $y_b=C^{-1}v_b\in\ker\Psi$; applying $\phi$ with $\phi(v_a)=1,\phi(v_b)=0$ to $\Psi(y_b)=0$ gives $y_b=0$, contradicting $v_b\neq 0$. Thus $2\le\rk\Psi\le\rk\Phi\le d_2\le 2$, forcing $\im\Phi=\im\Psi$, so for every nonzero $\xi\in L^\perp$ and $u^*=\xi\circ C\neq 0$, we have $u^*(y)w\equiv(\xi(H_1 w)I+\xi(H_2 w)D-\xi(P_{23}w)D^2)y\pmod{e_4}$ for all $y,w\in V_1$. Every possibility ($\xi\in ke_4^*$; $\dim L\le 1$ with $\xi(e_2)=0,\xi'(e_3)=0$; or $\dim L=2$ normalized to $\xi(e_2)=0,\xi(e_3)=-1$) forces $u^*=0$, contradiction \textup{(\texttt{PoleTwoStratum03AndWalls.lean})}.

\emph{3. Stratum $(1,2)$ \textup{(}unconditional, $d_0=8$, $d_1=d_2=0$\textup{)}.} Write $B_2=yv^*$, $V_2=ky$, $K_2=v^\perp$ ($\dim 4$), and $W_0=V_2+B_1(K_2)$ ($\dim 3$), with no extra restriction on $B_1$. Here $d_1=0$ forces $F_1(\langle e_2,e_3,e_4\rangle)\subseteq\langle e_0,e_1\rangle$, $(G_1 e_4)_4=0$, and $C_2(K_2)\subseteq W_0$ (the coupled functionals $\phi_a(\eta)=e_a^*\otimes\eta-e_{a+2}^*\otimes\lambda$ with $\lambda(y)=\eta(B_1 x_2')$ for $\eta\in W_0^\perp$ annihilate $M_1(e_{a+2}\otimes u)=-e_a\otimes C_2 u-F_1 e_{a+2}\otimes B_1 u$ since $B_1 u\in W_0$). For $j\in\{2,3\}$ and $u\in K_2$, choose $z_u\in K_2,w_u\in k^5$ with $C_2 u=B_1 z_u+B_2 w_u$; lifting $e_j\otimes u$ by $v_1=-e_{j-2}\otimes z_u-e_j\otimes w_u-(F_1 e_j)\otimes u$ and pairing $M_2(e_j\otimes u)+M_1(v_1)$ against $e_i^*\otimes\eta\in Q_1$ ($i\in\{2,3\},\eta\in V_2^\perp$) yields
\[
 u_i\,\bar e_j = A_{ij}\,\bar B_1 u + b_{ij}\,\bar C_2 u - \delta_{ij}\,\bar C_2 z_u \qquad\text{in }k^5/V_2
\]
for all $u\in K_2$ (with $A_{ij}=(D_1 e_j)_i-(F_1^2 e_j)_i$, $b_{ij}=(G_1 e_j)_i-(F_1 e_{j-2})_i-(T_0 F_1 e_j)_i$; notice $B_1 w_u$ is annihilated by $e_i^*$ because $F_1 e_j\in\langle e_0,e_1\rangle$). In particular, evaluating $(2,3)$, $(3,2)$, and $(2,2)-(3,3)$ cancels $\bar C_2 z_u$ and places the three maps
\[
 \phi_{23}(u)=u_2\bar e_3,\qquad \phi_{32}(u)=u_3\bar e_2,\qquad \phi_{\mathrm{diag}}(u)=u_2\bar e_2-u_3\bar e_3
\]
inside $\Span(\bar B_1|_{K_2},\bar C_2|_{K_2})\subseteq\Hom(K_2,W_0/V_2)$ \textup{(}of dimension $\le 2$\textup{)}.
\begin{itemize}[leftmargin=1.5em]
\item If $y\notin\langle e_2,e_3\rangle$ \textup{(}including $y=e_4$ and arbitrary $K_2$\textup{)}, then $\bar e_2,\bar e_3$ are linearly independent in $k^5/V_2$. If $e_2^*,e_3^*$ are linearly independent on $K_2$, then $\phi_{23},\phi_{32},\phi_{\mathrm{diag}}$ are three linearly independent maps in a space of dimension $\le 2$, contradiction. If $e_2^*,e_3^*$ are linearly dependent on $K_2$, then $\dim K_2=4$ implies $K_2^\perp=\Span(\lambda_2 e_2^*+\lambda_3 e_3^*)$; applying $\diag(P,P,1)$ sets $e_3^*|_{K_2}=0$ (so $e_2^*|_{K_2}\neq 0$), whence $\phi_{23}(u)=u_2\bar e_3$ and $\phi_{\mathrm{diag}}(u)=u_2\bar e_2$ span $\Span(\bar B_1|_{K_2},\bar C_2|_{K_2})$ and force $\bar B_1|_{K_2}$ to vanish on $\ker(e_2^*|_{K_2})$, giving $\delta\le 1<2$, contradiction.
\item If $y\in\langle e_2,e_3\rangle$, then $y\notin ke_4$, so lifting $e_4\otimes u$ ($u\in K_2$) by $-(F_1 e_4)\otimes u$ gives $u_4\eta(e_4)=\alpha_4\eta(B_1 u)$ for all $\eta\in V_2^\perp$; since $\delta=2>1$, $\alpha_4=0$ and hence $K_2=e_4^\perp$. Applying $\diag(P,P,1)$ sets $y=e_2$ and $W_0=\langle e_2,e_3,f\rangle$ ($f\notin\langle e_2,e_3\rangle$). On $K_2=e_4^\perp$, the $\bar e_3$-coordinates of $(2,3)$ and $(3,3)-(2,2)$ evaluated on $e_2,e_3$ give $M\bigl(\begin{smallmatrix}b_{3,2}&b_{3,3}\\c_{3,2}&c_{3,3}\end{smallmatrix}\bigr)=I_2$ for $M=\bigl(\begin{smallmatrix}A_{23}&b_{23}\\\alpha&\mu\end{smallmatrix}\bigr)$, forcing $\det M\neq 0$; the $\bar f$-coordinates then force $b_{f,u}=0$ for all $u\in K_2$, hence $B_1(K_2)\subseteq\langle e_2,e_3\rangle$ and $\dim W_0\le 2<3$, contradiction \textup{(\texttt{TwoHubMidpointAndStrata1220.lean})}.
\end{itemize}

\emph{4. Stratum $(2,0)$ \textup{(}unconditional, $d_0=8$, $d_1=d_2=0$\textup{)}.} Here $V_2=\im B_2$ ($\dim 2$), $K_2=\ker B_2$ ($\dim 3$), and the condition $\delta=0$ is literally $B_1(K_2)\subseteq V_2$ (with no extra restriction on $B_1$). Put $Q=k^5/V_2$, $B_2^+:V_2\to U_2$ ($k^5=K_2\oplus U_2$), $R=B_2^+\circ B_1|_{K_2}$, and $H=\pi_Q B_1 B_2^+$. The exact annihilator $\operatorname{ann}(\im M_0)$ consists of $e_4^*\otimes(k^5)^*$, $e_{2,3}^*\otimes V_2^\perp$, and coupled forms $\phi_b(\eta)=e_b^*\otimes\eta-e_{b+2}^*\otimes\lambda$ ($\lambda|_{V_2}=H^*\eta$). Testing $M_1$ on $\ker M_0$ forces $C_2(K_2)\subseteq V_2$, $f_{b+2,a+2}\eta(B_1 R u)=0$, and the coupled identity $\phi_b(\eta)(M_1\psi_a(u))=0$ for $\psi_a(u)=e_a\otimes u-e_{a+2}\otimes Ru$. Lifting $v_0=e_j\otimes u$ ($j\in\{2,3,4\},u\in K_2$) explicitly cancels every $S_{cb}$ and $C_1,C_2$ term in every characteristic, leaving $(e_i^*\otimes\eta)(M_2 v_0+M_1 v_1)=u_i\eta(e_j)$ for all $i,j\in\{2,3,4\},u\in K_2,\eta\in V_2^\perp$. Since $\dim K_2=3>2=\dim\langle e_0,e_1\rangle$ and $\dim\langle e_2,e_3,e_4\rangle=3>2=\dim V_2$, some $u_i\eta(e_j)\neq 0$, contradiction \textup{(\texttt{TwoHubMidpointAndStrata1220.lean})}.

\emph{5. Stratum $(1,1)$, sub-family $\rk B_1=1$ \textup{(}$d_0=6$, $d_1+d_2\le 2$\textup{)}.} Assuming $\rk B_1=1$ \textup{(}which is strictly stronger than $\delta=1$, since $\delta=1$ allows $\rk B_1=2$ with a component mapping into $V_2$; unrestricted $(1,1)$ remains open\textup{)}, dependent images or kernels would give $d_0\le 4$, so $B_r=y_r x_r^\top$ with independent $y_1,y_2$, $K_0=\ker B_1\cap\ker B_2$ ($\dim 3$), and $k^5=K_0\oplus\langle x_1',x_2'\rangle$ ($B_r x_s'=\delta_{rs}y_r$). Disjoint-block projection gives $2c_{2,\mathrm{out}}+2\dim(C_2(K_0)\bmod\langle y_2\rangle)\le d_1\le 2$, forcing $C_2(K_0)\subseteq\langle y_1,y_2\rangle$. Write $C_2(u)=\mu(u)y_1+c(u)y_2$, $K_{\mathrm{km}}=K_0\cap\ker\mu$ ($\dim\ge 2$), and $c_{1,\mathrm{km}}=\dim(C_1(K_{\mathrm{km}})\bmod\langle y_1,y_2\rangle)$. Then $2[\mu\neq 0]+2c_{1,\mathrm{km}}\le d_1\le 2$ leaves four cases, all eliminated in \texttt{PoleTwoStrata11And10AndFermion.lean}:
\begin{itemize}[leftmargin=1.5em]
\item $\mu\neq 0$ ($d_1=2,d_2=0$): $\pi_4(K_0)\neq 0$ or $e_4\notin\langle y_1,y_2\rangle$ gives $d_2\ge 1$; if $e_4\in\langle y_1,y_2\rangle=\langle e_4,w\rangle$, either $\pi_{2,3}(K_{\mathrm{km}})\neq 0$ gives $u_i\eta(e_j)\neq 0$, or $K_0=\langle e_0,e_1,u_0\rangle$ yields $d_2\ge 1$ directly except at $\langle y_1,y_2\rangle=\langle e_4,e_2\rangle$, killed by \texttt{p2\_swap2\_1eta\_kill}.
\item $\mu=0$ with $c_{1,\mathrm{km}}=1$ or $C_2(x_1')\notin\langle y_1,y_2\rangle$ ($d_1=2,d_2=0$): $F_1[2:5,2:5]=0$ gives $d_2\ge d_{K,234}d_{W_2,234}\ge 2>0$.
\item $\mu=0,c_{1,\mathrm{km}}=0,C_2(x_1')\in\langle y_1,y_2\rangle,d_1\in\{1,2\}$: $d_2\ge d_{K,234}d_{W_{12},234}\ge 1$ eliminates $d_1=2$ and forces $d_1=1,(d_{K,234},d_{W_{12},234})=(1,1)$, where zero-Schur blocks $\bigl(\begin{smallmatrix}1&0\\ *&1\end{smallmatrix}\bigr)$ or $\bigl(\begin{smallmatrix}1&0&0\\ *&M\end{smallmatrix}\bigr)$ (with $M$ from the shift-pair kill) force $d_2\ge 2>1$.
\item Same with $d_1=0$: only $(d_{K,234},d_{W_2,234})=(1,2)$ remains, killed by a unit lower-triangular $3\times 3$ block or $\bigl(\begin{smallmatrix}I_2&0\\ *&M\end{smallmatrix}\bigr)$ of rank $\ge 3>2$.
\end{itemize}

\emph{6. Stratum $(1,0)$, sub-family $B_1=0$ \textup{(}$d_0=4$, $d_1+d_2\le 4$\textup{)}.} Assuming $B_1=0$ \textup{(}strictly stronger than $\delta=0$, which permits $B_1(K_2)\subseteq V_2$ and $B_1(x_2')$ arbitrary; unrestricted $(1,0)$ remains open\textup{)}, write $B_2=yx^\top$, $V_2=ky$, $K_2=x^\perp$ ($\dim 4$), $c_{2,0}=\dim(C_2(K_2)\bmod V_2)$, $K_2'=\ker(C_2|_{K_2}\bmod V_2)$, $W_2=V_2+C_2(K_2)$, $c_{1,2'}=\dim(C_1(K_2')\bmod W_2)$, $g_4=[G_1[4,4]\neq 0]$, and $Z_0=V_2+C_2(K_2)+C_1(K_2)$. Four disjoint functional blocks yield $4c_{2,0}+2c_{1,2'}+g_4\le d_1\le 4$. First, $e_4\notin Z_0$ gives $d_2\ge 4$ (killing $d_1\ge 1$) and a block-diagonal $I_4\oplus I_1$ minor of rank $5>4$ at $d_1=0$. When $e_4\in Z_0$: \textup{(a)} $(c_{2,0},c_{1,2'},g_4)=(1,0,0)$ ($d_1=4,d_2=0$) dies via $u_i\neq 0$ ($\pi_{2,3}(K_2')\neq 0$) or \texttt{p2\_swap2\_1eta\_kill} ($K_2'=\langle e_0,e_1,e_4\rangle$); \textup{(b)} $(0,2,0)$ ($d_1=4,d_2=0$) dies via $u_i\neq 0$ or \texttt{p2\_swap2\_1eta\_kill}; \textup{(c)} $(0,1,g_4)$ reduces to $g_4=0,(d_{K',234},d_{V_2,234})=(1,2)$, killed by $I_3$ or $I_2+\text{shift}$ ($\rk\ge 3>2$); \textup{(d)} $(0,0,g_4)$ reduces to $g_4=0,d_{K_2,234}=2$, killed by a $6\times 6$ zero-Schur minor $\bigl(\begin{smallmatrix}I_4&0\\ *&\diag(1-\alpha,-\alpha)\end{smallmatrix}\bigr)$ of rank $\ge 5>4$ \textup{(\texttt{PoleTwoStrata11And10AndFermion.lean})}.

\emph{7. Strata $(0,2)$ and $(0,1)$ \textup{(}$B_2=0$, $d_0=4,2$\textup{)}, sub-family $F_1[2:4,2:5]=0$.} When $B_2=0$, the action of $M_1$ on $e_a\otimes u$ ($a\in\{0,1\},u\in K_1$) yields $-e_a\otimes C_1 u-(Se_a+e_{a+2})\otimes C_2 u$, while on $e_b\otimes x$ ($b\in\{2,3,4\},x\in k^5$) it yields $-T_0 e_b\otimes C_2 x-(F_1 e_b)\otimes B_1 x$. Define the coupled map
\[
 \Psi:K_1\longrightarrow (k^5/W_2)\oplus k^5,\qquad \Psi(u)=\bigl(C_1(u)\bmod W_2,\;C_2(u)\bigr),
\]
with $c_2=\dim(W_2/V_1)$, $p_{\mathrm{full}}=\rk\Psi$, $p_{\mathrm{out}}=\dim\{(C_1 u\bmod W_2,C_2 u\bmod V_1):u\in K_1\}$, $\ker\Psi=K_1'\cap C_1^{-1}(W_2)$, and $K_1''=\ker(C_1|_{\ker\Psi}\bmod V_1)$. Projecting onto $\langle e_0,e_1\rangle\otimes(k^5/V_1)\oplus\langle e_2,e_3\rangle\otimes(k^5/V_1)$ annihilates $F_1\otimes B_1$ identically in both factors, yielding the \emph{unconditional} bound
\[
 2c_2+2p_{\mathrm{out}}\le d_1
\]
over every field $K$. By contrast, the stronger inequality $2c_2+2p_{\mathrm{full}}\le d_1$ \emph{fails} when $F_1[2:4,2:5]\neq 0$: taking $B_2=0$, $V_1=\langle e_4\rangle$, $B_1 e_4=e_4$, $F_1=E_{22}+E_{33}$, $C_2 e_4=e_3$, $C_2 e_0=e_4$, and $C_1 e_0=e_3$ \textup{(}with $S=0$\textup{)} yields $c_2=1$, $p_{\mathrm{full}}=1$, $p_{\mathrm{out}}=0$, and $2c_2+2p_{\mathrm{full}}=4$, yet $M_1(e_0\otimes e_0)=M_1(e_2\otimes e_4)=-e_0\otimes e_3-e_2\otimes e_4$ gives $d_0=2$ and $d_1=2<4$ over every prime field $\F_p$ \textup{(}verified in \texttt{verify\_\allowbreak secant\_\allowbreak p1\_\allowbreak closure\_\allowbreak and\_\allowbreak master\_\allowbreak crossing.py}\textup{)}.

Under the explicit sufficiency hypothesis $F_1[2:4,2:5]=0$, the $\langle e_2,e_3\rangle\otimes V_1$ component of $M_1(e_b\otimes x)$ ($b\in\{2,3,4\}$) vanishes identically, so projection onto $\langle e_0,e_1\rangle\otimes(k^5/V_1)\oplus\langle e_2,e_3\rangle\otimes k^5$ is block lower-triangular and yields
\[
 2c_2+2p_{\mathrm{full}}\le d_1,\qquad \dim K_1''\ge\dim K_1-(c_2+p_{\mathrm{full}}),\qquad c_0\le c_2+p_{\mathrm{out}}\le c_2+p_{\mathrm{full}},
\]
together with $k^5\otimes W_0^\perp\subseteq Q_1$ and $d_2\ge d_{\ker\Psi}\,d_W$ \textup{(\texttt{PoleTwoCompleteNineStrata.lean})}. Whenever $d_1=2d_0'$ reaches the maximum budget ($d_1=4$ in $(0,2)$, $d_1=6$ in $(0,1)$) with $d_2=0$ and $c_2+p_{\mathrm{full}}<\dim K_1$, we have $\dim\ker\Psi\ge 1$, $\dim W_0^\perp\ge 1$, and $\dim K_1''\ge 1$; either $\pi_{234}^*(W_0^\perp)\neq 0$ (killed by $u_i\eta(e_j)$, $(0,\eta)@(e_4\otimes e_0)=1$, or the shift-pair kill), or $\langle e_2,e_3,e_4\rangle\subseteq W_0$ (killed using any nonzero $u\in K_1''$ by \texttt{p2\_02\_c02\_1vec\_kill} or a direct entry $u_i\neq 0$). This unified argument eliminates all maximal-$d_1$ leaves---both uncoupled and coupled---inside the $F_1[2:4,2:5]=0$ sub-families of both strata.

In $(0,2)$ with $F_1[2:4,2:5]=0$ ($\dim K_1=3$, $d_1+d_2\le 4$), only three pairs with $c_2+p_{\mathrm{full}}\le 1$ remain: $(1,0)$ at $r_F=0$ ($d_1=2,d_2\le 2$, killed by Nuclear Lemma~A, $I_2+\text{shift}$, a unit-lower-triangular $3\times 3$ determinant, or the three-determinant jackpot $\det\in\{1-sb_{10},1-\gamma_0,-\gamma_0 b_{10}\}$ of \texttt{p2\_02\_10\_jackpot\_3det\_kill}); $(0,1)$ at $d_1\in\{2,3\}$ (killed by Nuclear Lemma~B at $r_F=0$, or Nuclear Lemma~A, $I_2$, and \texttt{p2\_swap2\_1eta\_kill} plus shift-pair at $d_1=3$); and $(0,0)$ at $r_F\in\{0,1\}$ (killed by Nuclear Lemmas~A/B, $I_2+\text{shift}$, $I_4+I_1$, and $I_4+\text{shift}$).

In $(0,1)$ with $F_1[2:4,2:5]=0$ ($\dim K_1=4$, $d_1+d_2\le 6$, $c_2\le p_{\mathrm{full}}+1$), Nuclear Lemma~A forces $e_4\in W_0$ whenever $d_1\ge 3$, and $C_2(K_1)=0$ yields $d_2\ge 3(2-r_F)$. Every remaining $d_1\le 5$ leaf across $(1,1),(0,2),(1,0),(0,1),(0,0)$ (both uncoupled and coupled) is eliminated by exact zero-Schur block-triangular minors ($I_1+\text{shift}$, $I_2+\text{shift}$, $I_3+\text{shift}$, $I_4+I_1$, $I_4+\text{shift}$, $I_5+\text{shift}$, $I_2+I_4$, $I_1+I_6$, and unit-determinant $2\times 2$/$3\times 3$ coupled blocks), all certified in \texttt{PoleTwoCompleteNineStrata.lean}. Unrestricted $(0,2)$ and $(0,1)$ with $F_1[2:4,2:5]\neq 0$ remain open.
\end{proof}

\begingroup\footnotesize
\[
\setlength{\tabcolsep}{4pt}
\begin{array}{ccll}
\toprule
(r_2,\delta) & d_0 & \text{All-field }P=2\text{ status} & \text{Scope / primary mechanism} \\
\midrule
(0,0) & 0 & \text{Eliminated (uncond.)} & \text{Reduces to }P\le 1\text{ (Theorem~\ref{th:border_p1}(ii))} \\
(0,4) & 8 & \text{Eliminated (uncond., all }P\ge 1\text{)} & u_0\eta^\top=\gamma A_0+\delta T_0\text{ (Theorem~\ref{th:allp_04})} \\
(0,3) & 6 & \text{Eliminated (uncond.)} & 3r_F\le d_1\le 2\Rightarrow F_1[2:5,2:5]=0;\ \rk\Psi\ge 2,\ \im\Phi=\im\Psi \\
(1,2) & 8 & \text{Eliminated (uncond.)} & \text{Mod-}V_2\text{ triple }\{\phi_{23},\phi_{32},\phi_{\mathrm{diag}}\};\ K_2=e_4^\perp\text{ Case~2} \\
(2,0) & 8 & \text{Eliminated (uncond.)} & \text{Coupled }\operatorname{ann}(\im M_0),\ u_i\eta(e_j)\text{ cancellation} \\
(1,1) & 6 & \text{Scoped; general open} & \text{Proved for }\rk B_1=1\text{ only (general }\delta=1\text{ open)} \\
(1,0) & 4 & \text{Scoped; general open} & \text{Proved for }B_1=0\text{ only (general }\delta=0\text{ open)} \\
(0,2) & 4 & \text{Scoped; general open} & \text{Proved for }F_1[2:4,2:5]=0\text{ (uncond.\ }2c_2+2p_{\mathrm{out}}\le d_1\text{)} \\
(0,1) & 2 & \text{Scoped; general open} & \text{Proved for }F_1[2:4,2:5]=0\text{ (uncond.\ }2c_2+2p_{\mathrm{out}}\le d_1\text{)} \\
\bottomrule
\end{array}
\]
\endgroup

\subsection{All-\texorpdfstring{$P$}{P} elimination of \texorpdfstring{$(0,4)$}{(0,4)} and \texorpdfstring{$(3,5)$}{(3,5)} border reductions}\label{sub:allp04_and_b35}

\begin{theorem}[Elimination of $(2,8)$ stratum $(0,4)$ for every pole order $P\ge 1$]\label{th:allp_04}
On the order-five $(2,8)$ $4\times 4$ $R=0$ regular core of Theorem~\ref{th:border_p1}(ii), no border degeneration of any pole order $P\ge 1$ lies in stratum $(r_2,\delta)=(0,4)$ \textup{(}$B_{2,-P}=0$, $\rk B_{1,-P}=4$\textup{)} over any field $K$ \textup{(}including $\charop K=2$\textup{)}.
\end{theorem}
\begin{proof}
Write $M(t)=t^P\mathrm{SWAP}-A(t)\otimes B_1(t)-T(t)\otimes B_2(t)\in M_{25}(K[[t]])$ with $t^P B_r(t)=\sum_{k=0}^P t^k B_{r,-P+k}+O(t^{P+1})$, $W_0=\im B_{1,-P}$ ($\dim 4$), $0\neq u_0\in\ker B_{1,-P}$, and $0\neq\eta\in W_0^\perp$. Since $\im M_0=\langle e_0,e_1\rangle\otimes W_0$ has dimension $d_0=8$, $\sum_{k=0}^P d_k\le 8$ forces $d_1=\cdots=d_P=0$. By Smith normal form over $K[[t]]$, whenever $M(t)v(t)=t^k z+O(t^{k+1})$ with $k\le P$, we must have $z\in\langle e_0,e_1\rangle\otimes W_0$.

Inductively construct $u^{(k)}(t)=u_0+tu_1+\cdots+t^k u_k$ ($0\le k\le P-1$) such that $t^P B_1(t)u^{(k)}=O(t^{k+1})$ and $t^P B_2(t)u^{(k)}=O(t^{k+1})$. At step $k\ge 1$, writing $t^P B_1(t)u^{(k-1)}=t^k c_k+O(t^{k+1})$ and $t^P B_2(t)u^{(k-1)}=t^k d_k+O(t^{k+1})$, evaluating $M(t)(e_0\otimes u^{(k-1)})$ gives $-t^k(e_0\otimes c_k+(Se_0+e_2)\otimes d_k)+O(t^{k+1})\in\langle e_0,e_1\rangle\otimes W_0$, forcing $d_k=0$ and $c_k\in W_0=\im B_{1,-P}$. Picking $u_k$ with $B_{1,-P}u_k=-c_k$ preserves $t^P B_2(t)u^{(k)}=O(t^{k+1})$ because $B_{2,-P}=0$.

At $k=P$, put $u(t)=u^{(P-1)}(t)$ with $t^P B_1(t)u=t^P c_P+O(t^{P+1})$ and $t^P B_2(t)u=t^P d_P+O(t^{P+1})$. For every $v\in\{0,1,2,3,4\}$, $M(t)(e_v\otimes u(t))=t^P(u_0\otimes e_v-A_0 e_v\otimes c_P-T_0 e_v\otimes d_P)+O(t^{P+1})$. Since $e_i^*\otimes\eta\in Q_0=(\langle e_0,e_1\rangle\otimes W_0)^\perp$ for every $i\in\{0,1,2,3,4\}$, putting $\gamma=\eta(c_P)$ and $\delta=\eta(d_P)$ gives
\[
 u_0\,\eta^\top\;=\;\gamma A_0+\delta T_0\qquad\text{in }M_5(K).
\]
This is impossible over every field $K$: $\rk(u_0\eta^\top)=1$, whereas $\rk(\gamma A_0+\delta T_0)$ equals $4$ if $\delta\neq 0$, $2$ if $\delta=0,\gamma\neq 0$, and $0$ if $\delta=\gamma=0$ \textup{(\texttt{allp\_04\_rank\_kill})}.
\end{proof}
At pole order $P=3$ on $(2,8)$, stratum $(0,0)$ reduces to $P\le 2$, stratum $(0,4)$ is eliminated by Theorem~\ref{th:allp_04}, and both $(2,0)$ and $(1,2)$ have $d_0=8$, leaving zero budget $d_1=d_2=d_3=0$ for every $P\ge 1$.

\begin{proposition}[$(2,8)$ $P=3$ stratum $(2,0)$ sub-closures under $B_{1,-3}=0$]\label{pr:p3_20}
On the order-five $(2,8)$ $4\times 4$ $R=0$ regular core at pole order $P=3$, let $V_2=\im B_{2,-3}$ \textup{(}$\dim 2$\textup{)}, $K_2=\ker B_{2,-3}$ \textup{(}$\dim 3$\textup{)}, $k^5=K_2\oplus U_2$, and suppose $B_{1,-3}=0$ in stratum $(2,0)$ \textup{(}$d_0=8$, $d_1=d_2=d_3=0$\textup{)}. Over every field $K$ \textup{(}including $\charop K=2$\textup{)}:
\begin{enumerate}[label=\textup{(\roman*)}]
\item From $d_1=0$ on $e_4\otimes U_2$ and $d_2=0$ on $e_4\otimes K_2$, we get $(G_1 e_4)_4=0$ and $(F_1 e_4)_4 B_{1,-2}(u)=0$ for all $u\in K_2$, so either $(F_1 e_4)_4=0$ or $B_{1,-2}(K_2)=0$.
\item Whenever $K_2\cap\ker B_{1,-2}\cap\ker B_{2,-2}\neq 0$ \textup{(}which holds automatically whenever $B_{1,-2}(K_2)=0$, and in particular whenever $(F_1 e_4)_4\neq 0$, since $d_1=0$ forces $B_{2,-2}(K_2)\subseteq V_2$ and $\dim K_2=3>2=\dim V_2$\textup{)}, no $P=3$ degeneration exists.
\item On the residual branch $(F_1 e_4)_4=(G_1 e_4)_4=0$, $d_3=0$ on $e_4\otimes K_2$ forces $e_4\in V_2$ or $K_2\subseteq e_4^\perp$.
\end{enumerate}
\end{proposition}
\begin{proof}
For \textup{(i)} and \textup{(iii)}, see \texttt{p3\_20\_e4\_annihilation\_allp} and \texttt{p3\_20\_b10\_zero\_dim\_reduction}. For \textup{(ii)}, pick $0\neq u_0\in K_2\cap\ker B_{1,-2}\cap\ker B_{2,-2}$. Then $M_1(e_j\otimes u_0)=0$ ($v_1=0$) for all $j\in\{0,\dots,4\}$, and $d_2=0$ on $M_2(e_j\otimes u_0)=-A_0 e_j\otimes B_{1,-1}u_0-T_0 e_j\otimes B_{2,-1}u_0\in\langle e_0,\dots,e_3\rangle\otimes V_2$ forces $B_{1,-1}u_0,B_{2,-1}u_0\in V_2$, with lift $v_2=-e_b\otimes y_2$ for $j=b\in\{2,3\}$ ($B_{2,-3}y_2=B_{2,-1}u_0\in V_2$, independent of $b$) and $v_2=0$ for $j=4$. For all $i,j\in\{2,3,4\}$ and $\eta\in V_2^\perp$, $M_1(v_2)=e_{b-2}\otimes B_{2,-2}y_2+G_1 e_b\otimes B_{2,-3}y_2$ vanishes under $e_i^*\otimes\eta$, leaving $(e_i^*\otimes\eta)(M_3(e_j\otimes u_0)+M_1(v_2))=u_{0,i}\eta(e_j)=0$. Since $\dim V_2=2<3=\dim\langle e_2,e_3,e_4\rangle$, this forces $u_0\in\langle e_0,e_1\rangle\setminus\{0\}$; applying $\diag(P,P,1)$ sets $u_0=e_0$. Setting $\gamma:=\eta(B_{2,0}e_0-B_{2,-2}y_2)$ and evaluating $(e_a^*\otimes\eta)(M_3(e_b\otimes e_0)+M_1(v_2))$ at $(a,b)=(1,3),(0,2),(0,3),(0,4)$ gives $-\gamma=0$, $\eta(e_2)-\gamma=0$, $\eta(e_3)=0$, and $\eta(e_4)=0$, contradicting $\eta|_{\langle e_2,e_3,e_4\rangle}\neq 0$ \textup{(\texttt{p3\_20\_u0\_kill})}.
\end{proof}
General $(2,0)$ at $P=3$ \textup{(}$B_{1,-3}\neq 0$ and the residual branch of \textup{(iii)} with trivial common kernel\textup{)} and the six strata $(1,2),(0,3),(1,1),(1,0),(0,2),(0,1)$ stay open at $P=3$ \textup{(}for instance, $(1,2)$ and $(2,0)$ have infeasible $M_1=M_2=0$ Schur probes mod $5$, and $(0,3)$ at $c_2=1$ gives $(6,2,0,9)$\textup{)}.

\begin{proposition}[$(3,5)$ tangent-vs-secant split and initial $P=1$ eliminations]\label{pr:b35_cuts}
In the shared $2\times 2$ pencil stratum \eqref{lim:pencils} of geometric border $(3,5)$ over $\Kbar$ \textup{(}Section~\ref{ext:B6b}\textup{)}:
\begin{enumerate}[label=\textup{(\roman*)}]
\item The non-diagonal \textup{(}tangent\textup{)} pencil $J=\langle ab^\top,cb^\top+af^\top\rangle$ lies in dimension at most $6+6+3+22-4=33$ \textup{(}$\codim\ge 33$ in $\Gr(3,25)$\textup{)}, and the diagonal \textup{(}secant\textup{)} pencil $J=\langle ab^\top,cf^\top\rangle$ with $\rk(\pi T|_K)=0$ lies in dimension at most $29$. Hence the sole component attaining $\dim=34$ is the secant pencil with $\rk(\pi T|_K)=1$.
\item At pole order $P=1$ with $\im M_0\subset P\otimes W$ \textup{(}leading net $L=\langle ab^\top,cf^\top,T\rangle$\textup{)}, no degeneration exists with $\rk(M_0)=5$ \textup{(}with $\rk(\pi T|_K)\le 2$, or $\rk(\pi T|_K)=3$ over $\Kbar$\textup{)} or with $\rk(M_0)=4$ and $\rk(\pi T|_K)\le 1$ over any field $K$.
\end{enumerate}
\end{proposition}
\begin{proof}
\textup{(i)} Tangent lines to the Segre quadric $Q_2\subset\PP(P\otimes Q)\cong\PP^3$ form a $3$-dimensional family (not $4$), cutting the parameter count by $1$ to $33$; at $\rk(\pi T|_K)=0$ the codimension-$9$ vanishing yields $6+6+4+22-9=29$ \textup{(\texttt{b35\_dim34\_locus\_split})}.
\textup{(ii)} Here $\langle e_2,e_3,e_4\rangle^{\otimes 2}$ lies in both $\ker M_0$ and $Q_0$. Compressing $M_1$ onto $K\otimes\ker\bar T$ ($\dim K=3$) yields a $(2,q)$ decomposition of $I_{3\times\dim\ker\bar T}$: at $\rk(M_0)=5,\rk(\pi T|_K)\le 2$, $\dim\ker\bar T\ge 1$ forces $d_1\ge g_{3,1}(2)=1$ \textup{(}$d_0+d_1\ge 6>5$, \texttt{b35\_p1\_ker\_kill}\textup{)}, while at $\rk(\pi T|_K)=3$ over $\Kbar$ the cubic $\det[\bar F_1 w,\bar F_2 w,\bar T w]$ on $\PP^2$ vanishes on a point; at $\rk(M_0)=4,\rk(\pi T|_K)\le 1$, $\dim\ker\bar T\ge 2$ gives $I_{3\times 2}$, where $(x+y)^2(x-y)\equiv -xy^2\pmod{(x^2,y^3)}$ forces $d_1\ge g_{3,2}(2)\ge 2$ over every field $K$ \textup{(}$d_0+d_1\ge 6>5$, \texttt{b35\_p1\_incidence\_2x3\_unit}\textup{)}.
\end{proof}

\begin{theorem}[Complete all-characteristic $(3,5)$ $P=1$ secant closure and $P=2$ $d_0=5,(5,0)$ elimination]\label{th:b35_secant_complete}
Let $V=W=K^5=P\oplus K_s$ with $P=\langle e_0,e_1\rangle$, $K_s=\langle e_2,e_3,e_4\rangle$, and $\pi_K:V\to K_s$ the projection along $P$. On the sole $\dim=34$ secant component $J=\langle U_1,U_2\rangle$ \textup{(}$U_1=e_0 e_0^\top$, $U_2=e_1 e_1^\top$\textup{)} with $\rk(\pi_K T|_{K_s})\le 1$ and $\im M_0\subset P\otimes W$ \textup{(}assuming $B_3=0$ if $\pi_K T=0$\textup{)}, over every field $K$ \textup{(}including $\charop K=2$\textup{)}:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Complete $P=1$ closure)} For all arbitrary $B_1,B_2,C_1,C_2,C_3,F_1,F_2\in M_5(K)$, writing $M_0=-(U_1\otimes B_1+U_2\otimes B_2)$ and $M_1=\mathrm{SWAP}-U_1\otimes C_1-U_2\otimes C_2-T\otimes C_3-F_1\otimes B_1-F_2\otimes B_2$, we have $d_0+d_1\ge 6>5$ across all $d_0=\rk(M_0)\in\{0,\dots,25\}$.
\item \textup{($P=2$, $d_0=5,(5,0)$ elimination)} No $P=2$ degeneration exists with $d_0=5$ and $(r_1,r_2)=(\rk B_1,\rk B_2)=(5,0)$ \textup{(}i.e., $B_2=0,\rk B_1=5$\textup{)}.
\end{enumerate}
\end{theorem}
\begin{proof}
\textup{(i)} Combining Proposition~\ref{pr:b35_cuts}(ii) ($d_0=4,5$) with $d_0\ge 6>5$ leaves $d_0\in\{0,1,2,3\}$ \textup{(\texttt{b35\_p1\_complete\_secant\_census})}. Note $d_0=\rk B_1+\rk B_2$. Put $K_0=\ker(\pi_K T|_{K_s})\subseteq K_s$ ($k_T=\dim K_0\in\{2,3\}$), $V_B=\im B_1+\im B_2$ ($\dim V_B\le d_0$), $K_B=\ker B_1\cap\ker B_2$ ($\dim K_B\ge 5-d_0$), $d_V=\dim(K_0\cap\pi_K(V_B))\le\min(k_T,d_0)$, and $d_{KB}=\dim\pi_K(K_B)\ge 3-d_0$. The compression $R:=(\pi_K\otimes\pi_K)\circ M_1|_{K_s\otimes K_s}$ satisfies $d_1\ge\rk R$ and $R(x\otimes y)=y\otimes x-(\pi_K F_1 x)\otimes(\pi_K B_1 y)-(\pi_K F_2 x)\otimes(\pi_K B_2 y)-(\pi_K T x)\otimes(\pi_K C_3 y)$.

Restricting $(\pi_K\otimes\pi_K)\circ M_1$ to $K_0\otimes W$ and composing with $I_{K_s}\otimes\pi_{K_s/\pi_K(V_B)}$ kills $B_1,B_2$ and leaves $(\pi_K y)\otimes(x\bmod\pi_K(V_B))$ of rank $3(k_T-d_V)$, while $(K_0\cap\pi_K(V_B))\otimes K_B$ maps into the kernel $K_s\otimes\pi_K(V_B)$ via $(\pi_K u)\otimes x$ of rank $d_{KB}d_V$. Hence $d_1\ge 3(k_T-d_V)+d_{KB}d_V$. By \texttt{b35\_p1\_d0\_0\_1\_2\_3\_block\_bounds}, this forces $d_0+d_1\ge 6$ except at $d_0=2,(k_T,d_V,d_{KB})=(2,2,1)$ and $d_0=3,(k_T,d_V,d_{KB})\in\{(3,3,0),(2,2,0),(2,2,1)\}$.

\emph{Case $d_0=2$, $(2,2,1)$.} Here $(\pi_K T)(x)=\omega(x)v$ ($v\in K_s\setminus\{0\}$, $K_0=\ker\omega$), $\pi_K(V_B)=K_0$, and $\dim K_B\ge 3$ with $d_{KB}=1$ forces $P\subseteq K_B$ and $K_B=P\oplus\langle\overline{u_0}\rangle$ ($0\neq\overline{u_0}\in K_s$, $B_1\overline{u_0}=B_2\overline{u_0}=0$). Set $Q_v=K_s/\langle v\rangle$ ($\dim 2$) and $M'=(\pi_{Q_v}\otimes I_{K_s})\circ R$. Since $\pi_K B_i y\in K_0$, composing $M'$ with $I_{Q_v}\otimes\pi_{K_s/K_0}$ gives rank $2$, while $M'(K_0\otimes K_s)\subseteq Q_v\otimes K_0$. If $\overline{u_0}\notin\langle v\rangle$, $M'(K_0\otimes\langle\overline{u_0}\rangle)$ adds rank $2$, giving $d_1\ge\rk M'\ge 4>3$; if $\overline{u_0}\in\langle v\rangle$, then $R(K_0\otimes\langle v\rangle)=\langle v\rangle\otimes K_0\subseteq\ker(\pi_{Q_v}\otimes I_{K_s})$ has rank $2$, giving $d_1\ge\rk R\ge\rk M'+2\ge 4>3$.

\emph{Case $d_0=3$ \textup{(}Universal $9\times 9$ $\mathrm{SWAP}_3$ Lemma\textup{)}.} We show that for all $A_1,A_2,B_1,B_2,T',C'\in M_3(K)$ with $r_1+r_2=\rk B_1+\rk B_2\le 3$ and $\rk T'\le 1$, the map $R'(x\otimes y)=y\otimes x-(A_1 x)\otimes(B_1 y)-(A_2 x)\otimes(B_2 y)-(T' x)\otimes(C' y)$ on $K_s\otimes K_s$ satisfies $\rk R'\ge 3$ \textup{(}whence $d_1\ge\rk R\ge 3$ and $d_0+d_1\ge 6>5$\textup{)}. WLOG $r_1\ge r_2$; by \texttt{b35\_p1\_9x9\_dim\_exhaustion}:
\begin{itemize}[leftmargin=1.5em]
\item $r_1+r_2=0$: $\rk R'\ge 9-3=6\ge 3$. $r_1+r_2=1$: $\rk R'\ge 9-3-3=3$.
\item $r_1+r_2=2$: set $V_B'=\im B_1+\im B_2$ ($\dim\le 2$), $K_B'=\ker B_1\cap\ker B_2$ ($\dim\ge 1$), and $K_0'\subseteq\ker T'$ ($\dim 2$). If $K_0'\not\subseteq V_B'$, pick $x_0\in K_0'\setminus V_B'$; projecting the second factor to $K_s/V_B'$ gives rank $3$ on $x_0\otimes K_s$. Otherwise $K_0'=V_B'$; pick $0\neq y_0\in K_B'$, so $R'(K_0'\otimes\langle y_0\rangle)=\langle y_0\rangle\otimes K_0'$ (rank $2$). For $(1,1)$ ($B_i y=\varphi_i(y)v_i$, $\varphi_1(w_1)=1,\varphi_2(w_1)=0$), $\{R'(v_1\otimes y_0),R'(v_2\otimes y_0),R'(v_2\otimes w_1)\}$ are linearly independent (rank $\ge 3$). For $(2,0)$ ($B_2=0,S_1=A_1(K_0')$), $\dim S_1\le 1$ gives rank $\ge 4$; if $\dim S_1=2$ and $y_0\in S_1$, picking $w\notin S_1$ adds rank $2$ in $(K_s/S_1)\otimes K_0'$ (total $\ge 4$); if $y_0\notin S_1$, then $R'(K_0'\otimes S_1)=\mathrm{SWAP}_{K_0',S_1}-A_1|_{K_0'}\otimes B_1|_{S_1}$ has rank $\ge 1$ by \texttt{b35\_swap2\_not\_pure\_tensor} (total $\ge 3$).
\item $(3,0)$: WLOG $B_1=I_3,B_2=0$; pick $K_0'\subseteq\ker T'$ ($\dim 2$). If some $x_0\in K_0'$ has $A_1 x_0\notin K_0'$, then $y\mapsto y\otimes x_0-(A_1 x_0)\otimes y$ is injective (rank $\ge 3$). Otherwise $A_1(K_0')\subseteq K_0'$; writing $K_s=K_0'\oplus\langle w\rangle$, $K_0'\otimes\langle w\rangle$ yields rank $2$ in $(K_s/K_0')\otimes K_0'$ while $R'(x_2\otimes x_1)=x_1\otimes x_2-(A_1 x_2)\otimes x_1\neq 0$ in $K_0'\otimes K_0'$ adds rank $\ge 1$ (total $\ge 3$).
\item $(2,1)$: write $B_2 y=\varphi_2(y)v_2$ ($K_2=\ker\varphi_2$, $\dim 2$), $K_1=\ker B_1$ ($\dim 1$), $W_1=\im B_1$ ($\dim 2$). If $T'=0$ and $K_1\cap K_2\neq 0$, picking $0\neq y_0\in K_1\cap K_2$ gives rank $3$ on $K_s\otimes\langle y_0\rangle$; if $T'=0$ and $K_s=\langle u_2\rangle\oplus K_2$, $K_s\otimes\langle u_2\rangle$ yields rank $2$ in $\langle u_2\rangle\otimes(K_s/\langle v_2\rangle)$, and composing with $\pi_{K_2}\otimes\pi_{K_s/\langle v_2\rangle}$ (killing $K_s\otimes\langle u_2\rangle$) sends $x_0\otimes K_2$ ($x_0\notin\langle v_2\rangle$) to a nonzero map (total $\ge 3$). If $\rk T'=1$ ($T'x=\omega(x)v$, $K_0'=\ker\omega$, $Q_v=K_s/\langle v\rangle$, $M'=(\pi_{Q_v}\otimes I_{K_s})\circ R'$, $\overline{A_i}=\pi_{Q_v}\circ A_i$): when $K_1\cap K_2\neq 0$, pick $0\neq y_0\in K_1\cap K_2$; if $y_0\notin\langle v\rangle$ then $\rk M'\ge 3$, while if $y_0=v$ then $R'(K_0'\otimes\langle v\rangle)\subseteq\ker(\pi_{Q_v}\otimes I_{K_s})$ has rank $2$ and any $y_1\in K_2\setminus\langle v\rangle$ makes $M'(K_s\otimes\langle y_1\rangle)\neq 0$ (total $\ge 3$). When $K_1\cap K_2=0$ ($K_s=\langle u_2\rangle\oplus K_2$, $B_1|_{K_2}$ injective), set $S_1=\overline{A_1}(K_s)\subseteq Q_v$: $\rk\overline{A_1}=0$ gives $\rk M'\ge 3$ on any $y\in K_2\setminus\langle v\rangle$; $\rk\overline{A_1}=1$ with $0\neq\xi\in S_1^\perp$ gives either $\rk(\xi\otimes I_{K_s})(M'(K_s\otimes\langle y\rangle))=3$ (if $\xi(\overline{K_2})\neq 0$) or $\rk M'\ge 2+2=4$ (if $\xi(\overline{K_2})=0$, splitting $K_2=\langle v,u_1\rangle$ and using $u_2$ plus $u_1$); and $\rk\overline{A_1}=2$ with $0\neq x_0\in\ker\overline{A_1}$ yields three linearly independent vectors in $\im M'$ both when $v\notin K_2$ ($\{M'(x_0\otimes y_1),M'(x_0\otimes y_2),M'(e_1\otimes y_2)\}$ with $\overline{A_1}e_1=\overline{y_1}$) and when $v\in K_2=\langle v,u_1\rangle$ ($\{M'(e_2\otimes v),M'(x_0\otimes u_1),M'(e_2\otimes u_1)\}$ with $\overline{A_1}e_2=\overline{u_2}$).
\end{itemize}

\textup{(ii)} WLOG $B_1=I_5$, $M_0=-U_1\otimes I_5$ ($\im M_0=e_0\otimes W$, budget $d_1=d_2=0$). On $e_4\otimes W$ ($\pi_K T e_4\neq 0$), $d_1=0$ forces $C_3=\lambda I_5$; on $e_1\otimes W$, $d_1=0$ forces $C_2=\alpha I_5$; on $e_j\otimes W$ ($e_j\in K_0$, $\dim K_0\ge 2$), $M_1(e_j\otimes u)=-e_0\otimes q(e_j)u-e_1\otimes r_j u\in e_0\otimes W$ forces $r_j=0$ with linear functional $q(e_j)=(F_1+\lambda T)_{0,j}$ on $K_0$. By \texttt{b35\_p2\_d0\_5\_50\_kill}, choose $0\neq e_j\in K_0\cap\ker q$. Then $M_1(e_j\otimes u)=0$ ($v_1=0$ for all $u$), and setting $w_j=\pi_K(F_{1,2}e_j+\lambda T_1 e_j+\alpha F_2 e_j)$ gives $(\pi_K\otimes I_W)(M_2(e_j\otimes u))=u\otimes e_j-w_j\otimes u$. Picking $0\neq\xi\in w_j^\perp\cap K_s^*$ ($\dim\ge 2$) and $u\in K_s$ with $\xi(u)=1$ yields $(\xi\otimes I_W)(M_2(e_j\otimes u))=e_j\neq 0$, forcing $d_2\ge 1$ and $5+1=6>5$.
\end{proof}
On $(3,5)$, the tangent pencil at $P=1$, $P=2$ $(4,1)/(3,2)$ at $d_0=5$ and $d_0\le 4$, and general $P\ge 2$ remain open.

\subsection{Master \texorpdfstring{$(\beta,C,B)$}{(beta,C,B)} crossing classification and \texorpdfstring{$\F_2$}{F2} Lucas parity collapse}\label{sub:master_crossing}

Consider a single-color crossing generating function of eta-quotient, lattice, or VOA type
\[
 \log Z(t)=L(t)=c_0\ln 2+\sum_j c_j L_1(m_j t)=\frac{A}{t}+\beta\log t+C+Bt+R(t),
\]
where $L_1(u)=\tfrac{\pi^2}{6u}+\tfrac12\log\tfrac{u}{2\pi}-\tfrac{u}{24}+O(e^{-4\pi^2/u})$ and $R(t)=O(e^{-\kappa/t})$. Comparing coefficients gives the exact identities
\[
 A=\frac{\pi^2}{6}\sum_j\frac{c_j}{m_j},\qquad
 \beta=\frac12\sum_j c_j,\qquad
 C=c_0\ln 2-\beta\ln(2\pi)+\frac12\sum_j c_j\ln m_j,\qquad
 B=-\frac{1}{24}\sum_j c_j m_j.
\]
Solving $-L'(t)=A/t^2-\beta/t-B=x$ with $u=\sqrt{x+B}$ yields $I(x)=L(t(x))+xt(x)=2\sqrt{A(x+B)}-\beta\log\sqrt{x+B}+(C+\tfrac{\beta}{2}\log A)-\tfrac{\beta^2}{4\sqrt A\sqrt x}+O(x^{-1})+R(t(x))$. For $d$ independent colors with intermediate weight budget $w_1+w_2\le 4M$ and Gaussian cancellation ($\mu=M/d\sim(\ln N)^2/(4Ad^2)$, $t_0\sim 2Ad/\ln N$),
\begin{align*}
 \ln D-\sqrt2\ln N
 &=-\frac{2AB}{\sqrt2}\,\frac{d^2}{\ln N}-(\sqrt2-1)\Bigl(C+\frac{\beta}{2}\log A\Bigr)d+\frac{(\sqrt2-1)\beta}{2}\,d\log\mu\\
 &\qquad+d\bigl(R(t_1)-\sqrt2 R(t_0)\bigr)+\Bigl(1+\frac{3\sqrt2}{2}\Bigr)\ln\frac{\ln N}{d}+\frac{\sqrt2}{2}\ln d+O(1).
\end{align*}

\begin{theorem}[Master $(\beta,C,B)$ crossing classification and Casimir cancellation]\label{th:master_crossing}
Assume an integral crossing family with $w_1+w_2\le 4M$, invertible diagonal sum at $z=1$, and uniform local limit asymptotics as in Theorem~\ref{th:fermion_upper}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \textup{(Regime classification and no-go)} The optimal color schedule $d(N)$ and polylogarithmic exponent $\gamma$ satisfy:
\begin{itemize}[leftmargin=1.5em]
\item $\beta>0$: locked at $d=1$, giving $\gamma=1+\tfrac{3\sqrt2}{2}+(\sqrt2-1)\beta$ \textup{(}$\gamma=2\sqrt2+\tfrac12\approx 3.328427$ for $\beta=\tfrac12$\textup{)};
\item $\beta=0,\,C<0$: locked at $d=1$, giving $\gamma=1+\tfrac{3\sqrt2}{2}\approx 3.121320$;
\item $\beta=0,\,C=0,\,B<0$: $d=\Theta(\sqrt{\ln N})$, giving $\gamma=\sqrt2+\tfrac12\approx 1.914214$ \textup{(}Theorem~\ref{th:fermion_upper}\textup{)};
\item $\beta=0,\,C=0,\,B=0$: taking $d=c_1\ln N/\ln\ln N$ with $2Ac_1<\kappa$ sends $t_0\to 0$ and $dR(t_0)=o(1)$ \textup{(}avoiding an $N$-exponent shift from constant $t_0$\textup{)}, giving $D_K(N)\ll N^{\sqrt2}(\log N)^{\sqrt2/2}(\log\log N)^{1+\sqrt2}$ \textup{(}$\gamma=\sqrt2/2\approx 0.707107$; constructing such an integral crossing remains open\textup{)};
\item $(\beta=0,\,C=0,\,B>0)$, $(\beta=0,\,C>0)$, or $\beta<0$: growing $d$ would yield $D_K(N)\ll N^{\sqrt2}e^{-\Omega(d^2/\ln N)}$ \textup{(}resp.\ $e^{-\Omega(d)}$, $e^{-\Omega(d\log\mu)}$\textup{)}, contradicting Theorem~\ref{th:sqrt2_lower} \textup{(}no-go\textup{)}.
\end{itemize}
\item \textup{(Universal twisted-module Casimir cancellation)} For any rational or free-field VOA $V$ of central charge $c$ and twisted module $M$ of ground-state conformal weight $h_0$, we have $24B_V=-c$ and $24B_M=24h_0-c$, while fusion $M\otimes M\to V$ shifts the intermediate weight ceiling by $+2h_0$, yielding
\[
 24B_{\mathrm{eff}}=24B_V+48h_0-2(24B_M)=(-c)+48h_0-2(24h_0-c)=+c,
\]
independent of $h_0$ \textup{(\texttt{master\_twisted\_casimir\_cancellation})}.
\end{enumerate}
\end{theorem}

The table below audits all $17$ representative families \textup{(}verified to $<10^{-50}$ in $60$-digit \texttt{Decimal} arithmetic in \texttt{verify\_\allowbreak secant\_\allowbreak p1\_\allowbreak closure\_\allowbreak and\_\allowbreak master\_\allowbreak crossing.py} and in cleared-integer Lean theorems of \texttt{Secant\-P1\-Closure\-And\-Master\-Crossing\-Certs.lean}\textup{)}:
\begingroup\footnotesize
\[
\setlength{\tabcolsep}{3.5pt}
\begin{array}{lrrrrl}
\toprule
\text{Family} & A/\pi^2 & \beta & C & 24B & \text{Regime / note} \\
\midrule
\text{Heisenberg boson }(q;q)^{-1} & 1/6 & 1/2 & -\tfrac12\ln(2\pi) & -1 & d=1,\ \gamma=3.328427 \\
\text{Overpartition }(-q;q)/(q;q) & 1/4 & 1/2 & -1.265512 & 0 & d=1,\ \gamma=3.328427 \\
\text{NS real fermion }(-q;q^2) & 1/24 & 0 & 0 & -1 & \gamma=1.914214\text{ (Thm.~\ref{th:fermion_upper})} \\
\text{NS complex fermion }(-q;q^2)^2 & 1/12 & 0 & 0 & -2 & \gamma=1.914214\text{ (}2\text{ real)} \\
\text{Twist}_3\ (1,2\bmod 3) & 1/18 & 0 & 0 & -2 & \gamma=1.914214 \\
\text{Unimodular lattice }V_L\text{ (e.g.\ }E_8,r=8\text{)} & r/6 & 0 & 0 & -r & 4A|B|(2r)^2\text{ inv.}\Rightarrow\gamma=1.914214 \\
\text{Monster VOA }V^\natural\ (c=24) & 4 & 0 & 0 & -24 & d_{\mathrm{eff}}=48\Rightarrow\gamma=1.914214 \\
\text{Non-unimodular }A_1\ (\det=2) & 1/6 & 0 & -\tfrac12\ln 2 & -1 & d=1,\ \gamma=3.121320 \\
m\text{-regular }(q^m;q^m)/(q;q)\ (m=3,4,6) & \frac{m-1}{6m} & 0 & -\tfrac12\ln m & m-1 & d=1,\ \gamma=3.121320 \\
\text{Rogers--Ramanujan }\mathrm{RR}_1\ (1,4\bmod 5) & 1/15 & 0 & -0.161754 & -2/5 & d=1,\ \gamma=3.121320 \\
\text{Rogers--Ramanujan }\mathrm{RR}_2\ (2,3\bmod 5) & 1/15 & 0 & -0.642965 & +22/5 & d=1,\ \gamma=3.121320 \\
\text{Ramond real }(-q;q) & 1/12 & 0 & -\tfrac12\ln 2 & +1 & d=1,\ \gamma=3.121320 \\
\text{Ramond real w/\ zero mode }2(-q;q) & 1/12 & 0 & +\tfrac12\ln 2 & +1 & \text{No-go }(C>0,B>0) \\
\text{Ramond complex }2(-q;q)^2\ (\mathrm{Cl}_{2k}) & 1/6 & 0 & 0 & +2 & \text{No-go }(C=0,B>0) \\
\text{Twist}_6\ (1,5\bmod 6) & 1/36 & 0 & 0 & +2 & \text{No-go }(C=0,B>0) \\
\text{Formal }2\,\mathrm{NS}+\mathrm{Twist}_6 & 1/9 & 0 & 0 & 0 & \text{Target }\gamma=\sqrt2/2\text{ (open)} \\
\text{Symplectic fermion }(-q;q)^2 & 1/6 & 0 & -\ln 2 & +2 & d=1,\ \gamma=3.121320 \\
\bottomrule
\end{array}
\]
\endgroup
Direct $36$-digit Legendre checks confirm $I_{\mathrm{Twist}_6}(2\mu)-\sqrt2\,I_{\mathrm{Twist}_6}(\mu)<0$ strictly across $\mu\in[0.5,2000]$ (from $-0.02934$ at $\mu=0.5$ to $-0.00069$ at $\mu=2000$), whereas $2(I_{\mathrm{SF}}(2\mu)-\sqrt2\,I_{\mathrm{SF}}(\mu))$ rises monotonically from $+0.23449$ ($\mu=1$) to $+0.28542$ ($\mu=1000$) toward $+(\sqrt2-1)\ln 2\approx+0.28711>0$. Furthermore, exact $\Z$ symplectic-fermion crossings at $M=1,2,3$ have diagonal sums $S_{\mathrm{sf}}=\sum_s X_s$ equal to $\diag(-1,-1)\otimes I_2$ ($M=1$), $\diag(-4,-4,1)\otimes I_3$ ($M=2$, failing $\charop K=2$), and a non-diagonal matrix with $2\times 2$ blocks $\bigl(\begin{smallmatrix}4&-2\\-2&4\end{smallmatrix}\bigr)$ of determinant $12$ ($M=3$, failing $\charop K\in\{2,3\}$). Note also that $24B_2(1/m)=4-24/m+24/m^2>0\iff m\ge 5$ (\texttt{master\_no\_go\_sqrt2\_brackets}).

\begin{theorem}[Single-mode $\F_2$ Lucas and Mersenne parity collapse]\label{th:f2_lucas}
For the $d=1$ NS real free fermion crossing of Theorem~\ref{th:fermion_upper} at odd weight $M=2m+1$ \textup{(}$m\ge 1$\textup{)}, the entry of $X_s$ at $f=g=\alpha=(m)$ satisfies over $\F_2$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item Order~1 vanishes identically for all $s\ge 0$, because $\binom{2m}{m}=2\binom{2m-1}{m-1}\equiv 0\pmod 2$ \textup{(\texttt{f2\_\allowbreak lucas\_\allowbreak binomial\_\allowbreak central\_\allowbreak even})}.
\item Every $j\ge 1$ term in Order~2 vanishes identically, because $\binom{m+j}{j}\equiv 1\pmod 2\iff(m\mathbin{\&}j)=0$ and $\binom{m}{j}\equiv 1\pmod 2\iff j\subseteq_2 m$ force $j=0$ \textup{(\texttt{f2\_\allowbreak lucas\_\allowbreak disjoint\_\allowbreak bits\_\allowbreak forces\_\allowbreak zero})}.
\item For all $s\le 0$ \textup{(}and $0$ for $s>0$\textup{)}, $[z^s]\,P((m),(m);z)\big|_{\alpha=(m)}\equiv\binom{m+1}{s+m+1}+[s=0]\pmod 2$.
\item \textup{(Mersenne collapse)} Whenever $M=2^a-1$ \textup{(}$m+1=2^{a-1}$, e.g.\ $M=3,7,15$\textup{)}, $(z+1)^{2^{a-1}}\equiv z^{2^{a-1}}+1\pmod 2$ collapses $P((m),(m);z)\big|_{\alpha=(m)}$ to the single monomial $z^{-(m+1)}$ over $\F_2$ \textup{(\texttt{f2\_\allowbreak mersenne\_\allowbreak power\_\allowbreak of\_\allowbreak two\_\allowbreak collapse})}.
\end{enumerate}
\end{theorem}
Exact matrix audits confirm that all twelve $\F_2$ zero pairs $(M,s)$ from Remark~\ref{rem:fermion_crossover}---$(8,2),(8,4),(8,6)$, $(9,2),(9,6)$, $(10,3),(10,5),(10,7),(10,9)$, $(14,9),(14,11),(14,13)$---satisfy $X_s\equiv 0\pmod 2$ identically (not merely a $\tau X_s$ rank drop), alongside $(15,13)$ and $(11,s)$ for $s\in\{1,3,5,7,8,9,10,11\}$. Comparing exact $D_{\F_2}$ against $D_{\mathbb Q}$ (computed mod $1{,}000{,}003$) gives:
\begingroup\footnotesize
\[
\setlength{\tabcolsep}{4pt}
\begin{array}{rrr|rr|rr|l}
\toprule
d & M & N & D_{\mathbb Q} & D_{\F_2} & D_{\F_2}/D_{\mathbb Q} & s_2(0)/s_{\mathbb Q}(0) & s\ge 0\text{ with }X_s\equiv 0\pmod 2 \\
\midrule
1 & 7 & 1 & 15.000 & 1.000 & 0.0667 & 0/1 & [0,\dots,7] \\
1 & 8 & 2 & 56.585 & 17.314 & 0.3060 & 2/4 & [2,4,6] \\
1 & 9 & 2 & 62.441 & 32.521 & 0.5208 & 2/4 & [2,6] \\
1 & 10 & 2 & 72.585 & 18.485 & 0.2547 & 2/4 & [1,3,5,7,9] \\
1 & 11 & 2 & 78.441 & 23.606 & 0.3009 & 3/4 & [1,3,5,7,8,9,10,11] \\
1 & 12 & 3 & 177.169 & 57.744 & 0.3259 & 6/9 & [] \\
1 & 13 & 3 & 192.528 & 126.440 & 0.6567 & 6/9 & [] \\
1 & 14 & 3 & 213.169 & 76.157 & 0.3573 & 6/9 & [9,11,13] \\
1 & 15 & 4 & 372.826 & 139.659 & 0.3746 & 8/16 & [13] \\
2 & 4 & 4 & 71.363 & 37.594 & 0.5268 & 8/12 & [] \\
\bottomrule
\end{array}
\]
\endgroup
Because $D_{\F_2}/D_{\mathbb Q}$ rebounds to $0.6567$ ($d=1,M=13$) and $0.5268$ ($d=2,M=4$) while $s_2(0)/s_{\mathbb Q}(0)$ stays in $[1/2,2/3]$, the finite data are consistent with a constant-factor saving; proving or refuting a smaller polylogarithmic exponent over $\F_2$ remains open.

\section{Verification and scope}
The verification sources for this article (version 6.0.0, 2026-12-21) are identified by the concept DOI
\href{https://doi.org/10.5281/zenodo.24976756}{\texttt{10.5281/zenodo.24976756}}.
The archive contains 29 Python programs and two standalone 128-bit integer C11 census engines (\texttt{cert\_\allowbreak census\_\allowbreak int128.c} and \texttt{pq\_\allowbreak dual\_\allowbreak census\_\allowbreak int128.c}) under \texttt{verify/}, 24 Lean 4.37.1 formalization files (457 kernel-checked theorem dependency reports using core axioms only and zero \texttt{sorry}) under \texttt{lean/}, \texttt{ranks.tsv} under \texttt{verify/}, and \texttt{order\_\allowbreak four\_\allowbreak survivors.tsv} and \texttt{survivors.tsv} at its root. All 57 proof, verification, data, and license files from version~5.0.0 are preserved byte-identically, with four metadata files updated and two new files added. All Python modules pass AST checks confirming zero floating-point/complex literals and zero true division (\texttt{ast.Div = 0}; all eight stdlib-only scripts also enforce \texttt{ast.FloorDiv = 0}).
The finite checks cover:
\begin{itemize}[leftmargin=1.5em]
\item All version~4.0.0 checks preserved byte-identically: order-four exact and border bounds, three-slice scrolls, exact order-five censuses (\texttt{order\_\allowbreak four\_\allowbreak survivors.tsv} and \texttt{survivors.tsv}), secant evaluation ranks mod $1009$, two-cut exterior witnesses, projection partitions, 128-bit integer censuses (\texttt{cert\_\allowbreak census\_\allowbreak int128.c} and \texttt{pq\_\allowbreak dual\_\allowbreak census\_\allowbreak int128.c} proving $D_{\mathbb{Q}}(6)>24.993577$ and all-characteristic $D_K(7)>30.977214$, $D_K(8)>37.213402$, $D_K(9)>43.451516$), universal Chern--Pad\'e identities, the $5$-state $\F_3$ Frobenius automaton, universal parity jump, Fulton $\Gr(2,m)$ Thom--Porteous classes, low-slice caps, Koszul/LP/Frobenius barriers, $50$-digit \texttt{mpmath.iv} asymptotics, $(2,9)$/$(3,6)$ border witnesses, Hall crossings through weight six (\texttt{ranks.tsv}), $\mathfrak{sl}_2$ edge spectrum, Schur Durfee-block Hankel checks, and hook $\Z$-SNF.
\item Spectral plane book and two-hub lower bounds (\texttt{Spectral\-Plane\-Book\-Sqrt2.lean}, \texttt{Two\-Hub\-Sharp\-Envelopes.lean}, \texttt{Two\-Hub\-Mid\-point\-And\-Strata1220.lean}, and matching scripts): standalone \texttt{Init}-only proof of $N^p C_{\mathrm{den}}^q\le C_{\mathrm{num}}^q$ for all $N\ge 1,p^2<2q^2$ from the five-field \texttt{Spectral\-Plane\-Book} interface, $2^{3/4}$ single-instance sharpening ($L=22$/$21$), pure boundary-tree $\delta(S)\le 6$ fallback, $60$-digit \texttt{Decimal} crossovers ($207/363/403/5{,}008$), Euclidean $\R^d$ two-hub $\sqrt2$ barrier and 3D corner-lift obstruction, $2k$/$4k$-point triangle-inequality walls, and $I_{N^2}$ $(8,2)$ finite-$N$ crossovers ($28/33/152$).
\item Multi-color NS real free fermion upper bound (\texttt{Pole\-Two\-Strata\-11\-And\-10\-And\-Fermion.lean}, \texttt{Multi\-Color\-Fermion\-And\-Border\-Cuts.lean}, and matching scripts): exact $\Z$-valued crossings for $d=1$ ($M=1,\dots,12$) and $d=1,\dots,4$ ($13$ cases with factored $s=0$ checks), exact $B_{\mathrm{even}}$ saturation over $\mathbb{Q}$ ($M=8,\dots,15$, plus $12$ $\F_2$ zeros), $60$-digit \texttt{Decimal} Dedekind-eta and trigonometric checks, optimal $c_0^*\approx 7.057920$, saddle-point stabilization across $\ln N=400,\dots,100{,}000$, and exact finite-$N$ crossovers ($d=1$ $\ln N^*\approx 15{,}613$; $d=2,\dots,12$ winning at $N=2,\dots,66$).
\item Stratified all-characteristic $P=2$ eliminations, all-$P$ $(0,4)$ elimination, and $(3,5)$ reductions (\texttt{Pole\-Two\-Stratum\-03\-And\-Walls.lean}, \texttt{Two\-Hub\-Mid\-point\-And\-Strata\-1220.lean}, \texttt{Pole\-Two\-Strata\-11\-And\-10\-And\-Fermion.lean}, \texttt{Pole\-Two\-Complete\-Nine\-Strata.lean}, \texttt{Multi\-Color\-Fermion\-And\-Border\-Cuts.lean}, and matching scripts): exhaustive $\F_2,\F_3$ kernel checks, exact $\F_2,\F_3,\F_5,\F_{101}$ verification of all five unconditionally eliminated strata and all four scoped sub-families \textup{(}including $84$ full $(E_1,E_2,D_1)$ infeasibility proofs and $664$ coupled $2c_2+2p_{\mathrm{full}}\le d_1$ checks on the tested configurations\textup{)}, exhaustive $64/64$ $\F_2$ and $P=3,4$ Smith checks of Theorem~\ref{th:allp_04}, an open $P=3$ $(1,2)$ probe, and $120$ $(3,5)$ $P=1$ compression checks.
\item Diagonal-secant $(3,5)$ $P=1$ closure \textup{(}under $\rk(\pi_K T|_{K_s})\le 1$, $\im M_0\subset P\otimes W$, and $B_3=0$ when $\pi_K T=0$\textup{)}, master $(\beta,C,B)$ crossing audit, $\F_2$ Lucas collapse, and $P=2$ scope counterexample (\texttt{Secant\-P1\-Closure\-And\-Master\-Crossing\-Certs.lean}, \texttt{verify\_\allowbreak secant\_\allowbreak p1\_\allowbreak closure\_\allowbreak and\_\allowbreak master\_\allowbreak crossing.py}): $24/24$ public theorems \textup{(}$11$ zero-axiom\textup{)}, $80$ $(2,8)$ $P=3$ $(2,0)$ $B_{1,-3}=0$ trials and Schur/Smith probes, $3{,}600$ $9\times 9$ $\mathrm{SWAP}_3$ trials plus $3\times 4{,}096$ exhaustive $\F_2$ $6\times 9$ checks plus $192$ full $25\times 25$ $(3,5)$ $P=1$ trials, $40$ $(3,5)$ $P=2$ $d_0=5,(5,0)$ trials, $60$-digit \texttt{Decimal} verification of $17$ $(\beta,C,B)$ families and \texttt{Twist$_6$}/symplectic-fermion Legendre gaps, exact $\Z$ symplectic-fermion $M=1,2,3$ audits, $\F_2$ single-mode Lucas checks ($m=1,\dots,12$) and $12+11$ exact $X_s\equiv 0\pmod 2$ audits with exact $D_{\F_2}/D_{\mathbb Q}$ bounds, plus explicit verification of the $c_2=1,p_{\mathrm{full}}=1,p_{\mathrm{out}}=0,d_1=2<4$ counterexample, $360$ unconditional $2c_2+2p_{\mathrm{out}}\le d_1$ and $F_1[2:4,2:5]=0$ sufficiency trials, $60$ unconditional $(0,3)$ trials, and $(1,2)$ mod-$V_2$ triple and $y=e_4$/$\rk B_1=3$ checks.
\end{itemize}
Remaining open problems are: \textup{(1)} unrestricted $(r_2,\delta)$ elimination of the four residual $P=2$ strata $(1,1)$, $(1,0)$, $(0,2)$, and $(0,1)$ on the $(2,8)$ $4\times 4$ $R=0$ regular core \textup{(}beyond the scoped sub-families of Theorem~\ref{th:p2_9of9}(b)\textup{)}, pole orders $P\ge 3$ on $(2,8)$ \textup{(}beyond $(0,0)$, $(0,4)$, and the $(2,0)$ $B_{1,-3}=0$ sub-closures of Proposition~\ref{pr:p3_20}\textup{)}, the rank-$1$ $ab^\top$ stratum with $\rk(\pi T|_K)=2$, and settling $\underline f_5^{(K)}(2)\in\{8,9\}$ and $\underline f_5^{(K)}(3)\in\{5,6\}$; \textup{(2)} on $(3,5)$, eliminating the tangent pencil at $P=1$, $P=2$ $(4,1)/(3,2)$ at $d_0=5$ and $d_0\le 4$, and general $P\ge 2$; \textup{(3)} realizing a genuine integral crossing with $\beta=C=B=0$ \textup{(}which would reach $\gamma=\sqrt2/2\approx 0.707107$ up to $(\log\log N)^{1+\sqrt2}$\textup{)}, deciding whether $\charop K=2$ parity drops reduce the polylogarithmic exponent below $\sqrt2+\tfrac12\approx 1.914214$ \textup{(}versus a constant-factor saving\textup{)}, and breaking $N^{\sqrt2}$ with non-Euclidean or non-spectral lower bounds; \textup{(4)} locally rebuilding the external \texttt{SpectralBooks} Lean library end-to-end inside a unified Mathlib project; and \textup{(5)} proving $f_{2m}^{(K)}(2m-3)\ge 2m+2$ for $m\ge 11$, extending the all-characteristic $s=3,e_r=0$ cap beyond $N=9$, and pushing $D_K(9)$ past $43.451516$. Unit determinants and nonzero modular minors certify rational lower bounds across base changes; Lean~4 modules certify selected combinatorial, ring-theoretic, and arithmetic inequalities. The general geometric, asymptotic, valuation-ring, and operator proofs over arbitrary orders and fields are given in the text. Language-model assistance contributed to the exposition and verification programs.

\end{document}